\documentclass[10pt,letterpaper]{article}
\usepackage[textwidth=510pt,textheight=700pt,top=50pt,headheight=0pt,headsep=0pt,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[bb=ncmbbr]{mathalpha}
\pdfmapfile{+mathalpha.map}
\usepackage{graphicx,booktabs,longtable,array,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor,tikz,pgfplots}
\usetikzlibrary{arrows.meta,positioning,calc}
\pgfplotsset{compat=1.18}
\usepackage{listings}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,bookmarksdepth=3]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Single-letter quantum capacity from environmental observables},
pdfauthor={Siddhartha Das},
pdfsubject={Localized observable comparison, spin and symmetric Lie-generator channels, Weyl noise, and complementary capacities}}
\makeatletter
\renewcommand{\tagform@}[1]{\maketag@@@{\textcolor{red}{(#1)}}}
\makeatother
\newtheoremstyle{redplain}{3pt}{3pt}{\itshape}{}{\color{red}\bfseries}{.}{.5em}{}
\newtheoremstyle{reddefinition}{3pt}{3pt}{\normalfont}{}{\color{red}\bfseries}{.}{.5em}{}
\newtheoremstyle{redremark}{3pt}{3pt}{\normalfont}{}{\color{red}\itshape}{.}{.5em}{}
\theoremstyle{redplain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{reddefinition}

\theoremstyle{redremark}

\newcommand{\mainheading}[1]{\par\smallskip\noindent\textit{#1.---}\enspace}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\N}{\mathcal N}
\newcommand{\E}{\mathcal E}
\newcommand{\Ic}{I_{\mathrm c}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newif\ifprintcertificatecode
\printcertificatecodefalse

\begin{document}
\begin{center}
{\large\bfseries Single-letter quantum capacity from environmental observables\par}
\vspace{8pt}
{\normalsize Siddhartha Das\textsuperscript{*}\par}
\vspace{4pt}
{\itshape
q4i, Centre for Quantum Science and Technology (CQST),\\
Center for Security, Theory and Algorithmic Research (CSTAR),\\
International Institute of Information Technology Hyderabad,\\
Gachibowli 500032, Telangana, India\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\ensuremath{*}}
\footnotetext[1]{\href{mailto:das.seed@iiit.ac.in}{das.seed@iiit.ac.in}}
\endgroup
\vspace{7pt}
\begin{list}{}{\setlength{\leftmargin}{54pt}\setlength{\rightmargin}{54pt}}
\item\relax

Quantum capacity sets the maximum rate of reliable quantum communication through a noisy channel, but its evaluation generally requires optimization over arbitrarily many uses. We give a finite sufficient criterion, controlled by Stinespring variance, that compares environmental observables with positive receiver measurements and yields exact unassisted quantum capacities for nondegradable Landau–Streater, Weyl, and symmetric Lie-generator channels. The resulting formulas show that positive communication rates can persist even as the optimal worst-case recovery error over the full input space approaches one. For sufficiently large spins, the converse also covers arbitrary correlated error patterns. The capacity gain over independent switches with the same marginals equals their total correlation, while mixed quantum error records replace pattern entropy by conditional entropy. A quadratic support theorem determines exact finite-block distances of complementary channels from entanglement-breaking and positive-partial-transpose channels. These environmental resource values can coincide at every block length for channels with different quantum capacities. Together, these results distinguish the environmental structure that certifies communication rates from environmental entanglement and optimal recovery on the full input space.

\end{list}

\mainheading{Motivation and background}
Quantum capacity quantifies the optimal rate at which a noisy channel can transmit quantum information with vanishing error. Its general formula
optimizes coherent information over arbitrarily many uses
\cite{Lloyd1997,Shor2002,Devetak2005}.
Correlated inputs can improve this rate, and no fixed block length
detects positive capacity for every channel
\cite{DuDiVincenzoShorSmolin1998,SmithSmolin2007,CubittEtAl2015}.
A single-letter formula therefore needs a converse controlling every
correlated input. We identify a physical structure that permits one.

For degradable channels, it is known that the environment
can be simulated from the receiver, which makes coherent information
additive \cite{DevetakShor2005,CubittRuskaiSmith2008}.
Conjugate degradability and information orders provide further cases
\cite{BradlerEtAl2010Conjugate,Watanabe2012Orders,CrossLiSmith2017Uniform,HircheRouzeFranca2022Orders}.
There are also explicit nondegradable families with exact capacities
\cite{SmithWu2025Nondegradable,LeditzkyEtAl2023Platypus,Tripodo2026PlatypusV2}.
We seek a quantitative condition that remains effective when
the optimal recovery error over the full input space is large.

Approximate degradability bounds the possible regularization gain
\cite{SutterEtAl2017Approximate,LeditzkyLeungSmith2018LowNoise}.
Exact low-noise formulas follow from near-maximal optimized one-use
coherent information \cite{BhaleraoEtAl2026LowNoise} or small optimized
recovery error \cite{MaoFang2026LowNoiseV2}.
Measurement comparisons and moving stationary inputs extend this
approach to other mixtures and open nondegradable families
\cite{Das2026LocalAnalysis}.
Must the receiver recover all input observables, or can it suffice
to control those determining the environmental output?

Our finite sufficient condition uses the operator space generated by
Kraus products in the complementary channel. A positive receiver
measurement resolves this space, while Stinespring variance controls
its compression through the channel. The comparison extends to every
block length and fixes the coherent-information maximum at a stationary
input. In spin and symmetric Lie-generator channels, the environment
sees only two nonconstant operator harmonics. Increasing representation
size reduces the required variance even when other observables remain
strongly disturbed. Weyl error sets realize the same comparison and
admit unrestricted open neighborhoods of exact capacity. Communication
remains unassisted; environmental observables enter only the analysis. Figure~\ref{fig:observable-certificate} summarizes the channel structure
and the steps leading from the one-use certificate to the exact capacity.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
 >=Latex,font=\small,
 channelbox/.style={draw=black!55,rounded corners=3pt,align=center,
                   inner sep=5pt,fill=white},
 receiverbox/.style={channelbox,draw=blue!65!black,fill=blue!4},
 environmentbox/.style={channelbox,draw=orange!80!black,fill=orange!7},
 proofbox/.style={channelbox,fill=black!3},
 physical/.style={->,thick,draw=black!70},
 inference/.style={->,thick,dashed,draw=black!55}]
\node[channelbox,text width=58pt,minimum height=33pt] (input) at (36,80)
  {Input state\\$\rho_A$};
\node[channelbox,text width=65pt,minimum height=33pt] (isometry) at (133,80)
  {Isometry\\$V:A\to B\otimes E$};
\node[receiverbox,text width=118pt,minimum height=39pt] (receiver) at (270,111)
  {Receiver $\N(\rho)$\\Positive measurement $\{E_z\}$};
\node[environmentbox,text width=118pt,minimum height=39pt] (environment) at (270,49)
  {Environment $\E(\rho)$\\$\mathsf S_E=\operatorname{span}\{K_b^\dagger K_a\}$};
\node[proofbox,text width=124pt,minimum height=67pt] (comparison) at (433,80)
  {\textbf{One-use certificate}\\[3pt]
   Environmental response\\controlled by the frame\\and Stinespring variance\\[2pt]
   Theorem~\ref{thm:main-criterion}};
\draw[physical] (input) -- (isometry);
\draw[physical] (isometry.east) -- ++(15,0) |- (receiver.west);
\draw[physical] (isometry.east) -- ++(15,0) |- (environment.west);
\draw[inference] (receiver.east) -- (comparison.west |- receiver.east);
\draw[inference] (environment.east) -- (comparison.west |- environment.east);
\node[proofbox,text width=133pt,minimum height=35pt] (joint) at (76,-16)
  {Positive joint-operator\\comparison};
\node[proofbox,text width=135pt,minimum height=35pt] (allblocks) at (254,-16)
  {Tensorization and\\relative-entropy comparison};
\node[receiverbox,text width=133pt,minimum height=35pt] (capacity) at (433,-16)
  {Stationarity at $\tau$\\$Q(\N)=\Ic(\tau,\N)$};
\draw[inference] (comparison.south) -- (433,12) -- (76,12) -- (joint.north);
\draw[inference] (joint) -- (allblocks);
\draw[inference] (allblocks) -- (capacity);
\end{tikzpicture}
\caption{From environmental observables to an exact communication rate.
Here $V$ defines the receiver channel $\N$ and its complement $\E$;
the $K_a$ are Kraus operators of $\N$, and $\{E_z\}$ is a positive
receiver measurement. Solid arrows describe the two Stinespring outputs;
dashed arrows describe steps of the proof. A receiver measurement and
its Stinespring variance control the environmental response at a faithful
stationary input $\tau$. The positive joint-operator comparison then
extends to arbitrary block lengths, and the stationary-input identity
fixes the quantum capacity $Q(\N)$ at the coherent information
$\Ic(\tau,\N)$. The measurement is a tool for the converse; it is
not an additional operation imposed on the communication protocol.
No degrading channel from receiver to environment is required.}
\label{fig:observable-certificate}
\end{figure}

The resulting separation from recent sufficient regimes is explicit.
For input dimension \(d\), the condition in
Ref.~\cite{BhaleraoEtAl2026LowNoise} is
\(Q^{(1)}(\N)\ge\log_2d-1/(12d^2)\); the general recovery condition in
Ref.~\cite{MaoFang2026LowNoiseV2} is
\(r_{\rm rec}(\N)\le10^{-5}/d\).
Our dimension-\(26\) balanced spin example instead has a two-bit
capacity deficit and optimal full-input recovery error \(3/4\).
A full-Choi-rank Weyl sequence has a diverging deficit and recovery
error tending to one. Symmetric \(SU(k)\) examples can also approach
unit relative quantum capacity at recovery error tending to one,
while retaining positive complementary capacity and a strict
quantum--private--classical hierarchy. Recovery here concerns arbitrary
states on the full input space; communication still permits encoding
across many uses.

Our all-block correlated-spin converse identifies total switch correlation
as the capacity gain over independent errors at fixed marginals. Any
receiver record adds its Holevo information, giving a conditional error
entropy despite noncommuting local noise. Each use is a finite carrier
group; repeated uses are independent.

A separate quadratic support theorem computes complementary-channel
distances and max-relative resources. Two channels can have identical
local noise marginals and calculated environmental resource profiles
at every block length, yet exact quantum capacities differing by
$\log_2 3$ qubits per use. For independent spin complements with
\(j\ge3/2\) and \(0<p<1\), every optimal entanglement-breaking
approximation to two or more environments requires a genuinely
multipartite entangled prepared output. This remains compatible with
single-letter receiver capacity. The resource optimization uses its
own support theorem.

\mainheading{Relation to prior work}
The proof uses the positive-test tensorization, stationary-input
identity, and entropy-transfer mechanism of
Ref.~\cite{BhaleraoEtAl2026LowNoise}. Arbitrary channel pairs and the
moving-optimizer argument are treated in
Ref.~\cite{Das2026LocalAnalysis}.
Our contribution is the localized Stinespring variance comparison and
its product-vector, partial-transpose, and Hermitian-coefficient
refinements. A complete faithful-anchor entropy-transfer proof uses
standard pinching tools
\cite{OgawaHayashi2004}, with the underlying implication attributed
to those works. The SM shows why the specific reduced
recovery inequality of Ref.~\cite[Eq.~(S109)]{Das2026LocalAnalysis}
cannot certify our balanced spin and Weyl centers. This separates
sufficient inequalities, not their shared tensorization framework.

The channel families are established. Landau--Streater channels and
their one-use spectra were studied in
Refs.~\cite{LandauStreater1993Original,FilippovKuzhamuratova2019LS}.
Lie-generator constructions are due to earlier representation-theoretic
work \cite{Ritter2005LieChannels}; Lo, Lee, and Hsieh analyze both noisy
spin and general irreducible \(SU(k)\) generators at small noise
\cite{LoLeeHsieh2026LSV6}.
Our formulas cover stated high-noise representation regimes.
Coherent-state and Berezin methods are established
\cite{AschieriRubaSolovej2024Semiclassical,AschieriRubaSolovej2025Projective}.
The canonical spin family agrees with the all-dimensional
Werner--Holevo construction only at spin one
\cite{Karimipour2024LSWH}; the distinction matters for capacity claims.

Positive complementary capacity and strict private advantages have
precedents, including low-noise examples
\cite{LeungWatrous2017,BhaleraoEtAl2026LowNoise}.
We use the established entropy-support-growth method
\cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}
and complementary capacity bounds
\cite{HircheLeditzky2023Complementarity}.
We give an explicit higher-rank endpoint witness and quantitative
capacity hierarchy in the certified families.
For environmental geometry we use established symmetry reductions,
covariant norm identities, and support optimization
\cite{VollbrechtWerner2001Symmetry,Breuer2005Rotational,
LKDW2018Approximate,NewWangDuan2017Rains,WangWang2008Rotational}.
Collective optimal separable approximation already occurs for Werner
states \cite{VollbrechtWerner2001Symmetry}. Our result evaluates the
noisy-spin optimization for arbitrary patterns and finite blocks.
The SM distinguishes entanglement within prepared outputs from
entanglement with a reference
\cite{MoravcikovaZiman2010}.

Operator-space constructions provide another close comparison
\cite{GaoJungeLaRacuente2018OperatorSpaces,GaoJungeLaRacuente2018TRO}.
Our Weyl channels belong to their modified-TRO construction, but its
shared quantum/private upper bound cannot attain \(Q\) for members
with \(P>Q\). The SM states this limitation precisely. None of these
comparisons claims to exclude every other route to an exact capacity.

\mainheading{Preliminaries}
All Hilbert spaces are finite dimensional, and logarithms are base two.
We write \(d_A=\dim A\), \(\mathcal L(A)\) for the linear operators on \(A\),
\(\mathbb{1}_A\) for its identity operator, and \(\id_A\) for the
identity channel on \(\mathcal L(A)\). A state is a positive semidefinite
operator of trace one; a faithful state is positive definite.
A quantum channel is a completely
positive, trace-preserving (CPTP) linear map. The symbol \(\circ\)
denotes composition of maps on operator spaces; juxtaposition denotes
ordinary operator multiplication. A Stinespring isometry
\(V:A\to B\otimes E\) defines complementary channels
\[
 \N(\rho)=\Tr_E[V\rho V^\dagger],\qquad
 \E(\rho)=\Tr_B[V\rho V^\dagger].
\]
We also write \(\N^c=\E\) for this choice of complement. A dagger
on a map denotes its Hilbert--Schmidt adjoint, which need not be a
channel. Quantum relative entropy and Shannon entropy are
\[
 D(\rho\Vert\sigma)=\Tr[\rho(\log_2\rho-\log_2\sigma)],
 \qquad H(\boldsymbol q)=-\sum_aq_a\log_2q_a.
\]
Here \(\boldsymbol q=(q_a)_a\) is a probability vector:
\(q_a\ge0\) and \(\sum_aq_a=1\). We set \(D=+\infty\) when
\(\operatorname{supp}(\rho)\subseteq\operatorname{supp}(\sigma)\)
fails and use \(0\log_2 0=0\). The binary entropy is
\(h_2(p)=H(p,1-p)\), for \(p\in[0,1]\).
The coherent information, its one-use maximum, and quantum capacity are
\begin{align}
 \Ic(\rho,\N)&=S(\N(\rho))-S(\E(\rho)),\qquad
 Q^{(1)}(\N)=\max_\rho \Ic(\rho,\N),\notag\\
 Q(\N)&=\sup_{n\ge1}\frac1n Q^{(1)}(\N^{\otimes n}).
 \label{eq:main-q}
\end{align}
Here \(S(\rho)=-\Tr[\rho\log_2\rho]\), and all input optimizations
are over density operators.

For a finite ensemble \(\{p_x,\rho_x\}_{x\in\mathcal X}\), where
\(p_x\ge0\), \(\sum_{x\in\mathcal X}p_x=1\), and each \(\rho_x\)
is an input state, let \(\bar\rho=\sum_{x\in\mathcal X}p_x\rho_x\).
Its output Holevo information is
\[
 \chi\bigl(\{p_x,\N(\rho_x)\}_{x\in\mathcal X}\bigr)
 =S(\N(\bar\rho))-\sum_{x\in\mathcal X}p_xS(\N(\rho_x)).
\]
The optimized Holevo information and one-use private information are
\begin{align}
 \chi(\N)&=\sup_{\{p_x,\rho_x\}_{x\in\mathcal X}}
       \chi\bigl(\{p_x,\N(\rho_x)\}_{x\in\mathcal X}\bigr),\notag\\
 P^{(1)}(\N)&=\sup_{\{p_x,\rho_x\}_{x\in\mathcal X}}
       \Bigl[\chi\bigl(\{p_x,\N(\rho_x)\}_{x\in\mathcal X}\bigr)
            -\chi\bigl(\{p_x,\E(\rho_x)\}_{x\in\mathcal X}\bigr)\Bigr].
 \label{eq:main-oneuse-classical-private}
\end{align}
The unassisted classical and private capacities satisfy
\begin{align}
 C(\N)&=\sup_{n\ge1}\frac1n\chi(\N^{\otimes n}),&
 P(\N)&=\sup_{n\ge1}\frac1nP^{(1)}(\N^{\otimes n}).
 \label{eq:main-classical-private-capacities}
\end{align}
These are the classical and private coding formulas
\cite{Holevo1998ClassicalCapacity,SchumacherWestmoreland1997ClassicalCapacity,Devetak2005}.
The suprema range over all finite alphabets and input ensembles.
Private signal states may be mixed. The Holevo information
\(\chi(\N)\) is a one-use quantity and need not equal \(C(\N)\).
All capacities below are unassisted unless an assistance subscript
is written explicitly.

We write \(\pi_A=\mathbb{1}_A/d_A\). Recovery of the complete input
is quantified by
\begin{equation}
 r_{\rm rec}(\N)=
 \inf_{\mathcal R\ {\rm CPTP}}
 \frac12\|\mathcal R\circ\N-\id_A\|_\diamond ,
 \label{eq:main-recovery}
\end{equation}
where \(\mathcal R:\mathcal L(B)\to\mathcal L(A)\) is a recovery
channel. This error allows arbitrary input references. Communication
codes may encode into suitable subspaces across many uses, so large
recovery error does not preclude positive capacity.

The normalized Choi state of \(\mathcal T:\mathcal L(A)\to\mathcal L(B)\)
is \(\omega_{\mathcal T}=(\id_R\otimes\mathcal T)
(|\Omega_{d_A}\rangle\langle\Omega_{d_A}|)\), where
\(R\simeq A\) and
\(|\Omega_{d_A}\rangle=d_A^{-1/2}\sum_{a=1}^{d_A}|a\rangle_R|a\rangle_A\).
Full Choi rank means \(\omega_{\mathcal T}>0\) on \(R\otimes B\).
We use \(\|\cdot\|_1\), \(\|\cdot\|_2\), and \(\|\cdot\|_\infty\)
for the trace, Hilbert--Schmidt, and operator norms.

Repeated-use additivity means
\(Q^{(1)}(\N^{\otimes n})=nQ^{(1)}(\N)\) for every \(n\).
We also prove additivity for products of separately certified
channels, without asserting additivity with an arbitrary outside
partner. The Supplemental Material (SM) defines the remaining
norms and entanglement measures and contains the proofs.

\mainheading{A comparison localized to environmental observables}
Choose a faithful input \(\tau\), with receiver and environmental
output spaces restricted to the supports of \(\N(\tau)\) and
\(\E(\tau)\), respectively. Stationarity for coherent information means
\(\left.\frac{d}{dt}\Ic(\tau+tX,\N)\right|_{t=0}=0\)
for every Hermitian \(X\) with \(\Tr[X]=0\).
For such a stationary input,
\begin{align}
 \E^\dagger(\log_2\E(\tau))-\N^\dagger(\log_2\N(\tau))
 &=\Ic(\tau,\N)\mathbb{1}_A,\\
 n\Ic(\tau,\N)-\Ic(\rho,\N^{\otimes n})
 &=D(\N^{\otimes n}(\rho)\Vert\N(\tau)^{\otimes n})
   -D(\E^{\otimes n}(\rho)\Vert\E(\tau)^{\otimes n}).
 \label{eq:main-deficit}
\end{align}
Thus a comparison at one product reference is enough to identify
the capacity. It is weaker than comparing every pair of input
states or requiring a degrading channel. The identity alone is
not a finite test; the following criterion supplies one.

For a receiver positive operator-valued measure (POVM)
\(\{E_z\}_{z\in\mathcal Z}\), with \(E_z\succeq0\) and
\(\sum_{z\in\mathcal Z}E_z=\mathbb{1}_B\), define
\begin{align}
 p_z&=\Tr(\N(\tau) E_z),&
 F_{\N(\tau)}(Y)&=\sum_z\frac{|\Tr(E_zY)|^2}{p_z},&
 \mathcal A_{\N(\tau)}(Y)&=\sum_z\frac{E_z\Tr(E_zY)}{p_z}.
 \label{eq:main-frame}
\end{align}
Zero effects are omitted.
\(\mathcal A_{\N(\tau)}:\mathcal L(B)\to\mathcal L(B)\) is the linear
frame map; it is generally not trace preserving. Its square root below
is the positive square root on Hilbert--Schmidt operator space.
The geometric form and the observable variance are
\begin{align}
 \mathcal G_{\E(\tau)}(Z)&=\Tr(Z^\dagger\E(\tau)^{-1/2}
                              Z\E(\tau)^{-1/2}),\\
 \Gamma_\N(T)&=\N^\dagger(T^\dagger T)
                    -\N^\dagger(T)^\dagger\N^\dagger(T).
 \label{eq:main-variance}
\end{align}
Here \(Z\in\mathcal L(E)\), \(T\in\mathcal L(B)\), and
\(\preceq\) denotes the positive semidefinite order.

\begin{theorem}[Localized variance criterion]
\label{thm:main-criterion}
Suppose \(\tau>0\) is stationary. Let \(v\ge0\) satisfy
\[
 \Gamma_\N(\mathcal A_{\N(\tau)}(Y))
       \preceq v F_{\N(\tau)}(Y)\mathbb{1}_A
 \quad\text{for every Hermitian }Y\in\mathcal L(B).
\]
For some \(0<\alpha<1\), set
\[
 \eta=2\alpha-\alpha^2-\frac{2\alpha^2v}{1-\alpha}.
\]
If \(0\le\eta\le1\) and
\begin{equation}
 \mathcal G_{\E(\tau)}(\E(X))
 \le\eta F_{\N(\tau)}(\N(X))
 \quad (X\in\mathcal L(A),\ X=X^\dagger,\ \Tr[X]=0),
 \label{eq:main-response}
\end{equation}
then \(Q^{(1)}(\N^{\otimes n})=n\Ic(\tau,\N)\) for every \(n\ge1\),
and \(Q(\N)=\Ic(\tau,\N)\).
For products of separately certified channels, quantum capacities
and one-use maxima add; the corresponding product of stationary
inputs is optimal at every block length.
\end{theorem}

The variance is a finite-dimensional quantity.
Choose a Hermitian Hilbert--Schmidt orthonormal basis
\(\{F_a\}_{a=1}^{d_B^2}\) of \(\mathcal L(B)\) and an auxiliary
coefficient register \(K\simeq\mathbb C^{d_B^2}\). Set
\[
 D_a=(\mathbb{1}_{BE}-VV^\dagger)(\mathcal A_{\N(\tau)}^{1/2}(F_a)\otimes \mathbb{1}_E)V,
 \qquad
 \mathsf M=\sum_{a,b}|a\rangle\langle b|\otimes D_a^\dagger D_b .
\]
The maximum of
\(\langle x\otimes\psi|\mathsf M|x\otimes\psi\rangle\)
over real unit vectors \(x\in\mathbb R^{d_B^2}\) and unit vectors
\(\psi\in A\) is a valid variance constant for Hermitian dual
observables. Readily computed upper bounds give the valid choice
\begin{equation}
 v=
 \min\!\left\{
 \left\|\sum_aD_a^\dagger D_a\right\|_\infty,\,
 \left\|\sum_aD_aD_a^\dagger\right\|_\infty,\,
 \lambda_{\max}(\mathsf M^{\Gamma_K}),\,
 \lambda_{\max}\!\left(\frac{\mathsf M+\mathsf M^{\Gamma_K}}{2}\right)
 \right\}.
 \label{eq:main-variance-bounds}
\end{equation}
Here \(\lambda_{\max}\) is the largest eigenvalue, and
\(\Gamma_K\) transposes the auxiliary coefficient register in
the chosen Hermitian basis. A positive-partial-transpose (PPT)
semidefinite relaxation can improve the bound further.
Because the required dual observables are Hermitian, their
coefficients in this basis are real. Restricting the relaxation
to partial-transpose-invariant states gives a still stronger test
and justifies the final symmetrized bound. The SM gives a strict
factor-two example. Product-vector and partial-transpose
relaxations are established matrix tools
\cite{Montanaro2013WeakMultiplicativity,DPS2002};
their use here is inside a measurement variance estimate.
These tests quantify variance inside
Theorem~\ref{thm:main-criterion}; they do not evaluate quantum
capacity independently.

The proof first bounds off-diagonal blocks of positive Stinespring
output operators. Positivity of the measurement effects then permits
one-factor conditioning and tensorization. Entropy transfer applies
to all positive joint output operators, which is stronger than a
quadratic comparison only on channel outputs. A pinched likelihood projector gives a direct proof at every
faithful receiver reference, including the maximally mixed reference.
Equation~\eqref{eq:main-deficit} completes the converse.

The environmental operator system explains the physical scope.
For Kraus operators \(K_a\),
\[
 [\E(\rho)]_{ab}=\Tr(\rho K_b^\dagger K_a),
 \qquad
 \mathsf S_E=\operatorname{span}\{K_b^\dagger K_a\}.
\]
The response in Eq.~\eqref{eq:main-response} is localized to this
system. The variance
bound must still hold on the full resolving frame, or on its
precisely defined input-accessible real range; it is not a bound
only on environmental moments. Such a frame can have small
variance even when the optimal recovery error over the full input space is large.

\mainheading{Noisy Landau--Streater channels}
For \(j\in\{1/2,1,3/2,\ldots\}\), let \(J_x,J_y,J_z\) be
the spin-\(j\) angular-momentum operators on the \(d=2j+1\)
dimensional space \(\mathcal H_j\). They satisfy
\(\sum_aJ_a^2=\kappa\mathbb{1}\), where \(\kappa=j(j+1)\).
The Landau--Streater channel \(\Phi_j\), its identity mixture,
and a complementary channel are
\begin{equation}
 \Phi_j(\rho)=\frac1\kappa\sum_{a=x,y,z}J_a\rho J_a,\qquad
 \N_{j,p}=(1-p)\id+p\Phi_j,\qquad
 \E_{j,p}=\N_{j,p}^c .
 \label{eq:main-ls}
\end{equation}
The error probability satisfies \(0\le p\le1\).
At \(\pi_{\mathcal H_j}=\mathbb{1}_{\mathcal H_j}/(2j+1)\),
the environmental state has eigenvalues
\((1-p,p/3,p/3,p/3)\), with entropy \(h_2(p)+p\log_2 3\).

\begin{proposition}[Exact spin-channel capacity]
\label{thm:main-ls}
For every physical spin \(j\ge18\), every \(p\in[0,1]\), and every
\(n\ge1\),
\begin{equation}
 Q^{(1)}(\N_{j,p}^{\otimes n})
 =n[\log_2(2j+1)-h_2(p)-p\log_2 3].
 \label{eq:main-ls-q}
\end{equation}
It also holds for every \(j\ge31/2\) on
\(1-10^{-12}\le p\le1\); in particular,
\(Q(\Phi_j)=\log_2[(2j+1)/3]\) for every \(j\ge31/2\).
Additional certified intervals are \(j=35/2\) for
\(9999/10000\le p\le1\), at \(j=27/2\) for
\(149/200\le p\le151/200\), and throughout
\begin{equation}
 j=\frac{25}{2},\qquad
 \frac{749}{1000}\le p\le\frac{751}{1000}.
 \label{eq:main-d26}
\end{equation}
In particular, \(Q(\N_{25/2,\,3/4})=\log_2(13/2)\).
For every positive physical spin and every noise probability,
\begin{equation}
 r_{\rm rec}(\N_{j,p})
 =1-\max\{1-p,p/3\}=\min\{p,1-p/3\}.
 \label{eq:main-ls-recovery}
\end{equation}
\end{proposition}

At balanced noise \(p=3/4\), all four environmental eigenvalues
are equal and the optimal recovery error is \(3/4\);
at the pure Landau--Streater endpoint it is \(2/3\).
These values are separated from the small-recovery regime by a
constant. The certified spin values are sufficient bounds, not
boundaries of additivity.
Even a joint recovery on \(n\) uses has error
\[
 r_{\rm rec}(\N_{j,p}^{\otimes n})
 =1-[\max\{1-p,p/3\}]^n.
\]
Hilbert--Schmidt orthogonality bounds the entanglement fidelity
of every recovery. Identity recovery or \(\Phi_j\), applied
independently, attains the bound. This gives a simple converse
for global recovery alongside the distinct coding converse.

Only multipoles of ranks \(0,1,2\) reach the environment.
These are the irreducible operator sectors under spin rotations.
On rank \(\ell\), the receiver multiplier is
\(b_\ell=1-p\ell(\ell+1)/(2\kappa)\).
The two nonconstant geometric responses, divided by \(d\), are
\[
 e_1=2\sqrt{p(1-p)/3}+\frac{p}{2\kappa},\qquad
 e_2=\frac{p(4\kappa-3)}{10\kappa}.
\]
For a covariant positive frame with eigenvalues \(dR_\ell\),
the comparison reduces to
\(\eta R_\ell b_\ell^2\ge e_\ell\), \(\ell=1,2\).
Angular-momentum decomposition gives exact row-variance formulas.
For Eq.~\eqref{eq:main-d26}, the partial-transpose variance refinement
certifies \(v\le103/1000\), with \(\alpha=9/16\).
The SM gives rational highest-weight blocks and exact positivity
certificates covering the stated interval. The lower pure-endpoint
threshold uses four additional rational certificates with
\(3367\) positive LDL pivots; it does not assert optimality of
the spin threshold.

The low-moment picture has a useful qualification.
The normalized generators \(J_a/\sqrt{\kappa}\) have commutator norms
of order \(1/j\), yet every commuting Hermitian triple
\((X_x,X_y,X_z)\) satisfies
\(\max_a\|J_a/\sqrt{\kappa}-X_a\|_\infty
\ge\sqrt{j/(j+1)}/3\).
This is the familiar fuzzy-sphere obstruction
\cite{HastingsLoring2010AlmostCommuting}; a short signature proof is included in
the SM. The capacity argument therefore does not require replacing
the spin generators by jointly diagonalizable matrices. This
statement concerns that generator triple, not all possible Kraus
representations of the channel.

\mainheading{Symmetric Lie-generator channels}
The same comparison applies to higher-rank Lie-generator noise.
Let \(\mathcal H_{s,k}=\operatorname{Sym}^s(\mathbb C^k)\), where
\(s\) is a positive integer and \(k\ge3\). Its dimension and quadratic
Casimir are
\[
 d_{s,k}=\binom{s+k-1}{k-1},\qquad
 c_{s,k}=\frac{s(k-1)(s+k)}{2k}.
\]
The Hermitian generators \(T_a\), \(a=1,\ldots,g_k\), with
\(g_k=k^2-1\), are induced from fundamental generators normalized by
\(\Tr[t_at_b]=\delta_{ab}/2\). Thus
\(\sum_{a=1}^{g_k}T_a^2=c_{s,k}\mathbb{1}_{\mathcal H_{s,k}}\).
Define the quantum channel
\begin{equation}
 \mathcal N^{\mathrm{SU}}_{s,k,p}(X)
 =(1-p)X+\frac p{c_{s,k}}\sum_{a=1}^{g_k}T_aXT_a,
 \qquad 0\le p\le1.
 \label{eq:main-su-channel}
\end{equation}
Write \(\mathcal E^{\mathrm{SU}}_{s,k,p}
=(\mathcal N^{\mathrm{SU}}_{s,k,p})^c\) for a chosen complement.
This established Lie-algebra construction includes the symmetric
representations of the generalized channels studied in
Refs.~\cite{Ritter2005LieChannels,LoLeeHsieh2026LSV6}.
For \(s>1\) and \(p>0\), it is not the ordinary depolarizing channel.

\begin{proposition}[Symmetric generator channels]
\label{thm:main-su-capacity}
For a positive integer \(L\), define the measurement constant
\[
 w_{k,L}=\frac{(k-1)L}{2}\frac{d_{L,k}^2}{d_{2L,k}}.
\]
In each of the following regimes,
\begin{equation}
 Q^{(1)}\bigl((\mathcal N^{\mathrm{SU}}_{s,k,p})^{\otimes n}\bigr)
 =n[\log_2d_{s,k}-h_2(p)-p\log_2(k^2-1)]\qquad(n\ge1):
 \label{eq:main-su-capacity}
\end{equation}
\[
 \begin{array}{c|c|c}
 k&\text{representation size}&\text{mixing probability}\\ \hline
 3&s\ge99&0\le p\le1\\
 3&s\ge86&93/100\le p\le1\\
 k\ge3&c_{s,k}\ge30w_{k,4k}&0\le p\le1
 \end{array}
\]
The product maximally mixed input attains the value. Products of
separately certified channels obey the corresponding sum formula.
\end{proposition}

The environment sees operator harmonics only through degree two.
Positive coherent-state measurements, smoothed on complex projective
space, resolve these harmonics with a full column variance bounded by
\(p w_{k,L}/c_{s,k}\). The known Berezin eigenvalues
\cite{AschieriRubaSolovej2025Projective} reduce
Theorem~\ref{thm:main-criterion} to two scalar comparisons.
A mixture of two positive smoothing kernels improves the
all-probability \(SU(3)\) threshold to \(d_{99,3}=5050\);
the high-noise interval starts at \(d_{86,3}=3828\).
Section~\ref{sec:su-application} gives the proofs and exact certificates.
These are sufficient thresholds, not additivity transitions.

There is also a lower-dimensional consequence, independent of these
thresholds. For every \(k\ge3\), \(s\ge2\), and \(p>0\), the complement
\(\mathcal E^{\mathrm{SU}}_{s,k,p}\) satisfies
\(Q^{(1)}(\mathcal E^{\mathrm{SU}}_{s,k,p})>0\).
A mixture of two occupation states opens one environmental
support direction without enlarging receiver support. At \(p=1\),
two independent diagonal-generator directions preserve this entropy
singularity; the corresponding \(SU(2)\) witness loses that direction.
This applies the established support-growth method
\cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}.
It proves nondegradability of the receiver even at the pure-generator endpoint.
In every regime of Proposition~\ref{thm:main-su-capacity}, for \(p>0\),
\begin{align}
 Q(\mathcal N^{\mathrm{SU}}_{s,k,p})
 &<P(\mathcal N^{\mathrm{SU}}_{s,k,p})
   <C(\mathcal N^{\mathrm{SU}}_{s,k,p}),&
 C(\mathcal N^{\mathrm{SU}}_{s,k,p})-P(\mathcal N^{\mathrm{SU}}_{s,k,p})
 &>p(11/6-\log_2 3),\notag\\
 P(\mathcal N^{\mathrm{SU}}_{s,k,p})-Q(\mathcal N^{\mathrm{SU}}_{s,k,p})
 &=Q(\mathcal E^{\mathrm{SU}}_{s,k,p})>0,&
 C(\mathcal N^{\mathrm{SU}}_{s,k,p})-C(\mathcal E^{\mathrm{SU}}_{s,k,p})
 &=Q(\mathcal N^{\mathrm{SU}}_{s,k,p}).
 \label{eq:main-su-hierarchy}
\end{align}
Covariance, an entanglement-assisted upper bound, and a coherent-state
classical code prove these unassisted statements
\cite{HircheLeditzky2023Complementarity,BennettEtAl2002EA}, without
assuming private or classical additivity. The SM also proves
\(r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,p})
=1-\max\{1-p,p/(k^2-1)\}\).
At \(p=1-1/k^2\), representations satisfying the general-\(k\)
certificate therefore have
\(r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,1-1/k^2})\to1\) and
\(Q(\mathcal N^{\mathrm{SU}}_{s,k,1-1/k^2})/\log_2d_{s,k}\to1\)
as \(k\to\infty\), along any sequence satisfying that certificate.

\mainheading{Weyl noise with asymptotically maximal recovery error}
Let \(d\ge2\) and \(2\le k\le d\) be integers. On the basis
\(\{|x\rangle\}_{x=0}^{d-1}\), define
\(U|x\rangle=|x+1\bmod d\rangle\) and
\(Z|x\rangle=e^{2\pi ix/d}|x\rangle\).
For a probability law \(\boldsymbol q=(q_{ab})\) on
\(S_k=\{0,\ldots,k-1\}^2\), define
\begin{equation}
 \mathcal W_{d,k,\boldsymbol q}(\rho)
 =\sum_{a,b=0}^{k-1}q_{ab}U^aZ^b\rho Z^{-b}U^{-a}.
 \label{eq:main-box}
\end{equation}

\begin{proposition}[Growing error sets]
\label{thm:main-weyl}
For \(k\ge2\), either of the following conditions suffices:
\[
 d^2\ge2^{28}k^9\quad\text{for arbitrary }\boldsymbol q,
 \qquad
 d^2\ge2^{24}k^{15/2}\quad\text{if }q_{ab}\ge\frac1{2k^2}.
\]
In either case, at every block length,
\[
 Q^{(1)}(\mathcal W_{d,k,\boldsymbol q}^{\otimes n})
 =n[\log_2d-H(\boldsymbol q)].
\]
There is an explicit full-Choi-rank sequence \(\mathcal W_s\),
with \(k_s=s^4\), \(d_s=2^{20}s^{15}\), and \(s\ge2\), such that
\begin{align}
 Q(\mathcal W_s)&=\log_2d_s-8\log_2s+o(1),\\
 r_{\rm rec}(\mathcal W_s)&=1-(1+o(1))s^{-8}\longrightarrow1,\\
 \frac{Q(\mathcal W_s)}{\log_2d_s},\quad
 \frac{P(\mathcal W_s)}{\log_2d_s}
 &\longrightarrow\frac7{15},\qquad
 \frac{C(\mathcal W_s)}{\log_2d_s}\longrightarrow1,\\
 0<P(\mathcal W_s)-Q(\mathcal W_s)&\longrightarrow0,\qquad
 C(\mathcal W_s)-P(\mathcal W_s)=8\log_2s+o(1).
 \label{eq:main-weyl-limits}
\end{align}
Every \(\mathcal W_s\) has an unrestricted open neighborhood of
channels with single-letter quantum capacity and a unique faithful
product optimizer at every block length.
\end{proposition}

The converse uses the geometry of the error set. For a nonzero displacement
\(\boldsymbol t\in S_k-S_k\), the environmental response is
\(e_{\boldsymbol t}(\boldsymbol q)
=\sum_{\boldsymbol a\in\mathbb Z^2}
\sqrt{q_{\boldsymbol a}q_{\boldsymbol a+\boldsymbol t}}\),
where \(q_{(a,b)}=q_{ab}\) and probabilities are zero outside the box.
Translation partitions the box into
paths. Their adjacency eigenvalues give
\(1-e_{\boldsymbol t}(\boldsymbol q)
\ge2\|\boldsymbol t\|_\infty^2/(9k^2)\) for arbitrary laws, with
\(\|\boldsymbol t\|_\infty=\max\{|t_1|,|t_2|\}\).
A probability floor gives the stronger boundary estimate
\(1-e_{\boldsymbol t}(\boldsymbol q)
\ge\|\boldsymbol t\|_\infty/(2k)\).
A positive tent-window measurement resolves these directions with
small variance. Keeping the displacement dependence in both estimates
gives the two dimension exponents. The SM proves that the exponent
\(15/2\) cannot be improved within this particular scalar
column-variance certificate; this is a limitation of the certificate,
not of quantum capacity or of the stronger matrix relaxations.

The sequence mixes a slightly tilted product-geometric box law with
a strictly positive replacement channel. Section~\ref{sec:rev-seven-fifteenths}
specifies every parameter. The tilt removes zeros of the receiver
multipliers, while replacement makes the Choi matrix faithful. A strict
comparison persists in every direction, so the optimizer and capacity
continue analytically under small general channel perturbations.
The allowed perturbation radius depends on dimension.

A covariant norm reduction gives a complementary EB approximation with
half-diamond error at most
\(\sqrt{106}\,k/\sqrt d+\sqrt\epsilon\), where \(\epsilon\) is
the replacement probability.
This bound, a localized wave-packet classical code, and the covariance
identity \(P(\mathcal W_s)-Q(\mathcal W_s)=Q(\mathcal W_s^c)\)
prove the capacity limits.
Full Choi rank supplies strict complementary positivity through
entropy support growth \cite{SinghDatta2022PositiveCapacity}.
The smaller limiting fraction \(7/15\), compared with \(5/9\)
from the arbitrary-law construction, means that a larger relative
quantum-rate loss is now certified exactly. It is not an increased
rate for a fixed channel.

\mainheading{Correlated errors and quantum records}
The same observable comparison applies to an arbitrary distribution of
spin-error patterns. This connects an exact communication rate to the
environmental geometry below. Consider $r$ carriers with spins
$\boldsymbol j=(j_1,\ldots,j_r)$ and dimensions $d_i=2j_i+1$.
For a probability law
$\boldsymbol q=(q_{\boldsymbol s})_{\boldsymbol s\in\{0,1\}^r}$, define
\begin{equation}
 \mathcal N_{\boldsymbol j,\boldsymbol q}
 =\sum_{\boldsymbol s\in\{0,1\}^r}q_{\boldsymbol s}
             \bigotimes_{i=1}^r\Phi_{j_i}^{[s_i]},
 \qquad \Phi_{j_i}^{[0]}=\id,\quad\Phi_{j_i}^{[1]}=\Phi_{j_i}.
 \label{eq:main-pattern-channel}
\end{equation}
Its complement is denoted
$\mathcal E_{\boldsymbol j,\boldsymbol q}
=\mathcal N_{\boldsymbol j,\boldsymbol q}^{c}$.
One use acts jointly on all $r$ carriers; repeated uses are independent.
The hidden binary pattern selects which carriers undergo Landau--Streater
noise. Conditional on that pattern, the generator labels on the selected
carriers are independent. The marginal noise probability on carrier $i$
is $p_i=\sum_{\boldsymbol s\in\{0,1\}^r}q_{\boldsymbol s}s_i$.

\begin{theorem}[Arbitrary correlated spin patterns]
\label{thm:main-pattern-capacity}
If
\begin{equation}
 \sum_{i=1}^r\frac1{j_i(j_i+1)}
       \le\frac1{1536\,11^{r-1}},
 \label{eq:main-pattern-condition}
\end{equation}
then every probability law $\boldsymbol q$ satisfies
\begin{equation}
 Q^{(1)}(\mathcal N_{\boldsymbol j,\boldsymbol q}^{\otimes n})
 =n\left[\sum_{i=1}^r\log_2d_i-H(\boldsymbol q)
                         -\sum_{i=1}^r p_i\log_2 3\right]\qquad(n\ge1).
 \label{eq:main-pattern-capacity}
\end{equation}
The product maximally mixed input attains the value. At fixed marginal
noise probabilities, the exact gain over independent switches is
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q})
   -\sum_{i=1}^rQ(\mathcal N_{j_i,p_i})
 =\sum_{i=1}^r h_2(p_i)-H(\boldsymbol q).
 \label{eq:main-correlation-gain}
\end{equation}
\end{theorem}

The quantity on the right is the classical total correlation of the
switches. The theorem identifies it with the exact capacity gain for
this noncommuting-noise family. Its proof uses product positive frames.
Each local environmental response is a two-by-two matrix on the scalar
and vector labels; the correlated law enters through the vector
$(\sqrt{q_{\boldsymbol s}})_{\boldsymbol s}$. Uniform operator-norm bounds
control every law at once. The SM gives the full calculation and the
weaker sufficient condition
$j_i\ge39$ for all $i$ and
$\sum_{i=1}^r p_i/[j_i(j_i+1)]\le[1536\,11^{r-1}]^{-1}$.
Correlated-noise capacity formulas and entropy reductions have established
commuting examples \cite{PlenioVirmani2008Memory,MacchiavelloSacchi2016Correlated};
the present converse treats independently selected noncommuting local
generator errors at every repeated-use block length.

Under the same capacity condition, the receiver can additionally
receive any mixed quantum record $\omega_{\boldsymbol s}$ on a
register $F$ conditional on the pattern. Define the resulting channel
and its classical--quantum record state by
\begin{align*}
 \mathcal N_{\boldsymbol j,\boldsymbol q,F}(X)
 &=\sum_{\boldsymbol s\in\{0,1\}^r}q_{\boldsymbol s}
   \left(\bigotimes_{i=1}^r\Phi_{j_i}^{[s_i]}\right)(X)
   \otimes\omega_{\boldsymbol s},\\
 \Omega_{SF}
 &=\sum_{\boldsymbol s\in\{0,1\}^r}q_{\boldsymbol s}
   |\boldsymbol s\rangle\langle\boldsymbol s|_S
   \otimes\omega_{\boldsymbol s}.
\end{align*}
Its conditional entropy is
$H(S\mid F)_\Omega=H(\boldsymbol q)
+\sum_{\boldsymbol s}q_{\boldsymbol s}S(\omega_{\boldsymbol s})
-S(\sum_{\boldsymbol s}q_{\boldsymbol s}\omega_{\boldsymbol s})$.
The channel has exact capacity
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q,F})
 =\sum_{i=1}^r\log_2d_i-H(S\mid F)_\Omega
   -\sum_{i=1}^r p_i\log_2 3.
 \label{eq:main-pattern-flags}
\end{equation}
The record is part of the channel output, so this remains an unassisted
capacity. Proposition~\ref{revexp:thm:flags} in the SM proves the formula
from identical branch outputs and orthogonal branch Choi supports.
Quantum flags, including mixed and nonorthogonal records, are established
constructions \cite{FanizzaKianvashGiovannetti2020,KianvashFanizzaGiovannetti2022}.
Here the certified base converse makes the gain from switch correlations and the Holevo information
of the record additive, without assuming that the record states commute.

\mainheading{Exact environmental approximation over every block}
For a channel $\mathcal T$, let $\Delta_{\rm EB}(\mathcal T)$ and
$\Delta_{\rm PPT}(\mathcal T)$ be its minimum half diamond distance
to, respectively, entanglement-breaking (EB) channels and channels
with a positive-partial-transpose (PPT) Choi state~\cite{Horodecki2000Binding}. The comparison
channels have the same complete input and output spaces as $\mathcal T$.
An EB channel measures its input and prepares an output state; these
prepared states need not commute. For
$D_{\max}(\rho\Vert X)=\log_2\inf\{\lambda:\rho\preceq\lambda X\}$,
the channel quantity $E_{\max}(\mathcal T)$ maximizes, over inputs
with a reference, the minimum $D_{\max}$ of the output to a normalized
separable state. The output-optimized max-Rains quantity instead
minimizes over positive operators $X$ with $\|X^\Gamma\|_1\le1$;
the partial transpose acts on the output.
These quantities measure environmental entanglement and approximation,
and do not evaluate unassisted communication capacities.

\begin{theorem}[Exact complementary geometry]
\label{thm:main-complement}
For $j\ge1$ and $0\le p\le1$,
\begin{align}
 E_{\max}(\E_{j,p})&=\log_2(1+p/j),\\
 \Delta_{\rm PPT}(\E_{j,p})=\Delta_{\rm EB}(\E_{j,p})
 &=\frac{\sqrt{j^2+4p(j+1)}-j}{2(j+1)}.
 \label{eq:main-eb-distance}
\end{align}
For $j\ge3/2$, every $n\ge1$, and $p>0$, both distances for
$\E_{j,p}^{\otimes n}$ equal the unique positive solution $\delta_n$ of
\begin{equation}
 \sum_{m=0}^{n}
 \frac{\binom nm(1-p)^{n-m}p^m}
      {\delta_n+[j/(j+1)]^m}=1.
 \label{eq:main-exact-block-distance}
\end{equation}
At $p=0$ they vanish. The max-relative entanglement and the
output-optimized max-Rains quantity are both
$n\log_2(1+p/j)$. Moreover,
\begin{equation}
 1-\left(1-\frac p{j+1}\right)^n
 \le\delta_n\le1-(1+p/j)^{-n},
 \label{eq:main-block-eb}
\end{equation}
and, uniformly in $p$ and $n$,
\begin{equation}
 0\le1-e^{-np/j}-\delta_n<\frac1{ej}.
 \label{eq:main-uniform-profile}
\end{equation}
Thus, as $j\to\infty$ with $n_jp_j/j\to u$,
$\delta_{n_j}\to1-e^{-u}$.
\end{theorem}

The proof reduces a channel optimization to its representation
multiplicities. In $j\otimes(0\oplus1)$ there are two copies of
spin $j$. For $n$ uses put
$a=(\sqrt{1-p},\sqrt p)^{\otimes n}$ and
$W=\operatorname{diag}(1,j/(j+1))^{\otimes n}$.
The noisy Choi state is uniform on the representation space and
has multiplicity vector $a$. For any unit multiplicity vector $x$,
for $j\ge3/2$ the corresponding support projector has maximum
overlap $x^\dagger Wx$ with a separable state, a PPT state, or the
larger Rains set. The one-use PPT and EB statement also holds at $j=1$.
A Wang--Duan support certificate, positive-block Cauchy--Schwarz,
and an attaining spin-coherent orbit prove this equality.
Consequently the distance is
$\lambda_{\max}(aa^\dagger-W)$, whose rank-one secular equation is
Eq.~\eqref{eq:main-exact-block-distance}.
The orbit has the correct Choi marginal and defines an EB channel.
Covariance converts its Choi trace distance into diamond distance
\cite{NewWangDuan2017Rains,LKDW2018Approximate,VollbrechtWerner2001Symmetry}.
The SM proves the same formulas for arbitrary correlated distributions
of scalar and vector error patterns and for different spins.

\begin{corollary}[Multipartite preparations are necessary]
\label{cor:main-joint-approximation}
For $n\ge2$, $j\ge3/2$, and $0<p<1$, every EB channel whose
prepared outputs are all biseparable across the $n$ environmental
registers has half diamond distance strictly greater than $\delta_n$
from $\mathcal E_{j,p}^{\otimes n}$. Every optimal EB comparison
therefore requires a genuinely multipartite entangled preparation
in every measure-and-prepare representation. The conclusion also
holds for heterogeneous spins and noise probabilities in these ranges.
\end{corollary}

Here biseparable means a convex mixture of states separable across
nontrivial bipartitions, with the partition allowed to vary between terms.
The input measurement may be joint. For a quantitative proof, let
$x=(x_{\boldsymbol s})_{\boldsymbol s\in\{0,1\}^n}>0$
be the unit top eigenvector of $aa^\dagger-W$, and put
$w_{\boldsymbol s}=[j/(j+1)]^{|\boldsymbol s|}$, where
$|\boldsymbol s|=\sum_{i=1}^n s_i$.
For each nontrivial bipartition $I:I^c$ of the output indices,
form a matrix $B_{I:I^c}$ whose rows and columns are indexed by
$\boldsymbol s_I$ and $\boldsymbol s_{I^c}$ and whose corresponding
entry is $\sqrt{w_{\boldsymbol s}}x_{\boldsymbol s}$.
The support test bounds acceptance of a biseparable preparation by
$\max_{I:I^c}\|B_{I:I^c}\|_\infty^2$, strictly below
$x^\dagger Wx=\|B_{I:I^c}\|_2^2$.
Every cut has a nonzero two-by-two minor, giving an explicit positive
gap. For two outputs this reduces to the smaller squared singular
value in the original product-comparison bound. Convex mixtures of
product one-use PPT channels are also strictly suboptimal for two uses.
The SM proves both assertions and the exact Schmidt ranks of an
attaining preparation. These statements concern entanglement among
prepared outputs, not entanglement with the input reference.

\mainheading{Equal environmental resources, different quantum capacities}
For identical spins $j\ge3/2$, with $\boldsymbol j=(j,\ldots,j)$,
the arbitrary-pattern resource formulas depend on the pattern
through its weight $|\boldsymbol s|=\sum_{i=1}^r s_i$. If every allowed pattern
has the same weight $m$, the complement
$\mathcal E_{\boldsymbol j,\boldsymbol q}$ obeys,
for every $n\ge1$,
\begin{equation}
 \begin{aligned}
 \Delta_{\rm EB}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes n})
 &=\Delta_{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes n})
 =1-\left(\frac{j}{j+1}\right)^{mn},\\
 E_{\max}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes n})
 &=mn\log_2(1+1/j).
 \end{aligned}
 \label{eq:main-fixed-weight-resources}
\end{equation}
The same max-relative expression holds for max-Rains, and the optimal
fixed-probe zero-false-rejection acceptance is $[j/(j+1)]^{mn}$.
These quantities are independent of the distribution within that weight.
The capacity in Eq.~\eqref{eq:main-pattern-capacity} still depends on
$H(\boldsymbol q)$.

For a concrete pair, take four carriers and $m=2$. Let
$\boldsymbol q_A$ be uniform on all six weight-two patterns, and let
$\boldsymbol q_B$ put probability $1/2$ on each of $0011$ and $1100$.
Both have $p_i=1/2$ on every carrier. Their displayed environmental
quantities agree at every block length, whereas
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q_B})
 -Q(\mathcal N_{\boldsymbol j,\boldsymbol q_A})=\log_2 3
 \label{eq:main-fixed-weight-gap}
\end{equation}
whenever the capacity condition holds; $j=2022$ suffices by its
probability-dependent form. Thus even the complete block-length
profiles of these environmental entanglement quantities do not determine
the unassisted quantum rate. The distinction is the entropy of the
hidden pattern. No equality of all complementary-channel properties
is asserted.

The two error-pattern distributions are shown in
Fig.~\ref{fig:equal-resources-patterns}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Latex]
\node[anchor=west,font=\small\bfseries] at (0,126)
  {(a) Six equally likely patterns};
\node[anchor=west,font=\small\bfseries] at (282,126)
  {(b) Two equally likely patterns};
\foreach \carrierrow in {1,...,4}{
  \node[anchor=east,font=\scriptsize] at (50,{105-20*\carrierrow}) {Carrier \carrierrow};
  \node[anchor=east,font=\scriptsize] at (332,{105-20*\carrierrow}) {Carrier \carrierrow};
}
\foreach \patterncolumn/\patternbits in {1/0011,2/0101,3/0110,4/1001,5/1010,6/1100}{
  \node[font=\scriptsize] at ({47+31*\patterncolumn},105) {\texttt{\patternbits}};
  \foreach \carrierrow in {1,...,4}{
    \draw[black!50,line width=.6pt,fill=white]
      ({47+31*\patterncolumn},{105-20*\carrierrow}) circle[radius=3.2pt];
  }
}
\foreach \patterncolumn/\carrierrow in {1/3,1/4,2/2,2/4,3/2,3/3,4/1,4/4,5/1,5/3,6/1,6/2}{
  \filldraw[blue!70!black,line width=.6pt]
    ({47+31*\patterncolumn},{105-20*\carrierrow}) circle[radius=3.2pt];
}
\foreach \patterncolumn/\patternbits in {1/0011,2/1100}{
  \node[font=\scriptsize] at ({322+55*\patterncolumn},105) {\texttt{\patternbits}};
  \foreach \carrierrow in {1,...,4}{
    \draw[black!50,line width=.6pt,fill=white]
      ({322+55*\patterncolumn},{105-20*\carrierrow}) circle[radius=3.2pt];
  }
}
\foreach \patterncolumn/\carrierrow in {1/3,1/4,2/1,2/2}{
  \filldraw[orange!85!black,line width=.6pt]
    ({322+55*\patterncolumn},{105-20*\carrierrow}) circle[radius=3.2pt];
}
\node[align=center] at (147,2)
  {$H(\boldsymbol q_A)=\log_2 6$};
\node[align=center] at (405,2)
  {$H(\boldsymbol q_B)=1$};
\draw[black!20] (266,18) -- (266,117);
\node[draw=black!45,rounded corners=3pt,fill=black!3,
      align=center,text width=482pt,inner sep=6pt] at (250,-39)
  {Same local probabilities: $p_i=1/2$; same number of noisy carriers: $|\boldsymbol s|=2$.\\[3pt]
   Same displayed environmental resource profiles at every block length,\\
   but $Q(\mathcal N_{\boldsymbol j,\boldsymbol q_B})
       -Q(\mathcal N_{\boldsymbol j,\boldsymbol q_A})=\log_2 3$.};
\end{tikzpicture}
\caption{Hidden-pattern entropy distinguishes channels with the same
calculated environmental resources. A filled circle applies the
Landau--Streater channel to that carrier; an open circle applies the
identity. Both distributions have four identical spins and exactly two
noisy carriers in every pattern. Their local noise marginals and all
profiles in Eq.~\eqref{eq:main-fixed-weight-resources} agree. Their
pattern entropies differ by $\log_2 3$, which is the exact quantum-capacity
gain under the stated capacity condition; $j=2022$ suffices.
The comparison does not assert equality of every property of the
complementary channels.}
\label{fig:equal-resources-patterns}
\end{figure}

\mainheading{An exact test of non-PPT environmental behavior}
For \(j\ge3/2\), with maximally entangled probes fixed, require a binary test to
accept the true complementary Choi output with probability one.
Minimize its worst-case acceptance of any joint PPT alternative.
Denote this false-acceptance probability by
\(\beta_{\rm PPT}^{(0)}\); restricting the alternatives to EB channels
defines \(\beta_{\rm EB}^{(0)}\). For every \(0\le p\le1\) and \(n\ge1\),
\begin{equation}
 \beta_{\rm PPT}^{(0)}(\E_{j,p}^{\otimes n})
 =\beta_{\rm EB}^{(0)}(\E_{j,p}^{\otimes n})
 =\left(1-\frac p{j+1}\right)^n.
 \label{eq:main-certification}
\end{equation}
The product support test attains it: accept only when all local
tests accept. Zero false rejection forces any competing test to
dominate that support, and a product EB channel attains its worst-case
acceptance. This one-sided testing problem differs from the diamond
distance optimization in Corollary~\ref{cor:main-joint-approximation}.

For $j=25/2,p=3/4$, the one-use distance is
$(\sqrt{787}-25)/54\simeq0.05655$.
Exactly $81$ uses reduce the worst-case PPT acceptance below $1\%$,
since it is $(17/18)^n$; the exact distance at $81$ uses is
$0.99025288\ldots$.
One-use EB closeness therefore does not provide a uniformly accurate
approximation over all blocks. It can still imply a nearby Hadamard
channel after an output isometry and enlargement
\cite{KretschmannSchlingemannWerner2008,LKDW2018Approximate}.
Large full-input recovery error is not a claim of fixed distance
from every degradable approximation.

Figure~\ref{fig:main-separations} plots the exact uniform-box capacity
and the finite-block environmental distance in these examples.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=245pt,height=157pt,
 xmin=1,xmax=32,ymin=.44,ymax=1.02,
 xlabel={\(\log_2 s\)},ylabel={Rate or recovery error},
 title={Growing Weyl error sets},
 tick label style={font=\scriptsize},
 label style={font=\small},title style={font=\small},
 legend style={font=\scriptsize,at={(.98,.56)},anchor=east,
 draw=none,fill=white},grid=major,grid style={gray!15}]
\addplot[blue,thick,domain=1:32,samples=120] {(20+7*x)/(20+15*x)};
\addlegendentry{\(Q/\log_2 d_s\)}
\addplot[red,dashed,thick,domain=1:32,samples=120] {1-exp(-8*x*ln(2))};
\addlegendentry{\(r_{\rm rec}\)}
\addplot[black,dotted,domain=1:32] {7/15};
\addlegendentry{Limit \(7/15\)}
\end{axis}
\begin{axis}[at={(263pt,0)},anchor=south west,width=245pt,height=157pt,
 xmin=0,xmax=100,ymin=0,ymax=1.02,
 xlabel={Number of uses \(n\)},ylabel={Distance to EB},
 title={Dimension-26 spin environment},
 tick label style={font=\scriptsize},
 label style={font=\small},title style={font=\small},
 legend style={font=\scriptsize,at={(.98,.08)},anchor=south east,
 draw=none,fill=white},grid=major,grid style={gray!15}]
\addplot[blue,thick,domain=0:100,samples=150] {1-exp(x*ln(17/18))};
\addlegendentry{Lower bound}
\addplot[red,dashed,thick,domain=0:100,samples=150] {1-exp(x*ln(50/53))};
\addlegendentry{Upper bound}
\addplot[black,thick,mark=*,mark size=0.8pt,mark repeat=10]
 coordinates {(0,0) (1,0.0565466718187) (2,0.109793832197) (3,0.159947340034) (4,0.207198620276) (5,0.251725834088) (6,0.293694945295) (7,0.333260691171) (8,0.370567465604) (9,0.405750122401) (10,0.43893470613) (11,0.470239117373) (12,0.499773718773) (13,0.527641887706) (14,0.553940520875) (15,0.5787604956) (16,0.602187092116) (17,0.624300380727) (18,0.645175577268) (19,0.664883369947) (20,0.683490220316) (21,0.701058640832) (22,0.717647451167) (23,0.733312015251) (24,0.748104460762) (25,0.762073882636) (26,0.775266531989) (27,0.787725991704) (28,0.799493339792) (29,0.810607301566) (30,0.8211043915) (31,0.831019045633) (32,0.840383745228) (33,0.849229132381) (34,0.857584118176) (35,0.865475983949) (36,0.872930476164) (37,0.879971895361) (38,0.886623179592) (39,0.892905982739) (40,0.898840748067) (41,0.904446777327) (42,0.909742295713) (43,0.914744512953) (44,0.919469680777) (45,0.923933147006) (46,0.928149406471) (47,0.932132148966) (48,0.935894304425) (49,0.939448085482) (50,0.942805027596) (51,0.945976026869) (52,0.948971375711) (53,0.951800796473) (54,0.954473473176) (55,0.956998081441) (56,0.959382816736) (57,0.961635421027) (58,0.96376320794) (59,0.965773086504) (60,0.967671583572) (61,0.969464864985) (62,0.97115875556) (63,0.972758757961) (64,0.974270070522) (65,0.975697604077) (66,0.977045997856) (67,0.978319634505) (68,0.979522654264) (69,0.980658968367) (70,0.981732271694) (71,0.982746054733) (72,0.983703614865) (73,0.984608067041) (74,0.985462353859) (75,0.986269255089) (76,0.987031396668) (77,0.9877512592) (78,0.98843118599) (79,0.989073390631) (80,0.989679964172) (81,0.990252881889) (82,0.990794009689) (83,0.991305110155) (84,0.991787848255) (85,0.992243796745) (86,0.992674441261) (87,0.993081185145) (88,0.993465353992) (89,0.99382819995) (90,0.994170905787) (91,0.994494588726) (92,0.994800304074) (93,0.99508904865) (94,0.995361764017) (95,0.995619339547) (96,0.995862615306) (97,0.996092384783) (98,0.996309397475) (99,0.996514361317) (100,0.996707944987)};
\addlegendentry{Exact finite-block distance}
\addplot[black,dotted] coordinates {(81,0) (81,0.990252881889)};
\end{axis}
\end{tikzpicture}
\caption{Exact capacity and nonuniform complementary approximation.
Left: the uniform Weyl box with \(k_s=s^4\), \(d_s=2^{20}s^{15}\)
has \(Q=\log_2d_s-8\log_2s\) and \(r_{\rm rec}=1-s^{-8}\).
The full-rank tilted sequence in Proposition~\ref{thm:main-weyl} has the
same limits, with \(P/\log_2d_s\to7/15\) and
\(C/\log_2d_s\to1\). Right: for \(j=25/2,p=3/4\), the one-use
distance to both EB and PPT is about \(0.05655\), whereas the
\(81\)-use distance is \(0.99025288\ldots\).
The exact values solve Eq.~\eqref{eq:main-exact-block-distance};
the bounds are \(1-(17/18)^n\) and \(1-(50/53)^n\).
Curves interpolate formulas whose physical indices are integers.}
\label{fig:main-separations}
\end{figure}

\mainheading{Classical and private communication}
Suppose a Stinespring pair is covariant under a compact group with
irreducible input representation, and \(\pi_A^{\otimes n}\)
maximizes receiver coherent information for every \(n\ge1\). Then
\begin{align}
 P^{(1)}(\N^{\otimes n})
 &=nQ(\N)+Q^{(1)}(\E^{\otimes n}),\\
 P(\N)-Q(\N)&=Q(\E).
 \label{eq:main-private-duality}
\end{align}
The upper bound is the range of coherent information. Twirling a
minimizing input attains it. This is the covariance extension of
the argument in Refs.~\cite{HircheLeditzky2023Complementarity,BhaleraoEtAl2026LowNoise}.
In particular, exact quantum capacity need not evaluate private
capacity; its regularization is exactly the complementary quantum
regularization in this setting.

For noisy Landau--Streater with \(j\ge1\) and \(0<p<1\), a two-level
mixture with a small positive weight \(t\)
opens an environmental eigenvalue before it opens a receiver
eigenvalue. The resulting positive \(t\log_2(1/t)\) contribution proves
\(Q^{(1)}(\E_{j,p})>0\). Thus the certified interior channels have
nonconcave coherent information and are outside the more-capable,
less-noisy, degradable, and conjugate-degradable classes.
This support-growth method is established \cite{SinghDatta2022PositiveCapacity};
the explicit spin calculation is given in the SM.
This interior argument does not extend to \(p=1\), where its
coefficient vanishes for \(j>1\). Separate inputs prove positive
complementary coherent information at \(j=3/2,2\).
Even positivity remains unresolved here for \(j\ge5/2\);
no exact endpoint capacity is inferred from these witnesses.

Let \(\omega_{BE}=V\pi_A V^\dagger\). Covariance and the
Matsumoto--Shimono--Winter correspondence give
\begin{align}
 C(\N)-\chi(\N)&=C(\E)-\chi(\E)=E_F(\omega_{BE})-E_C(\omega_{BE}),\\
 C(\N)-C(\E)&=S(\N(\pi_A))-S(\E(\pi_A)).
 \label{eq:main-classical-duality}
\end{align}
Here \(E_F\) and \(E_C\) denote entanglement of formation and cost
\cite{MatsumotoShimonoWinter2004MSW,Holevo2007Complementary,Das2026Classical}.
The equality of defects does not assert that either defect vanishes.
Under the all-block optimizer hypothesis, these identities also give
\[
 C(\N)-P(\N)=C(\E)-Q(\E).
\]
Thus complementary quantum capacity gives the receiver's private
excess, while the complement's classical--quantum gap gives its
classical--private gap. Lemma~\ref{prop:focused-covariant-capacities}
collects the common argument and its useful upper bounds.
For \(j\ge3/2\), output-norm
multiplicativity and entropy concavity imply
\begin{align}
 \log_2(2j+1)-h_2\!\left(\frac{p}{j+1}\right)
 &\le C(\N_{j,p})\le\log_2(2j+1)-p\log_2(1+1/j),\\
 h_2(p)+p\log_2 3-h_2\!\left(\frac{p}{j+1}\right)
 &\le C(\E_{j,p})\le h_2(p)+p\log_2 3-p\log_2(1+1/j).
 \label{eq:main-classical-bounds}
\end{align}
The possible classical regularization gain on either side is at most
\(h_2(p/(j+1))-p\log_2(1+1/j)=O((\log_2 j)/j)\), uniformly in \(p\).
At fixed \(p>0\), the environment retains classical capacity
approaching \(h_2(p)+p\log_2 3\) as \(j\to\infty\), while
\(P(\E_{j,p})\) is at most
\(\log_2(1+p/j)\) by max-relative-entanglement bounds
\cite{ChristandlMullerHermes2017RelativeEntropy}.

These inequalities give a concrete capacity hierarchy at the
smallest certified balanced spin:
\begin{corollary}[A finite high-noise separation]
\label{cor:main-finite-separation}
For \(\N_{25/2,3/4}\) and its complement \(\E_{25/2,3/4}\),
\begin{align}
 Q(\N_{25/2,3/4})&=\log_2(13/2),&
 0<P(\N_{25/2,3/4})-Q(\N_{25/2,3/4})
 &=Q(\E_{25/2,3/4})\le\log_2(53/50),\\
 C(\N_{25/2,3/4})&\ge\log_2 26-h_2(1/18),&
 C(\N_{25/2,3/4})-P(\N_{25/2,3/4})
 &\ge2-h_2(1/18)-\log_2(53/50)>1.606.
\end{align}
The complement satisfies
\[
 0<Q(\E_{25/2,3/4})\le P(\E_{25/2,3/4})\le\log_2(53/50)<0.085,
 \qquad C(\E_{25/2,3/4})\ge2-h_2(1/18)>1.690.
\]
\end{corollary}
Thus \(Q(\N_{25/2,3/4})<P(\N_{25/2,3/4})<C(\N_{25/2,3/4})\),
with exact quantum capacity
approximately \(2.70044\) qubits per use and private capacity
at most \(2.78451\) bits per use. Its classical capacity is at
least \(4.39089\) bits per use. The environment simultaneously
carries classical information at a substantial rate and a
strictly positive but much smaller quantum rate. The corollary
uses unassisted capacities throughout; the max-relative
quantity supplies an upper bound, not a proposed coding rate.

\mainheading{Discussion and outlook}
The converse controls the variance of a positive measurement resolving
the observables visible to the environment. Spin and symmetric-generator
channels have bounded environmental harmonic degree, while increasing
representation size reduces the measurement variance. Weyl channels
use error-difference geometry; their exact rates persist on unrestricted
open sets despite recovery error approaching one. The contributions are
the localized estimates, certified parameter domains, and consequences
of the established entropy-transfer principle.

For strict full-frame certificates, receiver correlations have a
quantifiable cost. Near each full-rank center there is a contraction
factor $0<\eta_{\rm rel}<1$, uniform on a sufficiently small neighborhood.
Let $\tau_*$ be the unique one-use optimizing input state. Write
$\xi=\mathcal N^{\otimes n}(\rho)$ and let $\xi_i$ be its $i$th
receiver marginal. Then
\begin{equation}
 nQ(\mathcal N)-\Ic(\rho,\mathcal N^{\otimes n})
 \ge(1-\eta_{\rm rel})\left[\sum_{i=1}^nS(\xi_i)-S(\xi)
                         +\sum_{i=1}^nD(\xi_i\Vert\mathcal N(\tau_*))\right].
 \label{eq:main-correlation-cost}
\end{equation}
The SM proves analyticity and uniqueness of the moving product optimizer.
This receiver-output bound is not a coding strong converse. The criterion
also covers any fixed finite Weyl error cloud in sufficiently large
dimension, a four-error plaquette for $d\ge128$, and a five-error cross
for $d\ge448$. The SM gives their constants and serial-composition cases.

Correlations reduce hidden-pattern entropy and can increase capacity,
while the calculated environmental entanglement resources can increase,
decrease, or stay unchanged. At fixed equal marginals, a common switch
maximizes capacity and the environmental max-relative resource; if
$[j/(j+1)]^r\ge1/2$, it also maximizes EB and PPT distance. The
fixed-weight example has identical computed block profiles and different
exact rates. The converse is essential: error entropy alone would give
only achievable coherent information.

Receiver extensions preserve the converse under stationarity; the direct
mixed-record proof uses identical branch outputs and orthogonal branch
Choi supports. The SM derives information budgets and recovery formulas
from record discrimination and compares quantum and commuting records
of fixed dimension. These unassisted results use data processing and
established quantum-flag constructions.

The quadratic support envelope gives EB and PPT distances, max-relative
resources, and fixed-probe tests. Multipartite preparations attain the
distance optimum; a product support test optimizes zero-false-rejection
testing. The SM brackets relative entanglement and the Rains bound at
scale $np/j$, explains the earlier Werner-state collective approximation,
and treats the low-rank PPT/EB boundary under its established separability
hypothesis. Equality of selected EB and PPT optima does not equate the sets.

For finite-dimensional PPT channels $\mathcal T_1:A\to B$ and
$\mathcal T_2:B\to C$, Das, B{\"a}uml, and Horodecki show that
the serial composition $\mathcal T_2\circ\mathcal T_1$ has zero
secret-key-agreement capacity even with unlimited two-way public
classical communication \cite[Theorem~1]{DBH2026}.
The composite may nevertheless have an entangled Choi state.

The higher-rank endpoint witness starts at $s=2,k=3$, in dimension six;
it does not determine receiver capacity there. In certified regimes it
gives Eq.~\eqref{eq:main-su-hierarchy}. A matched-Choi-purity pair in the
SM has opposite capacity and recovery order, so that purity determines
neither ordering.

Repeated-use exact capacity need not imply additivity with another
channel. For the full-Choi-rank certified examples, every
qubit amplitude-damping channel with damping parameter
$1/2\le\lambda<1$ gives a strict capacity gain although its own quantum
capacity is zero. The SM gives a support-overlap criterion and explicit
finite gain. For an arbitrary full-Choi-rank principal channel, the
regularized conclusion additionally requires positive capacity attained
at finite block length. Small-record activation and a fixed qubit-input erasure helper have
close precedents \cite{BhaleraoEtAl2026LowNoise,IyerEtAl2026Symmetric};
the refinement concerns the prescribed qubit-input, qubit-output
amplitude-damping helper, arbitrary principal dimension, and
quantitative hypotheses.

Open questions include smaller representation thresholds, exact private
and classical capacities, and positivity of the pure spin complement
for $j\ge5/2$. The known spin-one complementary formula on $p\ge1/2$
is attributed to Hirche's less-noisy analysis
\cite[Theorem~5.1 and Corollary~5.2]{Hirche2026Estimation}.
The certified generator channels are not ordinary depolarizing channels.
Recent fixed-block estimates and positive-capacity regions of qubit
channels address different questions
\cite{Jian2026FixedBlockGap,AhmedEtAl2026GaussianLand}.
The final SM section distinguishes failed sufficient methods from
actual optimizer counterexamples. Better certificates, new additivity
regions, and better finite-block codes remain distinct goals.

\mainheading{Acknowledgments}
SD received support through the National Quantum Mission of the
Department of Science and Technology, Government of India.
The Foundation for QC Innovation (FQCI), the DST-NQM T-Hub at
IISc Bengaluru, supported the facilitation of this project.
SD also acknowledges the Ministry of Electronics and Information
Technology (MeitY), Government of India, for support under Grant
No.~4(3)/2024-ITEA.

Large language models assisted with mathematical derivations,
preparation of figures, and manuscript drafting. The author takes
full responsibility for the correctness of the results and the
integrity of this work.
\label{page:main-end}

\setlength{\bibsep}{2pt}
\bibliographystyle{unsrtnat}
\bibliography{single_letter_capacity_revised}

\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\renewcommand{\thesubsubsection}{\thesubsection.\arabic{subsubsection}}
\setcounter{theorem}{0}
\setcounter{proposition}{0}
\setcounter{lemma}{0}
\setcounter{corollary}{0}
\setcounter{definition}{0}
\setcounter{remark}{0}
\renewcommand{\thetheorem}{S\arabic{theorem}}
\renewcommand{\theproposition}{S\arabic{proposition}}
\renewcommand{\thelemma}{S\arabic{lemma}}
\renewcommand{\thecorollary}{S\arabic{corollary}}
\renewcommand{\thedefinition}{S\arabic{definition}}
\renewcommand{\theremark}{S\arabic{remark}}
\setcounter{figure}{0}
\renewcommand{\thefigure}{S\arabic{figure}}
\setcounter{table}{0}
\renewcommand{\thetable}{S\arabic{table}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theHsubsection}{supp.\arabic{section}.\arabic{subsection}}
\renewcommand{\theHsubsubsection}{supp.\arabic{section}.\arabic{subsection}.\arabic{subsubsection}}
\renewcommand{\theHtheorem}{supp.\arabic{theorem}}
\renewcommand{\theHproposition}{supp.\arabic{proposition}}
\renewcommand{\theHlemma}{supp.\arabic{lemma}}
\renewcommand{\theHcorollary}{supp.\arabic{corollary}}
\renewcommand{\theHdefinition}{supp.\arabic{definition}}
\renewcommand{\theHremark}{supp.\arabic{remark}}
\renewcommand{\theHfigure}{supp.\arabic{figure}}
\renewcommand{\theHtable}{supp.\arabic{table}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}
 {2.2ex plus 1ex minus .2ex}{1.3ex plus .2ex}
 {\normalfont\normalsize\bfseries}}
\renewcommand{\l@section}[2]{%
 \addpenalty{-\@highpenalty}\vskip .35em
 {\bfseries\@dottedtocline{1}{0em}{3em}{#1}{#2}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
 {1.9ex plus .5ex minus .2ex}{1.0ex plus .2ex}
 {\normalfont\normalsize\bfseries}}
\makeatother
\begin{center}
{\large\bfseries Supplemental Material\par}
\vspace{3pt}
{\normalsize Single-letter quantum capacity from environmental observables\par}
\vspace{3pt}
Siddhartha Das
\end{center}

This supplement gives complete proofs and reproducible exact certificates.
Section~\ref{sec:supp-criterion} proves the common positive-measurement
variance criterion and its faithful-anchor entropy transfer. The named
Landau--Streater and symmetric-generator families follow, then the Weyl
error sets, finite error clouds, and open full-rank extensions.
Section~\ref{sec:supp-families} proves the arbitrary-pattern spin
converse. Section~\ref{revexp:sec:extensions} treats receiver
extensions and mixed quantum error records.

The separate quadratic support theorem in
Section~\ref{sec:supp-environment} unifies complementary distances,
max-relative resources, and testing. It requires its own support
hypotheses; single-letter capacity alone does not imply these formulas.
The same section proves the multipartite preparation obstruction and
the correlation/resource comparisons. The following sections give
block-scale tests, common covariant-pair capacity identities, and the
prescribed-qubit activation refinement. Complete exact programs are in
Section~\ref{sec:supp-programs}; the final section records failed
approaches and unresolved regimes. References are shared with the
main text.

\begingroup
\small
\setcounter{tocdepth}{1}
\renewcommand{\contentsname}{Supplemental outline}
\tableofcontents
\endgroup
\medskip

\section{Notation, capacities, and standard facts}
\label{sec:article-notation}

\subsection{Systems, states, maps, and norms}

A system label \(A,B,E,R\), or \(K\) denotes a finite-dimensional
Hilbert space. Its dimension is \(d_A,d_B,d_E,d_R\), or \(d_K\).
The space of linear operators on \(A\) is \(\mathcal L(A)\).
A state is a positive semidefinite operator of trace one.
The symbols \(\rho,\tau,\sigma,\gamma,\zeta,\omega\) denote density
operators unless explicitly declared otherwise.
Subscripts identify their systems or roles. For a joint state
\(\rho_{XY}\), its marginals are
\(\rho_X=\Tr_Y[\rho_{XY}]\) and \(\rho_Y=\Tr_X[\rho_{XY}]\).
A normalized Choi state is distinguished below from the Choi operator
of a general linear map.
Scalars such as probabilities, trace weights, and rates are denoted
by lower-case Latin letters or by explicitly defined parameters.
The bold symbol $\boldsymbol q$ denotes a probability vector;
its entries $q_a$ are scalar probabilities. Coherent information is
written explicitly as $\Ic(\rho,\mathcal N)$, including its input state
and channel arguments. A symbol reused with a different role is defined
locally. Operators and scalar trace weights are distinguished within
each proof. The identity operator is \(\mathbb{1}_A\), while
\(\id_A\) denotes the identity channel. The maximally mixed state is
\(\pi_A=\mathbb{1}_A/d_A\).

A quantum channel is a completely positive, trace-preserving (CPTP)
linear map between operator spaces. The shorthand \(\mathcal T:A\to B\)
means \(\mathcal T:\mathcal L(A)\to\mathcal L(B)\).
We use \((\mathcal S\circ\mathcal T)(X)=\mathcal S(\mathcal T(X))\)
for map composition, and \(\mathcal T^{\circ n}\) for \(n\)-fold
serial composition. Tensor powers are written \(\mathcal T^{\otimes n}\).
Calligraphic notation alone does not imply that a map is a channel:
positivity and trace preservation are stated where required.
In every recovery optimization, \(\mathcal R\) denotes a CPTP map
from the receiver's operator space back to the input operator space.
The replacement channel is denoted
\(\mathcal P_\zeta(X)=\Tr[X]\zeta\), for a fixed state \(\zeta\).
For a unitary \(U\), \(\operatorname{Ad}_U(X)=UXU^\dagger\).
The identity channel \(\id_A\) acts on operators on \(A\); when an
identity acts on a specified operator Hilbert space, that space is
written in its subscript. These identity maps are distinct from the
identity operator \(\mathbb{1}_A\).

The Hilbert--Schmidt inner product is
\(\langle X,Y\rangle=\Tr(X^\dagger Y)\), and the adjoint of a map
is taken with respect to this inner product.
The Schatten norms are
\(\|X\|_1=\Tr[\sqrt{X^\dagger X}]\),
\(\|X\|_2=\sqrt{\Tr(X^\dagger X)}\), and
\(\|X\|_\infty\), the largest singular value.
For a linear map,
\[
 \|\mathcal T\|_\diamond
 =\sup_{r\ge1}\sup_{X\ne0}
 \frac{\|(\id_r\otimes\mathcal T)(X)\|_1}{\|X\|_1}.
\]
An ancillary dimension \(r=d_A\) suffices. Distances between channels
use one half of this norm. The completely bounded operator norm is
\[
 \|\mathcal T\|_{\mathrm{cb},\infty}
 =\sup_{r\ge1}\sup_{X\ne0}
 \frac{\|(\id_r\otimes\mathcal T)(X)\|_\infty}{\|X\|_\infty}
 =\|\mathcal T^\dagger\|_\diamond.
\]
The last identity is the duality between the trace and operator norms
\cite{Watrous2018}.

For a channel \(\mathcal T:\mathcal L(A)\to\mathcal L(B)\), let
\(|\Omega_d\rangle=d^{-1/2}\sum_{a=1}^d|a\rangle_R|a\rangle_A\),
where \(d=d_A\). Its normalized Choi state is
\[
 \omega_{\mathcal T}
 =(\id_R\otimes\mathcal T)(|\Omega_d\rangle\langle\Omega_d|).
\]
Thus \(\Tr[\omega_{\mathcal T}]=1\) and
\(\Tr_B[\omega_{\mathcal T}]=\mathbb{1}_R/d\).
For a general linear map the same construction gives a Choi
operator, which need not be positive or have unit trace.
When an unnormalized Choi operator is used, it is explicitly
written as \(J_{\mathcal T}=d\,\omega_{\mathcal T}\).
A bipartite state is separable when it is a convex combination of
product states. A channel is entanglement breaking (EB) precisely when
its Choi state is separable across the reference--output cut
\cite{Watrous2018}. The comparison set \(\mathrm{EB}\) always has
the same input and output spaces as the channel being approximated.
Partial transpose is taken in the displayed tensor-product basis.
A state is PPT if its partial transpose is positive semidefinite,
and NPT otherwise; a PPT or NPT channel has a Choi state with that
property. In the auxiliary variance test partial transpose instead
acts on a coefficient register, so that test imposes no PPT condition
on a channel's Choi state.

\subsection{Entropy, capacities, and information orders}

The von Neumann entropy and relative entropy are
\[
 S(\rho)=-\Tr(\rho\log_2\rho),\qquad
 D(\rho\Vert\sigma)=\Tr[\rho(\log_2\rho-\log_2\sigma)].
\]
The latter is infinite unless
\(\supp\rho\subseteq\supp\sigma\). We use the same trace expression
for \(D(\rho\Vert\sigma)\) when the positive second argument is
subnormalized, as in the Rains optimization below.
All inverse powers and logarithms of output reference states act
on their supports. For a faithful input \(\tau\), every channel
output lies in \(\supp\mathcal T(\tau)\): if \(X\ge0\), then
\(X\le c\tau\) for some finite \(c\), so
\(\mathcal T(X)\le c\mathcal T(\tau)\).
For a probability vector \(\boldsymbol q\),
\(H(\boldsymbol q)=-\sum_a q_a\log_2q_a\), and
\(h_2(p)=H(p,1-p)\), with \(0\log_2 0=0\).
For a classical random variable \(L\) with law \(\boldsymbol q\),
we also write \(H(L)=H(\boldsymbol q)\).

The coding theorem gives Eq.~\eqref{eq:main-q}
\cite{Lloyd1997,Shor2002,Devetak2005}.
For an ensemble \(\{p_x,\rho_x\}\) with average
\(\bar\rho=\sum_xp_x\rho_x\), the Holevo information is
\[
 \chi(\{p_x,\N(\rho_x)\})
 =S(\N(\bar\rho))-\sum_xp_xS(\N(\rho_x)).
\]
The optimized one-use quantity is
\(\chi(\N)=\sup_{\{p_x,\rho_x\}}\chi(\{p_x,\N(\rho_x)\})\), and
\[
 C(\N)=\sup_{n\ge1}\frac1n\chi(\N^{\otimes n}).
\]
The one-use private information is
\[
 P^{(1)}(\N)=
 \sup_{\{p_x,\rho_x\}}
 \left\{\chi(\{p_x,\N(\rho_x)\})
       -\chi(\{p_x,\E(\rho_x)\})\right\},
 \qquad
 P(\N)=\sup_{n\ge1}\frac1nP^{(1)}(\N^{\otimes n}).
\]
Signal states in a private ensemble may be mixed. These definitions
agree with Eqs.~\eqref{eq:main-oneuse-classical-private} and
\eqref{eq:main-classical-private-capacities}; classical capacity
regularizes the optimized Holevo information.
For a joint state \(\rho_{ABC}\), we use
\[
 S(A|B)_\rho=S(\rho_{AB})-S(\rho_B),\qquad
 I(A:B)_\rho=S(\rho_A)+S(\rho_B)-S(\rho_{AB}),
\]
\[
 I(A:B|C)_\rho
 =S(\rho_{AC})+S(\rho_{BC})-S(\rho_C)-S(\rho_{ABC}).
\]
If \(L\) is a classical register, \(H(L|F)\) denotes the conditional
entropy \(S(LF)-S(F)\) of the associated classical--quantum state.
Always \(Q(\N)\le P(\N)\le C(\N)\).
An arrow subscript denotes assistance by unlimited public
two-way classical communication. No such assistance is implicit
in the main capacity formulas.

A channel is degradable if \(\E=\mathcal D\circ\N\) for a channel
\(\mathcal D:\mathcal L(B)\to\mathcal L(E)\).
It is antidegradable if \(\N=\widetilde{\mathcal D}\circ\E\) for a channel
\(\widetilde{\mathcal D}:\mathcal L(E)\to\mathcal L(B)\). Conjugate degradability replaces the
environmental output by its complex conjugate in a fixed basis.
Watanabe's more-capable and less-noisy classes are defined by
\(Q(\E)=0\) and \(P(\E)=0\), respectively
\cite{Watanabe2012Orders}. Degradable and conjugate-degradable
channels are in the less-noisy class. Positive complementary
quantum capacity excludes all these receiver classes.
The anchored order used here is a different statement:
\[
 D(\E^{\otimes n}(\rho)\Vert\E(\tau)^{\otimes n})
 \le D(\N^{\otimes n}(\rho)\Vert\N(\tau)^{\otimes n}).
\]
It compares one reference state, not all pairs of inputs.

\subsection{Entanglement of formation and entanglement cost}
\label{sec:supp-state-entanglement}

For a finite-dimensional bipartite state \(\rho_{XY}\), its
entanglement of formation is the convex-roof quantity
\cite{BennettDiVincenzoSmolinWootters1996}
\[
 E_F(\rho_{XY})=
 \inf_{\substack{\rho_{XY}=\sum_\ell p_\ell
                    |\psi_\ell\rangle\langle\psi_\ell|\\
                  p_\ell\ge0,\ \sum_\ell p_\ell=1}}
 \sum_\ell p_\ell
 S\!\left(\Tr_Y[|\psi_\ell\rangle\langle\psi_\ell|]\right).
\]
The infimum runs over finite ensembles of normalized pure states.
For a pure state, this is the entropy of either marginal.

Entanglement cost \(E_C(\rho_{XY})\) is the optimal asymptotic
rate of maximally entangled qubit pairs consumed to prepare copies
of \(\rho_{XY}\) using local operations and classical communication
(LOCC). Write
\(\varphi_2=|\Omega_2\rangle\langle\Omega_2|\).
More precisely, \(E_C\) is the infimum of
\(\limsup_{n\to\infty}m_n/n\) over nonnegative integers \(m_n\)
and LOCC channels \(\Lambda_n\) satisfying
\[
 \frac12\left\|
 \Lambda_n(\varphi_2^{\otimes m_n})-\rho_{XY}^{\otimes n}
 \right\|_1\longrightarrow0.
\]
The parties hold \(X^{\otimes n}\) and \(Y^{\otimes n}\), respectively.
The rate is measured in ebits per copy; one maximally entangled qubit
pair is one ebit. Hayden, Horodecki, and Terhal proved
\cite{HaydenHorodeckiTerhal2001}
\begin{equation}
 E_C(\rho_{XY})
 =\lim_{n\to\infty}\frac1n E_F(\rho_{XY}^{\otimes n})
 =\inf_{n\ge1}\frac1n E_F(\rho_{XY}^{\otimes n}).
 \label{eq:supp-entanglement-cost}
\end{equation}
Subadditivity of \(E_F\) gives the limit and its infimum expression.
Equality with the one-copy quantity \(E_F(\rho_{XY})\) requires
separate justification.

Throughout this manuscript, \(E_F\) and \(E_C\) take bipartite
states as their arguments. In particular, for a Stinespring
isometry \(V:A\to B\otimes E\), the state
\(\omega_{BE}=V\pi_AV^\dagger\) is evaluated across the cut \(B:E\).
The output-optimized channel resources introduced in
Sec.~\ref{sec:supp-environment-resources} are defined separately.

\subsection{Stationarity, covariance, and the entropic tools}

An input \(\tau>0\) is stationary for coherent information if
\[
 \left.\frac{d}{dt}\Ic(\tau+tX,\N)\right|_{t=0}=0
 \quad(X=X^\dagger,\ \Tr[X]=0).
\]
This is a variational condition; it does not mean \(\N(\tau)=\tau\).
The stationary-anchor formulation and its variational identity are
established in Ref.~\cite{Das2026LocalAnalysis}.
Differentiating entropy proves the stationary identity in the main
text. Its scalar is \(\Ic(\tau,\N)\), as follows by taking the
expectation in \(\tau\).
A channel is input-covariant if
\(\N(U_g\rho U_g^\dagger)=W_g\N(\rho)W_g^\dagger\)
for unitary representations \(U_g,W_g\) of a compact group.
If the input representation is irreducible, averaging with normalized
Haar measure sends every input state to \(\pi_A\)
\cite{Watrous2018}. A compatible covariant complement gives
coherent-information invariance \cite{Holevo2007Complementary},
which makes \(\pi_A\) stationary. A separate argument is required
to prove that \(\pi_A\) is a global optimizer.

We use three standard entropy facts. First, the sandwiched
R\'enyi-two expression obeys
\[
 D(\rho\Vert\sigma)
 \le\log_2\Tr(\rho\sigma^{-1/2}\rho\sigma^{-1/2}).
\]
This follows from monotonicity in the sandwiched R\'enyi order
and its order-one limit
\cite[Theorems~5 and~7]{MuellerLennertEtAl2013Renyi}.
Second, if a projection \(P\) is accepted with probability tending
to one, then \(\|\rho-P\rho P\|_1\) tends to zero, by the
gentle-measurement bound \cite{Watrous2018,Wilde2017}.
Third, entropy and capacity continuity
bounds control changes by a small trace or diamond distance
\cite{Watrous2018,Wilde2017,LeungSmith2009,Winter2016}.
These facts are used with dimensions specified in each proof.
In particular, a trace error \(o(1)\) on a space of dimension
exponential in a copy number \(m\) changes entropy by \(o(m)\).

For a positive definite reference state \(\gamma\), the geometric
quadratic form is
\[
 \mathcal G_\gamma(Y)=
 \Tr(Y^\dagger\gamma^{-1/2}Y\gamma^{-1/2}).
\]
It is a positive quadratic form on operator Hilbert space.
An order between such forms is not an assertion that their
difference is a completely positive map.
The entropy Hessian instead uses the
Bogoliubov--Kubo--Mori form
\[
 \mathfrak B_\gamma(Y)=
 \int_0^\infty
 \Tr[Y^\dagger(\gamma+t\mathbb{1})^{-1}Y(\gamma+t\mathbb{1})^{-1}]\,dt.
\]
For Hermitian perturbations,
\(-D^2S(\gamma)[Y,Y]=\mathfrak B_\gamma(Y)/\ln2\).
The measurement Fisher form is bounded above by
\(\mathfrak B_\gamma\), which is bounded above by
\(\mathcal G_\gamma\); these standard monotone-metric comparisons
are used only where stated \cite{Petz1996}.
For clarity, the scalar comparison in an eigenbasis of
\(\gamma\) is
\[
 \frac{2}{x+y}\le\frac{\ln x-\ln y}{x-y}\le\frac1{\sqrt{xy}}
 \qquad(x,y>0),
\]
with the continuous value at \(x=y\).
The first inequality follows from the integral representation
of the logarithmic mean. For the second, put
\(x/y=e^{2u}\) and use \(|u|\le|\sinh u|\).
The measurement comparison follows by Cauchy--Schwarz as in
Lemma~\ref{lem:article-measurement}.

\section{The localized capacity criterion}
\label{sec:supp-criterion}

The localized variance estimate is the additional sufficient input to
the positive-measurement framework used here. The measurement comparison,
positive-test tensorization, and entropy-transfer implication are
established tools
\cite{BhaleraoEtAl2026LowNoise,Das2026LocalAnalysis}.
We state their hypotheses explicitly and reproduce the required arguments.
The new estimates concern the measured Stinespring variance and its
Hermitian restriction; the final transfer proof applies to every faithful
reference.

\subsection{Positive measurements and a localized variance criterion}
\label{sec:article-positive-variance}

Let \(\mathcal N:\mathcal L(A)\to\mathcal L(B)\) be a channel,
\(V:A\to B\otimes E\) a Stinespring isometry, and
\(\mathcal E(X)=\Tr_B[VXV^\dagger]\).
Let \(\tau\) be a positive definite input state. Denote its receiver
and environmental output states by \(\sigma=\mathcal N(\tau)\) and
\(\gamma=\mathcal E(\tau)\), respectively.
All output spaces are restricted to the supports of these states.
This restriction loses no output: every positive input is bounded by a
multiple of \(\tau\).  Define the geometric quadratic form
\[
 \mathcal G_\sigma(X)=
 \Tr(X^\dagger\sigma^{-1/2}X\sigma^{-1/2}).
\]
Choose a positive operator-valued measure \(\{E_z\}\), discard zero
effects, and set
\[
 p_z=\Tr(\sigma E_z),\qquad
 F_\sigma(X)=\sum_z\frac{|\Tr(E_zX)|^2}{p_z},
 \qquad
 \mathcal A_\sigma(X)=\sum_z
       \frac{E_z\Tr(E_zX)}{p_z}.
\]
The frame map
\(\mathcal A_\sigma:\mathcal L(B)\to\mathcal L(B)\) is completely
positive and positive semidefinite as an operator on Hilbert--Schmidt
space. It is generally not trace preserving. Its square root
\(\mathcal A_\sigma^{1/2}\) is the positive operator square root on
that Hilbert space, not a channel square root.
The functions \(F_\sigma\) and \(\mathcal G_\sigma\) are scalar
quadratic forms, and \(\Gamma_{\mathcal N}\) is an operator-valued
quadratic function; none is asserted to be a linear channel. The frame
map satisfies \(\mathcal A_\sigma(\sigma)=\mathbb{1}_B\).
Continuous measurements on compact groups are allowed: replace sums
by their finite-dimensional operator integrals.  Alternatively,
Carath\'eodory's theorem gives a finite positive quadrature reproducing
the normalization and frame operator exactly, so every argument
below can be formulated with finitely many outcomes.

The following measurement/geometric comparison is the standard
symmetric-logarithmic-derivative bound and monotone-metric comparison
\cite{Petz1996}. Its Hermitian form and the proof used below appear in
Ref.~\cite[Lemma~S4]{Das2026LocalAnalysis}; splitting an operator into
Hermitian and anti-Hermitian parts gives the stated complex extension.
\begin{lemma}[Measurement comparison]
\label{lem:article-measurement}
For every operator \(X\),
\[
 F_\sigma(X)\le\mathcal G_\sigma(X).
\]
\end{lemma}
\begin{proof}
First suppose that \(X=X^\dagger\).  Let \(L=L^\dagger\) solve
\((\sigma L+L\sigma)/2=X\).  Cauchy--Schwarz gives
\[
 |\Tr(E_zX)|^2
 =|\operatorname{Re}\Tr(E_z\sigma L)|^2
 \le p_z\Tr(E_zL\sigma L).
\]
Let \(\sigma_a>0\) be the eigenvalues of \(\sigma\), and let
\(X_{ab}\) be the entries of \(X\) in that eigenbasis.
Summing over \(z\) yields
\[
 F_\sigma(X)\le\Tr(\sigma L^2)
 =\sum_{a,b}\frac{2|X_{ab}|^2}{\sigma_a+\sigma_b}
 \le\sum_{a,b}\frac{|X_{ab}|^2}{\sqrt{\sigma_a\sigma_b}}
 =\mathcal G_\sigma(X).
\]
Both forms are self-adjoint and Hermiticity preserving on operator
space.  Their values at \(X_1+iX_2\), for Hermitian \(X_1,X_2\), are
the sums of their values at \(X_1\) and \(X_2\).
\end{proof}

Put \(\Pi=VV^\dagger\) and define
\[
 C(T)=(\mathbb{1}_{BE}-\Pi)(T\otimes \mathbb{1}_E)V.
\]
Its square is the standard Stinespring representation of the Kadison
variance \cite{Watrous2018}:
\[
 C(T)^\dagger C(T)
 =\Gamma_{\mathcal N}(T)
 =\mathcal N^\dagger(T^\dagger T)
  -\mathcal N^\dagger(T)^\dagger\mathcal N^\dagger(T).
\]
For a full Hilbert--Schmidt orthonormal basis \(\{F_i\}\) on \(B\),
set
\[
 C_i=C(\mathcal A_\sigma^{1/2}(F_i)),\qquad
 M=\sum_{i,k}|i\rangle\langle k|\otimes C_i^\dagger C_k.
\]
The coefficient register of \(M\) is denoted \(K\). The matrix \(M\)
is positive semidefinite, since its blocks form a Gram matrix.
The following are standard product-vector, operator-norm, and PPT
relaxation bounds, applied to this variance matrix
\cite{Montanaro2013WeakMultiplicativity,DPS2002,Watrous2018}.

\begin{lemma}[Variance bounds from product vectors]
\label{prop:article-product-variance}
Define
\[
 v_{\rm prod}=
 \max_{\|z\|=\|\psi\|=1}
 \langle z\otimes\psi|M|z\otimes\psi\rangle.
\]
For all coefficients \(z_i\),
\[
 \Gamma_{\mathcal N}\!\left(
       \sum_i z_i\mathcal A_\sigma^{1/2}(F_i)\right)
 \preceq v_{\rm prod}\left(\sum_i|z_i|^2\right)\mathbb{1}_A.
\]
Any of the following, or their minimum, is an upper bound on
\(v_{\rm prod}\):
\[
 \left\|\sum_i C_i^\dagger C_i\right\|_\infty,\qquad
 \left\|\sum_i C_i C_i^\dagger\right\|_\infty,\qquad
 \lambda_{\max}(M^{\Gamma_K}),\qquad
 \max_{\substack{X\succeq0,\ X^{\Gamma_K}\succeq0\\
                  \Tr[X]=1}}\Tr(MX).
\]
\end{lemma}
\begin{proof}
The left-hand side equals
\((\sum_i z_iC_i)^\dagger(\sum_i z_iC_i)\).  Its maximum
expectation over \(\psi\) is the product expectation of \(M\).
The column bound follows from operator Cauchy--Schwarz.
For the row bound, define the block row operator
\(R_{\mathrm{row}}=[C_1\ C_2\ \cdots]\); then
\(\|\sum_i z_iC_i\psi\|\le\|R_{\mathrm{row}}\|\|z\|\|\psi\|\).
For the partial-transpose bound, the product expectation of \(M\)
equals that of \(M^{\Gamma_K}\) at
\(\overline z\otimes\psi\).  Finally, every normalized product
projector is feasible in the displayed PPT relaxation.
\end{proof}

The row and column norms give inexpensive certificates.
The last two bounds retain more of the product-vector constraint.
The following compression estimate uses these bounds on the measured
Stinespring variance. It refines the positive-input compression strategy
of Ref.~\cite[Lemma~S5]{Das2026LocalAnalysis}; the new sufficient
constant is the explicit function of \(v\) below. The estimate becomes
a capacity converse after positive-test tensorization and entropy transfer.

\begin{lemma}[Positive-frame compression]
\label{thm:article-compression}
Let \(v\) be any upper bound in
Lemma~\ref{prop:article-product-variance}.  For \(0<\alpha <1\), put
\[
 \eta=2\alpha -\alpha ^2-\frac{2\alpha ^2v}{1-\alpha }.
\]
If \(0\le\eta\le1\), then every positive joint operator \(\omega_{BE}\)
satisfies
\[
 (1-\eta)[\Tr(V^\dagger\omega V)]^2
 +\eta F_\sigma\!\left(\mathcal N(V^\dagger\omega V)\right)
 \le F_\sigma(\Tr_E[\omega]).
\]
\end{lemma}
\begin{proof}
By homogeneity, assume \(\Tr[\omega]=1\).  Write
\[
 A_0=V^\dagger\omega V,\quad t=\Tr[A_0],\quad
 Y=\mathcal N(A_0)-t\sigma,\quad
 u=F_\sigma(Y),\quad T=\alpha \mathcal A_\sigma(Y).
\]
The symbols \(t,u\) are scalars; \(A_0,Y,T\) are operators.
Positivity of the frame and \(\mathcal A_\sigma(\sigma)=\mathbb{1}\) imply
\[
 T\succeq-\alpha t\mathbb{1},\quad
 \Tr(\sigma T)=0,\quad
 \Tr[\mathcal N(A_0)T]=\alpha u,\quad
 \Gamma_{\mathcal N}(T)\preceq \alpha ^2uv\mathbb{1}.
\]
For the last inequality, expand \(\mathcal A_\sigma^{1/2}(Y)\)
in the full orthonormal basis and use
\(\|\mathcal A_\sigma^{1/2}(Y)\|_2^2=u\).

Decompose both \(\omega\) and \(T\otimes \mathbb{1}\) with respect to
\(\Pi\oplus(\mathbb{1}-\Pi)\).  Their \(\Pi\)-block pairing is \(\alpha u\).
The other diagonal pairing is at least \(-\alpha t(1-t)\).
Positivity of \(\omega\) gives
\(\|\Pi\omega(\mathbb{1}-\Pi)\|_1\le\sqrt{t(1-t)}\); the off-diagonal
operator norm is \(\|C(T)\|\le \alpha \sqrt{uv}\).  Therefore
\[
 \Tr(\omega_BT)
 \ge \alpha u-\alpha t(1-t)-2\alpha \sqrt{uvt(1-t)}.
\]
Quadratic duality,
\[
 F_\sigma(X)\ge
 2\operatorname{Re}\langle X,\mathcal A_\sigma(Z)\rangle
       -F_\sigma(Z),
\]
with \(Z=t\sigma+\alpha Y\), yields
\[
 F_\sigma(\omega_B)\ge
 t^2+(2\alpha -\alpha ^2)u+2(1-\alpha )t(1-t)
       -4\alpha \sqrt{uvt(1-t)}.
\]
The last two terms are at least
\(-2\alpha ^2uv/(1-\alpha )\), by completing the square in
\(\sqrt{t(1-t)}\).  This proves the assertion.
\end{proof}

\subsection{A Hermitian refinement of the variance certificate}
\label{sec:revcore-hermitian}

The compression argument only uses Hermitian dual observables.  This
allows a stronger variance bound than an optimization over arbitrary
complex coefficient vectors.  The refinement concerns the one-use
variance estimate; tensorization is still supplied by the positive-test
tensorization argument of Ref.~\cite[Lemma 7]{BhaleraoEtAl2026LowNoise}.

Let $\tau>0$, $\sigma=\mathcal N(\tau)$, and let $\mathcal A_\sigma$
and $F_\sigma$ be the positive-measurement frame map and quadratic form.
Put $C(T)=(\mathbb{1}-VV^\dagger)(T\otimes \mathbb{1})V$.  Choose a Hilbert--Schmidt
orthonormal basis $F_1,\ldots,F_s$ of Hermitian receiver operators.
It is a real basis of the Hermitian operator space and a complex basis
of the full operator space.  Define
\[
 C_i=C(\mathcal A_\sigma^{1/2}(F_i)),\qquad
 M=\sum_{i,k}|i\rangle\langle k|\otimes C_i^\dagger C_k,
 \qquad M_{\mathrm H}=\frac{M+M^{\Gamma_K}}2.
\]
The partial transpose $\Gamma_K$ acts on the coefficient register in
this Hermitian basis.  An arbitrary complex change of coefficient
basis cannot be made while keeping the same meaning of ``real
coefficients.''  Real orthogonal basis changes preserve all the
quantities below. Applying the product-vector and PPT-relaxation ideas
\cite{Montanaro2013WeakMultiplicativity,DPS2002} to these real coefficient
vectors gives the following refinement.

\begin{lemma}[Hermitian variance bound]
\label{prop:revcore-hermitian}
Set
\begin{align}
 v_{\mathrm H}
 &=\max_{\substack{x\in\mathbb R^s,\ \|x\|_2=1\\
                  \psi\in A,\ \|\psi\|=1}}
       \langle x\otimes\psi|M|x\otimes\psi\rangle,\\
 v_{\mathrm{fix}}
 &=\max\left\{\Tr(MX):
       X\succeq0,\ X^{\Gamma_K}=X,\ \Tr[X]=1\right\}.
\end{align}
For every Hermitian $Y$,
\begin{equation}
 \Gamma_{\mathcal N}(\mathcal A_\sigma(Y))
 \preceq v_{\mathrm H}F_\sigma(Y)\mathbb{1}_A.
 \label{eq:revcore-hermitian-variance}
\end{equation}
Moreover,
\begin{equation}
 v_{\mathrm H}\le v_{\mathrm{fix}}
 \le\min\left\{v_{\mathrm{PPT}},\lambda_{\max}(M_{\mathrm H})\right\},
 \label{eq:revcore-fixed-bound}
\end{equation}
where $v_{\mathrm{PPT}}$ is the usual normalized PPT relaxation of
the complex product-vector expectation of $M$.
Thus either $v_{\mathrm{fix}}$ or $\lambda_{\max}(M_{\mathrm H})$,
together with any of the earlier valid bounds, may be used in
Lemma~\ref{thm:article-compression}.
\end{lemma}

\begin{proof}
The frame square root preserves Hermiticity.  One way to see this is
to diagonalize its real symmetric matrix in a Hermitian basis.
Consequently
$\mathcal A_\sigma^{1/2}(Y)=\sum_i x_iF_i$ has real coefficients when
$Y=Y^\dagger$, and $\sum_i x_i^2=F_\sigma(Y)$.  Therefore
\[
 \Gamma_{\mathcal N}(\mathcal A_\sigma(Y))
 =\left(\sum_i x_iC_i\right)^\dagger
       \left(\sum_i x_iC_i\right),
\]
which proves \eqref{eq:revcore-hermitian-variance}.  If the frame
form vanishes, the frame square root and the dual observable both
vanish, so the same assertion holds.

A projector $|x\rangle\langle x|\otimes|\psi\rangle\langle\psi|$
with real $x$ is invariant under $\Gamma_K$ and is feasible for
$v_{\mathrm{fix}}$.  Every feasible $X$ is PPT, proving the first
two comparisons.  For such $X$,
\[
 \Tr(MX)=\Tr(M^{\Gamma_K}X)
 =\Tr(M_{\mathrm H}X)
 \le\lambda_{\max}(M_{\mathrm H}),
\]
which proves the remaining comparison.  Positivity of $M_{\mathrm H}$
is not needed.  Its largest eigenvalue is nonnegative because its
expectation on a real product vector is a nonnegative variance.
\end{proof}

This is a refinement of the use of standard product-vector and
PPT relaxations~\cite{Montanaro2013WeakMultiplicativity,DPS2002},
not a PPT condition on either channel.  In contrast, the
operator-valued moment tensorization of
Ref.~\cite[Lemma 2.2]{MaoFang2026LowNoiseV2} requires a comparison
on complex matrices.  Here Hermitian variance suffices because it
is first used to prove a scalar inequality on every positive joint
operator; the subsequent conditioning retains positive operators.

\paragraph{A strict improvement of the variance bound.}
Let $\mathcal N$ be complete qubit dephasing in the $Z$ basis and
let $\sigma=\mathbb{1}/2$ be the receiver reference state. Use the
six-outcome POVM $E_{a,\pm}=(\mathbb{1}\pm\sigma_a)/6$, $a=x,y,z$,
where $\sigma_x=X$, $\sigma_y=Y$, and $\sigma_z=Z$ are the Pauli operators.
The frame eigenvalue on each normalized Pauli operator is $2/3$.
Thus the three nonconstant dual observables are
$T_a=\sigma_a/\sqrt3$.  The $z$ direction has zero variance, and
the nonzero part of the Gram matrix is
\[
 M=\frac13\begin{pmatrix}\mathbb{1}&iZ\\-iZ&\mathbb{1}\end{pmatrix}.
\]
The row norm, column norm, partial-transpose largest eigenvalue,
and complex product/PPT optima all equal $2/3$.  For example, a
complex eigenvector $(1,i)/\sqrt2$ on the coefficient register,
paired with the appropriate $Z$ eigenvector, attains $2/3$.
By contrast, $M_{\mathrm H}=\mathbb{1}/3$ on this nonzero block, and
\[
 v_{\mathrm H}=v_{\mathrm{fix}}=\frac13.
\]
Equivalently, for real $x,y,z$,
$\Gamma_{\mathcal N}((xX+yY+zZ)/\sqrt3)
=(x^2+y^2)\mathbb{1}/3$.  This example proves that the refinement is
strict; it is not an additional capacity claim for dephasing.

\paragraph{Restriction to the needed frame range.}
An additional valid restriction is available.  Let
\[
 \mathsf H_{\mathrm{acc}}=\left\{(\mathcal A_\sigma^{1/2}\circ\mathcal N)(X):
       X=X^\dagger,\ \Tr[X]=0\right\}.
\]
Choose the $F_i$ to be a real orthonormal basis of $\mathsf H_{\mathrm{acc}}$
instead of the full real vector space of Hermitian operators on $B$, and form $C_i$ and $M$ as
above.  In the compression proof, the only needed argument is
$Y=\mathcal N(A_0)-t\sigma=\mathcal N(A_0-t\tau)$, so its
coefficient vector belongs to $\mathsf H_{\mathrm{acc}}$.  The identical proof
therefore supplies the full compression inequality with this
restricted variance.  No restriction is imposed on the positive
joint operator being compressed.  At an invertible bistochastic
center with an informationally complete frame, $\mathsf H_{\mathrm{acc}}$ is
the whole traceless Hermitian space, so this observation alone
does not improve its spin or Weyl threshold.  At a nonuniform
anchor, merely deleting the ordinary identity basis vector is
not a substitute for the displayed definition of $\mathsf H_{\mathrm{acc}}$.

\subsection{Tensorization and entropy transfer}
\label{sec:article-tensor-transfer}

The following lemma is the positive identical-test mechanism of
Ref.~\cite[Lemma~7]{BhaleraoEtAl2026LowNoise}, in the form stated in
Ref.~\cite[Lemma~S6]{Das2026LocalAnalysis}. The short conditioning
proof is included to specify precisely what tensorizes, including
different local pairs and entangled positive inputs.

\begin{lemma}[Tensorization of positive tests]
\label{lem:article-positive-tests}
Suppose
\[
 f(X)=\sum_a|\Tr(A_aX)|^2,\qquad
 g(X)=\sum_b|\Tr(B_bX)|^2,
 \qquad A_a,B_b\succeq0,
\]
and \(f(X)\le g(X)\) for positive \(X\). Here \(f,g\) are scalar
quadratic forms. Their tensor powers are the quadratic forms obtained
by tensoring their representing operators on Hilbert--Schmidt space.
Then \(f^{\otimes n}(\omega)\le g^{\otimes n}(\omega)\)
for positive \(\omega\).  Different local pairs are allowed.
\end{lemma}
\begin{proof}
Condition all factors except one on their specified positive tests.
For example, conditioning the second factor on \(A_a\) produces
\[
 X_a=\Tr_2[
   (\mathbb{1}\otimes A_a^{1/2})\omega(\mathbb{1}\otimes A_a^{1/2})]\succeq0.
\]
Applying \(f(X_a)\le g(X_a)\), and summing, replaces the first
local form \(f\) by \(g\).  The remaining tests are still positive,
so the argument can be repeated one factor at a time.  This
proves the claim for arbitrary entangled \(\omega\).
The tests need not sum to the identity.  A compact continuous
family follows by integration, or by its finite convex
representation in the space of identical tensor products.
\end{proof}

Combining the compression estimate with the preceding established
tensorization lemma and the transfer implication of
Refs.~\cite[Lemma~6]{BhaleraoEtAl2026LowNoise}
and~\cite[Supplemental Proposition~S5]{Das2026LocalAnalysis}
gives the following anchored consequence. The stationary-anchor
identity used in its capacity conclusion is also the one in
Ref.~\cite{Das2026LocalAnalysis}.

\begin{lemma}[Anchored entropy criterion]
\label{thm:article-anchored-entropy}
Let \(\mathcal T:A\to C\) be any comparison channel and
\(\zeta=\mathcal T(\tau)\). Suppose the compression bound of
Lemma~\ref{thm:article-compression} holds with \(0\le\eta\le1\), and
\[
 \mathcal G_\zeta(\mathcal T(X))
 \le \eta F_\sigma(\mathcal N(X))
 \quad
 (X=X^\dagger,\ \Tr[X]=0).
\]
Then, for every \(n\) and input state \(\rho\),
\[
 D(\mathcal T^{\otimes n}(\rho)\Vert\zeta^{\otimes n})
 \le D(\mathcal N^{\otimes n}(\rho)\Vert\sigma^{\otimes n}).
\]
If \(\mathcal T=\mathcal E\) and \(\tau\) is stationary for
coherent information, then
\[
 Q^{(1)}(\mathcal N^{\otimes n})
 =n\Ic(\tau,\mathcal N),\qquad Q(\mathcal N)=\Ic(\tau,\mathcal N).
\]
\end{lemma}
\begin{proof}
Writing \(X=t\tau+X_0\), with scalar \(t=\Tr[X]\) and
\(\Tr[X_0]=0\), shows that
\[
 \mathcal G_\zeta(\mathcal T(X))
 \le F_\eta(X):=(1-\eta)|\Tr[X]|^2
                 +\eta F_\sigma(\mathcal N(X))
\]
on the full operator space.  The scalar term is \(|t|^2\) in
both forms and all cross terms vanish.
This is an ordinary positive-semidefinite superoperator order.

The compression inequality compares positive tests
\[
 \sqrt{1-\eta}\,VV^\dagger,\qquad
 \sqrt{\eta/p_z}\,V\mathcal N^\dagger(E_z)V^\dagger
\]
with the tests \(E_z\otimes \mathbb{1}_E/\sqrt{p_z}\).
Lemma~\ref{lem:article-positive-tests} tensorizes that comparison.
The outer orders
\(\mathcal G_\zeta\circ\mathcal T\preceq F_\eta\) and
\(F_\sigma\preceq\mathcal G_\sigma\) tensorize as usual
positive-semidefinite superoperator orders.  With
\(V_n=V^{\otimes n}\), this gives
\[
 \mathcal G_{\zeta^{\otimes n}}
  \!\left(\mathcal T^{\otimes n}(V_n^\dagger\omega V_n)\right)
 \le\mathcal G_{\sigma^{\otimes n}}(\omega_{B^n})
 \quad(\omega\succeq0).
 \tag{*}
\]
The all-positive-joint-input requirement is essential: a smoothed
receiver output need not belong to the channel range.

For arbitrary \(\sigma\), the asymptotic smooth-max-relative-entropy
argument applied to (*) proves the stated relative-entropy order.
Precisely this implication is proved in
\cite[Lemma 6]{BhaleraoEtAl2026LowNoise}; its proof for an arbitrary
comparison channel is given in
\cite[Supplemental Proposition S5, Eqs.\ (S115)--(S116)]{Das2026LocalAnalysis}.
Lemma~\ref{lem:revcore-transfer} below proves this implication
for every faithful anchor using pinching.

Finally, stationarity is
\[
 \mathcal E^\dagger(\log_2\gamma)
 -\mathcal N^\dagger(\log_2\sigma)=\Ic(\tau,\mathcal N)\mathbb{1}_A.
\]
Expanding the relative entropies gives
\[
 n\Ic(\tau,\mathcal N)-\Ic(\rho,\mathcal N^{\otimes n})
 =
 D(\mathcal N^{\otimes n}(\rho)\Vert\sigma^{\otimes n})
 -
 D(\mathcal E^{\otimes n}(\rho)\Vert\gamma^{\otimes n}).
\]
The product anchor attains equality.
\end{proof}

\subsection{A direct entropy-transfer proof for every faithful anchor}
\label{sec:revcore-pinching}

The entropy-transfer implication below is the one used in
Refs.~\cite[Lemma 6]{BhaleraoEtAl2026LowNoise} and
\cite[Supplemental Proposition S5]{Das2026LocalAnalysis}.
We give a complete alternative proof using the standard pinching
method of quantum hypothesis testing~\cite{OgawaHayashi2004}.
It applies to nonuniform anchors and uses neither a smooth-entropy
asymptotic theorem nor an extension of an approximating marginal.
This is a proof simplification, not a new entropy-transfer principle.
Related direct spectral tests appear in
Ref.~\cite[Lemma 2.1]{MaoFang2026LowNoiseV2}.

\begin{lemma}[Quadratic-to-entropic transfer]
\label{lem:revcore-transfer}
Let $\mathcal N:A\to B$ and $\mathcal T:A\to C$ be channels,
let $V:A\to B\otimes Z$ be a Stinespring isometry for $\mathcal N$,
and let $\tau>0$ be a faithful input state.
Put $\sigma=\mathcal N(\tau)$ and $\zeta=\mathcal T(\tau)$,
restricting the output spaces to their supports.  Suppose that,
for every integer $k\ge1$ and every $\omega\succeq0$,
\begin{equation}
 \mathcal G_{\zeta^{\otimes k}}
   \left(\mathcal T^{\otimes k}(V_k^\dagger\omega V_k)\right)
 \le \mathcal G_{\sigma^{\otimes k}}(\omega_{B^k}),
 \qquad V_k=V^{\otimes k}.
 \label{eq:revcore-all-positive}
\end{equation}
Then every $n\ge1$ and every input state $\rho$ satisfy
\begin{equation}
 D(\mathcal T^{\otimes n}(\rho)\Vert\zeta^{\otimes n})
 \le D(\mathcal N^{\otimes n}(\rho)\Vert\sigma^{\otimes n}).
 \label{eq:revcore-entropy-order}
\end{equation}
\end{lemma}

\begin{proof}
Fix $n$ and $\rho$.  For this proof, write
\[
 \rho_B=\mathcal N^{\otimes n}(\rho),\quad
 \rho_C=\mathcal T^{\otimes n}(\rho),\quad
 \sigma_B=\sigma^{\otimes n},\quad \zeta_C=\zeta^{\otimes n}.
\]
The states $\rho_B,\sigma_B$ act on $B^{\otimes n}$, and
$\rho_C,\zeta_C$ act on $C^{\otimes n}$; the system symbols $B,C$
retain their one-use meanings. The two reference states are faithful.
Choose a scalar threshold
$r_{\mathrm{cut}}>D(\rho_B\Vert\sigma_B)$. The Petz R\'enyi relative entropy
\[
 D_\beta^{\mathrm P}(\rho_B\Vert\sigma_B)
 =\frac{1}{\beta-1}\log_2
        \Tr(\rho_B^\beta\sigma_B^{1-\beta})
\]
converges to $D(\rho_B\Vert\sigma_B)$ as $\beta\downarrow1$:
differentiating the trace
at $\beta=1$ gives
\(\Tr[\rho_B(\ln\rho_B-\ln\sigma_B)]\).
The derivative is finite even when $\rho_B$ has a kernel, with
$0\ln0=0$.  Choose $1<\beta\le2$ such that
$D_\beta^{\mathrm P}(\rho_B\Vert\sigma_B)<r_{\mathrm{cut}}$.

Let $\mathcal P_m$ be the pinching channel associated with the spectral
projections of $\sigma_B^{\otimes m}$, and set
$\bar\rho_m=\mathcal P_m(\rho_B^{\otimes m})$.
If $\nu_m$ is the number of those projections, then
\begin{equation}
 \rho_B^{\otimes m}\preceq\nu_m\bar\rho_m,
 \qquad \nu_m\le(m+1)^{\dim(B^{\otimes n})}.
 \label{eq:revcore-pinching-bound}
\end{equation}
The first inequality follows by applying Cauchy--Schwarz to
$\|\sqrt X\sum_jP_j\psi\|^2$ for any positive $X$ and any
orthogonal resolution $\sum_jP_j=\mathbb{1}$.  The second follows by
counting the multiplicities of the finitely many eigenvalues in a
tensor product.  Only polynomial growth in $m$ is needed.

The function $x\mapsto x^\beta$ is operator convex for
$1\le\beta\le2$.  Jensen's inequality for the pinching map,
followed by its self-adjointness and the fact that it fixes
$\sigma_B^{\otimes m}$, therefore gives
\begin{align}
 \Tr\!\left[
       \bar\rho_m^\beta(\sigma_B^{\otimes m})^{1-\beta}\right]
 &\le\Tr\!\left[
       (\rho_B^{\otimes m})^\beta
       (\sigma_B^{\otimes m})^{1-\beta}\right]\notag\\
 &=2^{m(\beta-1)D_\beta^{\mathrm P}(\rho_B\Vert\sigma_B)}.
 \label{eq:revcore-petz-moment}
\end{align}
Pinching commutes with its reference, so the projector
\[
 P_m=\{\bar\rho_m\le2^{mr_{\mathrm{cut}}}\sigma_B^{\otimes m}\}
\]
is a joint spectral projector. Define its acceptance probability by
\[
 p_{\mathrm{acc},m}=\Tr[P_m\rho_B^{\otimes m}]
                  =\Tr[P_m\bar\rho_m]\in[0,1].
\]
The scalar Markov bound in that common eigenbasis yields
\begin{equation}
 1-p_{\mathrm{acc},m}\le
 2^{-m(\beta-1)[r_{\mathrm{cut}}-D_\beta^{\mathrm P}(\rho_B\Vert\sigma_B)]}
 \longrightarrow0.
 \label{eq:revcore-cutoff-tail}
\end{equation}

For all sufficiently large $m$, $p_{\mathrm{acc},m}>0$.  Apply this projector
directly to the receiver part of the joint
Stinespring state:
\[
 \Omega_m=\frac{(P_m\otimes \mathbb{1})
        V_{nm}\rho^{\otimes m}V_{nm}^\dagger(P_m\otimes \mathbb{1})}{p_{\mathrm{acc},m}},
 \qquad \xi_m=(\Omega_m)_{B^{nm}}.
\]
Filtering a purification gives the normalized gentle-measurement
bound \cite{Watrous2018,Wilde2017},
$\|\Omega_m-V_{nm}\rho^{\otimes m}V_{nm}^\dagger\|_1
 \le2\sqrt{1-p_{\mathrm{acc},m}}$.
The pinching bound and the cutoff imply
\[
 \xi_m\preceq\frac{\nu_m2^{mr_{\mathrm{cut}}}}{p_{\mathrm{acc},m}}\sigma_B^{\otimes m},
 \qquad
 \mathcal G_{\sigma_B^{\otimes m}}(\xi_m)
 \le\frac{\nu_m2^{mr_{\mathrm{cut}}}}{p_{\mathrm{acc},m}}.
\]
For the second inequality, if $\xi\preceq c\sigma$ and
$\Tr[\xi]=1$, then
$\mathcal G_\sigma(\xi)=\Tr[\xi\sigma^{-1/2}
\xi\sigma^{-1/2}]\le c$.

Define the positive subnormalized input operator
$A_m=V_{nm}^\dagger\Omega_mV_{nm}$ and its scalar trace weight
$s_m=\Tr[A_m]$. Compression gives $s_m\to1$. Hence, for all
sufficiently large $m$, the normalized output state
$\theta_m=\mathcal T^{\otimes nm}(A_m/s_m)$ is well defined and
$\|\theta_m-\rho_C^{\otimes m}\|_1\to0$.
By \eqref{eq:revcore-all-positive} and quadratic homogeneity,
\[
 D(\theta_m\Vert\zeta_C^{\otimes m})
 \le\log_2\mathcal G_{\zeta_C^{\otimes m}}(\theta_m)
 \le mr_{\mathrm{cut}}+\log_2\nu_m-\log_2p_{\mathrm{acc},m}-2\log_2s_m.
\]
The first inequality is the standard comparison with the order-two
sandwiched R\'enyi relative entropy
\cite[Theorems 5 and 7]{MuellerLennertEtAl2013Renyi}, for which
\[
 \widetilde D_2(\theta_m\Vert\zeta_C^{\otimes m})
 =\log_2\mathcal G_{\zeta_C^{\otimes m}}(\theta_m).
\]
For the lower bound, entropy subadditivity gives
\[
 D(\theta_m\Vert\zeta_C^{\otimes m})
 \ge\sum_{r=1}^mD((\theta_m)_r\Vert\zeta_C).
\]
All block marginals converge uniformly in trace norm to the fixed
state $\rho_C$.  Relative entropy is uniformly continuous on this
fixed-dimensional state space against the faithful reference
$\zeta_C$, by entropy continuity and continuity of the log-reference
term \cite{Winter2016}.  The last sum is therefore
$mD(\rho_C\Vert\zeta_C)+o(m)$.  Divide by $m$, use
$\log_2\nu_m=o(m)$, and then let $r_{\mathrm{cut}}$ decrease to
$D(\rho_B\Vert\sigma_B)$.  This proves the claim.
\end{proof}

\begin{corollary}[Products of separately certified channels]
\label{cor:article-certified-products}
Let $\mathcal N_i:A_i\to B_i$, $i=1,\ldots,m$, satisfy the
localized variance criterion with faithful stationary input states
$\tau_i$. Then
\[
 \begin{aligned}
 Q^{(1)}\!\left((\mathcal N_1\otimes\cdots\otimes
 \mathcal N_m)^{\otimes n}\right)
 &=n\sum_{i=1}^m\Ic(\tau_i,\mathcal N_i)\qquad(n\ge1),\\
 Q(\mathcal N_1\otimes\cdots\otimes\mathcal N_m)
 &=\sum_{i=1}^m Q(\mathcal N_i).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Positive-test conditioning allows different local test pairs
\cite[Lemma~7]{BhaleraoEtAl2026LowNoise}.
Apply it to the list of certified factors, repeated $n$ times.
The outer positive-semidefinite orders on operator Hilbert space
also tensorize across this list.  Entropy transfer therefore gives
an anchored relative-entropy comparison for the composite channel.
The reference outputs are products.  Their logarithms are sums,
so the stationary-anchor identity for the composite channel is
the sum of the local identities.  It bounds every joint input's
coherent information by $n\sum_{i=1}^m\Ic(\tau_i,\mathcal N_i)$.
The product of the local
anchors attains equality.  Regularization proves the capacity
identity.  The conclusion concerns products of separately certified
channels; it makes no assertion about an arbitrary additional partner.
\end{proof}

\section{Landau--Streater channels and exact capacity certificates}
\label{sec:supp-spin}

The spin specialization reduces the general criterion to two
response inequalities. We derive its variance spectrum, determine the
exact recovery error, and prove the three capacity-certification regimes.
The complete arithmetic programs are collected in
Sec.~\ref{sec:supp-programs}.

\subsection{Channel multipliers and environmental responses}
\label{sec:article-ls-certificate}

Let \(j\ge1\), \(0\le p\le1\), \(d=2j+1\), and
\(\kappa=j(j+1)\). The channel is
\[
 \mathcal N_{j,p}=(1-p)\operatorname{id}
       +\frac p\kappa\sum_{a=x,y,z}J_a(\,\cdot\,)J_a.
\]
The Kraus operators are \(K_0=\sqrt{1-p}\,\mathbb{1}\) and
\(K_a=\sqrt{p/\kappa}\,J_a\), with \(a=x,y,z\).
The associated complementary channel is denoted by \(\mathcal E_{j,p}\).
Under conjugation by spin-\(j\) rotations, operator space decomposes into ranks \(\ell=0,\ldots,2j\).
The channel multiplier on rank \(\ell\) is
\[
 b_\ell=1-\frac{p\ell(\ell+1)}{2\kappa}.
\]
At \(\pi=\mathbb{1}/d\), the environment is
\(\gamma_p=\operatorname{diag}(1-p,p/3,p/3,p/3)\), with zero
sectors removed at the endpoints.

\subsubsection{Environmental responses}

The products \(K_b^\dagger K_a\) contain only ranks zero, one,
and two.  Irreducibility makes the geometric response scalar
on each rank.  Its two nonconstant eigenvalues, divided by \(d\),
are
\[
 e_1=2\sqrt{p(1-p)/3}+\frac{p}{2\kappa},
 \qquad e_2=\frac{p(4\kappa-3)}{10\kappa}.
\]
To verify the normalization directly, use
\(\Tr[J_z^2]=d\kappa/3\) and test the rank-one form
at \(J_z/\sqrt{d\kappa/3}\).  Its scalar--vector matrix entries
contribute \(2d\sqrt{p(1-p)/3}\), and its antisymmetric vector
entries contribute \(dp/(2\kappa)\).
For rank two use \(3J_z^2-\kappa \mathbb{1}\), whose squared norm is
\(d\kappa(4\kappa-3)/5\).  The three diagonal vector entries
give \(dp(4\kappa-3)/(10\kappa)\).
Furthermore,
\[
 \mathcal E_{j,p}^\dagger(\log_2\gamma_p)
 =-[h_2(p)+p\log_2 3]\mathbb{1},
\]
so \(\pi\) is stationary.

\subsubsection{An exact finite-dimensional sufficient test}

For a diagonal density seed \(w=\sum_m w_m|m\rangle\langle m|\),
its rotation orbit defines a positive POVM.  If the frame
eigenvalues are \(D_\ell=dR_\ell\), then
\[
 R_1=\frac{(\sum_m mw_m)^2}{\kappa},\qquad
 R_2=\frac{(\sum_m(3m^2-\kappa)w_m)^2}
              {\kappa(4\kappa-3)}.
\]
The Casimir superoperator
\(\mathcal L_j:\mathcal L(\mathcal H_j)\to\mathcal L(\mathcal H_j)\)
is the self-adjoint linear map defined below; it is not a channel.
Define the frame moments by
\[
 \mu_1=d\Tr[w\mathcal L_j(w)],\qquad
 \mu_2=d\Tr[\mathcal L_j(w)^2],\qquad
 \mathcal L_j(X)=\sum_a[J_a,[J_a,X]].
\]
The column variance is
\[
 v_{\rm col}(p)=\frac{p\mu_1}{\kappa}
                     -\frac{p^2\mu_2}{4\kappa^2}.
\]
The exact row variance is
\[
 v_{\rm row}(p)=
 \max\left\{p x_+,p x_-,
                  \frac{p(1-p)\mu_2}{4\kappa^2}\right\},
\]
where
\[
 x_+=\frac{\mu_1}{2(j+1)^2}
       -\frac{\mu_2-2\mu_1}{4j(j+1)^2(2j+3)},\qquad
 x_-=\frac{\mu_1}{2j^2}
       -\frac{\mu_2-2\mu_1}{4j^2(j+1)(2j-1)}.
\]
Taking any valid variance bound, including the product-vector
refinements above, the two sufficient inequalities are simply
\[
 \eta R_1b_1^2\ge e_1,\qquad
 \eta R_2b_2^2\ge e_2.
\]
They imply, at every block length,
\[
 Q^{(1)}(\mathcal N_{j,p}^{\otimes n})
 =n[\log_2(2j+1)-h_2(p)-p\log_2 3].
\]
These formulas are a finite algebraic certificate.  They do not
assume degradability, a global recovery estimate, or prior
optimality of the maximally mixed input.

\subsection{The exact row-variance spectrum}

Write \(j\ge1\), \(d=2j+1\), and \(\kappa=j(j+1)\).  We use
\[
 \mathcal N_{j,p}=(1-p)\operatorname{id}+p\Phi_j,\qquad
 \Phi_j(X)=\frac{1}{\kappa}\sum_{a=x,y,z}J_aXJ_a.
\]
Its receiver multipliers on rank-\(\ell\) tensor operators are
\[
 b_\ell=1-\frac{p\,\ell(\ell+1)}{2\kappa}.
\]
For a covariant receiver frame, let \(D_\ell=dR_\ell\) be its
eigenvalue on the rank-\(\ell\) subspace.  Thus \(R_0=1\).
Define the two Casimir moments
\begin{equation}
 \mu_1=\sum_{\ell=1}^{2j}(2\ell+1)\ell(\ell+1)R_\ell,\qquad
 \mu_2=\sum_{\ell=1}^{2j}(2\ell+1)[\ell(\ell+1)]^2R_\ell.
 \label{eq:ls-row-casimir-moments}
\end{equation}
For a single orbit of a density seed \(w\), and
\(\mathcal L_j(X)=\sum_a[J_a,[J_a,X]]\), these are
\[
 \mu_1=d\,\Tr(w\mathcal L_j(w)),\qquad
 \mu_2=d\,\Tr[(\mathcal L_j(w))^2].
\]
For a convex combination of orbit POVMs, the moments are averaged
with the orbit probabilities.

\begin{proposition}[Exact row spectrum for noisy Landau--Streater channels]
\label{prop:ls-exact-row-spectrum}
Set
\begin{align}
 x_+&=\frac{\mu_1}{2(j+1)^2}
   -\frac{\mu_2-2\mu_1}{4j(j+1)^2(2j+3)},\\
 x_-&=\frac{\mu_1}{2j^2}
   -\frac{\mu_2-2\mu_1}{4j^2(j+1)(2j-1)} .
\end{align}
Then
\begin{equation}
 \boxed{\quad
 v_{\rm row}=\max\left\{
 p x_+,\ p x_-,\
 \frac{p(1-p)\mu_2}{4\kappa^2}
 \right\}.\quad}
 \label{eq:ls-exact-row-variance}
\end{equation}
The corresponding nonzero-sector eigenvalues have multiplicities
\(d+2,d-2,d\), respectively.  In a four-dimensional environment
there is also a zero eigenspace of dimension at least \(d\).
At \(p=0\) or \(p=1\), further zero eigenvalues are allowed.
For comparison,
\begin{equation}
 v_{\rm col}=\frac{p\mu_1}{\kappa}
                  -\frac{p^2\mu_2}{4\kappa^2}.
 \label{eq:ls-column-casimir}
\end{equation}
\end{proposition}

\begin{proof}
Choose Hilbert--Schmidt orthonormal multipoles \(T_{\ell m}\),
and define the completely positive map
\[
 \mathcal M(X)=\sum_{\ell,m}dR_\ell
                    T_{\ell m}XT_{\ell m}^\dagger.
\]
Let \(V\) be the Stinespring isometry defined by the Kraus operators of
\(\mathcal N_{j,p}\), and set \(\Pi=VV^\dagger\) and
\(\Pi^\perp=\mathbb{1}-\Pi\). For a receiver operator \(T\), define
\(C(T)=\Pi^\perp(T\otimes\mathbb{1}_E)V\).
Thus \(C\) is an operator-valued linear map. The row operator is
\begin{equation}
 \sum_{\ell,m}dR_\ell C(T_{\ell m})C(T_{\ell m})^\dagger
       =\Pi^\perp(\mathcal M\otimes\operatorname{id}_E)(\Pi)\Pi^\perp.
 \label{eq:row-map-compression}
\end{equation}
Use the Cartesian Kraus matrices
\[
 K_0=\sqrt{1-p}\,\mathbb{1},\qquad K_a=\sqrt{p/\kappa}\,J_a.
\]
The environmental blocks of \(\Pi\) are \(K_aK_b^\dagger\).
They contain only ranks zero, one, and two. Define the scalar
\[
 T=\sum_{\ell=0}^{2j}(2\ell+1)R_\ell .
\]
On those three ranks the eigenvalues of \(\mathcal M\) are
\begin{align}
 m_0&=T,&
 m_1&=T-\frac{\mu_1}{2\kappa},&
 m_2&=T-\frac{3\mu_1}{2\kappa}
          +\frac{3(\mu_2-2\mu_1)}{2\kappa(4\kappa-3)} .
 \label{eq:row-map-three-multipliers}
\end{align}
Here is an elementary derivation of these multipliers. Put
\(L_\ell=\ell(\ell+1)\) and define the bistochastic spin-sector channel
\[
 \mathcal T_\ell(X)=\frac{d}{2\ell+1}
             \sum_m T_{\ell m}XT_{\ell m}^\dagger.
\]
Define also the completely positive linear map
\(\mathcal K_j(X)=\sum_aJ_aXJ_a\), which is generally not trace
preserving, and the quadrupoles
\[
 Q_{ab}=\tfrac12(J_aJ_b+J_bJ_a)
                   -\tfrac\kappa3\delta_{ab}\mathbb{1}.
\]
The adjoint Casimir gives
\(\mathcal K_j(T_{\ell m})=(\kappa-L_\ell/2)T_{\ell m}\).
Expanding the spin commutators gives
\(\sum_{a,b}J_aJ_bXJ_aJ_b
 =(\mathcal K_j\circ\mathcal K_j)(X)-\mathcal K_j(X)\).
Symmetrizing and subtracting the scalar trace terms yields
\begin{equation}
 \sum_{a,b}Q_{ab}XQ_{ab}
 =(\mathcal K_j\circ\mathcal K_j)(X)
      -\tfrac12\mathcal K_j(X)-\tfrac{\kappa^2}{3}X.
 \label{eq:article-quadrupole-map}
\end{equation}
Define the scalar polynomial
\[
 f_{\mathrm{quad},j}(L)=\frac{\kappa(4\kappa-3)}6
                      -\frac{L(4\kappa-L-1)}4.
\]
The right side has rank-\(\ell\) multiplier
\(f_{\mathrm{quad},j}(L_\ell)\).
Contract \(\mathcal T_\ell(J_a)\) against \(J_a\), sum over \(a\),
and exchange the finite traces. The exchanged trace is
\(d(\kappa-L_\ell/2)\), with normalization \(d\kappa\), so the
rank-one multiplier is \(1-L_\ell/(2\kappa)\).
Contracting instead against all \(Q_{ab}\) gives exchanged trace
\(d\,f_{\mathrm{quad},j}(L_\ell)\) and normalization \(d\,f_{\mathrm{quad},j}(0)\). The rank-two multiplier is
\[
 \frac{f_{\mathrm{quad},j}(L_\ell)}{f_{\mathrm{quad},j}(0)}
 =1-\frac{3L_\ell}{2\kappa}
       +\frac{3L_\ell(L_\ell-2)}{2\kappa(4\kappa-3)}.
\]
Averaging with weights \((2\ell+1)R_\ell\) proves
\eqref{eq:row-map-three-multipliers} without recoupling symbols.

On the vector environmental sector, let
\[
 \mathsf R_{ab}=\frac{J_aJ_b}{\kappa},\qquad
 \mathsf S_{ab}=\frac{[J_a,J_b]}{2\kappa}.
\]
Here \(\mathsf R\) projects onto the total-spin-\(j\) component
of \(j\otimes1\), and
\[
 (\mathcal M\otimes\operatorname{id})(\mathsf R)
 =m_2\mathsf R+\frac{m_0-m_2}{3}\mathbb{1}+(m_1-m_2)\mathsf S.
\]
Writing \(\mathsf S=-\mathbf J\cdot\mathbf S_1/(2\kappa)\),
its eigenvalues on total spins \(j+1,j-1,j\) are
\[
 -\frac{1}{2(j+1)},\qquad
 \frac{1}{2j},\qquad
 \frac{1}{2\kappa},
\]
respectively.  Hence the first two row eigenvalues are \(px_+\)
and \(px_-\).

There are two copies of total spin \(j\), one from the scalar
environment and one from the vector environment.  If
\[
 x_j=\frac{m_0}{3}+\frac{2m_2}{3}
                  +\frac{m_1-m_2}{2\kappa},
\]
then the uncompressed operator on these two copies is
\[
 \begin{pmatrix}
 (1-p)m_0&\sqrt{p(1-p)}m_1\\
 \sqrt{p(1-p)}m_1&p x_j
 \end{pmatrix}\otimes \mathbb{1}_d.
\]
The projector \(\Pi^\perp\) retains the vector
\((\sqrt p,-\sqrt{1-p})\), orthogonal to the Stinespring image.
Its eigenvalue is
\[
 p(1-p)(m_0-2m_1+x_j)
       =\frac{p(1-p)\mu_2}{4\kappa^2}.
\]
This proves the row formula.  The column formula follows by
expanding
\(\sum_\ell(2\ell+1)R_\ell(1-b_\ell^2)\).
\end{proof}

\paragraph{Why the improvement is appreciable.}
For a frame with bounded Casimir moments and large \(j\),
\[
 v_{\rm col}=\frac{p\mu_1}{j^2}+O(j^{-3}),\qquad
 v_{\rm row}=\frac{p\mu_1}{2j^2}+O(j^{-3}).
\]
The factor of approximately two comes from resolving the two
transverse total-spin sectors.  The column bound sums their
disturbance; the row bound uses the largest sector eigenvalue.
The small remaining total-spin-\(j\) contribution is of order
\(j^{-4}\).  This is a finite-dimensional representation-theoretic
improvement, not an assumption that the channel has small overall
noise.

\subsection{Exact recovery from orthogonal Kraus weights}
\label{sec:article-recovery-elementary}
\label{sec:ac-block-recovery}

The following form of the Choi-spectral entanglement-fidelity bound
\cite[Theorem~3]{ShahbeigiEtAl2021QuasiInverse} gives one proof for
all the recovery formulas used here. Its attainment condition is an
explicit identity branch after correction. No covariance or capacity
certificate is required.

\begin{lemma}[Orthogonal Kraus weights and joint recovery]
\label{lem:focused-orthogonal-recovery}
Let $\mathcal M_i:\mathcal L(\mathcal H_i)\to\mathcal L(\mathcal H_i)$,
$i=1,\ldots,t$, be channels with nonzero Kraus operators satisfying
\[
 \Tr(K_{i,a}^\dagger K_{i,b})=d_iw_{i,a}\delta_{ab},\qquad
 d_i=\dim\mathcal H_i,\qquad w_i=\max_a w_{i,a}.
\]
The weights sum to one by trace preservation.
Then every joint CPTP recovery $\mathcal R$ obeys
\[
 \frac12\left\|\mathcal R\circ\left(\bigotimes_i\mathcal M_i\right)
                      -\id_{\bigotimes_i\mathcal H_i}\right\|_\diamond
 \ge1-\prod_iw_i.
\]
If each factor admits a CPTP correction $\mathcal R_i$ for which
$\mathcal R_i\circ\mathcal M_i-w_i\id$ is completely positive,
then
\begin{equation}
 r_{\rm rec}\!\left(\bigotimes_i\mathcal M_i\right)
 =1-\prod_iw_i.
 \label{eq:focused-orthogonal-recovery}
\end{equation}
\end{lemma}
\begin{proof}
Let $D=\prod_i d_i$ be the joint input dimension and let
the scalar $w=\prod_iw_i$ be the product of the maximal Kraus weights.
Set $\pi_D=\mathbb{1}_D/D$. The product Kraus operators are Hilbert--Schmidt orthogonal, with squared norms at
most $Dw$. For Kraus operators $R_b$ of any joint recovery,
Bessel's inequality and trace preservation give
\[
 F_{\rm e}(\pi_D,\mathcal R\circ\left(\bigotimes_i\mathcal M_i\right))
 =\frac1{D^2}\sum_{\boldsymbol a,b}
        |\Tr(R_bK_{\boldsymbol a})|^2
 \le\frac wD\sum_b\Tr(R_b^\dagger R_b)=w.
\]
Evaluating the diamond norm on a normalized maximally entangled
state and measuring its projector gives the lower bound $1-F_{\rm e}$.
For attainment, complete positivity and trace preservation imply
\[
 \mathcal R_i\circ\mathcal M_i
 =w_i\id+(1-w_i)\mathcal T_i
\]
with a channel $\mathcal T_i$ whenever $w_i<1$; if $w_i=1$, the
corrected composition $\mathcal R_i\circ\mathcal M_i$ is exactly the
identity channel. Their product has an
identity branch of weight $w$, so the triangle inequality gives
half diamond error at most $1-w$.
\end{proof}

\paragraph{Weyl channels.}
For $\mathcal W_{\boldsymbol q}=\sum_aq_a\operatorname{Ad}_{W_a}$
with distinct Weyl operators, the orthogonal Kraus weights are $q_a$.
Applying the inverse of a most probable error leaves an identity
branch of weight $\max_aq_a$. The lemma therefore gives
\[
 r_{\rm rec}(\mathcal W_{\boldsymbol q})=1-\max_aq_a,
\]
and its product formula applies to arbitrary collections of such
channels, with a joint recovery permitted.

\begin{corollary}[Uniform orthogonal noise]
\label{cor:focused-uniform-recovery}
Let $\Phi$ be a bistochastic channel on $\mathbb C^d$ with Kraus
operators $L_1,\ldots,L_g$ satisfying
\[
 \Tr[L_a]=0,\qquad
 \Tr(L_a^\dagger L_b)=\frac d g\delta_{ab}.
\]
For $\mathcal M_p=(1-p)\id+p\Phi$, $0\le p\le1$, one has
\[
 r_{\rm rec}(\mathcal M_p)=1-\max\{1-p,p/g\},
\]
with the product formula \eqref{eq:focused-orthogonal-recovery}
for heterogeneous factors satisfying these hypotheses.
\end{corollary}
\begin{proof}
The Kraus weights are $1-p$ and $p/g$, with zero-weight operators
omitted. Identity correction leaves the first branch. Since $\Phi$
is bistochastic, $\Phi^\dagger$ is also a channel. A unitary mixing
of the diagonal quadratic Kraus operators of
$\Phi^\dagger\circ\mathcal M_p$ isolates
\[
 \frac{\sqrt p}{\sqrt g}\sum_aL_a^\dagger L_a
       =\sqrt{p/g}\,\mathbb{1}.
\]
The remaining Kraus operators define a completely positive
residual map, so the preceding lemma applies. Average-fidelity
quasi-inversion by the adjoint is already
known~\cite[Theorem~4]{ShahbeigiEtAl2021QuasiInverse}; its spin and
Lie-generator specializations appear there in Examples~2.1--2.2.
\end{proof}

\begin{corollary}[Optimal recovery on the full input space]
\label{thm:ac-exact-block-recovery}
For every physical spin $j\ge1/2$, every $0\le p\le1$, and
every positive integer $n$,
\begin{equation}
 r_{\rm rec}(\mathcal N_{j,p}^{\otimes n})
 =1-[\max\{1-p,p/3\}]^n.
 \label{eq:ac-exact-block-recovery}
\end{equation}
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:focused-uniform-recovery} with
$L_a=J_a/\sqrt{j(j+1)}$ and $g=3$. The spin trace and Casimir
identities verify its hypotheses, and
Lemma~\ref{lem:focused-orthogonal-recovery} permits every joint recovery.
\end{proof}

At balanced noise the error is $1-4^{-n}$; at the pure endpoint
it is $1-3^{-n}$. This is recovery of the complete input, whereas
quantum capacity permits encoding into a subspace across many uses.

\subsection{All noise probabilities at spin at least 18}
\label{sec:article-all-p-certificate}

\begin{proposition}[All probabilities at spin at least 18]
\label{thm:article-ls18}
For every physical spin \(j\ge18\), every \(p\in[0,1]\),
and every positive integer \(n\),
\[
 Q^{(1)}(\mathcal N_{j,p}^{\otimes n})
 =n[\log_2(2j+1)-h_2(p)-p\log_2 3].
\]
The endpoint values are understood by continuity on the support of
the environmental anchor.
\end{proposition}

The proof has an analytic part for \(j\ge39\) and a finite
rational part for \(18\le j\le77/2\).  We supply both complete
recipes.  Neither part uses numerical optimization as a proof step.

\subsubsection{A finite exact cover requiring only 32 seeds}

The following complete data use 32 positive diagonal seeds at
\(j=18\).  In each row of the embedded verifier, the first integer
is the right interval endpoint in units of \(10^{-6}\), and the
second gives \(\alpha\) in units of \(10^{-7}\).  The left
endpoint is the preceding right endpoint, starting at zero.
The two lists are the lower and upper tails of a 37-entry integer
seed, with all middle entries zero.  Normalize the resulting vector
to obtain \(w\).

The same seeds work at all intermediate spins after a simple exact
interpolation.  If \(s_0,\ldots,s_{36}\) is an integer seed and
\(n_0=2j\in\{36,37,\ldots,77\}\), then, for each
\(a=0,\ldots,n_0\), write \(36a=n_0\nu_a+r_a\), where
\(\nu_a\) is the nonnegative integer quotient and \(0\le r_a<n_0\)
is the integer remainder, and put
\[
 \widetilde s_a=
 \begin{cases}
 n_0s_{\nu_a},&r_a=0,\\
 (n_0-r_a)s_{\nu_a}+r_as_{\nu_a+1},&r_a>0.
 \end{cases}
\]
This preserves positivity, and normalization gives the rescaled
measurement seed.  On a probability interval \([a,b]\), let
\(p_*\) be the closest point of that interval to \(1/2\).  Use
\[
 \overline v=\max\left\{bx_+,bx_-,
                 p_*(1-p_*)\frac{\mu_2}{4\kappa^2}\right\}
\]
in the compression coefficient.  Bound the environmental dipole
response by \(\sqrt{4p_*(1-p_*)/3}+b/(2\kappa)\), with the
integer-square-root rational upper bound defined in
Eq.~\eqref{eq:article-rational-square-root}, and use
\(b\) for the quadrupole response and both receiver losses.
All 1344 comparisons pass exactly.  Uniformly across them, the
dipole comparison margin is greater than \(1/6000\), and the
quadrupole comparison margin is greater than \(1/9000\).
The intervals form an exact cover of \([0,1]\) for each spin.

Two additional rows give useful smaller-spin intervals:
\[
 \begin{array}{c|c|c}
 j&p\text{ interval}&\alpha\\\hline
 27/2&[149/200,151/200]&5585509/10^7\\
 35/2&[9999/10000,1]&2783401/5000000
 \end{array}
\]
For the first row, the unnormalized seed has 22 initial zeros
followed by the six entries
\[
 (452547,3992817,9716920,17728141,27910451,40199124).
\]
For the second, the lower and upper tails are respectively
\[
 \begin{gathered}
 (21022837,12645517,6326964,2096907),\\
 (862498,4136692,9496342,16950096,26462146),
 \end{gathered}
\]
with 27 zeros between the two tails.
The same rational interval test verifies both rows.  Each has
dipole margin greater than \(1/12500\) and quadrupole margin
greater than \(1/1000\).  The verifier gives their sharper
rounded-down rational margins as well: in the order shown, these
are \((3211738,1854635)/10^9\) and
\((80403,2415263)/10^9\).  They therefore imply
the same single-letter formula on their respective closed
intervals.  In particular,
\(Q(\Phi_{35/2})=\log_2 12\).

\subsubsection{An analytic certificate for the infinite ray}

For \(j\ge39\), take the diagonal seed proportional to
\[
 f(m)=m^8(j+m)^2,\qquad m=-j,-j+1,\ldots,j.
\]
It is nonnegative and has positive trace.  Put
\(Z=\sum_mf(m)\).  Its required moments are
\[
 R_1=\frac{[\sum_mmf(m)]^2}{\kappa Z^2},\quad
 R_2=\frac{[\sum_m(3m^2-\kappa)f(m)]^2}
                {\kappa(4\kappa-3)Z^2},\quad
 \mu_1=\frac{d\sum_m f(m)[\mathcal L_j(f)](m)}{Z^2}.
\]
Exact polynomial calculation gives, for all \(d\ge79\),
\[
 R_1>81/100,\qquad R_2>111/200,\qquad\mu_1<100.
\]
On diagonal operators, \(\mathcal L_j\) induces the corresponding
difference operator on their functions of the magnetic number; we
use \([\mathcal L_j(f)](m)\) for that action evaluated at \(m\).
Here is a reproducible algebraic proof over the whole real ray,
which in particular covers every physical spin.  Evaluate the sums
using
\[
 \sum_{m=-(d-1)/2}^{(d-1)/2}m^r
 =\frac{B_{r+1}((d+1)/2)-B_{r+1}((1-d)/2)}{r+1},
\]
where \(B_a(x)\) is the Bernoulli polynomial of degree \(a\).
The expressions \(R_1-81/100\), \(R_2-111/200\), and
\(100-\mu_1\) are rational functions of \(d\).  Reduce each
to a numerator and denominator with positive denominator leading
coefficient.  On substituting \(d=79+u\), all coefficients of
both polynomials are strictly positive.  The numerator and
denominator degrees are respectively \((16,17)\), \((18,18)\),
and \((18,18)\).  The symbolic program in Sec.~\ref{program:infinite-spin}
constructs these functions from the seed and checks every coefficient exactly;
it has no stored numerical or polynomial input.

Since \(v_{\rm col}(p)\le\mu_1/\kappa<100/\kappa\), choose
\(\alpha=5/8\).  At the smallest \(\kappa=39\cdot40=1560\),
\[
 \eta\ge\frac{55}{64}-\frac{25}{12}\frac{100}{1560}
       =\frac{5435}{7488}.
\]
The environmental bounds \(e_1\le7/12+1/(2\kappa)\) and
\(e_2\le2/5\) hold for every \(p\in[0,1]\).
Both receiver lower bounds improve as \(\kappa\) increases.
The two terminal margins at \(\kappa=1560\) are therefore
valid throughout the ray and equal
\[
 \frac{15808047}{4499456000}>0,\qquad
 \frac{11578553}{8998912000}>0.
\]
The finite cover and the analytic ray complete the proof of
Proposition~\ref{thm:article-ls18}.

The complete finite-cover and infinite-ray programs are given in
Secs.~\ref{program:finite-spin} and~\ref{program:infinite-spin}.

\subsection{The dimension-26 interval}
\label{sec:article-ppt26}

\begin{proposition}[An explicit smaller-spin interval]
\label{thm:article-ppt26}
Let \(j=25/2\) and \(749/1000\le p\le751/1000\).
For every positive integer \(n\),
\[
 Q^{(1)}(\mathcal N_{j,p}^{\otimes n})
 =n\bigl[\log_2 26-h_2(p)-p\log_2 3\bigr].
\]
In particular, the unassisted quantum capacity has this single-letter
value throughout the stated closed interval.  At \(p=3/4\) it is
\(\log_2(26)-2\).
\end{proposition}

We give the complete finite certificate and its reduction to rational
arithmetic.  This is a computer-assisted proof: every matrix entry and
every positivity test used below is rational.  Floating-point
eigenvalues play no role in the conclusion.

The diagonal measurement seed, in increasing magnetic order, is
\begin{equation}
 w=\frac{1}{2380398248}\operatorname{diag}
 \bigl(\underbrace{0,\ldots,0}_{20},6788205,71498265,
 208578382,411158641,677396655,1004978100\bigr).
 \label{eq:article-ppt26-seed}
\end{equation}
Its entries are nonnegative and sum to one.  The measurement consists
of its complete rotation orbit with effects \(dUwU^\dagger\,dU\),
where \(dU\) is normalized Haar measure. Here \(M\) is the positive
semidefinite variance Gram matrix used in
Lemma~\ref{prop:article-product-variance}, and \(\Gamma_K\) is partial
transposition on its auxiliary coefficient register \(K\). We certify
\begin{equation}
 \lambda_{\max}(M^{\Gamma_K})\le \frac{103}{1000}
 \quad\text{for all }p\in[749/1000,751/1000].
 \label{eq:article-ppt26-variance}
\end{equation}
Choosing \(\alpha=9/16\) in the compression inequality gives
\[
 \eta=2\alpha-\alpha^2-
       \frac{2\alpha^2(103/1000)}{1-\alpha}
      =\frac{147753}{224000}.
\]
Write \(a=749/1000\), \(b=751/1000\), and \(\kappa=675/4\).
The function \(\sqrt{4p(1-p)/3}\) decreases on this interval,
and the multipliers \(1-p/\kappa\) and \(1-3p/\kappa\)
are positive and decreasing.  Thus the terminal conditions follow from
\begin{align}
 \eta R_1(1-b/\kappa)^2
 -\sqrt{4a(1-a)/3}-b/(2\kappa)&>0,
 \label{eq:article-ppt26-dipole}\\
 \eta R_2(1-3b/\kappa)^2
 -b(4\kappa-3)/(10\kappa)&>0.
 \label{eq:article-ppt26-quadrupole}
\end{align}
Replacing the sole square root by a rational upper bound with
denominator \(10^{12}\), the resulting exact lower margins are
\[
 \frac{1190954478901902176500645827208927}
 {169424458387340266868625000000000000}>0,
 \qquad
 \frac{575608976455761605724585146833}
 {2657080352780523684000000000000000}>0.
\]
They are approximately \(0.00702941\) and \(0.000216632\),
respectively.  The rational upper bound is obtained by integer square
root: for integers \(r\ge0\), \(s>0\), and \(x=r/s\), use
\begin{equation}
 \frac{\lfloor\sqrt{\lfloor 10^{24}r/s\rfloor}\rfloor+1}{10^{12}}.
 \label{eq:article-rational-square-root}
\end{equation}
It is strictly greater than \(\sqrt{x}\).

\subsubsection{Rational angular-momentum blocks}

Here are explicit formulas for the finite matrices in
\eqref{eq:article-ppt26-variance}.  They also make the certificate
reproducible without choosing Clebsch--Gordan phase conventions.
Put \(n_0=2j\), \(d=n_0+1\), and use the nonorthonormal basis
\[
 u_a=\sqrt{\binom{n_0}{a}}\,|j,a-j\rangle,
 \qquad g_a=\langle u_a,u_a\rangle=\binom{n_0}{a},
 \qquad 0\le a\le n_0.
\]
Then \(J_+u_a=(a+1)u_{a+1}\) and
\(J_-u_a=(n_0-a+1)u_{a-1}\).
Let \(P_\ell\) be the monic polynomials determined by
\begin{align}
 P_0(x)&=1,\qquad P_1(x)=x,\\
 P_{\ell+1}(x)&=xP_\ell(x)
 -\frac{\ell^2(d^2-\ell^2)}{4(4\ell^2-1)}P_{\ell-1}(x).
 \label{eq:article-ppt-polynomials}
\end{align}
These are the orthogonal Gram polynomials for the uniform magnetic
grid.  Their defining recurrence, or direct substitution into the
discrete second-order equation, gives
\[
 \mathcal L_j(P_\ell(J_z))=\ell(\ell+1)P_\ell(J_z),
 \qquad \mathcal L_j(X)=\sum_{r=x,y,z}[J_r,[J_r,X]].
\]
For completeness, at \(m=a-j\) that difference equation is
\[
 [\kappa-m(m-1)]\,[P_\ell(m)-P_\ell(m-1)]
 +[\kappa-m(m+1)]\,[P_\ell(m)-P_\ell(m+1)]
 =\ell(\ell+1)P_\ell(m),
\]
with absent boundary terms zero.  The eigenvalues are distinct, so
orthogonality also follows from the self-adjointness of \(\mathcal L_j\).

Set \(B_{\ell,0}=P_\ell(J_z)\),
\(B_{\ell,m}=(\operatorname{ad}_{J_+})^{\circ m}(B_{\ell,0})\)
for \(m>0\), where
\(\operatorname{ad}_{J_+}(X)=[J_+,X]\) is the commutator map
and the superscript \(\circ m\) denotes \(m\)-fold composition,
and \(B_{\ell,-m}=(-1)^mB_{\ell,m}^\dagger\).
If \(h_\ell=\sum_aP_\ell(a-j)^2\), then
\[
 H_{\ell,m}=\Tr[B_{\ell,m}^\dagger B_{\ell,m}]
 =h_\ell\frac{(\ell+|m|)!}{(\ell-|m|)!}.
\]
The normalized tensors \(B_{\ell,m}/\sqrt{H_{\ell,m}}\)
are Hilbert--Schmidt orthonormal.  Write
\(B_{\ell,m}u_a=b_{\ell,m}(a)u_{a+m}\).
Their rational coefficients are
\begin{align}
 b_{\ell,0}(a)&=P_\ell(a-j),\\
 b_{\ell,m+1}(a)&=(a+m+1)b_{\ell,m}(a)
                     -(a+1)b_{\ell,m}(a+1),\quad m\ge0,\\
 b_{\ell,-m}(a)&=(-1)^m\frac{g_a}{g_{a-m}}
                              b_{\ell,m}(a-m),\quad m\ge1.
\end{align}
Terms outside the magnetic range are zero.  The frame eigenvalue on
rank \(\ell\) is
\[
 D_\ell=\frac{d^2}{(2\ell+1)h_\ell}
       \left[\sum_aw_aP_\ell(a-j)\right]^2.
\]
For the seed \eqref{eq:article-ppt26-seed}, each \(D_\ell\),
\(1\le\ell\le25\), is nonzero.  Rank zero contributes no variance
and is omitted.

Since the channel is self-adjoint and acts on rank \(\ell\) by
\(\beta_\ell(p)=1-p\ell(\ell+1)/(2\kappa)\), the partial
transpose of the variance Gram matrix has blocks
\begin{equation}
 (M^{\Gamma_K})_{(\ell,m),(\ell',m')}
 =\sqrt{\frac{D_\ell D_{\ell'}}{H_{\ell,m}H_{\ell',m'}}}
 \left[\mathcal N_{j,p}(B_{\ell',m'}^\dagger B_{\ell,m})
 -\beta_\ell(p)\beta_{\ell'}(p)
                   B_{\ell',m'}^\dagger B_{\ell,m}\right].
 \label{eq:article-ppt-block-operator}
\end{equation}
It is invariant under the tensor product of the conjugate
operator-index representation and the input spin representation.
For each total spin \(J\), its multiplicity basis has one vector for
each rank \(\ell\) satisfying \(|j-\ell|\le J\le j+\ell\).
After the diagonal congruence that removes the square roots in
\eqref{eq:article-ppt-block-operator}, these highest-weight vectors
have the following rational coordinates.  For
\(-\ell\le m\le j-J\), put \(a=j+J+m\) and set
\begin{equation}
 x_{\ell,-\ell}=1,\qquad (-\ell\le m<j-J),\qquad
 \frac{x_{\ell,m+1}}{x_{\ell,m}}=
 \begin{cases}
 a+1,&m<0,\\
 (a+1)/[(\ell-m)(\ell+m+1)],&m\ge0.
 \end{cases}
 \label{eq:article-ppt-highest-weight}
\end{equation}
These equations follow by applying the total raising operator:
the input contribution at one magnetic index cancels the conjugate
operator-index contribution at the adjacent index.  The factorial
norms \(H_{\ell,m}\) and magnetic metric \(g_a\) remove the
square roots of the usual normalized coefficients.

The diagonal metric on this highest-weight multiplicity space is
\[
 G_\ell^{(J)}=\sum_{m=-\ell}^{j-J}
       x_{\ell,m}^2 g_{j+J+m}\frac{H_{\ell,m}}{D_\ell}.
\]
Let \(A^{(J)}(p)\) be the real symmetric matrix with entries
\begin{align}
 A_{\ell\ell'}^{(J)}(p)
 ={}&\sum_{m=-\ell}^{j-J}\sum_{m'=-\ell'}^{j-J}
 x_{\ell,m}x_{\ell',m'}g_a\,
 \bigl[\mathcal N_{j,p}(Y)
       -\beta_\ell(p)\beta_{\ell'}(p)Y\bigr]_{ab},
 \label{eq:article-ppt-rational-block}\\
 &a=j+J+m,\quad b=j+J+m',\quad
 Y=B_{\ell',m'}^\dagger B_{\ell,m}.
 \nonumber
\end{align}
All entries are rational when \(p\) is rational.  Explicitly, for
\(k=b+m=a+m'\),
\[
 Y_{ab}=\frac{g_k}{g_a}b_{\ell',m'}(a)b_{\ell,m}(b),
\]
and the entry is zero if the indices are inconsistent or outside
\(0,\ldots,d-1\).  For any such banded operator,
\begin{align}
 [\mathcal N_{j,p}(Y)]_{ab}
 ={}&\left(1-p+\frac{p(a-j)(b-j)}{\kappa}\right)Y_{ab}
 \\
 &+\frac{p}{2\kappa}
 \left[a(d-b)Y_{a-1,b-1}
 +(d-1-a)(b+1)Y_{a+1,b+1}\right].
\end{align}
Consequently \(v\mathbb{1}-M^{\Gamma_K}\) is positive semidefinite if
and only if every rational matrix
\[
 F^{(J)}(p)=v\operatorname{diag}(G_\ell^{(J)})-A^{(J)}(p)
\]
is positive semidefinite.  At \(j=25/2\), there are 38 blocks,
\(J=1/2,3/2,\ldots,75/2\).  Their multiplicities sum to 506,
and their full representation dimensions sum to
\(26(26^2-1)=17550\).  This accounts for the full nonconstant
operator-index space tensored with the input.

\subsubsection{An interval proof by matrix Bernstein coefficients}

Each \(F^{(J)}(p)\) is a quadratic matrix polynomial.
Here \(a=749/1000\) and \(b=751/1000\) denote the scalar interval
endpoints. For \(c=(a+b)/2\), define
\[
 F_0^{(J)}=F^{(J)}(a),\quad
 F_1^{(J)}=2F^{(J)}(c)
                 -\tfrac12[F^{(J)}(a)+F^{(J)}(b)],\quad
 F_2^{(J)}=F^{(J)}(b).
\]
With \(t=(p-a)/(b-a)\), the exact identity
\[
 F^{(J)}(p)=(1-t)^2F_0^{(J)}
              +2t(1-t)F_1^{(J)}+t^2F_2^{(J)}
\]
shows that positivity of these three coefficient matrices proves
positivity on the whole closed interval.  For \(v=103/1000\),
all three matrices in every block are positive definite.  This was
verified by rational \(LDL^{\mathsf T}\) elimination: all 1518
pivots are strictly positive.  In each matrix, the smallest pivot
divided by the corresponding diagonal metric entry is at least
\(6317613/250000000\).  This normalized pivot bound is a certificate
of strict positivity; it is not asserted to be a spectral gap.

The program in Sec.~\ref{program:dimension26} uses integer and rational arithmetic only.
It contains the seed, interval, all recurrence coefficients, and all
terminal inequalities.  Its output gives the three rounded-down
normalized pivot bounds for each block, in units of \(10^{-9}\).
The separate operator derivation above identifies the matrices being
checked; the code only performs their finite arithmetic evaluation.
Equations \eqref{eq:article-ppt26-variance}--
\eqref{eq:article-ppt26-quadrupole}, followed by
Lemma~\ref{thm:article-anchored-entropy}, prove
Proposition~\ref{thm:article-ppt26}.

This example lowers the smallest balanced-noise spin certified by the
previous row-Gram bound from \(j=27/2\) to \(j=25/2\), and
certifies a nonzero noise interval.  It does not establish the optimal
spin threshold.  The corresponding dimension-25 numerical searches at
\(j=12\) did not yield a passing certificate.  Failure of this
sufficient criterion neither proves nonadditivity nor rules out a
different measurement or a sharper product-vector bound.

\subsection{The improved pure-spin endpoint}
\label{sec:verified-lower-endpoint}
\begin{proposition}[A lower spin at the pure endpoint]
\label{thm:verified-lower-pure-spin}
For every physical spin $j\ge31/2$ and
$1-10^{-12}\le p\le1$,
\[
 Q^{(1)}(\mathcal N_{j,p}^{\otimes n})
 =n[\log_2(2j+1)-h_2(p)-p\log_2 3]\qquad(n\ge1).
\]
In particular, $Q(\Phi_j)=\log_2((2j+1)/3)$ for every
$j\ge31/2$.
\end{proposition}
\begin{proof}
The previously verified endpoint certificate for $j=35/2$ and
Proposition~\ref{thm:article-ls18} for $j\ge18$ reduce the new assertion to
$2j\in\{31,32,33,34\}$.  For each of these spins, use the
rotation-covariant POVM generated by the diagonal seed proportional
to the integer vector
\[
 (262640185,177259353,28674695,295659,
 \underbrace{0,\ldots,0}_{2j-8},
 177,676667,46234251,196742164,287476850).
\]
The seed entries are ordered from magnetic number $-j$ to $j$.
The exact rational block construction for the coefficient-register
partial transpose gives
\[
 \lambda_{\max}(M^{\Gamma_K}(1))<\frac{1399}{10000}.
\]
Every highest-weight block is checked by rational LDL elimination;
no floating-point eigenvalue is used in this certificate.  The
program in Sec.~\ref{program:pure-endpoint} contains the polynomial recurrence,
highest-weight recurrence, block matrices, and all four seeds.

For completeness, the endpoint bound extends to the stated interval
by a dimension-explicit derivative estimate.  Fix the frame observables
$T_i$ and put
$H_0=\sum_{i,k}|i\rangle\langle k|\otimes T_i^\dagger T_k$.
The covariant frame obeys
$\|H_0\|_\infty=\|\sum_iT_iT_i^\dagger\|_\infty\le d$.
Partial transposition on the coefficient factor is, up to a full
transpose, partial transposition on the $d$-dimensional input;
therefore $\|H_0^{\Gamma_K}\|_\infty\le d^2$.
If $B_p$ is the diagonal matrix of the real spin multipliers $b_\ell(p)$,
then
\[
 M^{\Gamma_K}(p)
 =(\operatorname{id}\otimes\mathcal N_{j,p})(H_0^{\Gamma_K})
 -(B_p\otimes \mathbb{1})H_0^{\Gamma_K}(B_p\otimes \mathbb{1}).
\]
The bounds $\|B_p\|_\infty\le1$, $\|\dot B_p\|_\infty\le2$,
and $\|\Phi_j-\operatorname{id}\|_{\mathrm{cb},\infty}\le2$
give $\|\partial_pM^{\Gamma_K}(p)\|_\infty\le6d^2$.
Thus throughout the interval,
\[
 \lambda_{\max}(M^{\Gamma_K}(p))
 <\frac{1399}{10000}+6d^2\,10^{-12}<\frac7{50}.
\]
Use $v=7/50$ and $\alpha=21/40$, giving
$\eta=93009/152000$.  The exact seed moments satisfy, for each
of the four spins,
\begin{align*}
 \eta R_1(1-1/\kappa)^2-2\cdot10^{-6}-\frac1{2\kappa}&>0,\\
 \eta R_2(1-3/\kappa)^2-\frac{4\kappa-3}{10\kappa}&>0.
\end{align*}
These are rational inequalities checked by the verifier.  On the
noise interval, $e_1(p)\le2\cdot10^{-6}+1/(2\kappa)$ and
$e_2(p)\le(4\kappa-3)/(10\kappa)$; both receiver multipliers
are at least their values at $p=1$.  The localized variance
criterion therefore proves the displayed formula for every block
length.  At \(p=1\), one may omit the inactive scalar environmental
sector. Alternatively, continuity of \(Q^{(1)}\) at each fixed
block length gives the endpoint from \(p<1\).
The interval is a sufficient certified region; it is not
asserted to be an optimal endpoint neighborhood.
\end{proof}

\paragraph{Exact arithmetic certificate.}
The standard-library Python program in
Sec.~\ref{program:pure-endpoint} verifies all four additional spins. The angular-momentum conventions and the rational
highest-weight block derivation are given in Sec.~\ref{sec:article-ppt26}.
It checks every polynomial recurrence, block dimension, positive
rational LDL pivot, and terminal scalar inequality.
There are \(198\) blocks and \(3367\) positive pivots, representing
full Gram dimensions \(32736,35904,39270,42840\).
Floating-point searches supplied candidate seeds only; they are
not part of the certificate.

\section{Symmetric Lie-generator channels}
\label{sec:su-application}

This section proves Proposition~\ref{thm:main-su-capacity} and applies the
shared recovery and covariant-pair results to obtain
\eqref{eq:main-su-hierarchy}. The representation degree \(s\),
defining dimension \(k\), and number of channel uses \(n\) are distinct.
Lie-generator channels and their small-noise analysis are established
\cite{Ritter2005LieChannels,LoLeeHsieh2026LSV6}, as are the projective
harmonic and Berezin identities
\cite{AschieriRubaSolovej2025Projective}. We evaluate the two
environmental response sectors, construct finite positive measurements,
and verify the exact capacity certificates. The explicit endpoint
witness applies the established entropy-support-growth method
\cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}.

\subsection{Channel, representations, and reference states}
\label{sec:su-definitions}
\label{sec:su-generator}

Let \(k\ge3\) and \(s\ge1\) be integers. The representation degree is
\(s\); the number of channel uses is denoted by \(n\). Define
\begin{equation}
 \mathcal H_{s,k}=\operatorname{Sym}^{s}(\mathbb C^k),\qquad
 d_{s,k}=\binom{s+k-1}{k-1},\qquad
 g_k=k^2-1,\qquad
 c_{s,k}=\frac{s(k-1)(s+k)}{2k}.
 \label{eq:su-dimension-casimir}
\end{equation}
Choose Hermitian fundamental generators \(t_1,\ldots,t_{g_k}\), normalized
by \(\Tr[t_at_b]=\delta_{ab}/2\), and let \(T_a^{(s,k)}\) be their
induced Hermitian operators on \(\mathcal H_{s,k}\). At fixed \(s,k\),
write \(T_a=T_a^{(s,k)}\) and \(d=d_{s,k}\).
The Casimir and trace identities are
\begin{equation}
 \sum_{a=1}^{g_k}T_a^2=c_{s,k}\mathbb{1},\qquad
 \Tr[T_a]=0,\qquad
 \Tr[T_aT_b]=\frac{dc_{s,k}}{g_k}\delta_{ab}.
 \label{eq:su-generator-normalization}
\end{equation}
For the stated generator normalization, the quadratic Casimir of highest
weight \(\lambda\) is
\((\lambda,\lambda+2\varpi)/2\), where \(\varpi\) is the Weyl vector
and roots have squared length two. The identities
\((\omega_1,\omega_1)=(k-1)/k\) and
\((\omega_1,\varpi)=(k-1)/2\), where \(\omega_a\) is the
\(a\)-th fundamental weight, give at \(\lambda=s\omega_1\)
\(c_{s,k}\) in \eqref{eq:su-dimension-casimir}.
The generator trace is an invariant linear functional on the simple Lie
algebra, so it vanishes. The quadratic trace is an invariant bilinear
form, hence a scalar multiple of \(\delta_{ab}\); taking the trace of the
Casimir identity fixes its coefficient in
\eqref{eq:su-generator-normalization}.
These conventions agree with the harmonic decomposition below; they are
one half of the Casimir convention in
Ref.~\cite{AschieriRubaSolovej2025Projective}.

The pure generator channel and its identity mixture are the CPTP maps
on \(\mathcal L(\mathcal H_{s,k})\) defined by
\begin{equation}
 \Phi^{\mathrm{SU}}_{s,k}(X)=\frac1{c_{s,k}}
           \sum_{a=1}^{g_k}T_aXT_a,\qquad
 \mathcal N^{\mathrm{SU}}_{s,k,p}
       =(1-p)\id+p\Phi^{\mathrm{SU}}_{s,k},\qquad 0\le p\le1.
 \label{eq:su-channel-definition}
\end{equation}
The first identity in \eqref{eq:su-generator-normalization} proves both
trace preservation and unitality. The Kraus operators are Hermitian,
so both channels are self-adjoint for the Hilbert--Schmidt inner product.
Conjugating the generators by the symmetric representation rotates them
by the orthogonal adjoint representation. Thus the channels are covariant
under that irreducible input/output representation.

Use the Kraus operators
\[
 K_0=\sqrt{1-p}\,\mathbb{1},\qquad
 K_a=\sqrt{p/c_{s,k}}\,T_a\quad(1\le a\le g_k),
\]
and the Stinespring isometry
\(V:\mathcal H_{s,k}\to\mathcal H_{s,k}\otimes\mathbb C^{g_k+1}\),
\(V|\psi\rangle=\sum_{a=0}^{g_k}K_a|\psi\rangle\otimes|a\rangle\).
The chosen complementary channel is
\begin{equation}
 \mathcal E^{\mathrm{SU}}_{s,k,p}(X)
 =\sum_{a,b=0}^{g_k}\Tr[K_b^\dagger K_aX]\,|a\rangle\langle b|.
 \label{eq:su-complement-definition}
\end{equation}
At an endpoint, omit zero Kraus operators and restrict the environmental
space to the resulting support. Set
\(\pi_{s,k}=\mathbb{1}/d_{s,k}\). Its two output reference states are
\begin{equation}
 \mathcal N^{\mathrm{SU}}_{s,k,p}(\pi_{s,k})=\pi_{s,k},\qquad
 \gamma_p=\mathcal E^{\mathrm{SU}}_{s,k,p}(\pi_{s,k})
       =(1-p)|0\rangle\langle0|
         +\frac p{g_k}\sum_{a=1}^{g_k}|a\rangle\langle a|.
 \label{eq:su-reference-state}
\end{equation}
The Kraus operators are Hilbert--Schmidt orthogonal. Their normalized
squared norms are \(1-p,p/g_k,\ldots,p/g_k\), so these are also the
nonzero eigenvalues of the normalized Choi state
\(\omega_{\mathcal N^{\mathrm{SU}}_{s,k,p}}\), with zero entries omitted.
In particular,
\begin{equation}
 S(\gamma_p)=S(\omega_{\mathcal N^{\mathrm{SU}}_{s,k,p}})
       =h_2(p)+p\log_2g_k.
 \label{eq:su-reference-entropy}
\end{equation}

For \(0<p<1\), direct use of the diagonal reference state gives
\begin{equation}
 (\mathcal E^{\mathrm{SU}}_{s,k,p})^\dagger(\log_2\gamma_p)
  =\bigl[(1-p)\log_2(1-p)+p\log_2(p/g_k)\bigr]\mathbb{1}.
 \label{eq:su-stationarity}
\end{equation}
Indeed, the generator block contributes
\((p/c_{s,k})\log_2(p/g_k)\sum_aT_a^2\).
The receiver adjoint sends \(\log_2\pi_{s,k}\) to
\(-\log_2d_{s,k}\mathbb{1}\). Thus \(\pi_{s,k}\) is stationary in the
sense of Theorem~\ref{thm:main-criterion}, with coherent information
\(\log_2d_{s,k}-h_2(p)-p\log_2g_k\).
At the endpoints these statements follow directly on the retained support,
using \(0\log_2 0=0\).

\subsection{Harmonic sectors and receiver multipliers}
\label{sec:su-harmonics}

The operator representation decomposes without multiplicities as
\begin{equation}
 \mathcal L(\mathcal H_{s,k})
   =\bigoplus_{\ell=0}^{s}\mathsf V_{\ell}^{(s,k)},\qquad
 D_{k,0}=1,\qquad
 \dim\mathsf V_{\ell}^{(s,k)}=D_{k,\ell}
   =\binom{k+\ell-1}{\ell}^{\!2}
      -\binom{k+\ell-2}{\ell-1}^{\!2}\quad(\ell\ge1).
 \label{eq:su-harmonic-decomposition}
\end{equation}
Here \(\mathsf V_{\ell}^{(s,k)}\) has highest weight
\(\ell(\omega_1+\omega_{k-1})\). One construction identifies operators
with polynomials of bidegree \((s,s)\) on \(\mathbb C^k\).
Successive removal of traces gives the direct decomposition into
\(\|z\|^{2(s-\ell)}\) times complex harmonic polynomials of bidegree
\((\ell,\ell)\). The trace map lowers both degrees by one and is
surjective: applying the complex Laplacian to \(\|z\|^2f\) gives a
nonzero multiple of \(f\) plus \(\|z\|^2\) times its Laplacian, which
can be eliminated recursively. Its kernel therefore has the dimension
difference displayed in \eqref{eq:su-harmonic-decomposition}.
The harmonic highest-weight vector \(z_1^\ell\overline z_k^{\,\ell}\)
generates the representation of highest weight
\(\ell(\omega_1+\omega_{k-1})\); its Weyl dimension is precisely this
difference, which identifies the whole kernel. This is the decomposition
in Ref.~\cite[Eqs.~(2.5)--(2.8)]{AschieriRubaSolovej2025Projective}.

In the present Casimir normalization,
\(\|\omega_1+\omega_{k-1}\|^2=2\) and
\((\omega_1+\omega_{k-1},\varpi)=k-1\). Thus the commutator Casimir on
\(\mathsf V_{\ell}^{(s,k)}\) has eigenvalue \(\ell(\ell+k-1)\).
The identity
\[
 \sum_a[T_a,[T_a,X]]=2c_{s,k}X-2\sum_aT_aXT_a
\]
then gives the receiver multiplier
\begin{equation}
 \mathcal N^{\mathrm{SU}}_{s,k,p}(X)
   =\lambda_{s,k,p,\ell}X\quad
     (X\in\mathsf V_{\ell}^{(s,k)}),\qquad
 \lambda_{s,k,p,\ell}
   =1-\frac{p\ell(\ell+k-1)}{2c_{s,k}}.
 \label{eq:su-receiver-multiplier}
\end{equation}

Only the first two nonconstant sectors can affect the complement.
To see this directly, write
\(T_a=\sum_{i,j}(t_a)_{ij}a_i^\dagger a_j\) on the fixed-occupation
bosonic subspace, where \(a_i^\dagger\) and \(a_i\) are the bosonic
creation and annihilation operators. Normal ordering gives
\[
 T_aT_b=\sum_{i,v}(t_at_b)_{iv}a_i^\dagger a_v
   +\sum_{i,j,u,v}(t_a)_{ij}(t_b)_{uv}
                         a_i^\dagger a_u^\dagger a_ja_v.
\]
The one-body terms transform in the degree-zero and degree-one sectors.
The two-body terms transform in the image of
\(\mathcal L(\operatorname{Sym}^2\mathbb C^k)\), whose decomposition
contains only degrees zero, one, and two by
\eqref{eq:su-harmonic-decomposition}. Consequently every
\(K_b^\dagger K_a\) lies in those sectors. Equation
\eqref{eq:su-complement-definition} therefore vanishes on
\(\mathsf V_{\ell}^{(s,k)}\) for \(\ell>2\).

\subsection{Exact environmental response}
\label{sec:su-environment-response}

We calculate the environmental quadratic form
\(\mathcal G_{\gamma_p}\) in the notation of the main text.
All inverse powers of \(\gamma_p\) are restricted to its support.
The following calculation also records the normalization of the cubic
trace needed for the degree-one response.

\subsubsection{Cubic trace from occupation moments}

Put \(I_2=dc_{s,k}/g_k\) and
\(\varkappa_{s,k}=(2s+k)/(k+2)\), both positive scalars.
Define real structure constants by
\[
 [t_a,t_b]=i\sum_c f_{abc}t_c,\qquad
 \{t_a,t_b\}=\frac{\delta_{ab}}k\mathbb{1}
                   +\sum_c d_{abc}t_c.
\]
We will use
\begin{equation}
 \Tr[T_aT_bT_c]
   =\frac{I_2}{2}\bigl(\varkappa_{s,k}d_{abc}+if_{abc}\bigr).
 \label{eq:su-cubic-trace}
\end{equation}

For completeness, let \(H=\operatorname{diag}(h_1,\ldots,h_k)\) with
real scalars \(h_i\) satisfying \(\sum_i h_i=0\).
Its induced Hermitian operator \(T(H)\) has eigenvalues
\(\sum_i h_i n_i\), with one eigenvalue for each occupation vector
\(\boldsymbol n\) satisfying \(n_i\ge0\) and \(\sum_i n_i=s\).
For the uniform distribution on these vectors, and nonnegative integers
\(r_i\) with \(\nu=\sum_ir_i\),
\begin{equation}
 \mathbb E\!\left[\prod_i(n_i)_{\underline{r_i}}\right]
   =\frac{(s)_{\underline\nu}\prod_ir_i!}{(k)_{\overline\nu}}.
 \label{eq:su-occupation-moments}
\end{equation}
The subscripts denote falling and rising factorials, respectively.
Indeed, the generating function of the unnormalized numerator is
\(\bigl(\prod_ir_i!\bigr)t^\nu(1-t)^{-k-\nu}\).
Taking its coefficient at degree \(s\) and dividing by
\(d_{s,k}\) proves \eqref{eq:su-occupation-moments}.
Expanding ordinary second and third moments in these factorials gives
\begin{align}
 \frac1d\Tr[T(H)^2]
  &=\frac{s(s+k)}{k(k+1)}\sum_i h_i^2,\\
 \frac1d\Tr[T(H)^3]
  &=\frac{s(s+k)(2s+k)}{k(k+1)(k+2)}\sum_i h_i^3.
 \label{eq:su-diagonal-moments}
\end{align}
For the third moment, use
\(\sum_{i\ne j}h_i^2h_j=-\sum_i h_i^3\) and
\(\sum_{i<j<u}h_ih_jh_u=\sum_i h_i^3/3\).
The resulting coefficient is
\[
 \frac{2s(s-1)(s-2)}{k(k+1)(k+2)}
 +\frac{3s(s-1)}{k(k+1)}+\frac{s}{k},
\]
which factors as the second expression in
\eqref{eq:su-diagonal-moments}. Every Hermitian fundamental matrix is
unitarily diagonalizable. Polarization therefore determines its symmetric
cubic trace from this diagonal calculation. The antisymmetric trace is
fixed by \([T_a,T_b]=i\sum_c f_{abc}T_c\) and
\eqref{eq:su-generator-normalization}. Combining the two parts gives
\eqref{eq:su-cubic-trace}.

\subsubsection{Product-frame eigenvalues}

Define the linear map on operator Hilbert space
\[
 \mathsf P_{s,k}(X)=\sum_{a,b=1}^{g_k}
                    T_aT_b\,\Tr[(T_aT_b)^\dagger X].
\]
This is a positive semidefinite operator for the Hilbert--Schmidt inner
product. Its frame elements \(T_aT_b\) need not be Hermitian or positive;
\(\mathsf P_{s,k}\) is not asserted to be a quantum channel.
It is covariant, and its support is in degrees zero, one, and two.
By multiplicity freeness, it acts as a scalar \(\mu_\ell\) on each
supported harmonic sector.

The fundamental completeness identity is
\[
 \sum_a(t_a)_{ij}(t_a)_{uv}
 =\frac12\left(\delta_{iv}\delta_{ju}
                    -\frac1k\delta_{ij}\delta_{uv}\right).
\]
It follows by adding \(\mathbb{1}/\sqrt{2k}\) to the orthonormal traceless
basis. Equivalently,
\(\sum_at_aXt_a=(\Tr[X]\mathbb{1}-X/k)/2\).
Inserting this identity into the traces of commutator and anticommutator
products gives
\begin{equation}
 \sum_{a,b}f_{abc}f_{abd}=k\delta_{cd},\qquad
 \sum_{a,b}d_{abc}d_{abd}=\frac{k^2-4}{k}\delta_{cd},\qquad
 \sum_{a,b}f_{abc}d_{abd}=0.
 \label{eq:su-structure-contractions}
\end{equation}
For example, summing the anticommutator product first over \(a\) gives
\(2\sum_b\Tr[\{t_b,t_c\}\{t_b,t_d\}]-2\delta_{cd}/k\).
Expansion with the displayed completeness identity evaluates the first
term as \((k^2-2)\delta_{cd}/k\), proving the second contraction.
The commutator calculation gives the first, and symmetry versus
antisymmetry in \(a,b\) gives the third.

Equations \eqref{eq:su-cubic-trace} and
\eqref{eq:su-structure-contractions}, evaluated on
\(T_c/\sqrt{I_2}\), yield
\[
 \mu_1=\frac{I_2}{4}
       \left[k+\varkappa_{s,k}^2\frac{k^2-4}{k}\right].
\]
The scalar-sector eigenvalue is \(\mu_0=dc_{s,k}^2/g_k\), since
\(\mathsf P_{s,k}(\mathbb{1})=I_2c_{s,k}\mathbb{1}\).
Furthermore,
\[
 \Tr_{\mathrm{HS}}[\mathsf P_{s,k}]
 =\sum_{a,b}\Tr[(T_aT_b)^\dagger T_aT_b]
 =\Tr\!\left[\Bigl(\sum_aT_a^2\Bigr)
                  \Bigl(\sum_bT_b^2\Bigr)\right]=dc_{s,k}^2.
\]
For \(s\ge2\), the remaining supported sector has dimension
\(D_{k,2}=k^2(k-1)(k+3)/4\), so
\(dc_{s,k}^2=\mu_0+g_k\mu_1+D_{k,2}\mu_2\).
Define the scalar normalized eigenvalues
\begin{align}
 A_1(s,k)&=\frac{g_k\mu_1}{dc_{s,k}^2}
 =\frac{2(k-2)}{(k-1)(k+2)}
       +\frac{k^3}{(k-1)(k+2)s(s+k)},\\
 A_2(s,k)&=\frac{g_k\mu_2}{dc_{s,k}^2}
 =\frac{4k}{(k-1)(k+2)(k+3)}
       \left(1-\frac{k+1}{s(s+k)}\right).
 \label{eq:su-normalized-product-eigenvalues}
\end{align}
The first equality follows by substituting \(c_{s,k}\) and \(\varkappa_{s,k}\);
the second follows from
\(A_2=(g_k-1-g_kA_1)/D_{k,2}\).
At \(s=1\), the degree-two space is absent. The displayed expression for
\(A_2\) is zero and is used only as a scalar convention, without adding
an eigenspace.

\subsubsection{The geometric response coefficients}

For \(0<p<1\), the generator--generator block in the complement contributes
\[
 \frac{g_kp}{c_{s,k}^2}
        \sum_{a,b}|\Tr[T_bT_aX]|^2
\]
to \(\mathcal G_{\gamma_p}(\mathcal E^{\mathrm{SU}}_{s,k,p}(X))\).
The \(0a\) and \(a0\) entries contribute
\[
 \frac{2\sqrt{g_kp(1-p)}}{c_{s,k}}
       \sum_a|\Tr[T_aX]|^2.
\]
On degree one, the latter sum equals \(I_2\|X\|_2^2\);
on other nonconstant degrees it is zero. Therefore the environmental
form divided by \(d_{s,k}\) has the scalar coefficients
\begin{equation}
 e_1(s,k,p)=2\sqrt{\frac{p(1-p)}{g_k}}+pA_1(s,k),\qquad
 e_2(s,k,p)=pA_2(s,k)
 \label{eq:su-environment-eigenvalues}
\end{equation}
on degrees one and two, and zero on all higher degrees.
On the scalar sector its coefficient is one, because
\(\mathcal E^{\mathrm{SU}}_{s,k,p}(\mathbb{1})=d_{s,k}\gamma_p\).
Thus, for an arbitrary orthogonal harmonic decomposition
\(X=\sum_\ell X_\ell\),
\[
 \mathcal G_{\gamma_p}(\mathcal E^{\mathrm{SU}}_{s,k,p}(X))
  =d_{s,k}\bigl[\|X_0\|_2^2
       +e_1\|X_1\|_2^2+e_2\|X_2\|_2^2\bigr],
\]
with the absent degree-two term omitted when \(s=1\).
The calculation on the retained support gives the same formulas at
\(p=0,1\).
For later use, the exact maximum of the first coefficient is
\begin{equation}
 \max_{0\le p\le1}e_1(s,k,p)
 =\frac{A_1(s,k)+\sqrt{A_1(s,k)^2+4/g_k}}2.
 \label{eq:su-adjoint-response-maximum}
\end{equation}
This follows by writing \(p=(1+t)/2\) and maximizing a linear functional
on the upper unit semicircle \((t,\sqrt{1-t^2})\).

\subsection{Positive smoothing and its exact frame}
\label{sec:su-positive-smoothing}

Let \(x\in\mathbb{CP}^{k-1}\), represented by a unit vector in
\(\mathbb C^k\), and let
\(P_x^{(s)}=|x\rangle^{\otimes s}\langle x|^{\otimes s}\).
The phase of the representative cancels. Normalize invariant measure
\(dx\) to one. Irreducibility and trace one give
\(d_{s,k}\int P_x^{(s)}dx=\mathbb{1}\).
Define the linear symbol maps
\[
 \mathsf S_{s,k}(f)=d_{s,k}\int P_x^{(s)}f(x)\,dx,
 \qquad
 (\mathsf H_{s,k}(X))(x)=\Tr[P_x^{(s)}X].
\]
They map functions to operators and operators to functions, respectively;
they are not being treated as channels on a common operator space.
For the invariant \(L^2\) inner product and the Hilbert--Schmidt inner
product, \(\mathsf S_{s,k}^\dagger=d_{s,k}\mathsf H_{s,k}\).
The Berezin integral operator
\(\mathsf B_{s,k}=\mathsf H_{s,k}\circ\mathsf S_{s,k}\)
has positive symmetric kernel
\(d_{s,k}|\langle x,y\rangle|^{2s}\).

On the function harmonic space corresponding to degree \(\ell\), its
eigenvalue is
\begin{equation}
 b^{(k)}_{s,\ell}
 =\frac{s!(s+k-1)!}{(s-\ell)!(s+k-1+\ell)!}
 =\prod_{t=0}^{\ell-1}\frac{s-t}{s+k+t}\quad(0\le\ell\le s),
 \qquad b^{(k)}_{s,\ell}=0\quad(\ell>s).
 \label{eq:su-berezin}
\end{equation}
This is the exact multiplier in
Ref.~\cite[Proposition~11]{AschieriRubaSolovej2025Projective}.
An integral calculation fixes all normalization factors. With one point
fixed, \(t=|\langle x,y\rangle|^2\) has density
\((k-1)(1-t)^{k-2}\) on \([0,1]\).
The normalized degree-\(\ell\) zonal harmonic is
\(P_\ell^{(k-2,0)}(2t-1)/\binom{\ell+k-2}{\ell}\), where the
numerator is the Jacobi polynomial. Covariance makes each harmonic space
an eigenspace, and evaluating this zonal function at its pole gives
\[
 b^{(k)}_{s,\ell}
 =\frac{d_{s,k}(k-1)}{\binom{\ell+k-2}{\ell}}
      \int_0^1 t^s(1-t)^{k-2}P_\ell^{(k-2,0)}(2t-1)\,dt.
\]
Use the Rodrigues expression
\[
 (1-t)^{k-2}P_\ell^{(k-2,0)}(2t-1)
 =\frac{(-1)^\ell}{\ell!}
   \frac{d^\ell}{dt^\ell}
       \bigl[t^\ell(1-t)^{\ell+k-2}\bigr].
\]
Integrating by parts \(\ell\) times has zero boundary terms and leaves
\((s)_{\underline\ell}\int_0^1t^s(1-t)^{\ell+k-2}dt/\ell!\).
The beta integral equals \(s!(\ell+k-2)!/(s+\ell+k-1)!\).
Substitution gives \eqref{eq:su-berezin}, and the derivative vanishes
when \(\ell>s\).

The operator harmonics and function harmonics are related by
\(\mathsf H_{s,k}\). This map is injective, since a polynomial diagonal
symbol \(\Tr[P_x^{(s)}X]\) determines its operator coefficients by
polarization. The nonzero spectra of
\(\mathsf H_{s,k}\circ\mathsf S_{s,k}\) and
\(\mathsf S_{s,k}\circ\mathsf H_{s,k}\) agree on each irreducible
sector. It follows that, for \(X\in\mathsf V_{\ell}^{(s,k)}\),
\begin{equation}
 \|\mathsf H_{s,k}(X)\|_{L^2}^2
       =\frac{b^{(k)}_{s,\ell}}{d_{s,k}}\|X\|_2^2.
 \label{eq:su-symbol-norm}
\end{equation}

For an integer \(L\le s\), use the positive normalized scalar kernel
\(K_L(x,y)=d_{L,k}|\langle x,y\rangle|^{2L}\) and the receiver POVM
effect density
\begin{equation}
 E_x=d_{s,k}\int K_L(x,y)P_y^{(s)}\,dy.
 \label{eq:su-povm-density}
\end{equation}
Each effect is positive, \(\int E_xdx=\mathbb{1}\), and
\(\Tr[\pi_{s,k}E_x]=1\).
Moreover,
\(\Tr[E_xX]=d_{s,k}((\mathsf B_{L,k}\circ\mathsf H_{s,k})(X))(x)\).
The positive frame \(\mathcal A_{\pi_{s,k}}\) and its quadratic form
from the main text therefore have, on degree \(\ell\),
\begin{equation}
 \mathcal A_{\pi_{s,k}}(X)=d_{s,k}f_{s,k,L,\ell}X,
 \qquad
 f_{s,k,L,\ell}
      =b^{(k)}_{s,\ell}\bigl(b^{(k)}_{L,\ell}\bigr)^2.
 \label{eq:su-frame-multiplier}
\end{equation}
There is one representation multiplier and two smoothing multipliers.
Equation \eqref{eq:su-symbol-norm} and the squared measurement norm prove
this count directly.

Continuous notation is convenient but is not essential. Consider the
joint vector of real coordinates of \(E_x\) and of the Hilbert--Schmidt
frame operator \(X\mapsto E_x\Tr[E_xX]\). These coordinates span a
finite-dimensional real space and vary continuously on a compact domain.
Their integral belongs to the convex hull of the resulting compact set.
Carath\'eodory's theorem
\cite[Theorem~1.9]{Watrous2018} therefore supplies points \(x_1,\ldots,x_M\) and positive weights \(w_i\), with
\(\sum_iw_i=1\), such that
\[
 \sum_iw_iE_{x_i}=\mathbb{1},\qquad
 \sum_iw_iE_{x_i}\Tr[E_{x_i}X]
       =\int E_x\Tr[E_xX]\,dx
 \quad\text{for every operator }X.
\]
Any zero weights are discarded. The actual discrete POVM effects are
\(M_i=w_iE_{x_i}\), with reference probabilities
\(p_i=\Tr[\pi_{s,k}M_i]=w_i>0\). Their frame map is exactly
\[
 \sum_i\frac{M_i\Tr[M_iX]}{p_i}
      =\sum_iw_iE_{x_i}\Tr[E_{x_i}X].
\]
Thus normalization, the frame, the comparison inequality, and the column
variance below are unchanged. This gives a finite POVM to which
Theorem~\ref{thm:main-criterion} applies directly, without requiring a
continuous-outcome extension of its tensorization proof. The same reduction
works for any finite convex mixture of the positive kernels used here.

\subsection{The complete column variance and a closed energy formula}
\label{sec:su-variance-energy}

For each harmonic sector choose a Hilbert--Schmidt orthonormal basis
\(\{F_{\ell,j}\}_{j=1}^{D_{k,\ell}}\) of Hermitian operators.
The sector is closed under adjoints, so such a basis exists.
The sum \(\sum_jF_{\ell,j}^2\) is invariant under the irreducible
input representation. Taking its trace fixes the scalar:
\[
 \sum_jF_{\ell,j}^2=\frac{D_{k,\ell}}{d_{s,k}}\mathbb{1}.
\]
The square root \(\mathcal A_{\pi_{s,k}}^{1/2}\) here is the positive
square root on Hilbert--Schmidt space. Applying the receiver multiplier
and using unitality gives the exact column identity
\begin{equation}
 \sum_{\ell,j}\Gamma_{\mathcal N^{\mathrm{SU}}_{s,k,p}}
    \bigl(\mathcal A_{\pi_{s,k}}^{1/2}(F_{\ell,j})\bigr)
   =v_{\rm col}\mathbb{1},\qquad
 v_{\rm col}=\sum_{\ell=1}^{L}D_{k,\ell}f_{s,k,L,\ell}
                  (1-\lambda_{s,k,p,\ell}^2).
 \label{eq:su-column-variance}
\end{equation}
The scalar sector contributes zero. The whole frame is included in this
sum, even though the environmental comparison only uses two sectors.

To see explicitly why this scalar gives the required variance bound,
let \(C_V(T)=(\mathbb{1}-VV^\dagger)(T\otimes\mathbb{1})V\).
For Hermitian \(T\),
\(C_V(T)^\dagger C_V(T)=\Gamma_{\mathcal N^{\mathrm{SU}}_{s,k,p}}(T)\).
Expand \(\mathcal A_{\pi_{s,k}}^{1/2}(Y)=\sum_{\ell,j}y_{\ell,j}F_{\ell,j}\)
for a Hermitian \(Y\). The coefficients satisfy
\(\sum|y_{\ell,j}|^2=F_{\pi_{s,k}}(Y)\).
Cauchy--Schwarz on every vector, followed by
\eqref{eq:su-column-variance}, gives
\[
 \Gamma_{\mathcal N^{\mathrm{SU}}_{s,k,p}}
       (\mathcal A_{\pi_{s,k}}(Y))
   \preceq v_{\rm col}F_{\pi_{s,k}}(Y)\mathbb{1}.
\]
No invertibility of the frame is required.

Since \(0\le b^{(k)}_{s,\ell}\le1\) and
\(1-\lambda_{s,k,p,\ell}^2\le p\ell(\ell+k-1)/c_{s,k}\),
\begin{equation}
 v_{\rm col}\le\frac{p}{c_{s,k}}w_{k,L},\qquad
 w_{k,L}=\sum_{\ell=1}^{L}D_{k,\ell}\ell(\ell+k-1)
                                  \bigl(b^{(k)}_{L,\ell}\bigr)^2
        =\frac{(k-1)L}{2}\frac{d_{L,k}^2}{d_{2L,k}}.
 \label{eq:su-closed-energy}
\end{equation}
Here is a proof of the final equality. Let \(\mathsf D_k\) be the
positive differential Casimir on functions on \(\mathbb{CP}^{k-1}\),
normalized to have eigenvalues \(\ell(\ell+k-1)\).
The finite-rank integral operator \(\mathsf B_{L,k}\) has image in its
polynomial domain. The spectral sum in \eqref{eq:su-closed-energy} is
\(\Tr_{L^2}[\mathsf B_{L,k}^\dagger\circ\mathsf D_k\circ\mathsf B_{L,k}]\).
In kernel form this is the average Dirichlet energy of
\(d_{L,k}t^L\), where \(t=|\langle x,y\rangle|^2\).
Invariance makes the energy independent of the fixed point \(y\).
The radial Casimir and its Dirichlet form are
\[
 (\mathsf D_k(f))(t)
     =-t(1-t)f''(t)-(1-kt)f'(t),\qquad
 \langle f,\mathsf D_k(f)\rangle
     =\mathbb E\bigl[t(1-t)|f'(t)|^2\bigr],
\]
with \(t\) distributed as \(\mathrm{Beta}(1,k-1)\).
The derivative of \(t(1-t)(k-1)(1-t)^{k-2}\) is the corresponding
coefficient \((1-kt)\) times the density, which verifies the integration
by parts and its zero boundary terms. The beta moments satisfy
\(\mathbb E[t^r]=1/d_{r,k}\) for every integer \(r\ge0\). Hence
\[
 w_{k,L}=L^2d_{L,k}^2\mathbb E[t^{2L-1}(1-t)]
       =L^2d_{L,k}^2\frac{k-1}{2L\,d_{2L,k}},
\]
which proves \eqref{eq:su-closed-energy}.

\subsection{An explicit condition for all group parameters}
\label{sec:su-general-certificate}

\begin{proposition}[Symmetric generator capacity certificate]
\label{thm:su-general-exact}
Let \(k\ge3\), and suppose
\begin{equation}
 c_{s,k}\ge30w_{k,4k},\qquad
 w_{k,4k}=2k(k-1)\frac{\binom{5k-1}{k-1}^{\!2}}
                                   {\binom{9k-1}{k-1}}.
 \label{eq:su-general-condition}
\end{equation}
Then every \(p\in[0,1]\) and every positive integer \(n\) satisfy
\begin{equation}
 Q^{(1)}\!\left((\mathcal N^{\mathrm{SU}}_{s,k,p})^{\otimes n}\right)
 =n\bigl[\log_2d_{s,k}-h_2(p)-p\log_2g_k\bigr].
 \label{eq:su-general-capacity}
\end{equation}
The product maximally mixed input attains the maximum. The expression
per use is the unassisted quantum capacity. Finite heterogeneous
products of channels satisfying these certificates have additive
quantum capacity.
\end{proposition}

\begin{proof}
First, the single condition \eqref{eq:su-general-condition} implies
\(s\ge20k\). At \(L=4k\),
\[
 \frac{d_{L,k}^2}{d_{2L,k}}
   =\prod_{i=1}^{k-1}\frac{(L+i)^2}{i(2L+i)}
   \ge\left(\frac{25}{9}\right)^{k-1},
\]
because each factor equals \(1+L^2/[i(2L+i)]\) and \(i\le k\).
Consequently,
\[
 30w_{k,4k}\ge60k(k-1)(25/9)^{k-1}
       >210k(k-1)=c_{20k,k}.
\]
The strict inequality already holds at \(k=3\), since
\(60(25/9)^2-210=6830/27>0\), and its left scalar factor increases
with \(k\). The Casimir increases with \(s\), proving the claimed
size implication. In particular \(L=4k\le s\).

Take this cutoff and \(\alpha=2/3\). Equation
\eqref{eq:su-closed-energy} gives \(v\le1/30\), so
\[
 \eta=\frac89-\frac83v\ge\frac45,
 \qquad 0\le\eta\le\frac89<1.
\]
For \(s\ge20k\), the finite-size correction in \(A_1\) satisfies
\[
 \frac{k^3}{(k-1)(k+2)s(s+k)}
 \le\frac{k}{420(k-1)(k+2)}\le\frac1{1400}.
\]
The last rational function decreases for \(k\ge3\) and equals
\(1/1400\) at \(k=3\).
Also,
\[
 \frac{2}{9}-\frac{2(k-2)}{(k-1)(k+2)}
   =\frac{2(k-4)^2}{9(k-1)(k+2)}\ge0,
\]
and
\[
 \frac15-\frac{4k}{(k-1)(k+2)(k+3)}
   =\frac{(k-3)(k^2+7k+2)}{5(k-1)(k+2)(k+3)}\ge0.
\]
Thus \(A_2\le1/5\). At \(k=3\),
\(A_1\le1/5+1/1400\); at \(k\ge4\),
\(A_1\le2/9+1/1400<1/4\) and \(g_k\ge15\).
Equation \eqref{eq:su-adjoint-response-maximum} then gives
\begin{equation}
 e_1(s,k,p)\le\frac{47}{100},\qquad
 e_2(s,k,p)\le\frac15.
 \label{eq:su-general-response-bounds}
\end{equation}
For a rational verification of the first inequality, use the scalar
bound \(a=1/5+1/1400\) when \(k=3\). Then
\((47/50-a)^2-a^2-1/2=219/35000>0\).
For \(k\ge4\), use \(a=1/4\); then
\((47/50-a)^2-a^2-4/15=551/3750>0\).
Both square-root comparisons have positive left sides.

The two relevant receiver multipliers are positive and at least
\(99/100\). Indeed,
\((k+1)/c_{s,k}\le(k+1)/[210k(k-1)]\le1/315\), and this
also bounds the smaller subtraction \(k/(2c_{s,k})\).
The two representation Berezin coefficients satisfy
\[
 b^{(k)}_{s,1}\ge\frac{20}{21},\qquad
 b^{(k)}_{s,2}
   \ge\frac{20}{21}\frac{20k-1}{21k+1}
   \ge\frac{295}{336}.
\]
The final bound is attained by the lower expression at \(k=3\);
its second factor increases with \(k\), as follows from
\(64(20k-1)-59(21k+1)=41(k-3)\ge0\).
For the smoothing coefficients,
\[
 b^{(k)}_{4k,1}=\frac45,\qquad
 b^{(k)}_{4k,2}=\frac45\frac{4k-1}{5k+1}\ge\frac{11}{20},
\]
where \(16(4k-1)-11(5k+1)=9(k-3)\ge0\).
It follows that the frame/receiver coefficients obey
\begin{align*}
 \eta f_{s,k,4k,1}\lambda_{s,k,p,1}^2
 &\ge\frac45\frac{20}{21}\left(\frac45\right)^2
                         \left(\frac{99}{100}\right)^2
  =\frac{47}{100}+\frac{3463}{437500},\\
 \eta f_{s,k,4k,2}\lambda_{s,k,p,2}^2
 &\ge\frac45\frac{295}{336}\left(\frac{11}{20}\right)^2
                         \left(\frac{99}{100}\right)^2
  =\frac15+\frac{923113}{112000000}.
\end{align*}
Together with \eqref{eq:su-environment-eigenvalues} and
\eqref{eq:su-general-response-bounds}, these inequalities prove
\(\mathcal G_{\gamma_p}(\mathcal E^{\mathrm{SU}}_{s,k,p}(X))
 \le\eta F_{\pi_{s,k}}(\mathcal N^{\mathrm{SU}}_{s,k,p}(X))\)
for every traceless Hermitian \(X\). All higher environmental
coefficients are zero. The stationarity identity
\eqref{eq:su-stationarity} and Theorem~\ref{thm:main-criterion} now give
\eqref{eq:su-general-capacity} for every block length, with equality at
\(\pi_{s,k}^{\otimes n}\). Its regularization is the stated quantum
capacity. The same theorem handles separately certified heterogeneous
factors; it does not assert additivity with an arbitrary auxiliary channel.
Zero-weight Kraus operators are omitted at \(p=0,1\), so the proof applies
directly at the endpoints.
\end{proof}

\subsection{Sharper all-noise and high-noise certificates for SU(3)}
\label{sec:su-sharp-certificates}

A convex combination of the positive Berezin kernels remains positive and
normalized. If its harmonic eigenvalues are \(\vartheta_\ell\), the
measurement frame on degree \(\ell\) has eigenvalue
\(d_{s,3}b^{(3)}_{s,\ell}\vartheta_\ell^2\).
Its column-variance bound is
\begin{equation}
 v_s(p)=\sum_{\ell\ge1}(\ell+1)^3b^{(3)}_{s,\ell}
 \vartheta_\ell^2
 \left[1-\left(1-\frac{p\ell(\ell+2)}{2c_{s,3}}\right)^2\right].
 \label{eq:su-column-exact}
\end{equation}
Only finitely many summands are nonzero for the kernels used below.
This expression bounds the full operator-valued variance required by the
positive-frame criterion, not only its restriction to the environmental
response sectors.

\paragraph{All probabilities at degree at least 99.}
Choose the positive scalar kernel
\[
 \mathcal K(x,y)=\tfrac13 K_{12}(x,y)+\tfrac23 K_{13}(x,y),
 \qquad
 \vartheta_\ell=\tfrac13b^{(3)}_{12,\ell}
                +\tfrac23b^{(3)}_{13,\ell},
\]
and choose the compression parameter \(\alpha=5/8\).
In particular, \(\vartheta_1=97/120\),
\(\vartheta_2=577/1020\), and \(\vartheta_\ell=0\) for \(\ell>13\).
Dropping the negative quadratic term in \eqref{eq:su-column-exact} gives
\[
 v_s(p)\le pM_s,\qquad
 M_s=\frac1{c_{s,3}}\sum_{\ell=1}^{13}(\ell+1)^3\ell(\ell+2)
                b^{(3)}_{s,\ell}\vartheta_\ell^2.
\]
The sequence \(M_s\) decreases for \(s\ge99\). To prove this, extend the
finite product defining \(b^{(3)}_{s,\ell}\) to real \(s\ge99\), and put
\(z_s=s(s+3)\). For \(1\le\ell\le13\),
\begin{align*}
 \frac{d}{ds}\ln b^{(3)}_{s,\ell}
 &=\sum_{t=0}^{\ell-1}\frac{3+2t}{z_s-t(t+3)}
 \le\frac{195}{z_s-180},\\
 \frac{d}{ds}\ln c_{s,3}&=\frac{2s+3}{z_s}.
\end{align*}
The inequality
\[
 (2s+3)\left(1-\frac{180}{z_s}\right)-195
 \ge (201)\left(1-\frac{180}{10098}\right)-195
 =\frac{452}{187}>0
\]
follows because both positive factors in the first product increase with
\(s\). Thus each \(b^{(3)}_{s,\ell}/c_{s,3}\), and hence \(M_s\), decreases.
The finite rational sum at \(s=99\) satisfies
\[
 \frac{217}{2500}-M_{99}
 =\frac{83942146821286024903}{2294530171720913906460000}
 >\frac3{100000}.
\]
Consequently, \(v_s(p)\le217p/2500\), and the compression criterion permits
\begin{equation}
 \eta(p)=\frac{55}{64}-\frac{217p}{1200},\qquad
 \frac{3257}{4800}\le\eta(p)\le\frac{55}{64}<1.
 \label{eq:su-eta-99}
\end{equation}

Define the following positive scalars, using the worst receiver
multipliers at \(s=99,p=1\):
\begin{align*}
 u_1&=b^{(3)}_{99,1}\vartheta_1^2
       \left(1-\frac1{2244}\right)^2
       =\frac{47337140041}{74709043200},\\
 u_2&=b^{(3)}_{99,2}\vartheta_2^2
       \left(1-\frac2{1683}\right)^2
       =\frac{46098111414481}{156365443753200},\\
 a_\star&=\frac{55u_1}{64},\qquad
 b_\star=\frac{217u_1}{1200}+\frac{749}{3740}.
\end{align*}
The two Berezin factors and the two positive receiver multipliers
increase with \(s\). The coefficient \(A_1(s,3)\) decreases
with \(s\), and \(A_1(99,3)=749/3740\). Hence the first response
comparison follows if
\[
 \sqrt{\frac{p(1-p)}2}+b_\star p\le a_\star
 \quad(0\le p\le1).
\]
The maximum on the left is
\((b_\star+\sqrt{b_\star^2+1/2})/2\).
The exact inequalities
\begin{align*}
 a_\star&>b_\star>0,\\
 8a_\star(a_\star-b_\star)-1
 &=\frac{1849819909147728459017}{3896860720309154611200000}>0
\end{align*}
therefore prove the first comparison throughout the mixing interval.
For the second response sector, \(e_2(s,3,p)\le1/5\), whereas
\[
 \eta(p)u_2\ge\frac{3257}{4800}u_2
 =\frac15+\frac{30722873892617}{750554130015360000}.
\]
Higher environmental sectors vanish. The positive-frame theorem now
proves the exact coherent-information and quantum-capacity formula for
all \(s\ge99\) and \(p\in[0,1]\). The smallest displayed dimension is
\(d_{99,3}=5050\).

\paragraph{Degree at least 86 on a high-noise interval.}
For each integer \(86\le s\le98\), take the single kernel \(K_{17}\) and
\(\alpha=5/11\). The thirteen exact rational sums
\begin{equation}
 \sum_{\ell=1}^{17}(\ell+1)^3b^{(3)}_{s,\ell}
       \bigl(b^{(3)}_{17,\ell}\bigr)^2
 \left[1-\left(1-\frac{\ell(\ell+2)}{2c_{s,3}}\right)^2\right]
 <\frac{29}{125}-\frac1{4000}
 \qquad(86\le s\le98)
 \label{eq:su-finite-86}
\end{equation}
are verified by the standalone rational-arithmetic program below.
Since \(\ell(\ell+2)/(2c_{s,3})<1\) in this range, every summand of
\eqref{eq:su-column-exact} increases with \(p\in[0,1]\).
Thus \(v_s(p)\le29/125\), and the criterion permits
\(\eta=956/1815\).

Set \(p_0=93/100\), and define positive scalars
\[
 u_\ell^{\rm hi}=b^{(3)}_{86,\ell}
            \bigl(b^{(3)}_{17,\ell}\bigr)^2
       \left(1-\frac{\ell(\ell+2)}{2c_{86,3}}\right)^2
 \quad(\ell=1,2),\qquad
 A_\star=\frac15+\frac{27}{10\cdot86\cdot89}.
\]
The receiver/frame factors for every \(s\ge86\) are at least these
values. The degree-one environmental function is decreasing for
\(p\ge3/4\), since its linear coefficient is below \(1/4\) and its
derivative at \(p=3/4\) is at most \(1/4-1/\sqrt6<0\).
It follows that, for \(p\ge p_0\),
\[
 e_1(s,3,p)\le\sqrt{\frac{p_0(1-p_0)}2}+A_\star p_0.
\]
The exact comparisons are
\begin{align*}
 \left(\frac{956}{1815}u_1^{\rm hi}-A_\star p_0\right)^2
       -\frac{p_0(1-p_0)}2
 &=\frac{386619360934241205363481}
         {1937359353124086026256000000}>\frac{19}{100000},\\
 \frac{956}{1815}u_2^{\rm hi}-\frac15
 &=\frac{5323982187943}{5459290598656125}>\frac9{10000}.
\end{align*}
The expression being squared is positive. These inequalities prove
both response comparisons on \([93/100,1]\). Together with the
all-probability result for \(s\ge99\), they establish the exact capacity
formula for every \(s\ge86\) throughout this high-noise interval.
The smallest displayed dimension is \(d_{86,3}=3828\).

At \(p=0\) or \(p=1\), zero-weight Kraus operators are omitted, and
reference-state inverses are restricted to their supports. The response
formulas and these certificates remain valid directly at both endpoints.
Neither representation threshold is claimed optimal.


\subsection{Exact recovery of complete inputs and heterogeneous products}
\label{sec:su-full-input-recovery}

The recovery error is \(r_{\rm rec}\) from
\eqref{eq:main-recovery}. Its optimization permits every CPTP recovery
channel on the complete output, including a joint recovery across all
tensor factors. The proof below extends the elementary argument in
Corollary~\ref{thm:ac-exact-block-recovery}. Average-fidelity quasi-inversion
of Lie-generator channels is studied in
Ref.~\cite{ShahbeigiEtAl2021QuasiInverse}; the statement here uses the
half diamond norm and permits heterogeneous products.

\begin{corollary}[Optimal full-input recovery]
\label{prop:su-exact-recovery}
For \(s\ge1\), \(k\ge3\), and \(0\le p\le1\),
\begin{equation}
 r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,p})
 =1-\max\left\{1-p,\frac p{g_k}\right\}.
 \label{eq:su-exact-recovery}
\end{equation}
More generally, let
\(\mathcal N_i=\mathcal N^{\mathrm{SU}}_{s_i,k_i,p_i}\),
\(i=1,\ldots,t\), where each \(s_i\ge1\), \(k_i\ge3\), and
\(p_i\in[0,1]\). Then
\begin{equation}
 \inf_{\mathcal R\ {\rm CPTP}}
 \frac12\left\|\mathcal R\circ\left(\bigotimes_{i=1}^t\mathcal N_i\right)
                  -\id_{\bigotimes_i\mathcal H_{s_i,k_i}}\right\|_\diamond
 =1-\prod_{i=1}^t\max\left\{1-p_i,\frac{p_i}{g_{k_i}}\right\}.
 \label{eq:su-heterogeneous-recovery}
\end{equation}
Here \(\mathcal R\) is a channel from
\(\mathcal L(\bigotimes_i\mathcal H_{s_i,k_i})\) to that same operator
space. No capacity certificate is required for either statement.
\end{corollary}

\begin{proof}
The generator identities
\[
 \Tr[T_a]=0,\qquad
 \Tr[T_aT_b]=\frac{d_{s,k}c_{s,k}}{g_k}\delta_{ab},\qquad
 \sum_{a=1}^{g_k}T_a^2=c_{s,k}\mathbb{1}
\]
verify that the channel with Kraus operators
$L_a=T_a/\sqrt{c_{s,k}}$ is bistochastic and satisfies
Corollary~\ref{cor:focused-uniform-recovery} with $g=g_k$.
The two attaining corrections are the identity and
$\Phi^{\mathrm{SU}}_{s,k}$, selected according to the larger of
$1-p$ and $p/g_k$. Lemma~\ref{lem:focused-orthogonal-recovery}
then gives both the one-use formula and the heterogeneous-product
formula against arbitrary joint recoveries.
\end{proof}

Corollary~\ref{prop:su-exact-recovery} includes the defining representation \(s=1\), where
the generator mixture is depolarizing. This is a recovery statement;
it does not extend the receiver-capacity certificate to \(s=1\), or
determine receiver quantum capacity at \(s=2\). The complementary
positivity result in Proposition~\ref{prop:su-complement-positive}
for \(s\ge2\) addresses a different channel and
does not change that qualification.

\subsection{A matched-purity pair with opposite capacity and recovery order}
\label{sec:su-matched-purity}

The orthogonal Kraus representation gives the normalized Choi spectrum
\[
 \boldsymbol q_p=(1-p,p/g_k,\ldots,p/g_k).
\]
Thus, in a certified representation,
\[
 Q(\mathcal N^{\mathrm{SU}}_{s,k,p})
 =\log_2d_{s,k}-H(\boldsymbol q_p),\qquad
 r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,p})
 =1-\|\boldsymbol q_p\|_\infty.
\]
The Choi spectrum supplies the uniform-input coherent information; the
capacity converse is what makes the first identity exact.

For a representation certified throughout \([0,1]\), the capacity
curve is strictly convex on \((0,1)\):
\[
 \frac{dQ}{dp}=\log_2\frac{p}{g_k(1-p)},\qquad
 \frac{d^2Q}{dp^2}=\frac1{p(1-p)\ln2}>0.
\]
It decreases until \(p_\ast=g_k/(g_k+1)\) and increases for
\(p>p_\ast\). Its minimum is \(\log_2d_{s,k}-2\log_2k\).
The increase near \(p=1\) reflects the disappearance of the identity
Choi component and the resulting reduction in spectral entropy.

Fix a representation certified for all \(p\), put \(g=g_k\), and choose
\[
 p_A=\frac{g-1}{g+1},\qquad p_B=1.
\]
Let \(\mathcal N_A,\mathcal N_B\) be the resulting channels and
\(\omega_A,\omega_B\) their normalized Choi states. Direct substitution
gives equal purity,
\[
 \Tr[\omega_A^2]=\Tr[\omega_B^2]=\frac1g.
\]
Their largest eigenvalues are \(2/(g+1)\) and \(1/g\), respectively,
so
\[
 r_{\rm rec}(\mathcal N_B)=1-\frac1g
 >1-\frac2{g+1}=r_{\rm rec}(\mathcal N_A).
\]
For a probability vector, Jensen's inequality for \(-\log_2\) gives
\(H(\boldsymbol q)\ge-\log_2\sum_aq_a^2\), with equality precisely
when its positive entries are equal. The spectrum at \(p_A\) has
unequal positive entries; at \(p_B\) it is uniform on \(g\) entries.
Therefore
\[
 Q(\mathcal N_B)-Q(\mathcal N_A)
 =H(\boldsymbol q_{p_A})-\log_2g>0.
\]
For \(k=3\), this gives
\begin{align}
 p_A&=7/9,&p_B&=1,\notag\\
 r_{\rm rec}(\mathcal N_A)&=7/9,&
 r_{\rm rec}(\mathcal N_B)&=7/8,\notag\\
 Q(\mathcal N_B)-Q(\mathcal N_A)
 &=h_2(7/9)-\frac23
 =\frac19\log_2\frac{3^{18}}{2^8 7^7}
 \simeq0.09753784.
 \label{eq:su-equal-purity-gap}
\end{align}
The difference is independent of the certified representation size.

These two channels are incomparable under output postprocessing.
If \(\mathcal N_B=\mathcal D\circ\mathcal N_A\) for a channel
\(\mathcal D\), quantum-capacity monotonicity would give the opposite
capacity inequality. If \(\mathcal N_A=\mathcal D\circ\mathcal N_B\),
then minimizing over recovery channels would give
\(r_{\rm rec}(\mathcal N_A)\ge r_{\rm rec}(\mathcal N_B)\), again a
contradiction. Thus increasing the branch weight \(p\) is not a
postprocessing order. The example distinguishes coding from recovery of
every uncoded input, and entropy from the largest eigenvalue at fixed
Choi purity. No first-existence claim is made for these general
distinctions.

\subsection{Near-maximal relative capacity and nearly maximal recovery error}
\label{sec:su-asymptotic-separation}

At the balanced value \(p_\ast=1-1/k^2=g_k/(g_k+1)\), all \(k^2\)
nonzero Choi weights are equal. Equations for capacity and recovery give
\[
 r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,p_\ast})=1-\frac1{k^2},
 \qquad
 Q(\mathcal N^{\mathrm{SU}}_{s,k,p_\ast})
 =\log_2d_{s,k}-2\log_2k.
\]
Choose any sequence satisfying the general capacity certificate with
\(k\longrightarrow\infty\). That certificate implies \(s\ge2k\),
and
\[
 d_{s,k}=\prod_{\ell=1}^{k-1}\frac{s+\ell}{\ell}
 \ge\left(\frac{s}{k-1}\right)^{k-1}\ge2^{k-1}.
\]
Consequently,
\[
 \begin{gathered}
 r_{\rm rec}(\mathcal N^{\mathrm{SU}}_{s,k,p_\ast})\longrightarrow1,\\
 1\ge\frac{Q(\mathcal N^{\mathrm{SU}}_{s,k,p_\ast})}{\log_2d_{s,k}}
 \ge1-\frac{2\log_2k}{k-1}\longrightarrow1.
 \end{gathered}
\]
The absolute capacity deficit is nevertheless \(2\log_2k\), which
diverges. At fixed \(k\), increasing \(s\) also sends the relative
capacity to one, but leaves this recovery error fixed at \(1-1/k^2\).
The limit in which recovery error approaches one therefore uses growing
group rank, not only growing representation degree.

The exact formulas remain statements about unassisted communication.
Large \(r_{\rm rec}\) concerns arbitrary states on the full input
space, including their reference entanglement. Capacity permits an
encoding into appropriate subspaces across many uses.


\subsection{Positive complementary capacity, including the pure-generator endpoint}
\label{sec:su-complement-positive}

Write \(\mathcal N=\mathcal N^{\mathrm{SU}}_{s,k,p}\) and
\(\mathcal E=\mathcal E^{\mathrm{SU}}_{s,k,p}\) for the generator
mixture and its chosen complement. In this subsection \(s\ge2\),
\(k\ge3\), and \(0<p\le1\). No capacity-certificate threshold on
\(s\) is needed. Define the orthogonal occupation states
\[
 |\varphi_s\rangle=|s,0,\ldots,0\rangle,\qquad
 |\psi_s\rangle=|s-1,1,0,\ldots,0\rangle
\]
and the scalars
\begin{align}
 a_{s,k,p}&=1-p+\frac{ps^2(k-1)}{2k c_{s,k}}
            =1-\frac{pk}{s+k},\notag\\
 b_{s,k,p}&=a_{s,k,p}-\frac{p(s-1)}{c_{s,k}},\qquad
 \beta_{s,k,p}=\frac{ps}{2c_{s,k}}.
 \label{eq:su-witness-scalars}
\end{align}
The coefficient
\begin{equation}
 \zeta_{s,k,p}
 =\frac{p}{c_{s,k}b_{s,k,p}}
   \left(1-p+\frac{ps^2(k-2)}{4k c_{s,k}}\right)
 >0
 \label{eq:su-leakage-coefficient}
\end{equation}
will quantify one additional environmental support direction.
The calculation uses the entropy-support-growth method
\cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}.

\begin{proposition}[Positive complementary quantum capacity]
\label{prop:su-complement-positive}
For every \(s\ge2\), \(k\ge3\), and \(0<p\le1\),
\(Q^{(1)}(\mathcal E^{\mathrm{SU}}_{s,k,p})>0\), and hence
\(Q(\mathcal E^{\mathrm{SU}}_{s,k,p})>0\).
More precisely, the state
\[
 \rho_t=(1-t)|\psi_s\rangle\langle\psi_s|
             +t|\varphi_s\rangle\langle\varphi_s|
\]
satisfies
\begin{equation}
 \Ic(\rho_t,\mathcal E^{\mathrm{SU}}_{s,k,p})
 =\zeta_{s,k,p}\,t\log_2(1/t)+O(t)>0
 \label{eq:su-positive-complement-expansion}
\end{equation}
for sufficiently small positive \(t\), at each fixed \(s,k,p\).
\end{proposition}

\begin{proof}
We give the support calculation explicitly. Choose diagonal fundamental
generators \(H_\mu=\diag(h_{\mu1},\ldots,h_{\mu k})\), normalized by
\(\Tr[H_\mu H_\nu]=\delta_{\mu\nu}/2\). Their completeness identity is
\[
 \sum_{\mu=1}^{k-1}h_{\mu i}h_{\mu j}
   =\frac12\left(\delta_{ij}-\frac1k\right).
\]
For an occupation vector \(\boldsymbol\nu\) with
\(\sum_i\nu_i=s\), define an environmental vector
\[
 |d_{\boldsymbol\nu}\rangle
 =\sqrt{1-p}\,|0\rangle+
   \sqrt{\frac p{c_{s,k}}}
   \sum_{\mu=1}^{k-1}\left(\sum_i\nu_i h_{\mu i}\right)|\mu\rangle.
\]
At \(p=1\), the zero identity component is omitted. For distinct ordered
pairs \(i,j\), let \(|e_{ij}\rangle\) be orthonormal environmental
vectors orthogonal to the identity and diagonal-generator subspace.
Combining the symmetric and antisymmetric off-diagonal generators gives
the following Stinespring isometry on occupation states:
\begin{equation}
 V|\boldsymbol\nu\rangle
 =|\boldsymbol\nu\rangle|d_{\boldsymbol\nu}\rangle
  +\sqrt{\frac p{2c_{s,k}}}
   \sum_{i\ne j}\sqrt{\nu_j(\nu_i+1)}
   |\boldsymbol\nu+\mathbf e_i-\mathbf e_j\rangle|e_{ij}\rangle.
 \label{eq:su-occupation-isometry}
\end{equation}
Here \(\mathbf e_i\) is a coordinate unit vector, and terms with
\(\nu_j=0\) vanish. This formula follows directly from
\(a_i^\dagger a_j|\boldsymbol\nu\rangle
=\sqrt{\nu_j(\nu_i+1)}
|\boldsymbol\nu+\mathbf e_i-\mathbf e_j\rangle\).

Temporarily abbreviate the scalars in
\eqref{eq:su-witness-scalars} by \(a,b,\beta\), respectively. Write
\(|d_\varphi\rangle\) and \(|d_\psi\rangle\) for the two diagonal
environmental vectors. Completeness gives
\[
 \langle d_\varphi|d_\varphi\rangle=a,\qquad
 \langle d_\psi|d_\psi\rangle=b,\qquad
 \langle d_\psi|d_\varphi\rangle=a-\beta.
\]
The number \(b\) is positive throughout the stated range. Indeed, its
value at \(p=1\) is
\[
 b_{s,k,1}=
 \frac{(k-1)s^2-2ks+2k}{2k c_{s,k}}>0,
\]
because the numerator has negative discriminant for \(k>2\).
For smaller \(p\), \(b\) is a convex combination of this value and one.

The receiver output at \(|\psi_s\rangle\) is diagonal on the following
\(2k-1\) distinct occupation states:
\[
 \begin{array}{c|c}
 \text{occupation}&\text{positive probability}\\ \hline
 (s,0,\ldots,0)&\beta\\
 (s-1,1,0,\ldots,0)&b\\
 (s-2,2,0,\ldots,0)&p(s-1)/c_{s,k}\\
 (s-1,0,\ldots,1_i,\ldots,0),\ i\ge3&p/(2c_{s,k})\\
 (s-2,1,\ldots,1_i,\ldots,0),\ i\ge3&p(s-1)/(2c_{s,k})
 \end{array}
\]
The receiver output at \(|\varphi_s\rangle\) is supported on the first
two states and the fourth row. Consequently its support is contained in
that of the output at \(|\psi_s\rangle\). Receiver entropy therefore
has an ordinary \(O(t)\) change at \(t=0\).

The environmental root directions at \(|\varphi_s\rangle\) are
\(|e_{i1}\rangle\), \(i\ge2\). All already have strictly positive
weights at \(|\psi_s\rangle\), since \(s-1>0\). Thus every new
environmental direction lies in the subspace spanned by the identity
and diagonal-generator Kraus labels. The only changing block there is
\[
 (1-t)|d_\psi\rangle\langle d_\psi|
       +t|d_\varphi\rangle\langle d_\varphi|.
\]
Its trace is \(b+t(a-b)\), and its determinant on the span of the two
vectors is \(t(1-t)[ab-(a-\beta)^2]\). The smaller eigenvalue is
\[
 \lambda_-(t)
 =\frac{ab-(a-\beta)^2}{b}\,t+O(t^2)
 =\zeta_{s,k,p}\,t+O(t^2).
\]
The last equality is direct substitution. Positivity in
\eqref{eq:su-leakage-coefficient} proves that the two diagonal vectors
are linearly independent, so precisely one new environmental direction
appears. All other eigenvalues that are nonzero for \(t>0\) are already
positive at \(t=0\) and change by \(O(t)\); the eigenvalues on the
common kernel remain zero.
Since the two outputs have equal entropy at the
pure input \(|\psi_s\rangle\), the new eigenvalue contributes
\(\zeta_{s,k,p}t\log_2(1/t)+O(t)\) to their entropy difference. This proves
\eqref{eq:su-positive-complement-expansion}.
\end{proof}

This is an explicit application of the established entropy-support-growth
method \cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}; the representation-specific
content is the support inclusion and the coefficient
\eqref{eq:su-leakage-coefficient}. For \(k=2\), the term proportional to
\(k-2\) is absent and the coefficient reduces to the earlier spin
interior witness. At \(p=1\), the identity Kraus direction is absent as
well. A one-dimensional Cartan sector cannot supply the extra direction
used here, whereas \(\mathrm{SU}(k)\) with \(k\ge3\) has at least two
Cartan directions. The present proof establishes positivity at the pure-generator
endpoint for the higher-rank symmetric family. It leaves the large-spin
\(\mathrm{SU}(2)\) endpoint unresolved.

For fixed \(k\), the pure-endpoint coefficient satisfies
\[
 \zeta_{s,k,1}\sim
 \frac{k(k-2)}{(k-1)^2s^2}\qquad(s\longrightarrow\infty).
\]
Strict positivity is asserted separately at every finite representation
size. This argument does not provide a positive lower bound uniform in
\(s\), nor does it assert a practically large complementary rate.

\begin{corollary}[Nondegradability and strict private advantage]
\label{cor:su-private-advantage}
For \(s\ge2\), \(k\ge3\), and \(0<p\le1\), receiver coherent
information is nonconcave. In particular, the receiver channel is neither
degradable nor conjugate degradable. In any certified all-block uniform-
optimizer regime,
\[
 P(\mathcal N^{\mathrm{SU}}_{s,k,p})
 -Q(\mathcal N^{\mathrm{SU}}_{s,k,p})
 =Q(\mathcal E^{\mathrm{SU}}_{s,k,p})>0.
\]
\end{corollary}
\begin{proof}
Receiver coherent information is zero on each of the pure components of
\(\rho_t\), but is negative at \(\rho_t\) by
Proposition~\ref{prop:su-complement-positive}. Hence it is nonconcave.
For a degrading or conjugate-degrading channel \(\mathcal D\), the
standard conditional-entropy argument
\cite{DevetakShor2005,BradlerEtAl2010Conjugate} uses an
isometric dilation of \(\mathcal D\) to express receiver coherent
information as a conditional entropy; transposition of the environmental
output does not change its entropy. Conditional-entropy concavity rules
out either property here. The private-capacity identity is
\eqref{eq:ac-private-duality}, because the symmetric input representation
is irreducible and the certified optimizer is the product maximally
mixed state.
\end{proof}

\subsection{Classical and private capacity bounds for the symmetric family}
\label{sec:su-classical-private}

Throughout this subsection, \(k\ge3\), \(s\ge2\), and
\(0\le p\le1\); statements of strict positivity require \(p>0\).
Define the environmental reference entropy \(H_p\), the coherent-state
leakage probability \(\delta_{s,k,p}\), and the coherent-state output
entropy \(h_{\mathrm{coh}}\) by
\[
 H_p=h_2(p)+p\log_2 g_k,\qquad
 \delta_{s,k,p}=\frac{pk}{s+k},\qquad
 h_{\mathrm{coh}}=h_2(\delta_{s,k,p})+
                  \delta_{s,k,p}\log_2(k-1).
\]
The coherent-state output has eigenvalues
\(1-\delta_{s,k,p}\) and
\(\delta_{s,k,p}/(k-1)\), the latter repeated \(k-1\) times. Its group
orbit therefore gives
\begin{align}
 \log_2 d_{s,k}-h_{\mathrm{coh}}
   &\le C(\mathcal N^{\mathrm{SU}}_{s,k,p})\le\log_2 d_{s,k},\notag\\
 H_p-h_{\mathrm{coh}}
   &\le C(\mathcal E^{\mathrm{SU}}_{s,k,p})\le H_p.
 \label{eq:su-classical-bounds}
\end{align}
The upper receiver bound follows from its output dimension; independent
twirling bounds the environmental output entropy by \(nH_p\) at every
block length. Lemma~\ref{prop:focused-covariant-capacities}, with
\(h=H_p\) and \(t=h_{\mathrm{coh}}\), supplies both classical lower
bounds, the identity
\[
 C(\mathcal N^{\mathrm{SU}}_{s,k,p})
 -C(\mathcal E^{\mathrm{SU}}_{s,k,p})=\log_2d_{s,k}-H_p,
\]
and \(C_{\mathrm{EA}}(\mathcal E^{\mathrm{SU}}_{s,k,p})=H_p\).
The classical difference holds even without a receiver capacity
certificate. Combining the same lemma with
Proposition~\ref{prop:su-complement-positive} gives
\begin{equation}
 0<Q(\mathcal E^{\mathrm{SU}}_{s,k,p})\le\frac{H_p}{2},\qquad
 P(\mathcal N^{\mathrm{SU}}_{s,k,p})
 \le\log_2d_{s,k}-\frac{H_p}{2}
 \label{eq:su-private-upper}
\end{equation}
for \(p>0\), with the private upper bound restricted to certified
receiver regimes. It remains only to compare the two explicit
entropy terms to obtain a quantitative strict hierarchy.

\begin{corollary}[A strict unassisted capacity hierarchy]
\label{cor:su-strict-hierarchy}
Suppose \(k\ge3\), \(s>2k\), \(0<p\le1\), and the all-block
uniform receiver formula has been certified. Then
\[
 Q(\mathcal N^{\mathrm{SU}}_{s,k,p})
 <P(\mathcal N^{\mathrm{SU}}_{s,k,p})
 <C(\mathcal N^{\mathrm{SU}}_{s,k,p}),
\]
with the explicit gap
\begin{equation}
 C(\mathcal N^{\mathrm{SU}}_{s,k,p})
 -P(\mathcal N^{\mathrm{SU}}_{s,k,p})
 \ge\frac{H_p}{2}-h_{\mathrm{coh}}>p\left(\frac{11}{6}-\log_2 3\right).
 \label{eq:su-classical-private-gap}
\end{equation}
The complement satisfies
\(0<Q(\mathcal E^{\mathrm{SU}}_{s,k,p})
<C(\mathcal E^{\mathrm{SU}}_{s,k,p})\).
Every capacity regime certified above satisfies \(s>2k\).
These claims do not evaluate either channel's individual private or
classical capacity exactly.
\end{corollary}
\begin{proof}
Only \(h_{\mathrm{coh}}<H_p/2\) remains to be proved. Since
\(s>2k\), we have \(\delta_{s,k,p}<p/3\). The function
\(x\mapsto h_2(x)+x\log_2(k-1)\) is increasing on \([0,1/3]\).
Define the scalar function
\[
 D_k(p)=\frac12[h_2(p)+p\log_2(k^2-1)]
          -h_2(p/3)-\frac p3\log_2(k-1).
\]
For \(0<p<1\),
\[
 D_k''(p)=-\frac{1+p}{2p(1-p)(3-p)\ln2}<0.
\]
Continuity gives \(D_k(0)=0\), while
\[
 D_k(1)=\frac16\log_2(k-1)+\frac12\log_2(k+1)-h_2(1/3)
 \ge\frac{11}{6}-\log_2 3>\frac16.
\]
The first inequality follows from \(k\ge3\), and the final inequality
also follows directly from \(h_2(1/3)<1\). Concavity therefore gives
\[
 \frac{H_p}{2}-h_{\mathrm{coh}}> D_k(p)
 \ge pD_k(1)\ge p(11/6-\log_2 3)>0.
\]
Now apply \eqref{eq:su-classical-bounds},
\eqref{eq:su-private-upper}, and
Corollary~\ref{cor:su-private-advantage}.
\end{proof}

For fixed \(k\), \(h_{\mathrm{coh}}=O((\log_2 s)/s)\) uniformly in
\(p\in[0,1]\). In the certified large-\(s\) regime,
\[
 C(\mathcal N^{\mathrm{SU}}_{s,k,p})
 =\log_2d_{s,k}-O((\log_2 s)/s),\qquad
 C(\mathcal E^{\mathrm{SU}}_{s,k,p})
 =H_p-O((\log_2 s)/s),
\]
where each displayed deficit is nonnegative. The strict private excess
is not bounded away from zero by the support-growth proof. In contrast,
\eqref{eq:su-classical-private-gap} is an explicit finite-size lower
bound and approaches \(H_p/2\) at each fixed \(k,p\).

\paragraph{Growing group rank.}
Choose a sequence satisfying the general capacity certificate with
\(k\to\infty\), and write
\[
 p_\ast=1-\frac1{k^2},\qquad
 \mathcal N_k=\mathcal N^{\mathrm{SU}}_{s_k,k,p_\ast},\qquad
 \mathcal E_k=\mathcal E^{\mathrm{SU}}_{s_k,k,p_\ast},\qquad
 d_k=d_{s_k,k}.
\]
The sufficient condition gives \(s_k>20k\), so
\(\delta_{s_k,k,p_\ast}\le1/21\). Monotonicity of
\(h_2(x)+x\log_2(k-1)\) on this interval and \(H_{p_\ast}=2\log_2k\)
give the stronger growing gap
\begin{align}
 C(\mathcal N_k)-P(\mathcal N_k)
 &\ge\log_2k-h_2(1/21)-\frac1{21}\log_2(k-1)\notag\\
 &\ge\frac{20}{21}\log_2k-h_2(1/21)
   \longrightarrow\infty.
 \label{eq:su-diverging-classical-private-gap}
\end{align}
The inequalities
\(Q(\mathcal N_k)\le P(\mathcal N_k)\le C(\mathcal N_k)\le\log_2d_k\)
and the quantum-capacity limit in
Sec.~\ref{sec:su-asymptotic-separation} imply
\begin{align}
 r_{\rm rec}(\mathcal N_k)&\longrightarrow1,&
 \frac{Q(\mathcal N_k)}{\log_2d_k}&\longrightarrow1,\notag\\
 \frac{P(\mathcal N_k)}{\log_2d_k}&\longrightarrow1,&
 \frac{C(\mathcal N_k)}{\log_2d_k}&\longrightarrow1.
 \label{eq:su-three-relative-rates}
\end{align}
Thus nearly maximal relative rates coexist with nearly maximal
full-input recovery error and a diverging absolute classical--private
capacity gap.

At every finite member of this sequence, both complementary channels
have positive quantum capacity: Proposition~\ref{prop:su-complement-positive}
gives \(Q(\mathcal E_k)>0\), while
\(d_k\ge(s_k+1)(s_k+2)/2>k^2\) gives \(Q(\mathcal N_k)>0\).
These are distinct coding tasks with independently chosen encoders and
receivers. They do not assert that one code recovers the same unknown
quantum state from both outputs.

\section{Weyl error sets and environmental approximation}
\label{sec:supp-weyl}

Translation paths control the environmental response, while a
localized positive measurement controls the receiver response. We first
treat arbitrary box laws, then improve the dimension bound under a
probability floor and derive a smaller complementary-approximation
problem.

\subsection{The arbitrary-law box certificate}
\label{sec:article-growing-boxes}

Let \(k\ge2\) and \(d\) be integers, and let
\[
 U|x\rangle=|x+1\bmod d\rangle,\qquad
 Z|x\rangle=e^{2\pi i x/d}|x\rangle.
\]
For any probability law \(\boldsymbol q=(q_{ab})_{(a,b)\in S_k}\) on
\(S_k=\{0,\ldots,k-1\}^2\), define
\[
 \mathcal W_{d,k,\boldsymbol q}(X)
 =\sum_{(a,b)\in S_k}q_{ab}U^aZ^bX(U^aZ^b)^\dagger.
\]
This is the Weyl channel of Proposition~\ref{thm:main-weyl}.
For \(t=(u,v)\in\mathbb Z_d^2\), write \(W_t=U^uZ^v\).
Phases in the Weyl representatives do not affect any response below.

\begin{proposition}[Growing-error-set capacity]
\label{thm:article-growing-improved}
If \(d^2\ge2^{28}k^9\), then, for every \(\boldsymbol q\) and every \(n\ge1\),
\[
 Q^{(1)}(\mathcal W_{d,k,\boldsymbol q}^{\otimes n})
 =n[\log_2d-H(\boldsymbol q)].
\]
The formula is additive for heterogeneous products of separately
certified channels.
\end{proposition}

The dimension bound uses the dependence of the environmental
spectral gap on the visible displacement. Large displacements connect
shorter paths in the error set.  Their environmental responses have
a larger gap below one, so the receiver measurement needs less
accuracy in those directions.

\subsubsection{The environmental response and its directional gap}

The channel is diagonal in the normalized Weyl basis. Its
multiplier on \(W_{(u,v)}\) is explicitly
\[
 \lambda_{(u,v)}=\sum_{(a,b)\in S_k}q_{ab}
                  e^{2\pi i(bu-av)/d}.
\]
This phase convention follows from \(ZU=e^{2\pi i/d}UZ\).  The complementary anchor is
\(\gamma_{\boldsymbol q}=\operatorname{diag}(\boldsymbol q)\), restricted to its active support.
On a nonzero Weyl mode the environmental geometric response,
divided by \(d\), is
\[
 e_t(\boldsymbol q)=\sum_{a,a+t\in S_k}\sqrt{q_aq_{a+t}}.
\]
Distinct integer differences do not alias under the stated
dimension bound.  For \(t=(u,v)\ne0\), put
\(a_t=\max\{|u|,|v|\}\).  A nonzero response requires
\(1\le a_t\le k-1\).

Join \(a\) to \(a+t\) inside the error set.  This graph is a union
of paths, and its longest path has at most
\(\lfloor(k-1)/a_t\rfloor+1\) vertices.  Its adjacency Rayleigh
quotient gives
\[
 e_t(\boldsymbol q)\le\cos\frac{\pi}{L_t+1}.
\]
Here \(L_t\) is the number of vertices in a longest path.
Since
\[
 L_t+1\le\frac{k-1}{a_t}+2\le\frac{3k}{a_t},
\]
the elementary sine chord bound gives the uniform-in-\(\boldsymbol q\) estimate
\begin{equation}
 \boxed{\quad e_t(\boldsymbol q)\le1-\frac{2a_t^2}{9k^2}.\quad}
 \label{eq:article-direction-gap}
\end{equation}

\subsubsection{A positive measurement with matching directional accuracy}

Set \(K=16k=2M\), and use the zero-extended tent window
\[
 \boldsymbol c=(1,2,\ldots,M,M,\ldots,2,1),\qquad
 S=\sum_i c_i^2=\frac{M(M+1)(2M+1)}3.
\]
Define
\[
 A=\sum_{a,b=0}^{K-1}c_ac_bU^aZ^b,\qquad
 \omega=\frac{A^\dagger A}{dS^2}.
\]
Weyl orthogonality gives \(\Tr[\omega]=1\).
The positive receiver POVM has effects
\[
 E_z=\frac1d W_z\omega W_z^\dagger,\qquad z\in\mathbb Z_d^2,
 \qquad \sum_zE_z=\mathbb{1},\qquad p_z=\Tr(E_z\mathbb{1}/d)=d^{-2}.
\]
At the maximally mixed receiver reference \(\pi_d=\mathbb{1}_d/d\),
its frame \(\mathcal A_{\pi_d}\) has eigenvalues \(df_t\) below.
The map that measures this POVM and prepares
\(W_z\omega W_z^\dagger\) is entanglement breaking and has
Weyl multipliers \(f_t\).
For
\[
 a_u=\frac1S\sum_i c_ic_{i-u},\qquad
 S_0=\sum_u a_u^2,\qquad S_2=\sum_u u^2a_u^2,
\]
the exact character formula is
\[
 \Tr(\omega U^uZ^v)
 =\frac{a_u}{S}\sum_b c_bc_{b-v}
                 e^{2\pi i(b-v)u/d}.
\]
The dimension bound implies \(d>2K\), so these are ordinary
zero-extended sums without modular overlap.

The following estimates are elementary:
\[
 S_0\le K,\qquad S_2\le K^3/8,\qquad
 a_u\ge1-\frac{6u^2}{K^2}.
\]
Indeed, \(0\le a_u\le1\) and
\(\sum_u a_u=(\sum_i c_i)^2/S\le K\).
The probability law proportional to \(c_i\) is a convolution
of uniform laws on \(M\) and \(M+1\) sites, so its variance is
\((2M^2+2M-1)/12\le M^2/4\).
This gives \(\sum_u u^2a_u\le K^3/8\).
Finally, \(\sum_i(c_i-c_{i-1})^2=K\) and \(S\ge K^3/12\);
telescoping the shift by \(u\) proves the last bound.

Let \(f_t=|\Tr(\omega W_t)|^2\) be the frame
response divided by \(d\).  Centering the nonnegative character
weights and using \(\cos x\ge1-x^2/2\) yields
\[
 f_t\ge1-\frac{24a_t^2}{K^2}
             -\frac{\pi^2a_t^2K^2}{d^2}
 >1-\frac{a_t^2}{8k^2}.
\]
The first loss is \(3a_t^2/(32k^2)\).  With \(\pi^2<10\),
the second is at most \(5a_t^2/(524288k^7)\).
The receiver phase range is at most \(4\pi k a_t/d\);
the phase-variance inequality therefore gives
\[
 |\lambda_t|^2\ge1-\frac{4\pi^2 k^2a_t^2}{d^2}
 >1-\frac{a_t^2}{32k^2}.
\]

\subsubsection{Variance and completion of the all-block proof}

The Weyl-frame column variance equals
\[
 v_{\rm col}=\sum_{t\ne0}f_t(1-|\lambda_t|^2).
\]
The character bound \(f_{u,v}\le a_u^2a_v^2\), together with
the covariance matrix of the error coordinates, gives
\[
 v_{\rm col}
 \le\frac{2\pi^2(k-1)^2}{d^2}S_0S_2
 <\frac52\,\frac{k^2K^4}{d^2}
 \le\frac{5}{8192k^3}.
\]
Cross-covariance terms cancel against the even product majorant.
The majorization is applied first to the nonnegative phase-variance
quadratic form, so this step does not assume independent errors.

Choose \(\alpha=1-1/(8k)\).  Then
\[
 1-\eta
 =\frac1{64k^2}+\frac{2\alpha^2v_{\rm col}}{1-\alpha}
 <\frac{13}{512k^2}<\frac1{32k^2}.
\]
For every visible mode,
\[
 \eta|\lambda_t|^2f_t
 >
 \left(1-\frac{a_t^2}{32k^2}\right)^2
 \left(1-\frac{a_t^2}{8k^2}\right)
 \ge1-\frac{3a_t^2}{16k^2}
 >e_t(\boldsymbol q).
\]
The comparison margin is at least
\(5a_t^2/(144k^2)\).
All other environmental responses vanish.  Moreover,
\[
 (\mathcal W_{d,k,\boldsymbol q}^c)^\dagger(\log_2\gamma_{\boldsymbol q})=-H(\boldsymbol q)\mathbb{1}.
\]
The anchored entropy criterion proves
Proposition~\ref{thm:article-growing-improved}, including boundary
probability laws on their active supports.

\subsection{A probability-floor refinement}
\label{sec:rev-weyl-boundary}

Write $W_{(a,b)}=U^a Z^b$ and
$S_k=\{0,\ldots,k-1\}^2$.  For a probability law $\boldsymbol q$
supported on $S_k$, let
\[
 \mathcal W_{d,k,\boldsymbol q}(Y)
 =\sum_{z\in S_k}q_z W_zYW_z^\dagger.
\]
All logarithms below are base two.  The dimension condition ensures
that the differences used below do not wrap around $\mathbb Z_d^2$.

\begin{proposition}[Directional probability-floor certificate]
\label{thm:rev-floor-box}
Let $k\ge2$ and $d$ be integers.  Suppose
\[
 d^2\ge 2^{24}k^{15/2},\qquad
 q_z\ge\frac1{2k^2}\quad(z\in S_k).
\]
Then, for every positive integer $n$,
\[
 Q^{(1)}(\mathcal W_{d,k,\boldsymbol q}^{\otimes n})
 =n[\log_2d-H(\boldsymbol q)].
\]
The maximally mixed product input attains this value.  The same
certificate gives additivity for heterogeneous products of separately
certified factors.
\end{proposition}

\begin{proof}
For a nonzero visible displacement $t=(u,v)$, put
$\ell_t=\max\{|u|,|v|\}\in\{1,\ldots,k-1\}$.  The normalized
environmental response is
\[
 e_t(\boldsymbol q)=\sum_z\sqrt{q_zq_{z+t}}.
\]
Extend $q_z$ by zero off $S_k$.  The identity
$1-e_t=\frac12\sum_z(\sqrt{q_z}-\sqrt{q_{z+t}})^2$ and the
two exposed boundaries give
\begin{equation}
 1-e_t(\boldsymbol q)
 \ge\frac{k^2-(k-|u|)(k-|v|)}{2k^2}
 \ge\frac{\ell_t}{2k}.
 \label{eq:rev-directional-boundary}
\end{equation}
Keeping this displacement dependence is essential.

Use the positive tent POVM of width $K=16k$.  Its normalized Weyl
frame multipliers $f_t$, receiver multipliers $\lambda_t$, and
column variance $v_{\rm col}$ obey the established tent estimates
\begin{align}
 f_t&\ge1-\frac{24\ell_t^2}{K^2}
                -\frac{\pi^2\ell_t^2K^2}{d^2},\\
 |\lambda_t|^2&\ge1-\frac{4\pi^2k^2\ell_t^2}{d^2},\\
 v_{\rm col}&<\frac52\frac{k^2K^4}{d^2}.
 \label{eq:rev-tent-inputs}
\end{align}
These estimates hold for correlated error coordinates.  The variance
bound follows by majorizing the nonnegative phase-variance quadratic
form with the even product of the two tent autocorrelations; only
then is its covariance cross term canceled.

Using $\pi^2<10$, the dimension hypothesis, and $\ell_t\le k$,
\[
 f_t>1-\frac{\ell_t}{8k},\qquad
 |\lambda_t|^2>1-\frac{\ell_t}{32k},\qquad
 v_{\rm col}<\frac5{512k^{3/2}}.
\]
For the first inequality, the two losses divided by $\ell_t/k$
are at most $3/32$ and $5/(32768k^{7/2})$, whose sum is less than
$1/8$.  For the second, the corresponding bound is
$5/(2^{21}k^{7/2})<1/32$.  Also $d>2K$, as required for the
zero-extended tent formulas.

Choose $\alpha=1-1/(4\sqrt k)$ in the scalar compression coefficient.
Then
\[
 \eta=2\alpha-\alpha^2-
       \frac{2\alpha^2v_{\rm col}}{1-\alpha},\qquad
 1-\eta<\frac1{16k}+8\sqrt k\,\frac5{512k^{3/2}}
 =\frac9{64k}.
\]
All factors are positive.  Since $\ell_t\ge1$,
\[
 \eta |\lambda_t|^2 f_t
 >1-\frac{19\ell_t}{64k}
 \ge e_t(\boldsymbol q)+\frac{13\ell_t}{64k}.
\]
Invisible modes have zero environmental response.  The receiver
anchor is $\mathbb{1}_d/d$, the environmental anchor is
$\operatorname{diag}(\boldsymbol q)$, and
$(\mathcal W^c)^\dagger(\log_2\operatorname{diag}(\boldsymbol q))
=-H(\boldsymbol q)\mathbb{1}_d$.  The positive-frame entropy criterion now
proves the assertion for arbitrary joint inputs and every block length.
\end{proof}

\paragraph{Comparison of domains.}
This exponent improves the probability-floor result, not the
arbitrary-law certificate in Proposition~\ref{thm:article-growing-improved}.
The direction-dependent path estimate gives
the separate sufficient condition $d^2\ge2^{28}k^9$ for every law on
$S_k$, including laws with zero entries.  Neither sufficient dimension
condition is a physical transition or an optimal capacity threshold.

\subsection{A reduced complementary-approximation matrix}
\label{sec:rev-complement-matrix}

The following reduction applies the standard covariance form of the
diamond-norm semidefinite program
\cite{Watrous2009CompletelyBounded,Watrous2018}.

\begin{lemma}[Covariant norm reduction]
\label{prop:rev-weyl-complement-norm}
Let $\mathcal E_{\boldsymbol q}$ be the Weyl-label complement of
$\mathcal W_{d,k,\boldsymbol q}$.  Let $\mathcal T$ be a
Weyl-covariant channel, and write its Heisenberg multipliers as
$\mathcal T^\dagger(W_t)=\beta_tW_t$.  Define the density matrix
\[
 \Xi_{\boldsymbol q,\beta}
 =\big[\sqrt{q_aq_b}\,\beta_{a-b}\big]_{a,b\in S_k},\qquad
 |\chi_{\boldsymbol q}\rangle=\sum_{a\in S_k}\sqrt{q_a}|a\rangle.
\]
Then
\begin{equation}
 \frac12\|\mathcal E_{\boldsymbol q}
       -\mathcal E_{\boldsymbol q}\circ\mathcal T\|_\diamond
 =\frac12\|
 |\chi_{\boldsymbol q}\rangle\langle\chi_{\boldsymbol q}|
       -\Xi_{\boldsymbol q,\beta}\|_1.
 \label{eq:rev-exact-complement-norm}
\end{equation}
In particular, for the self-adjoint tent measure-and-prepare channel,
with $\beta_t=f_t$, this distance is at most
\[
 \sqrt{\sum_{a,b}q_aq_b(1-f_{a-b})}.
\]
\end{lemma}

\begin{proof}
Use unnormalized Choi operators, ordered as the environment label
followed by the reference.  Their $(a,b)$ block for
$\mathcal E_{\boldsymbol q}$ is
$\sqrt{q_aq_b}(W_b^\dagger W_a)^T$.
The block-diagonal unitary
$D=\sum_a|a\rangle\langle a|\otimes W_a^T$ therefore gives
\[
 D^\dagger J_{\mathcal E_{\boldsymbol q}}D
 =|\chi_{\boldsymbol q}\rangle\langle\chi_{\boldsymbol q}|\otimes \mathbb{1}_d,
 \qquad
 D^\dagger J_{\mathcal E_{\boldsymbol q}\circ\mathcal T}D
 =\Xi_{\boldsymbol q,\beta}\otimes \mathbb{1}_d.
\]
This also proves positivity and unit trace of $\Xi_{\boldsymbol q,\beta}$.

Both maps have the same covariance with irreducible input Weyl
representation; see also Lemma~\ref{lem:ac-covariant-diamond}.  For their Hermiticity-preserving difference
$\Delta$, the standard covariant diamond-norm identity is
$\|\Delta\|_\diamond=\|J_\Delta\|_1/d$, from the standard
completely bounded norm formulation \cite{Watrous2018}.
For completeness, covariance makes
$\Tr_E[|J_\Delta|]=(\|J_\Delta\|_1/d)\mathbb{1}_d$.
The completely positive map with Choi operator $|J_\Delta|$
dominates both $\Delta$ and $-\Delta$, giving the upper bound on
every input with a reference.  A maximally entangled input attains
the matching lower bound.  Substitution proves
\eqref{eq:rev-exact-complement-norm}.
Finally apply the Fuchs--van de Graaf inequality
\cite{FuchsVanDeGraaf1999} to
$|\chi_{\boldsymbol q}\rangle\langle\chi_{\boldsymbol q}|$ and
$\Xi_{\boldsymbol q,f}$.
\end{proof}

Choose the tent width $K'=2\lfloor\sqrt d/2\rfloor$ in
Lemma~\ref{prop:rev-weyl-complement-norm}.  The established
character estimate gives $1-f_t\le106k^2/d$ on $S_k-S_k$.
Since $\mathcal T$ is entanglement breaking, so is
$\mathcal E_{\boldsymbol q}\circ\mathcal T$.  Thus, for every law on the
box in the stated dimension range,
\begin{equation}
 \inf_{\mathcal F\ {\rm EB}}
 \frac12\|\mathcal E_{\boldsymbol q}-\mathcal F\|_\diamond
 \le\frac{\sqrt{106}\,k}{\sqrt d}.
 \label{eq:rev-eb-bound}
\end{equation}
This is an upper bound on distance to the entanglement-breaking set,
not a formula for that minimum.  The exact equality is for the
particular comparison in \eqref{eq:rev-exact-complement-norm}.

If replacement noise of weight $\epsilon$ is added to the receiver,
the probability amplitudes give a common dilation with
\[
 \frac12\|\mathcal E_\epsilon-\mathcal E_0\|_\diamond
 \le\sqrt\epsilon.
\]
Indeed, $\sum_a\sqrt{q_aq_a^\epsilon}\ge\sqrt{1-\epsilon}$,
so the overlap of the two dilations, also with a reference, is at
least $\sqrt{1-\epsilon}$.  Consequently one may use
\begin{equation}
 \delta_E=\frac{\sqrt{106}\,k}{\sqrt d}+\sqrt\epsilon,
 \qquad
 Q(\mathcal E_\epsilon)
 \le8\delta_E\log_2d+2g(\delta_E),\quad
 g(x)=(1+x)h_2\!\left(\frac{x}{1+x}\right),
 \label{eq:rev-complement-capacity}
\end{equation}
whenever $\delta_E<1/2$.  This last step is the established
continuity bound for quantum capacity
\cite{LeungSmith2009,Winter2016}.  No additivity of the
complementary capacity is assumed.

\subsection{Finite Weyl error clouds}
\label{revexp:sec:finite-weyl-clouds}

The Weyl certificate extends to every fixed finite subset of a
multimode integer phase space. The relevant uniform gap is the
spectral gap of a finite translation path. The proof applies
Theorem~\ref{thm:main-criterion} with the column variance
bound from Lemma~\ref{prop:article-product-variance}.

Let \(m\ge1\), \(D=d^m\), and
\[
 W_a=\bigotimes_{\nu=1}^m U^{a_{2\nu-1}}Z^{a_{2\nu}},
 \qquad a\in\mathbb Z^{2m},
\]
with \(UZ=e^{-2\pi i/d}ZU\). For a finite error set \(S\) and a probability law
\(\boldsymbol q=(q_a)_{a\in S}\), define
\[
 \mathcal W_{d,S,\boldsymbol q}=\sum_{a\in S}q_a\operatorname{Ad}_{W_a}.
\]
Translating \(S\) only changes the channel by a fixed output unitary.
We therefore place \(S\) in \(\{0,\ldots,R\}^{2m}\), where \(R\ge1\).
The singleton case is simply a unitary channel.

\begin{proposition}[Finite-cloud exact capacity, uniform over probabilities]
\label{revexp:thm:finite-weyl-cloud-capacity}
Fix \(m,R\) and \(S\subseteq\{0,\ldots,R\}^{2m}\).
There is an explicit finite \(d_0(m,R)\) such that, for every integer
\(d\ge d_0(m,R)\) and every probability distribution \(\boldsymbol q\) on \(S\),
\[
 Q(\mathcal W_{d,S,\boldsymbol q})
 =Q^{(1)}(\mathcal W_{d,S,\boldsymbol q})
 =m\log_2d-H(\boldsymbol q).
\]
The maximally mixed product input is optimal at every block length,
and heterogeneous products of separately certified clouds are additive.
One sufficient threshold is specified in the proof below.
\end{proposition}

\subsubsection{A translation-path bound for the environment}

If \(d>2R\), distinct integer differences of error indices do not
alias modulo \(d\). The complementary anchor is
the density operator \(\gamma=\operatorname{diag}(\boldsymbol q)\),
restricted to its active support.
On a normalized nonidentity Weyl mode, its geometric quadratic
response has eigenvalue
\begin{equation}
 c_t=D\,e_t(\boldsymbol q),\qquad
 e_t(\boldsymbol q)=\sum_{\substack{a\in S\\a+t\in S}}
                 \sqrt{q_aq_{a+t}},
 \quad t\ne0.
 \label{revexp:eq:cloud-environment-autocorrelation}
\end{equation}
The coefficient vanishes unless \(t\in S-S\).
Indeed, the complementary matrix entries are
\(\sqrt{q_aq_b}\Tr(W_b^\dagger W_aX)\);
the geometric form weights their squared magnitudes by
\(\sqrt{q_aq_b}\). Terms with the same difference add with no phase
interference, because they occur in different matrix entries.

For fixed nonzero \(t\), connect \(a\) to \(a+t\) when both belong
to \(S\). This directed graph is a union of paths: every vertex
has at most one predecessor and one successor, and an integer
translation has no finite nontrivial cycle. The condition \(d>2R\)
ensures that a modular edge in this graph is exactly an integer edge.
Let \(L_t\) be the maximum number of vertices in one path.
For \(y_a=\sqrt{q_a}\), the quantity \(e_t(\boldsymbol q)\) is the quadratic
form of the path adjacency matrices divided by two, evaluated at
a unit vector \(y\). The adjacency matrix of a path with \(L\)
vertices, divided by two, has eigenvalues
\(\cos(k\pi/(L+1))\), \(1\le k\le L\). Hence
\begin{equation}
 \sup_{\boldsymbol q} e_t(\boldsymbol q)=\cos\!\left(\frac{\pi}{L_t+1}\right).
 \label{revexp:eq:cloud-sharp-path-gap}
\end{equation}
The supremum is attained by squared sine amplitudes on a longest
path. Since \(L_t\le R+1\),
\begin{equation}
 e_t(\boldsymbol q)\le\cos\!\left(\frac{\pi}{R+2}\right)
 \le1-\delta,\qquad \delta=\frac{2}{(R+2)^2}.
 \label{revexp:eq:cloud-uniform-gap}
\end{equation}
The last inequality follows from
\(1-\cos x=2\sin^2(x/2)\) and the chord lower bound for sine.

\subsubsection{Positive localization and explicit constants}

For an integer \(K\ge2\), use the one-mode seed
\[
 A_K=\sum_{a,b=0}^{K-1}U^aZ^b,\qquad
 \sigma_K=\frac{A_K^\dagger A_K}{K^2d}.
\]
For \(m\) modes take \(\sigma=\sigma_K^{\otimes m}\) and its Weyl
orbit POVM \(E_z=W_z\sigma W_z^\dagger/D\).
The frame eigenvalue is \(D_t=Df_t\), with
\[
 f_t=|\Tr(\sigma W_t)|^2.
\]
For one mode, write \(a_u=(1-|u|/K)_+\). Provided \(d>2K\),
the exact overlap formula is
\begin{equation}
 \Tr(\sigma_KU^uZ^v)
 =\frac{a_u}{K}
   \sum_{b=\max(0,v)}^{\min(K-1,K-1+v)}
      e^{2\pi i(b-v)u/d}.
 \label{revexp:eq:cloud-uniform-overlap}
\end{equation}
It vanishes outside \(|u|,|v|<K\), and its magnitude is at most
\(a_ua_v\).
Centering the geometric sum and using \(\cos x\ge1-x^2/2\) gives,
on \(|u|,|v|\le R\),
\[
 |\Tr(\sigma_KU^uZ^v)|
 \ge
 (1-R/K)^2
 \left(1-\frac{\pi^2R^2K^2}{6d^2}\right),
\]
whenever the last factor is nonnegative. Therefore every
environment-visible multimode direction satisfies
\begin{equation}
 f_t\ge
 (1-R/K)^{4m}
 \left(1-\frac{\pi^2R^2K^2}{6d^2}\right)^{2m}.
 \label{revexp:eq:cloud-frame-lower}
\end{equation}

The exact one-dimensional autocorrelation moments are
\[
 S_0=\sum_u a_u^2=\frac{2K^2+1}{3K},
 \qquad
 S_2=\sum_u u^2a_u^2=\frac{K^4-1}{15K}.
\]
The receiver multiplier has the form
\[
 \lambda_t=\mathbb E_{\boldsymbol q} e^{(2\pi i/d)\langle a,t\rangle_{\mathrm{sp}}},
\]
where \(\langle\cdot,\cdot\rangle_{\mathrm{sp}}\) is the standard
integer symplectic pairing.
The phase-variance bound and the even product majorant
\(f_t\le\prod_i a_{t_i}^2\) imply
\begin{align}
 v_{\mathrm{Gram}}
 &=\sum_{t\ne0}f_t(1-|\lambda_t|^2)\notag\\
 &\le\frac{4\pi^2}{d^2}S_2S_0^{2m-1}
          \Tr[\operatorname{Cov}_{\boldsymbol q}(a)]
 \le\frac{2m\pi^2R^2}{d^2}S_2S_0^{2m-1}.
 \label{revexp:eq:cloud-gram-bound}
\end{align}
The cross-covariance terms cancel after summation, because each
coordinate majorant is even. Replacing \(f_t\) by that majorant is
legitimate before cancellation: the phase-variance quadratic form is
nonnegative pointwise.
On visible modes, the phase range is at most \(4\pi mR^2/d\), so
\begin{equation}
 |\lambda_t|^2\ge1-\frac{4\pi^2m^2R^4}{d^2}.
 \label{revexp:eq:cloud-visible-receiver}
\end{equation}

Here is one wholly explicit sufficient dimension threshold.
Set
\[
 K=16mR(R+2)^2,\qquad
 \alpha=1-\frac1{2(R+2)},\qquad
 \delta=\frac2{(R+2)^2}.
\]
Choose an integer \(d_0>2K\) for which all three inequalities hold:
\begin{align}
 d_0^2&\ge \frac{80}{3\delta}\,mR^2K^2,\notag\\
 d_0^2&\ge \frac{160}{\delta}\,m^2R^4,\notag\\
 d_0^2&\ge320mR^2(R+2)^3S_2S_0^{2m-1}.
 \label{revexp:eq:cloud-explicit-threshold}
\end{align}
Use the displayed rational formulas for \(S_0,S_2\).
The threshold is finite and directly computable from \(m,R\);
it is intentionally conservative.

\begin{proof}[Completion of Proposition~\ref{revexp:thm:finite-weyl-cloud-capacity}]
All estimates improve with increasing \(d\).
Since \(4mR/K=\delta/8\), Bernoulli's inequality and the first
threshold give \(f_t\ge1-\delta/4\).
The second gives \(|\lambda_t|^2\ge1-\delta/4\).
The third and \(\pi^2<10\) give
\[
 v_{\mathrm{Gram}}\le\frac1{16(R+2)^3}.
\]
Put \(s=1-\alpha=1/[2(R+2)]\). Then \(s^2=\delta/8\), and
the coefficient-Gram compression formula gives
\[
 \eta=1-s^2-\frac{2\alpha^2}{s}v_{\mathrm{Gram}}
 \ge1-\frac{\delta}{4}.
\]
Thus every visible direction satisfies
\[
 \eta|\lambda_t|^2f_t
 \ge(1-\delta/4)^3
 \ge1-\frac{3\delta}{4}
 >1-\delta\ge e_t(\boldsymbol q).
\]
On all other directions the environmental response is zero.
This proves the full frame comparison.
Moreover,
\[
 (\mathcal W_{d,S,\boldsymbol q}^c)^\dagger(\log_2\gamma)
 =-H(\boldsymbol q)\mathbb{1},
\]
so Lemma~\ref{thm:article-anchored-entropy} gives
\[
 Q^{(1)}(\mathcal W_{d,S,\boldsymbol q}^{\otimes n})
 =n[m\log_2d-H(\boldsymbol q)]
\]
for every \(n\). Boundary probability distributions are covered on
their active environmental support. The same local positive-test
comparison permits heterogeneous products.
\end{proof}

\subsubsection{Recovery, nondegradability, and serial composition}

For every finite cloud whose Weyl indices remain distinct,
\begin{equation}
 r_{\mathrm{rec}}(\mathcal W_{d,S,\boldsymbol q})=1-\max_aq_a.
 \label{revexp:eq:cloud-recovery}
\end{equation}
The entanglement-fidelity upper bound is the largest normalized
Choi eigenvalue, \(\max q_a\); correcting the most likely unitary
attains the associated half-diamond error.
At uniform weights on \(r\) errors, the certified formula is
\[
 Q=m\log_2d-\log_2r,\qquad r_{\mathrm{rec}}=1-\frac1r.
\]

A useful nondegradability test is that the active affine error
support is symplectically nonisotropic modulo \(d\):
there exist active \(a,b,c\) with
\(\langle b-a,c-a\rangle_{\mathrm{sp}}\not\equiv0\pmod d\).
Then the relative mode \(t=b-a\) has \(|\lambda_t|<1\).
If \(\lambda_t=0\), the nonzero complementary response on that
mode already makes the degrading equation impossible. Otherwise,
after twirling any putative degrading map, its adjoint must send
environment diagonal projectors to \(q_a\mathbb{1}\), and its \(a,b\)
off-diagonal matrix unit to a scalar multiple of \(W_t/\lambda_t\)
of norm \(\sqrt{q_aq_b}/|\lambda_t|\).
The corresponding \(2\times2\) positive block would require
\(|\lambda_t|\ge1\), a contradiction. Conjugating the environment
only exchanges the mode and its adjoint, giving the same obstruction
to conjugate degradability. This is a direct extension of the
three-error Schur-complement argument; no priority claim for the
general nondegradability test is needed.

Finally, finite-depth serial composition gives another family.
Let \(k\) be the number of layers, let \(\boldsymbol q_i\) be the
error probability law in layer \(i\), and let \(*\) denote convolution
of these laws. Weyl phases disappear under conjugation, hence
\[
 \mathcal W_{\boldsymbol q_1}\circ\cdots\circ\mathcal W_{\boldsymbol q_k}
 =\mathcal W_{\boldsymbol q_1*\cdots*\boldsymbol q_k}.
\]
The integer error support is the Minkowski sum of the layer supports.
For fixed supports and fixed depth, in every sufficiently large
dimension Proposition~\ref{revexp:thm:finite-weyl-cloud-capacity}
gives the exact serial-noise capacity
\begin{equation}
 Q(\mathcal W_{\boldsymbol q_1}\circ\cdots\circ\mathcal W_{\boldsymbol q_k})
 =m\log_2d-H(\boldsymbol q_1*\cdots*\boldsymbol q_k),
 \label{revexp:eq:cloud-serial-capacity}
\end{equation}
uniformly over the layer probabilities.
This is a serial-composition statement, beyond tensor-product
additivity. Arbitrarily correlated multimode error probabilities
are also allowed by Proposition~\ref{revexp:thm:finite-weyl-cloud-capacity};
they need not factor into
one-mode distributions.

\subsection{The four-error plaquette}
\label{revexp:sec:weyl-plaquette}

\begin{corollary}[A four-error plaquette]
\label{revexp:thm:weyl-plaquette}
For every integer \(d\ge128\) and every probability quadruple
\(\boldsymbol q=(q_{00},q_{10},q_{01},q_{11})\),
\[
 \mathcal P_{d,\boldsymbol q}
 =q_{00}\operatorname{id}+q_{10}\operatorname{Ad}_U+
   q_{01}\operatorname{Ad}_Z+q_{11}\operatorname{Ad}_{UZ}
\]
has exact unassisted quantum capacity
\[
 Q(\mathcal P_{d,\boldsymbol q})=\log_2d-H(\boldsymbol q).
\]
The equality holds at every block length and for heterogeneous
products of certified channels. Every interior channel is neither
degradable nor conjugate degradable.
\end{corollary}

Setting one plaquette weight to zero also certifies the full
three-error probability simplex for every \(d\ge128\).

\begin{proof}
All nonzero translation paths in \(\{0,1\}^2\) have at most two
vertices, so \(e_t(\boldsymbol q)\le1/2\), uniformly over the full simplex.
Use the integer window
\[
 \boldsymbol v=(1,2,3,3,2,1),\quad
 S=\sum_iv_i^2=28,\quad
 A=\sum_{a,b=0}^5v_av_bU^aZ^b,\quad
 \sigma=\frac{A^\dagger A}{784d}.
\]
For a zero-extended window, put
\[
 a_u=S^{-1}\sum_i v_iv_{i-u},\qquad
 S_0=\sum_u a_u^2=\frac{729}{196},\qquad
 S_2=\sum_u u^2a_u^2=\frac{1551}{196}.
\]
The exact weighted version of \eqref{revexp:eq:cloud-uniform-overlap} is
\begin{equation}
 \chi_{u,v}:=\Tr(\sigma U^uZ^v)
 =\frac{a_u}{S}\sum_bv_bv_{b-v}
                    e^{2\pi i(b-v)u/d}.
 \label{revexp:eq:cloud-weighted-overlap}
\end{equation}
Thus \(f_{u,v}=|\chi_{u,v}|^2\le a_u^2a_v^2\).
For integer-valued random error coordinates
\((\mathsf A,\mathsf B)\in\{0,1\}^2\) with law \(\boldsymbol q\),
\(\operatorname{Var}(\mathsf A)+\operatorname{Var}(\mathsf B)\le1/2\), so
\[
 v_{\mathrm{Gram}}
 \le\frac{2\pi^2}{d^2}S_0S_2
 <\frac{5653395}{157351936}\qquad(d\ge128).
\]
Taking \(\alpha=2/3\) gives
\[
 \eta>\frac{140391751}{177020928}>\frac{19}{24}.
\]

The visible directions are all eight nonzero points of
\(\{-1,0,1\}^2\).
The centered overlap moments for \(|v|=1\) are \(25\) and \(28\).
Consequently, with \(\theta=2\pi/d\),
\[
 |\chi_{1,\pm1}|
 \ge\frac{25}{784}(25-14\theta^2)
 >\frac{639125}{802816}.
\]
The axis overlaps have larger lower bounds:
\[
 |\chi_{1,0}|\ge\frac{25}{784}
       \left(28-\frac{35}{2}\theta^2\right),
 \qquad |\chi_{0,1}|=\frac{25}{28}.
\]
Therefore
\[
 f_t>\frac{408480765625}{644513529856}>\frac{19}{30}.
\]
On these directions the receiver phase range is at most \(2\theta\).
Hence
\[
 |\lambda_t|^2\ge1-\theta^2
 >1-\frac{40}{128^2}
 =\frac{2043}{2048}>\frac{399}{400}.
\]
The final comparison is certified by the simple rational margin
\[
 \frac{19}{24}\frac{19}{30}\frac{399}{400}-\frac12
 =\frac{13}{96000}>0.
\]
The anchored entropy criterion proves the capacity formula.
The nondegradability test above applies to every positive quadruple.
\end{proof}

For two successive, noncommuting rank-two dephasing stages,
\[
 \mathcal D_{U,r}=(1-r)\operatorname{id}+r\operatorname{Ad}_U,\qquad
 \mathcal D_{Z,s}=(1-s)\operatorname{id}+s\operatorname{Ad}_Z,
\]
the resulting plaquette probabilities factor. Thus for every
\(d\ge128\) and \(0\le r,s\le1\),
\[
 \boxed{Q(\mathcal D_{U,r}\circ\mathcal D_{Z,s})
 =\log_2d-h_2(r)-h_2(s).}
\]
At \(r=s=1/2\), the optimal recovery error is \(3/4\).
For \(d=128\), the exact capacity is five qubits per use.
As with the earlier balanced examples, divisible dimensions can
have simple exact codes; Corollary~\ref{revexp:thm:weyl-plaquette}
supplies the all-block converse throughout the probability simplex.

\subsection{The five-error cross}
\label{revexp:sec:weyl-cross}

\begin{corollary}[The five-error cross]
\label{revexp:thm:weyl-cross}
Let \(S_\times=\{(0,0),(1,0),(-1,0),(0,1),(0,-1)\}\).
For every integer \(d\ge448\) and every probability distribution
\(\boldsymbol q=(q_a)_{a\in S_\times}\), the channel with errors
\(\{\mathbb{1},U,U^\dagger,Z,Z^\dagger\}\) satisfies
\[
 Q^{(1)}(\mathcal W_{d,S_\times,\boldsymbol q}^{\otimes n})
 =n[\log_2d-H(\boldsymbol q)]\qquad(n\ge1).
\]
Consequently its unassisted quantum capacity is
\(\log_2d-H(\boldsymbol q)\). In particular, for all \(0\le p\le1\),
\[
 \mathcal X_{d,p}
 =(1-p)\operatorname{id}+\frac p4
  (\operatorname{Ad}_U+\operatorname{Ad}_{U^\dagger}
       +\operatorname{Ad}_Z+\operatorname{Ad}_{Z^\dagger})
\]
satisfies
\[
 Q(\mathcal X_{d,p})=\log_2d-h_2(p)-2p.
\]
For every \(p>0\) these one-parameter channels are neither
degradable nor conjugate degradable.
\end{corollary}

\begin{proof}
The twelve visible directions fall into three types.
For the four unit axis steps, the longest translation path has
three vertices, giving \(e_t\le1/\sqrt2<442/625\).
For the four doubled axis steps and the four diagonal steps,
the paths have at most two vertices, giving \(e_t\le1/2\).

Use the window
\[
 \boldsymbol v=(1,2,3,4,4,3,2,1),\qquad S=60,
 \qquad \sigma=A^\dagger A/(3600d),
\]
where \(S=\sum_i v_i^2\) and
\(A=\sum_{a,b=0}^{7}v_av_bU^aZ^b\), as in the weighted construction above.
Its autocorrelation moments are
\[
 S_0=\frac{481}{100},\qquad S_2=\frac{15463}{900}.
\]
The integer-valued random error coordinates \((\mathsf A,\mathsf B)\)
with law \(\boldsymbol q\) satisfy
\(\operatorname{Var}(\mathsf A)+\operatorname{Var}(\mathsf B)\le
\mathbb E[\mathsf A^2+\mathsf B^2]\le1\). Thus, for \(d\ge448\),
\[
 v_{\mathrm{Gram}}
 <\frac{40S_0S_2}{448^2}
 =\frac{1062529}{64512000}.
\]
With \(\alpha=3/4\),
\[
 \eta>\frac{12377471}{14336000}.
\]
For unit and doubled axis overlaps the centered window moment is
\(\sum_bv_b^2(b-7/2)^2=123\); for a diagonal overlap, the
zeroth and second moments are \(56\) and \(108\).
Formula \eqref{revexp:eq:cloud-weighted-overlap} and \(\cos x\ge1-x^2/2\)
therefore give the following common endpoint bounds:
\[
\begin{array}{c|c|c|c}
\text{direction type}&f_t\text{ lower bound}
 &|\lambda_t|^2\text{ lower bound}&e_t\text{ upper bound}\\ \hline
\text{unit axis}&40265639569/46242201600
 &25083/25088&442/625\\
\text{doubled axis}&53186045641/90634715136
 &6267/6272&1/2\\
\text{diagonal}&493266024241/650280960000
 &25083/25088&1/2
\end{array}
\]
The receiver bounds follow from phase ranges \(2\theta,4\theta,2\theta\),
respectively. Multiplying each row's first two entries by the
displayed lower bound on \(\eta\) and subtracting its last entry
gives a strictly positive rational number.
The smallest of these three margins is
\[
 \frac{16964295981839968079}
      {2716485313420591104000}>0,
\]
coming from the doubled axis directions.
All bounds improve with \(d\), proving the full probability-simplex
comparison and hence the exact all-block capacity.
The active error support is symplectically nonisotropic for every
\(p>0\), including \(p=1\), proving the structural assertions.
\end{proof}

At \(p=4/5\), all five error weights are equal:
\[
 Q(\mathcal X_{d,4/5})=\log_2(d/5),\qquad
 r_{\mathrm{rec}}(\mathcal X_{d,4/5})=4/5.
\]
\paragraph{Exact arithmetic certificate.}
The program in Sec.~\ref{program:finite-cloud} contains all finite
inputs and uses only integer and rational arithmetic. Its purpose is to check the
normalizations, path lengths, overlap moments, and strict endpoint
comparisons used in the analytic proof above.

\section{Strict certificates and open families}
\label{sec:supp-open}

A strict certificate gives stability and a unique analytic
optimizer. We then construct full-Choi-rank Weyl centers, first with a
uniform box law and then with a geometric tilt that removes the
coprimality restriction.

\subsection{Moving optimizers and the cost of output correlations}
\label{sec:revcore-open}

The moving-stationary-input argument and the replacement contraction
below follow the strategy of
Ref.~\cite[Supplemental Sec. SIII.F]{Das2026LocalAnalysis}; see also
Ref.~\cite[Sec. 2.1 and Sec. 3]{MaoFang2026LowNoiseV2} for the
replacement comparison and uniqueness in a near-reversible regime.
The following statement supplies the full hypotheses for the
high-noise variance certificate.

\begin{lemma}[An open exact-capacity region]
\label{thm:revcore-open}
Let $\mathcal N_0:A\to B$ be a channel with a positive definite Choi matrix,
and let $\tau_0>0$ be stationary for coherent information.
Suppose a fixed receiver POVM, a fixed $0<\alpha<1$, and a
continuous valid variance bound give $0<\eta_0<1$ and
\[
 \mathcal G_{\zeta_0}(\mathcal E_0(X))
 <\eta_0F_{\sigma_0}(\mathcal N_0(X))
 \quad (0\ne X=X^\dagger,\ \Tr[X]=0),
\]
where $\mathcal E_0$ is a complementary channel of $\mathcal N_0$,
$\sigma_0=\mathcal N_0(\tau_0)$, and
$\zeta_0=\mathcal E_0(\tau_0)$.
There is a neighborhood $\mathcal U$ in the affine space of
trace-preserving Hermiticity-preserving maps, contained in the
positive definite Choi cone, and an analytic faithful stationary
input $\tau(\mathcal N)$ on $\mathcal U$.  For every
$\mathcal N\in\mathcal U$ and every $n\ge1$, its unique
maximizing input is $\tau(\mathcal N)^{\otimes n}$ and
\[
 Q^{(1)}(\mathcal N^{\otimes n})
 =nQ(\mathcal N)=n\Ic(\tau(\mathcal N),\mathcal N).
\]
The capacity is real analytic on $\mathcal U$.
After shrinking $\mathcal U$, there is a single $0<\eta_{\rm rel}<1$ such that
\begin{equation}
 nQ(\mathcal N)-\Ic(\rho,\mathcal N^{\otimes n})
 \ge(1-\eta_{\rm rel})D(\mathcal N^{\otimes n}(\rho)\Vert\sigma^{\otimes n})
 \quad\text{for every }\rho,n,\mathcal N\in\mathcal U,
 \label{eq:revcore-strict-deficit}
\end{equation}
with $\sigma=\mathcal N(\tau(\mathcal N))$.
\end{lemma}

\begin{proof}
Let $\mathfrak B_\omega$ denote the BKM quadratic form in natural
logarithms.  For Hermitian $Y$, the scalar logarithmic-mean
inequalities and measurement data processing give
$F_\omega(Y)\le\mathfrak B_\omega(Y)\le \mathcal G_\omega(Y)$.
Strict response comparison forces $\mathcal N_0(X)\ne0$ for
every nonzero traceless Hermitian $X$.  The entropy Hessian in
bits consequently obeys
\[
 D^2\Ic(\tau_0,\mathcal N_0)[X,X]
 < -\frac{1-\eta_0}{\ln2}
          \mathfrak B_{\sigma_0}(\mathcal N_0(X))<0.
\]
Thus the Hessian on the input tangent space is invertible.

The positive square root of the Choi matrix is analytic on the
positive definite cone.  Reshaping its columns gives an analytic
linearly independent Kraus family of the common size $d_A d_B$.
For each nearby $\mathcal N$, let $\mathcal E$ be the complementary
channel defined by this family and set
$\zeta=\mathcal E(\tau(\mathcal N))$.
At a faithful input, the complementary output is the Gram matrix
of the independent matrices $K_i\tau^{1/2}$, and is positive
definite.  The receiver output is also positive definite, since
$J_{\mathcal N}\succeq c\mathbb{1}$ implies
$\mathcal N(X)\succeq c\Tr(X)\mathbb{1}_B$ for $X\succeq0$.
The coherent-information stationarity equation is therefore
analytic in the channel and input variables.  The analytic
implicit-function theorem gives the branch $\tau(\mathcal N)>0$.

Frame probabilities, the positive frame square root, the chosen
variance bound, and the output geometric forms vary continuously.
The strict difference has a positive minimum on the unit sphere
of the finite-dimensional input tangent space.  Hence the same
strict certificate persists on a sufficiently small neighborhood.
The compression, positive-test tensorization, and
Lemma~\ref{lem:revcore-transfer} prove global product-input
optimality for every block length.

To obtain strictness with one block-independent constant, define
the channel that mixes the identity with replacement by $\sigma$:
$\mathcal L_{\eta_{\rm rel},\sigma}(Y)=\eta_{\rm rel}Y+(1-\eta_{\rm rel})\Tr[Y]\sigma$.
For this continuity argument use the common-size dilation obtained
from the positive Choi square root; full Choi rank prevents a rank
jump as $\eta_{\rm rel}$ changes near one.  For $\eta_{\rm rel}<1$ sufficiently close to one,
continuity preserves the
certificate for receiver $\mathcal L_{\eta_{\rm rel},\sigma_0}\circ\mathcal N_0$
and comparison channel $\mathcal E_0$. Fix such $\eta_{\rm rel}$ and shrink
$\mathcal U$ again so that the comparison holds for
$\mathcal L_{\eta_{\rm rel},\sigma}\circ\mathcal N$ and $\mathcal E$
at every $\mathcal N\in\mathcal U$. This pair need not be complementary,
and its reference states remain $\sigma,\zeta$.
Lemma~\ref{lem:revcore-transfer} gives
\[
 D(\mathcal E^{\otimes n}(\rho)\Vert\zeta^{\otimes n})
 \le D(\mathcal L_{\eta_{\rm rel},\sigma}^{\otimes n}
                (\mathcal N^{\otimes n}(\rho))\Vert\sigma^{\otimes n}).
\]
For any state $\xi$, independent replacement is a mixture of
$\xi_S\otimes\sigma_{S^c}$ over retained subsets $S$, each site
retained with probability $\eta_{\rm rel}$.  The entropy chain rule and strong
subadditivity give
\[
 S(\xi_S)
 \ge\sum_{i\in S}S(B_i\mid B_1\cdots B_{i-1})_\xi,
 \qquad \mathbb E_S S(\xi_S)\ge \eta_{\rm rel}S(\xi).
\]
Negative conditional entropies cause no difficulty in this
expectation.  The reference-log term has expectation exactly $\eta_{\rm rel}$
times its full value.  Relative-entropy convexity therefore proves
\[
 D(\mathcal L_{\eta_{\rm rel},\sigma}^{\otimes n}(\xi)\Vert\sigma^{\otimes n})
 \le \eta_{\rm rel}D(\xi\Vert\sigma^{\otimes n}).
\]
The stationary-anchor identity now proves
\eqref{eq:revcore-strict-deficit}.

Equality at the optimum forces
$\mathcal N^{\otimes n}(\rho)=\sigma^{\otimes n}$.
Strict comparison implies injectivity on traceless Hermitian
operators, hence on all complex operators by trace preservation
and Hermitian/anti-Hermitian decomposition.  Tensor products of
injective linear maps are injective, so
$\rho=\tau(\mathcal N)^{\otimes n}$.  Finally the exact formula
for $Q$ is analytic because it is a composition of analytic maps
and logarithms on positive matrices.
\end{proof}

No informational completeness assumption on the whole receiver
space was used.  Strictness is imposed on every input tangent
direction.  For the explicit row, column, partial-transpose, and
Hermitian-symmetrized bounds, continuity follows directly from
continuity of matrix square roots and largest eigenvalues.
The PPT and partial-transpose-invariant SDP optima are continuous
as well: they maximize a continuously varying linear functional
over a fixed compact feasible set.

\begin{corollary}[A quantitative cost of receiver correlations]
\label{cor:revcore-correlation}
Under Lemma~\ref{thm:revcore-open}, write
$\xi=\mathcal N^{\otimes n}(\rho)$, let $\xi_i$ be its marginal
on $B_i$, and set $\sigma=\mathcal N(\tau(\mathcal N))$.
Define the total correlation
$\mathcal I(\xi)=\sum_{i=1}^nS(\xi_i)-S(\xi)$. Then
\begin{equation}
 nQ(\mathcal N)-\Ic(\rho,\mathcal N^{\otimes n})
 \ge(1-\eta_{\rm rel})\left[\mathcal I(\xi)
                   +\sum_{i=1}^nD(\xi_i\Vert\sigma)\right].
 \label{eq:revcore-correlation-cost}
\end{equation}
In particular, if the coherent-information deficit is at most
$n\delta$ for a scalar $\delta\ge0$, then
\[
 \frac{\mathcal I(\xi)}n\le\frac{\delta}{1-\eta_{\rm rel}},\qquad
 \frac1n\sum_i\|\xi_i-\sigma\|_1^2
       \le\frac{2\ln2}{1-\eta_{\rm rel}}\,\delta.
\]
\end{corollary}
\begin{proof}
Expansion of relative entropy gives the exact identity
$D(\xi\Vert\sigma^{\otimes n})
=\mathcal I(\xi)+\sum_iD(\xi_i\Vert\sigma)$.
Use \eqref{eq:revcore-strict-deficit} and the quantum Pinsker
inequality \cite{Watrous2018,Wilde2017} $D(\omega\Vert\upsilon)\ge
\|\omega-\upsilon\|_1^2/(2\ln2)$ in bits.
For completeness, measure the positive spectral projection of
$\omega-\upsilon$.  Its two outcome probabilities differ by
$\|\omega-\upsilon\|_1/2$. Let $u$ and $v$ be the probabilities
of the positive-projection outcome for $\omega$ and $\upsilon$,
respectively. Relative-entropy data processing reduces the claim to
$D((u,1-u)\Vert(v,1-v))$. Its second derivative with respect to $u$ is
$1/[u(1-u)\ln2]\ge4/\ln2$; integrating twice from its minimum
at $u=v$ proves the displayed bound, with endpoint cases obtained
by continuity.
\end{proof}

This is a consequence of the strict deficit, not a separate
single-letterization mechanism.  It concerns receiver outputs.
It does not provide a dimension- or block-independent estimate
of the distance between the input $\rho$ and its product optimizer:
the inverse of an injective noisy channel can be poorly conditioned.
It also does not imply a strong converse for quantum coding or a
complete relative-entropy order with arbitrary untouched ancillas.

\subsection{Uniform-box full-rank centers}
\label{sec:article-growing-fullrank}

Now take \(\boldsymbol q\) uniform on \(S_k\), assume \(\gcd(k,d)=1\),
write \(\pi_d=\mathbb{1}_d/d\), and put
\[
 \mathcal W_\epsilon=(1-\epsilon)\mathcal W_{d,k,\boldsymbol q}
                     +\epsilon\mathcal P_{\pi_d},\qquad
 \mathcal P_{\pi_d}(X)=\Tr[X]\pi_d,
 \qquad
 0<\epsilon\le2^{-30}k^{-14}d^{-12}.
\]
Regard \(\boldsymbol q\) as a law on \(\mathbb Z_d^2\) by setting
\(q_z=0\) outside \(S_k\). The perturbed law is
\(\boldsymbol q^\epsilon=(q_z^\epsilon)_{z\in\mathbb Z_d^2}\), where all
\(d^2\) probabilities \(q_z^\epsilon=(1-\epsilon)q_z+\epsilon/d^2\)
are positive.

\begin{proposition}[Full-rank centers]
\label{thm:article-growing-fullrank}
Under \(d^2\ge2^{28}k^9\) and the preceding conditions,
\[
 Q^{(1)}(\mathcal W_\epsilon^{\otimes n})
 =n[\log_2d-H(\boldsymbol q^\epsilon)]\qquad(n\ge1).
\]
The receiver is invertible as a linear map.  Its positive-frame
comparison is strict on every nonzero traceless direction.
Each center therefore has a relative-open neighborhood in the
fixed-dimensional CPTP affine space with single-letter quantum
capacity and a faithful analytic optimizer.  No
dimension-independent neighborhood radius is asserted.
\end{proposition}

\begin{proof}
The unperturbed multiplier factors into two Dirichlet sums.
Coprimality and \(\sin(\pi/d)\ge2/d\) give, on every Weyl mode,
\[
 |\lambda_t|\ge\frac4{k^2d^2}>0.
\]
The nonidentity multipliers after replacement noise are
\((1-\epsilon)\lambda_t\), so invertibility persists.

Mix the tent POVM with a rank-one Haar POVM, retaining the
measurement-choice label, with Haar weight
\[
 t_0=\frac{2^{-12}}{k^3d}.
\]
Its normalized frame response is
\[
 f_t^{\rm mix}=(1-t_0)f_t+\frac{t_0}{d+1}\qquad(t\ne0).
\]
This frame is informationally complete.  Finite positive
quadrature may replace the continuous Haar average.
Using \(\sum_t f_t\le K^2\), its variance satisfies
\[
 v_{\rm mix}\le v_{\rm col}+t_0d
                       +2\epsilon(K^2+t_0d)
 <\frac9{8192k^3}.
\]
The same \(\alpha=1-1/(8k)\) consequently gives
\[
 1-\eta<\frac{17}{512k^2}<\frac3{64k^2}.
\]
Hellinger continuity, with square roots taken componentwise,
bounds every environmental response change:
\[
 |e_t(\boldsymbol q^\epsilon)-e_t(\boldsymbol q)|
 \le2\|\sqrt{\boldsymbol q^\epsilon}-\sqrt{\boldsymbol q}\|_2
 \le2\sqrt{2\epsilon}<3\sqrt\epsilon.
\]
On the originally visible modes, the new receiver-frame product
is at least
\[
 1-\frac{13a_t^2}{64k^2}-t_0-2\epsilon.
\]
Its margin over the unperturbed environment is therefore at least
\(11a_t^2/(576k^2)-t_0-2\epsilon\).
The sum \(t_0+2\epsilon+3\sqrt\epsilon\) is less than
\(3/(8192k^2)<1/(2048k^2)\).
The resulting visible-mode margin is greater than \(1/(64k^2)\).

On a previously invisible mode, use \(\eta\ge1/2\),
\((1-\epsilon)^2\ge1/2\), and \(d+1\le2d\):
\[
 \eta(1-\epsilon)^2|\lambda_t|^2 f_t^{\rm mix}
 \ge\frac12\frac12\frac{16}{k^4d^4}\frac{t_0}{2d}
 =2^{-11}k^{-7}d^{-6}.
\]
The environmental increase is at most
\(3\cdot2^{-15}k^{-7}d^{-6}\).
Thus every traceless mode has a strict normalized margin at least
\[
 13\cdot2^{-15}k^{-7}d^{-6}.
\]
Stationarity and entropy transfer prove the capacity formula.

The verified full Choi rank, injectivity, faithful stationary anchor,
and strict comparison satisfy Lemma~\ref{thm:revcore-open}.
That lemma gives the analytic stationary optimizer and the
unrestricted open neighborhood, including uniqueness at every block
length. No additional openness argument is required.
\end{proof}

\subsection{Geometrically tilted centers}
\label{sec:rev-geometric-centers}

\begin{proposition}[A geometric tilt removes the coprimality condition]
\label{thm:rev-geometric-fullrank}
Let $k\ge2$, $d^2\ge2^{24}k^{15/2}$, and
$0<\vartheta\le1/4$.  Set
\[
 r=1-\frac{\vartheta}{k},\qquad
 p_a=\frac{r^a}{\sum_{j=0}^{k-1}r^j},\qquad
 q_{ab}=p_ap_b.
\]
For
\[
 0<\epsilon\le2^{-44}\vartheta^8 k^{-13}d^{-2},\qquad
 \mathcal W_\epsilon
 =(1-\epsilon)\mathcal W_{d,k,\boldsymbol q}
       +\epsilon\mathcal P_{\pi_d},
\]
the channel has full Choi rank, is invertible as a linear map, and
satisfies
\[
 Q^{(1)}(\mathcal W_\epsilon^{\otimes n})
 =n[\log_2d-H(\boldsymbol q^\epsilon)]\quad(n\ge1),\qquad
 q_z^\epsilon=(1-\epsilon)q_z+\epsilon/d^2.
\]
Its positive-frame comparison is strict on every nonzero traceless
direction.  It therefore has a sufficiently small unrestricted open
neighborhood with single-letter quantum capacity and a unique faithful
analytic optimizer.  No coprimality assumption on $k,d$ is needed.
\end{proposition}

\begin{proof}
Bernoulli's inequality gives $r^{k-1}\ge1-\vartheta$.  Therefore
\[
 \frac{1-\vartheta}{k}\le p_a\le\frac1{k(1-\vartheta)},\qquad
 q_{ab}\ge\frac9{16k^2}>\frac1{2k^2}.
\]
Proposition~\ref{thm:rev-floor-box} applies to the unperturbed law.  For every
real $x$, its one-coordinate characteristic function obeys
\[
 \left|\sum_{a=0}^{k-1}p_ae^{iax}\right|
 =\frac{1-r}{1-r^k}\frac{|1-r^ke^{ikx}|}{|1-re^{ix}|}
 \ge\frac{1-r}{1+r}\ge\frac{\vartheta}{2k}.
\]
Hence every receiver multiplier has modulus at least
$\vartheta^2/(4k^2)$.  Replacement multiplies every nonidentity
multiplier by $1-\epsilon$, preserving invertibility.

Mix the width-$16k$ tent measurement with a rank-one Haar measurement,
keeping the measurement-choice label, with weight
$t_0=2^{-12}k^{-3/2}d^{-1}$.  Its normalized nonidentity frame
response is $(1-t_0)f_t+t_0/(d+1)$.  Since
$\sum_tf_t\le K^2$, the perturbed column variance satisfies
\[
 v_{\rm mix}\le v_{\rm col}+t_0d
                    +2\epsilon(K^2+t_0d)
 <\frac{21}{2048k^{3/2}}.
\]
The last replacement term is less than
$2^{-12}k^{-3/2}$ under the stated bound.  The same
$\alpha=1-1/(4\sqrt k)$ thus gives
$1-\eta<37/(256k)<5/(32k)$.

On a previously visible direction the receiver/frame comparison,
before changing the environmental response, is at least
$1-5\ell_t/(16k)-t_0-2\epsilon$.
Hellinger continuity bounds the environmental increase by
$3\sqrt\epsilon$.  The sum
$t_0+2\epsilon+3\sqrt\epsilon<1/(32k)$, so the visible margin is
greater than $1/(8k)$.

For a previously invisible displacement, the box and its translate
are disjoint.  Put $b=\epsilon/d^2$.  Directly summing the
inside--outside and outside--outside terms gives
\[
 e_t(\boldsymbol q^\epsilon)
 =2\sqrt b\sum_{a\in S_k}\sqrt{q_a^\epsilon}
       +(d^2-2k^2)b
 \le\frac{2k\sqrt\epsilon}{d}+\epsilon.
\]
In contrast, the mixed receiver/frame response is at least
\[
 \frac12\frac12\frac{\vartheta^4}{16k^4}
       \frac{t_0}{2d}
 =2^{-19}\vartheta^4 k^{-11/2}d^{-2}=:G.
\]
The noise bound makes the first environmental term at most $G/4$
and the second less than $2^{-33}G$.  Every such direction therefore
has margin at least
$G/2=2^{-20}\vartheta^4k^{-11/2}d^{-2}$.

All Weyl probabilities are positive, so the Choi matrix and both
anchors are faithful.  Stationarity gives the displayed entropy
formula. Lemma~\ref{thm:revcore-open} applies: the
stationary faithful input continues analytically, the finite
comparison remains strict, and its all-block conclusion persists.
The sufficient replacement weight still tends to zero with dimension;
this is not tolerance to order-one isotropic noise.
\end{proof}

The tilt has a controlled entropy cost:
\[
 0\le2\log_2k-H(\boldsymbol q)
 \le-2\log_2(1-\vartheta).
\]
Thus a fixed tilt gives an $O(1)$ entropy change, while a vanishing
tilt gives $o(1)$.  The factor $\vartheta^8$ in the sufficient
replacement weight explicitly records the conditioning cost of
approaching the uniform box law.

\section{Weyl capacity bounds and the asymptotic separation}
\label{sec:supp-weyl-capacities}

We derive a classical lower bound that is uniform over the probability
law on the error box, combine it with the complementary approximation
from Sec.~\ref{sec:rev-complement-matrix}, and apply the resulting bounds
to the geometrically tilted centers. The exact quantum-capacity
formula is supplied by the localized criterion; the classical and
private quantities below are bounded, not evaluated separately.

\subsection{Bounds uniform in the box law}
\label{sec:article-growing-capacities}
\label{sec:article-weyl-details}

Let $\boldsymbol q$ be a probability law on $S_k$, let
$0\le\epsilon\le1$, and put $\pi_d=\mathbb{1}_d/d$.
The replacement channel is $\mathcal P_{\pi_d}(X)=\Tr[X]\pi_d$.
Write
\[
 \mathcal W_\epsilon
 =(1-\epsilon)\mathcal W_{d,k,\boldsymbol q}
       +\epsilon\mathcal P_{\pi_d},\qquad
 q_z^\epsilon=(1-\epsilon)q_z+\epsilon/d^2,
\]
where $q_z=0$ off $S_k$, and let
$\boldsymbol q^\epsilon=(q_z^\epsilon)_{z\in\mathbb Z_d^2}$.
Assume the dimension range
$d^2\ge2^{24}k^{15/2}$, and set
\[
 \delta_B=\frac{40k^2}{d}+\epsilon,\qquad
 \delta_E=\frac{\sqrt{106}\,k}{\sqrt d}+\sqrt\epsilon,\qquad
 g(x)=(1+x)h_2\!\left(\frac{x}{1+x}\right).
\]
The estimates below are used when $\delta_B<1-1/d$ and
$\delta_E<1/2$, as holds for the sequence constructed below.

\paragraph{Classical communication.}
Take $\ell=\lfloor\sqrt d\rfloor$ and the normalized sine packet
\[
 |\psi\rangle=
 \sqrt{\frac2{\ell+1}}\sum_{x=1}^{\ell}
       \sin\frac{\pi x}{\ell+1}\,|x\rangle.
\]
The shift difference has norm at most $\pi/(\ell+1)$.
After removing a constant phase, the clock difference has norm at
most $\pi(\ell-1)/d$. Telescoping $a$ shifts and $b$ clock steps
therefore gives
\[
 1-|\langle\psi|U^aZ^b|\psi\rangle|^2
 \le\left[\frac{\pi a}{\ell+1}
           +\frac{\pi b(\ell-1)}d\right]^2
 <\frac{40k^2}{d}\qquad(0\le a,b<k).
\]
This estimate holds separately for every error, so no condition on
the probabilities is needed. The largest eigenvalue of
$\mathcal W_\epsilon(|\psi\rangle\langle\psi|)$ is at least
$1-\delta_B$, and its entropy is at most
$h_2(\delta_B)+\delta_B\log_2(d-1)$.
The full Weyl orbit of the packet has average input and average
output $\pi_d$, and all its output entropies agree. Its Holevo
information and the output dimension consequently give
\begin{equation}
 \log_2d-h_2(\delta_B)-\delta_B\log_2(d-1)
 \le C(\mathcal W_\epsilon)\le\log_2d.
 \label{eq:focused-weyl-classical-bound}
\end{equation}

\paragraph{Private communication and the complementary channel.}
The covariant norm reduction in
Lemma~\ref{prop:rev-weyl-complement-norm} gives an
entanglement-breaking approximation to the complement with half
diamond error at most $\delta_E$. The capacity continuity estimate
\eqref{eq:rev-complement-capacity} therefore yields
\[
 Q(\mathcal W_\epsilon^c)
 \le8\delta_E\log_2d+2g(\delta_E).
\]
If the localized criterion certifies $\pi_d^{\otimes n}$ as an
optimizer at every block length, then
$Q(\mathcal W_\epsilon)=\log_2d-H(\boldsymbol q^\epsilon)$.
The covariance identity in Sec.~\ref{sec:ac-unassisted-relations}
then gives
\begin{align}
 P(\mathcal W_\epsilon)
 &=Q(\mathcal W_\epsilon)+Q(\mathcal W_\epsilon^c),\notag\\
 0\le P(\mathcal W_\epsilon)-Q(\mathcal W_\epsilon)
 &\le8\delta_E\log_2d+2g(\delta_E).
 \label{eq:focused-weyl-private-bound}
\end{align}
This applies in particular to every geometrically tilted center of
Proposition~\ref{thm:rev-geometric-fullrank}. It uses no additivity
assumption for the complementary quantum capacity.

For $\epsilon>0$ in a certified regime, the private excess is strict
by the established
support-growth method~\cite{SinghDatta2022PositiveCapacity}.
Indeed, every rank-one input density operator $\rho$ has a positive
definite receiver output of rank $d$, and its complementary output has
the same $d$ nonzero eigenvalues. The complementary anchor
$\mathcal W_\epsilon^c(\pi_d)$ has rank $d^2$.
Along $\rho_t=(1-t)\rho+t\pi_d$, receiver entropy has an ordinary
Taylor expansion at $t=0$, whereas the environmental entropy
gains a strictly positive $t\log_2(1/t)$ term from its kernel.
Thus $\Ic(\rho_t,\mathcal W_\epsilon^c)>0$ for sufficiently
small $t>0$. The one-use covariance identity
\eqref{eq:ac-private-duality} implies
\[
 Q(\mathcal W_\epsilon)
 <P^{(1)}(\mathcal W_\epsilon)
 \le P(\mathcal W_\epsilon).
\]

Full Choi rank also excludes a nontrivial exactly correctable
subspace at any finite block length. Every output of every tensor
power is positive definite, so orthogonal code states cannot have
orthogonal outputs; trace-distance contraction then rules out exact
recovery. This is a standard consequence of strict positivity.

\subsection{The seven-fifteenths sequence}
\label{sec:rev-seven-fifteenths}

For integers $s\ge2$, choose
\[
 k_s=s^4,\qquad d_s=2^{20}s^{15},\qquad
 \vartheta_s=\frac1{4k_s},\qquad
 \epsilon_s=2^{-60}k_s^{-21}d_s^{-2}.
\]
Use the product-geometric law in
Proposition~\ref{thm:rev-geometric-fullrank}, denote its unperturbed
probability vector by $\boldsymbol q_s$, and denote the resulting
channel by $\mathcal W_s$. Its dimension and replacement-weight
hypotheses hold for every $s\ge2$:
$d_s^2=2^{40}k_s^{15/2}$ and
$\epsilon_s=2^{-44}\vartheta_s^8k_s^{-13}d_s^{-2}$.
Since the entropy cost of the tilt tends to zero,
$H(\boldsymbol q_s)=8\log_2s+o(1)$.
Replacement changes this entropy by at most
$h_2(\epsilon_s)+2\epsilon_s\log_2d_s$, so
\[
 Q(\mathcal W_s)=\log_2d_s-8\log_2s+o(1).
\]
The largest error probability is
$(1-\epsilon_s)p_0^2+\epsilon_s/d_s^2=(1+o(1))s^{-8}$,
where $p_0$ is the zeroth component of the geometric marginal
at the displayed parameters.
The Weyl recovery identity proved in
Sec.~\ref{sec:article-recovery-elementary} gives
\[
 r_{\rm rec}(\mathcal W_s)=1-(1+o(1))s^{-8}\longrightarrow1.
\]

For these parameters,
\[
 \delta_B=40k_s^2/d_s+\epsilon_s=O(s^{-7}),\qquad
 \delta_E=\sqrt{106}\,k_s/\sqrt{d_s}
                  +\sqrt{\epsilon_s}=O(s^{-7/2}).
\]
Equations~\eqref{eq:focused-weyl-classical-bound} and
\eqref{eq:focused-weyl-private-bound} imply
$C(\mathcal W_s)=\log_2d_s-o(1)$ and
$P(\mathcal W_s)=Q(\mathcal W_s)+o(1)$.
Consequently,
\begin{align*}
 \frac{Q(\mathcal W_s)}{\log_2d_s},\quad
 \frac{P(\mathcal W_s)}{\log_2d_s}
 &\longrightarrow\frac7{15},&
 \frac{C(\mathcal W_s)}{\log_2d_s}&\longrightarrow1,\\
 0<P(\mathcal W_s)-Q(\mathcal W_s)&\longrightarrow0,&
 C(\mathcal W_s)-P(\mathcal W_s)
 &=8\log_2s+o(1)\longrightarrow\infty.
\end{align*}
The strict inequality at every finite $s$ follows from the
full-Choi-rank support-growth argument above.

The same estimates give the following finite bounds for every $s\ge2$:
\[
 \log_2d_s-C(\mathcal W_s)<1/1024,\qquad
 0<P(\mathcal W_s)-Q(\mathcal W_s)<1/2,\qquad
 C(\mathcal W_s)-P(\mathcal W_s)>8\log_2s-1.
\]
To check the constants, the functions
$(20+15\log_2s)/s^a$ decrease on $s\ge2$ for $a\ge7/2$.
Using $\sqrt{106}<11$ and $\sqrt2>7/5$ gives
$\delta_B<2^{-21}$, $\delta_B\log_2d_s<2^{-16}$,
$\delta_E<2^{-10}$, and
$8\delta_E\log_2d_s<5/16$.
The bounds $h_2(x)\le x\log_2(e/x)$ and
$g(x)\le x\log_2[e(1+x)/x]$, with $e<3$, prove the first
two inequalities. For the last, use
$H(\boldsymbol q_s^{\epsilon_s})\ge H(\boldsymbol q_s)
 \ge8\log_2s-1/8$ and subtract the preceding two deficits.

Thus the construction certifies $k_s^2$ noncommuting error labels
of order $d_s^{8/15}$ while retaining exactly computable quantum
capacity and recovery error tending to one. Each center has a
sufficiently small unrestricted open neighborhood with the same
single-letter property. The permitted replacement weight and the
neighborhood radius depend on dimension.

\subsection{Two further limits from uniform-box full-rank centers}
\label{sec:new-uniform-box-rate-limits}

Let $\boldsymbol q$ be uniform on the $k\times k$ box, and use the full-support
centers of Proposition~\ref{thm:article-growing-fullrank}:
\[
 \gcd(k,d)=1,\qquad d^2\ge2^{28}k^9,\qquad
 0<\epsilon\le2^{-30}k^{-14}d^{-12},\qquad
 q_z^\epsilon=(1-\epsilon)q_z+\epsilon/d^2.
\]
Here $\boldsymbol q^\epsilon=(q_z^\epsilon)_{z\in\mathbb Z_d^2}$,
with $q_z=0$ outside $S_k$.
In this subsection, capacity and recovery quantities without channel
arguments refer to the center $\mathcal W_\epsilon$ at the displayed
parameters. The retained bounds apply with
$\delta_B=40k^2/d+\epsilon$ and
$\delta_E=\sqrt{106}\,k/\sqrt d+\sqrt\epsilon$.
The base complement has output dimension $d^2$, so the separate
private-capacity continuity estimate
Eq.~\eqref{eq:new-record-private-continuity} gives
\[
 P(\mathcal W_\epsilon^c)
 \le16\delta_E\log_2d+4g(\delta_E).
\]
In particular, its private capacity, as well as its quantum capacity,
tends to zero whenever $\delta_E\log_2 d\to0$. Small quantum capacity
alone would not justify the private-capacity conclusion.

\paragraph{Relative quantum and private rate five ninths.}
For integers $s\ge2$, set $k_s=s^2$ and $d_s=2^{14}s^9+1$,
and choose any allowed positive $\epsilon_s$. The center conditions
hold, $\delta_B=O(s^{-5})$, and $\delta_E=O(s^{-5/2})$.
Entropy concavity and the mixture entropy bound give
$0\le H(\boldsymbol q^{\epsilon_s})-2\log_2k_s
\le h_2(\epsilon_s)+2\epsilon_s\log_2d_s=o(1)$.
Consequently
\[
 Q=\log_2d_s-4\log_2s+o(1),\quad
 P=Q+o(1),\quad C=\log_2d_s-o(1),
\]
and
\[
 \frac{Q}{\log_2d_s},\frac{P}{\log_2d_s}\longrightarrow\frac59,
 \qquad\frac{C}{\log_2d_s}\longrightarrow1,
 \qquad C-P=4\log_2s+o(1)\longrightarrow\infty.
\]
Recovery is exactly
$r_{\rm rec}=1-(1-\epsilon_s)/s^4-\epsilon_s/d_s^2\to1$.
Full Choi rank gives $Q<P^{(1)}\le P$ at every finite member.

\paragraph{Nearly maximal relative quantum rate.}
For sufficiently large integers $k$, instead take $d_k=k^k+1$ with
an allowed positive $\epsilon_k$. Again the center hypotheses hold,
$H(\boldsymbol q^{\epsilon_k})=2\log_2k+o(1)$, and
\[
 \delta_B\log_2 d_k=O(k^3\log_2 k/k^k),\qquad
 \delta_E\log_2 d_k=O(k^2\log_2 k/k^{k/2})\longrightarrow0.
\]
Therefore
\[
 r_{\rm rec}\to1,\qquad
 \frac{Q}{\log_2d_k},\frac{P}{\log_2d_k},\frac{C}{\log_2d_k}\to1,
 \qquad0<P-Q\to0,\qquad C-P=2\log_2k+o(1)\to\infty.
\]
These limits vary the channel dimension. They compare asymptotic coding
with recovery of every uncoded input, and do not imply an exactly
correctable subspace: positive-definite Choi matrices at every tensor
power make all nonzero positive input outputs faithful.
\subsubsection{Finite bounds for uniform-box centers}
The earlier uniform-box estimates can also be retained without a
second localization proof. For the same tent comparison used in
Lemma~\ref{prop:rev-weyl-complement-norm}, each complementary
matrix-entry functional has completely bounded trace norm one. Thus
the triangle inequality and
$\sum_{a\ne b}\sqrt{q_aq_b}\le k^2-1$ give the additional bound
\[
 \tfrac12\|\mathcal E_{\boldsymbol q}-\mathcal E_{\boldsymbol q}\circ\mathcal T\|_\diamond
 \le\frac{53k^4}{d}.
\]
One may use the minimum of this bound and
$\sqrt{106}\,k/\sqrt d$. The latter has a better asymptotic order
along the growing sequences, but neither dominates uniformly in all
parameters. With replacement noise put
$\widetilde\delta_E=53k^4/d+\sqrt\epsilon$.

For uniform-box centers with $d^2\ge2^{28}k^9$ and
$0<\epsilon\le2^{-30}k^{-14}d^{-12}$, the following explicit bounds hold:
\begin{equation}
 \log_2d-C<\frac1{32},\qquad
 0<P-Q<\frac7{16},\qquad
 C-P>2\log_2k-\frac{15}{32}\ge\frac{49}{32}.
 \label{eq:restored-uniform-finite-bounds}
\end{equation}
Here the capacities are those of the full-rank receiver channel.
For completeness, monotonicity of $\log_2 d/d$ in the stated range
and of $(14+(9/2)\log_2k)/k^{5/2}$ and
$(14+(9/2)\log_2k)/\sqrt k$ for $k\ge2$ reduces the estimates to
$k=2$ and $d=16384k^{9/2}$. Using $\sqrt2>7/5$ gives
\[
 \delta_B<2^{-10},\quad
 \delta_B\log_2d<45/4096+2^{-44},\quad
 \widetilde\delta_E<2^{-8},\quad
 8\widetilde\delta_E\log_2d<11/32+2^{-19}.
\]
The leading endpoint expressions in the second and fourth bounds
are $185/(16384\sqrt2)$ and $1961/(4096\sqrt2)$.
The elementary entropy bounds
$h_2(x)\le x\log_2(\mathrm e/x)$ and
$g(x)\le x\log_2[\mathrm e(1+x)/x]$, with $\mathrm e<3$, give
$h_2(\delta_B)<12/1024$ and
$2g(\widetilde\delta_E)<20/256$.
Apply the common classical and private bounds and
$H(\boldsymbol q^\epsilon)\ge2\log_2k$ to obtain
Eq.~\eqref{eq:restored-uniform-finite-bounds}.

\section{Correlated spin noise}
\label{sec:supp-families}

This application connects the exact capacity criterion to the arbitrary-
pattern environmental formulas. Correlation benefits and entropy-rate
formulas have precedents for commuting memory noise
\cite{PlenioVirmani2008Memory}. Here the local errors are noncommuting
and a channel use contains finitely many correlated carriers.

\subsection{Arbitrary correlated spin-error patterns}
\label{revexp:sec:correlated-spins}

Fix an integer $r\ge1$ and physical spins $j_i\ge1/2$,
$i=1,\ldots,r$.
Write $d_i=2j_i+1$, $\kappa_i=j_i(j_i+1)$, and
$d_{\boldsymbol j}=\prod_i d_i$. For a binary pattern
$\boldsymbol s\in\{0,1\}^r$, define
$|\boldsymbol s|=\sum_i s_i$ and
\[
 \Phi_{\boldsymbol j,\boldsymbol s}
   =\bigotimes_{i=1}^r\Phi_{j_i}^{[s_i]},\qquad
 \Phi_{j_i}^{[0]}=\id_{d_i},\qquad
 \Phi_{j_i}^{[1]}(X)=\frac1{\kappa_i}
                 \sum_{a=x,y,z}J_{i,a}XJ_{i,a}.
\]
Let $\boldsymbol q=(q_{\boldsymbol s})$ be an arbitrary probability
law on the patterns. The unflagged channel is
\begin{equation}
 \mathcal N_{\boldsymbol j,\boldsymbol q}
   =\sum_{\boldsymbol s}q_{\boldsymbol s}
                         \Phi_{\boldsymbol j,\boldsymbol s}.
 \label{eq:pattern-channel}
\end{equation}
One use acts jointly on the $r$ carriers. Repeated uses of this
joint channel are independent. The pattern and the local generator
labels are not given to the receiver. Set
\[
 p_i=\sum_{\boldsymbol s}q_{\boldsymbol s}s_i,\qquad
 \zeta_{\boldsymbol q}=\sum_{i=1}^r\frac{p_i}{\kappa_i}.
\]
The scalar $p_i$ is the marginal probability that carrier $i$ takes
the generator branch, and $\zeta_{\boldsymbol q}$ is the scalar
sum of these probabilities weighted by $\kappa_i^{-1}$.
No independence of these branch choices is assumed.

\begin{theorem}[Exact capacity for arbitrary correlated patterns]
\label{thm:unified-pattern-capacity}
Suppose $j_i\ge39$ for every $i$ and
\begin{equation}
 \zeta_{\boldsymbol q}\le\frac1{1536\,11^{r-1}}.
 \label{eq:pattern-weighted-condition}
\end{equation}
Then, for every positive integer $n$,
\begin{equation}
 \boxed{\quad
 Q^{(1)}\!\left(\mathcal N_{\boldsymbol j,\boldsymbol q}^{\otimes n}\right)
 =n\left[\sum_{i=1}^r\log_2d_i-H(\boldsymbol q)
                    -\sum_{i=1}^r p_i\log_2 3\right].\quad}
 \label{eq:pattern-capacity}
\end{equation}
The product maximally mixed input attains the bound, and the expression
per use is the unassisted quantum capacity. A sufficient condition
independent of the pattern law is
\begin{equation}
 \sum_{i=1}^r\frac1{\kappa_i}\le\frac1{1536\,11^{r-1}}.
 \label{eq:pattern-uniform-condition}
\end{equation}
Under \eqref{eq:pattern-uniform-condition}, the conclusion holds for
every probability law $\boldsymbol q$, including laws with zero entries.
\end{theorem}

\begin{proof}
The uniform condition implies \eqref{eq:pattern-weighted-condition}
and $\kappa_i\ge1536$ for every $i$. The smallest physical spin
satisfying the latter inequality is 39. It therefore suffices to
prove the probability-dependent statement.

\paragraph{The complementary reference and its response.}
Put $\mathcal I_0=\{0\}$, $\mathcal I_1=\{x,y,z\}$, and define
\[
 L_{i,0,0}=\mathbb{1}_{d_i},\qquad
 L_{i,1,a}=J_{i,a}/\sqrt{\kappa_i}.
\]
A Kraus representation of \eqref{eq:pattern-channel} is
\[
 K_{\boldsymbol s,\boldsymbol a}
    =\sqrt{q_{\boldsymbol s}}\bigotimes_i L_{i,s_i,a_i},
 \qquad \boldsymbol a\in\prod_i\mathcal I_{s_i}.
\]
These Kraus operators are Hilbert--Schmidt orthogonal. Their squared
norms divided by $d_{\boldsymbol j}$ are
$q_{\boldsymbol s}/3^{|\boldsymbol s|}$. Thus the environmental
reference at $\pi=\bigotimes_i\mathbb{1}_{d_i}/d_i$ is
\[
 \gamma_{\boldsymbol q}
  =\bigoplus_{\boldsymbol s:q_{\boldsymbol s}>0}
       \frac{q_{\boldsymbol s}}{3^{|\boldsymbol s|}}
                                      \mathbb{1}_{3^{|\boldsymbol s|}}.
\]

Independent rotations on the carriers give a multiplicity-free
decomposition of input operators into product multipoles
$\boldsymbol\ell=(\ell_1,\ldots,\ell_r)$. The complementary geometric
response is scalar on each such sector. To calculate it, use a
Hilbert--Schmidt normalized local multipole $F_{i,\ell}$ and form the
two-by-two matrix
\[
 (B_{i,\ell})_{st}
 =\frac{3^{(s+t)/2}}{d_i}
   \sum_{a\in\mathcal I_s,\,b\in\mathcal I_t}
    \left|\Tr\!\left[
       L_{i,t,b}^\dagger L_{i,s,a}F_{i,\ell}\right]\right|^2,
 \qquad s,t\in\{0,1\}.
\]
The local trace identities give
\begin{equation}
 B_{i,0}=\mathbb{1}_2,\qquad
 B_{i,1}=\begin{pmatrix}
       0&1/\sqrt3\\[1pt]1/\sqrt3&1/(2\kappa_i)
        \end{pmatrix},\qquad
 B_{i,2}=\begin{pmatrix}
       0&0\\0&(4\kappa_i-3)/(10\kappa_i)
        \end{pmatrix},
 \label{eq:pattern-local-response}
\end{equation}
and $B_{i,\ell}=0$ for $\ell>2$. For the scalar sector, take
$F_{i,0}=\mathbb{1}/\sqrt{d_i}$ and use Kraus orthogonality.
For rank one, take
$F_{i,1}=J_{i,z}/\sqrt{d_i\kappa_i/3}$.
The identity--generator entries then equal $1/\sqrt3$.
The generator--generator entry follows from
$\Tr[J_{i,a}J_{i,b}J_{i,c}]
 =i d_i\kappa_i\epsilon_{abc}/6$, giving $1/(2\kappa_i)$.
The rank-two entry follows by testing
$3J_{i,z}^2-\kappa_i\mathbb{1}$, as in
Sec.~\ref{sec:article-ls-certificate}. Products of two generators have
no component above rank two.

Let $\boldsymbol a=(\sqrt{q_{\boldsymbol s}})_{\boldsymbol s\in\{0,1\}^r}$
be the unit vector of square-root pattern probabilities, including
zero components when needed. Tensoring the local traces proves that the
environmental response on sector $\boldsymbol\ell$, divided by
$d_{\boldsymbol j}$, is
\begin{equation}
 e_{\boldsymbol\ell}(\boldsymbol q)
  =\left\langle \boldsymbol a,
       \left(\bigotimes_{i=1}^r B_{i,\ell_i}\right)\boldsymbol a\right\rangle.
 \label{eq:pattern-response}
\end{equation}
This formula is valid for correlated pattern laws. Its scalar value is
one, and it vanishes whenever any $\ell_i>2$.
The matrices $B_{i,1}$ need not be positive. Their operator norm is
their positive eigenvalue, and
\[
 \|B_{i,1}\|_\infty\le\frac7{12}\quad(\kappa_i\ge42),
 \qquad \|B_{i,2}\|_\infty\le\frac25.
\]
Indeed, the first radical comparison reduces to
$1/(2\kappa_i)\le1/84$. These bounds apply throughout the stated
spin range.

\paragraph{A positive frame and its full variance.}
On carrier $i$, use the rotation-covariant POVM generated by the
positive diagonal seed proportional to
$f_{j_i}(m)=m^8(j_i+m)^2$. Its normalized frame coefficients
$R_{i,\ell}$ obey $R_{i,0}=1$, $R_{i,\ell}=0$ for $\ell>10$, and
\begin{equation}
 R_{i,1}\ge\frac{81}{100},\qquad
 R_{i,2}\ge\frac{111}{200},\qquad
 T_i:=\sum_{\ell\ge0}(2\ell+1)R_{i,\ell}\le11,
 \qquad
 C_i:=\sum_{\ell\ge1}(2\ell+1)\ell(\ell+1)R_{i,\ell}\le100.
 \label{revexp:eq:correlated-frame}
\end{equation}
The exact polynomial verification following this proof establishes
all four inequalities for every physical $j_i\ge39$.
The product measurement has normalized frame coefficient
$\prod_iR_{i,\ell_i}$. Since $\|\boldsymbol a\|_2=1$, every nonconstant visible
mode satisfies
\begin{align}
 \frac{e_{\boldsymbol\ell}(\boldsymbol q)}
      {\prod_i R_{i,\ell_i}}
 &\le\prod_{i:\ell_i=1}\frac{175}{243}
          \prod_{i:\ell_i=2}\frac{80}{111}
 \le\frac{80}{111},
 \label{eq:pattern-response-ratio}
\end{align}
where $80/111-175/243=5/8991>0$.

The receiver multiplier is
\[
 \beta_{\boldsymbol\ell}
  =\sum_{\boldsymbol s}q_{\boldsymbol s}
      \prod_i\left(1-\frac{\ell_i(\ell_i+1)}{2\kappa_i}\right)^{s_i}.
\]
Every local factor lies in $[0,1]$ on the whole frame support.
Using $1-x^2\le2(1-x)$ and
$1-\prod_i x_i\le\sum_i(1-x_i)$ gives
\[
 1-\beta_{\boldsymbol\ell}^2
 \le\sum_i\frac{p_i\ell_i(\ell_i+1)}{\kappa_i}.
\]
Summing all frame sectors, not only the visible sectors, bounds the
column variance by
\begin{align*}
 v_{\rm col}
 &=\sum_{\boldsymbol\ell\ne\boldsymbol0}
       \left[\prod_i(2\ell_i+1)R_{i,\ell_i}\right]
                          (1-\beta_{\boldsymbol\ell}^2)\\
 &\le\sum_i\frac{p_i}{\kappa_i}C_i\prod_{h\ne i}T_h
 \le100\,11^{r-1}\zeta_{\boldsymbol q}
 \le\frac{25}{384}.
\end{align*}
On the visible band, each $\ell_i\le2$, so
\[
 \beta_{\boldsymbol\ell}
 \ge1-3\zeta_{\boldsymbol q}\ge\frac{511}{512}.
\]
With $\alpha=5/8$, the compression coefficient in
Theorem~\ref{thm:main-criterion} is at least
\[
 \eta_* =\frac{55}{64}-\frac{25}{12}\frac{25}{384}
         =\frac{3335}{4608}.
\]
The exact positive margin
\[
 \eta_*\left(\frac{511}{512}\right)^2-\frac{80}{111}
   =\frac{8771075}{44694503424}>0
\]
and \eqref{eq:pattern-response-ratio} prove the required response
comparison on every visible nonconstant mode. All other environmental
responses vanish, so their comparisons are automatic.

Finally,
\[
 S(\gamma_{\boldsymbol q})
    =H(\boldsymbol q)+\sum_i p_i\log_2 3,\qquad
 (\mathcal N_{\boldsymbol j,\boldsymbol q}^{c})^\dagger
            (\log_2\gamma_{\boldsymbol q})
    =-S(\gamma_{\boldsymbol q})\mathbb{1}.
\]
The stationary-anchor identity and
Theorem~\ref{thm:main-criterion} therefore give
\eqref{eq:pattern-capacity} for every block length, with equality at
$\pi^{\otimes n}$. Restriction to the active environmental support
handles zero pattern probabilities directly.
\end{proof}

\begin{corollary}[The capacity gain equals the pattern's total correlation]
\label{cor:pattern-total-correlation}
Under the hypotheses of Theorem~\ref{thm:unified-pattern-capacity},
let $\boldsymbol q_i=(1-p_i,p_i)$ be the binary marginal laws. Then
\begin{equation}
 \boxed{\quad
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q})
  -Q\!\left(\bigotimes_i\mathcal N_{j_i,p_i}\right)
  =\sum_i h_2(p_i)-H(\boldsymbol q)
  =D\!\left(\boldsymbol q\middle\|\bigotimes_i\boldsymbol q_i\right).\quad}
 \label{eq:pattern-total-correlation}
\end{equation}
Thus the exact capacity benefit at fixed local marginals is the
classical total correlation of the unobserved branch pattern.
\end{corollary}
\begin{proof}
The independent pattern law has the same $p_i$, hence the same
$\zeta_{\boldsymbol q}$, and also satisfies the theorem. Subtract its
capacity formula from \eqref{eq:pattern-capacity}. The entropy terms
of the three generator labels cancel, leaving the displayed classical
relative entropy. This includes deterministic marginals on their
supports.
\end{proof}

\begin{corollary}[Exact recovery for a pattern law]
\label{cor:pattern-recovery}
For every finite collection of physical spins $j_i\ge1/2$, every
pattern law $\boldsymbol q$, and every positive integer $n$,
\begin{equation}
 r_{\rm rec}\!\left(\mathcal N_{\boldsymbol j,\boldsymbol q}^{\otimes n}\right)
 =1-\left[\max_{\boldsymbol s}
              \frac{q_{\boldsymbol s}}{3^{|\boldsymbol s|}}\right]^n.
 \label{eq:pattern-recovery}
\end{equation}
This statement does not require the capacity-size condition.
\end{corollary}
\begin{proof}
The orthogonal Kraus weights were computed above. Choose a maximizing
pattern $\boldsymbol t$ and correct with
$\Phi_{\boldsymbol j,\boldsymbol t}^{\dagger}
 =\Phi_{\boldsymbol j,\boldsymbol t}$, which is a channel.
Write its normalized Kraus operators as $L_a$, with
$a=1,\ldots,3^{|\boldsymbol t|}$. A unitary change of Kraus basis
among the diagonal products in the corrected
$\boldsymbol t$ branch isolates
\[
 \frac{\sqrt{q_{\boldsymbol t}}}{\sqrt{3^{|\boldsymbol t|}}}
              \sum_aL_a^\dagger L_a
 =\sqrt{\frac{q_{\boldsymbol t}}{3^{|\boldsymbol t|}}}
              \mathbb{1}.
\]
The corrected channel therefore contains an identity branch of the
largest orthogonal Kraus weight. Apply
Lemma~\ref{lem:focused-orthogonal-recovery} to $n$ repeated factors.
\end{proof}

\begin{corollary}[Common-switch specialization]
\label{revexp:thm:correlated-spins}
For $r\ge2$, set
$\mathcal C_{j,p}^{(r)}=(1-p)\id^{\otimes r}+p\Phi_j^{\otimes r}$.
If $j(j+1)\ge1536r11^{r-1}$, then, for every $p\in[0,1]$ and $n\ge1$,
\[
 Q^{(1)}\!\left((\mathcal C_{j,p}^{(r)})^{\otimes n}\right)
 =n\left[r\log_2(2j+1)-h_2(p)-rp\log_2 3\right].
\]
\end{corollary}
\begin{proof}
Use the law supported on $\boldsymbol0$ and $\boldsymbol1$ in
Theorem~\ref{thm:unified-pattern-capacity}. Its uniform sufficient
condition is $r/[j(j+1)]\le1/(1536\,11^{r-1})$.
\end{proof}

\paragraph{Exact frame verification.}
For a single physical spin $j$, put $d=2j+1$,
$\kappa=j(j+1)$, and $f_j(m)=m^8(j+m)^2$.
Define the linear map $\mathcal L_j$ on diagonal polynomials by
\[
 [\mathcal L_j(f)](m)
 =[\kappa-m(m-1)][f(m)-f(m-1)]
 +[\kappa-m(m+1)][f(m)-f(m+1)].
\]
The boundary terms vanish at the endpoints of the magnetic
grid. The monic weight-zero multipoles of ranks zero, one,
and two are $1,m,m^2-\kappa/3$. Let these polynomials be
$P_0,P_1,P_2$, and set $Z_j=\Tr[f_j(J_z)]$.
Direct spectral expansion gives, for $\ell=0,1,2$,
\[
 R_\ell=
 \frac{d\,[\Tr[f_j(J_z)P_\ell(J_z)]]^2}
 {Z_j^2(2\ell+1)\Tr[P_\ell(J_z)^2]},\qquad
 T_f=\frac{d\Tr[f_j(J_z)^2]}{Z_j^2},\qquad
 C_f=\frac{d\Tr[f_j(J_z)[\mathcal L_j(f_j)](J_z)]}{Z_j^2}.
\]
Here $f_j(J_z)$ and $P_\ell(J_z)$ are diagonal operators obtained by
functional calculus. At carrier $i$, these formulas give the
quantities $T_i$ and $C_i$ in Eq.~\eqref{revexp:eq:correlated-frame}.
The complete trace is obtained from
\[
 \sum_{m=-j}^{j}m^a
 =\frac{B_{a+1}((d+1)/2)-B_{a+1}((1-d)/2)}{a+1},
\]
where $B_a$ is the Bernoulli polynomial. The program in Sec.~\ref{program:correlated-spin}
checks the multipole identities and verifies that the
numerator and denominator of each of the four rational
differences in \eqref{revexp:eq:correlated-frame} have strictly
positive coefficients after $d=79+u$. This proves all four
inequalities throughout the stated dimension range. It also checks the
terminal comparison margin. Its complete source is included in
Sec.~\ref{program:correlated-spin}.

The following structural statement also includes the single-carrier
case $r=1$, where $\mathcal C_{j,p}^{(1)}=\mathcal N_{j,p}$.

\begin{lemma}[Nondegradability and exact recovery]
\label{revexp:prop:correlated-structure}
For $r\ge1$, $j\ge3/2$, and $0<p\le1$, the correlated dipole channel
is neither degradable nor conjugate degradable. For every $p\in[0,1]$,
\[
 r_{\mathrm{rec}}(\mathcal C_{j,p}^{(r)})
 =1-\max\{1-p,p/3^r\}.
\]
\end{lemma}

\begin{proof}
Put $\kappa=j(j+1)$ and average a hypothetical degrading
channel over the product rotation group. In this argument, diagonal
operators are identified with functions on the joint magnetic grid,
and the adjoint channel acts through this identification. Pull back the positive projector onto the environmental
all-highest-weight dipole error. Its input effect is a
nonnegative diagonal polynomial $g(x_1,\ldots,x_r)$ of degree
at most two in each magnetic coordinate, because the selected
environmental projector has only ranks zero, one, and two at
each site. The degrading equation requires
\[
 (\mathcal C_{j,p}^{(r)})^\dagger(g)
 =c\prod_i(\kappa-x_i^2-x_i),\qquad c>0.
\]
The right side vanishes on each input face $x_i=j$.
For such an input the dipole branch has positive populations
at $x_i=j$ and $x_i=j-1$. Varying the other input coordinates
covers their output grids. Positivity forces $g$ to vanish on
both output faces for every $i$. Since each magnetic grid has
at least four points, polynomial interpolation and the degree
bound imply
$g=c'\prod_i(x_i-j)(x_i-j+1)$ with $c'\ne0$.
Its coefficient ratio between $x_i$ and $x_i^2$, keeping the
other variables at degree two, is $1-2j<0$. The channel
multiplies this ratio by the strictly positive number
\[
 \frac{1-p+p b_1b_2^{r-1}}{1-p+p b_2^r},
 \qquad b_1=1-1/\kappa,\quad b_2=1-3/\kappa.
\]
The required polynomial has ratio $+1$, which is impossible.
The selected environmental projector is unchanged by transpose
in its magnetic basis, so the same argument excludes conjugate
degradability.

For $r=1$, a direct operator witness gives a shorter proof.
Choose the environmental projector $P_+$ associated with the
Kraus operator $\sqrt{p/(2\kappa)}J_+$. Then
\[
 (\mathcal N_{j,p}^{c})^\dagger(P_+)
 =\frac{p}{2\kappa}(\kappa \mathbb{1}-J_z^2-J_z).
\]
Set $T_2=J_z^2-\kappa \mathbb{1}/3$ and
$\beta_1=1-p/\kappa$, $\beta_2=1-3p/\kappa$.
Both $\beta_1$ and $\beta_2$ are positive for $j\ge3/2$.
For a hypothetical degrading channel $\mathcal D$, covariance
confines the positive operator $g=\mathcal D^\dagger(P_+)$ to the
magnetic-weight-zero parts
of multipoles zero, one, and two. The degrading equation
therefore fixes
\[
 g=\frac{p}{2\kappa}
 \left(\frac{2\kappa}{3}\mathbb{1}-\frac{T_2}{\beta_2}
                         -\frac{J_z}{\beta_1}\right).
\]
Its highest-weight expectation is
\begin{equation}
 \langle j,j|g|j,j\rangle
 =-\frac{p^2}{2\kappa^2}
 \left(\frac{j(2j-1)}{\beta_2}
       +\frac{j}{\beta_1}\right)<0,
 \label{revexp:eq:single-spin-degrading-obstruction}
\end{equation}
contradicting positivity. This proof only inverts the nonzero
rank-one and rank-two multipliers; it does not assume that
the full channel is invertible. Since $P_+$ is fixed by
transpose, it also rules out conjugate degradability.
Nondegradability of the pure Landau--Streater endpoint
$p=1$ for $j\ge3/2$ was already proved in
Ref.~\cite{FilippovKuzhamuratova2019LS}, Proposition~9.
The witness above treats the whole noisy interval.

For recovery, apply Corollary~\ref{cor:focused-uniform-recovery}
to the bistochastic map \(\Phi_j^{\otimes r}\). Its \(3^r\) Kraus
operators are tensor products of \(J_a/\sqrt{\kappa}\), hence traceless
and Hilbert--Schmidt orthogonal, with normalized squared norm \(3^{-r}\).
The common-switch mixture therefore has recovery error
\(1-\max\{1-p,p/3^r\}\), including both endpoints.

\end{proof}

\begin{corollary}[Finite-noise bounds on approximate degradability]
\label{revexp:cor:quadratic-degradability}
Define the optimized half-diamond error by
\[
 \delta_{\mathrm{deg}}(\mathcal N)
 =\inf_{\mathcal D\ {\rm CPTP}}
   \frac12\|\mathcal N^c-\mathcal D\circ\mathcal N\|_\diamond.
\]
For every physical spin $j\ge1/2$, with $\kappa=j(j+1)$,
\begin{equation}
 \frac{5p^2}{73(j+1)^2}
 \le\delta_{\mathrm{deg}}(\mathcal N_{j,p})
 \le\left(1+\frac4\kappa\right)p^2,
 \qquad 0\le p\le\frac18.
 \label{revexp:eq:quadratic-degrading-two-sided}
\end{equation}
The upper bound is the constructive result of
Ref.~\cite{LoLeeHsieh2026LSV6}, converted to the half-diamond
convention. The simpler lower bound $p^2/[15(j+1)^2]$ also
follows. Thus the optimized error is $\Theta_j(p^2)$ as
$p\downarrow0$ at every fixed physical spin.
For $j\ge3/2$, the stronger all-noise bound is
\begin{equation}
 \delta_{\mathrm{deg}}(\mathcal N_{j,p})
 \ge\frac{p^2(j^2-p)}{9\kappa^2-18\kappa p+3p^2}
 \ge\frac{p^2}{9(j+1)^2},
 \qquad 0\le p\le1.
 \label{revexp:eq:quadratic-degrading-lower}
\end{equation}
\end{corollary}

\begin{proof}
The case $p=0$ is immediate. Fix $p>0$ in either stated
regime and a candidate degrading channel $\mathcal D$.
Average it over rotations; channel covariance, convexity,
and unitary invariance of the diamond norm ensure that
this does not increase its error. Use the same covariant
Stinespring environment and projector $P_+$ as in
Lemma~\ref{revexp:prop:correlated-structure}.
The unused scalar environmental sector may be retained
at $p=1$. Write
\[
 \delta_{\mathcal D}
 =\tfrac12\|\mathcal N_{j,p}^c-
                 \mathcal D\circ\mathcal N_{j,p}\|_\diamond,
 \quad
 R=(\mathcal N_{j,p}^\dagger\circ\mathcal D^\dagger)(P_+)
        -(\mathcal N_{j,p}^{c})^\dagger(P_+).
\]
For every input state, the difference of the two channel
outputs is Hermitian and has trace zero. Testing the effect
$0\le P_+\le \mathbb{1}$ therefore gives
$\|R\|_\infty\le\delta_{\mathcal D}$, with no additional
factor of two. Covariance confines the Hermitian residual $R$ and
the positive operator $g=\mathcal D^\dagger(P_+)\succeq0$ to multipoles zero,
one, and two. At $j=1/2$ the rank-two subspace is absent.

Let $\Pi_\ell$ denote the linear projection map onto input operators
of multipole rank $\ell$. For normalized Haar measure,
Schur orthogonality gives
\[
 \Pi_\ell(X)
 =(2\ell+1)\int_{SU(2)}\overline{\chi_\ell(U)}
                   U_j XU_j^\dagger\,dU,
 \qquad
 \|\Pi_\ell\|_{\infty\to\infty}\le2\ell+1.
\]
Here $U_j$ is the spin-$j$ representation and
$\chi_\ell$ is the spin-$\ell$ character. The norm bound
follows from $\int|\chi_\ell|\le
(\int|\chi_\ell|^2)^{1/2}=1$. If $j=1/2$, the displayed
integral gives $\Pi_2=0$.
Set $\beta_1=1-p/\kappa$ and $\beta_2=1-3p/\kappa$;
both are positive in either stated regime. On the visible
multipoles the inverse of $\mathcal N_{j,p}^\dagger$ is the linear map
$\mathcal K_{j,p}=\Pi_0+\beta_1^{-1}\Pi_1+
\beta_2^{-1}\Pi_2$, so
\[
 \|\mathcal K_{j,p}(R)\|_\infty
 \le(1+3/\beta_1+5/\beta_2)\delta_{\mathcal D}.
\]
The forced exact-degrading witness in the preceding proof,
\[
 g_0=\frac{p}{2\kappa}
 \left(\frac{2\kappa}{3}\mathbb{1}-
       \frac{J_z^2-\kappa \mathbb{1}/3}{\beta_2}
       -\frac{J_z}{\beta_1}\right),
\]
obeys $g=g_0+\mathcal K_{j,p}(R)$. This formula and
Eq.~\eqref{revexp:eq:single-spin-degrading-obstruction}
remain valid at $j=1/2$, since $J_z^2-\kappa \mathbb{1}/3=0$.
Positivity of $g$ and the negative highest-weight
expectation of $g_0$ imply
\begin{equation}
 \delta_{\mathcal D}
 \ge
 \frac{\displaystyle\frac{p^2}{2\kappa^2}
       \left[j(2j-1)/\beta_2+j/\beta_1\right]}
      {1+3/\beta_1+5/\beta_2}
 =\frac{p^2(j^2-p)}{9\kappa^2-18\kappa p+3p^2}.
 \label{revexp:eq:quadratic-degrading-rational}
\end{equation}
The denominator is positive because it equals
$\kappa^2\beta_1\beta_2(1+3/\beta_1+5/\beta_2)$.
For every physical spin and $p\le1/8$, the numerator
before division in Eq.~\eqref{revexp:eq:quadratic-degrading-rational}
is at least $p^2/(j+1)^2$, since $\beta_1,\beta_2\le1$
and $j(2j-1)\ge0$. Moreover,
$\beta_1\ge5/6$ and $\beta_2\ge1/2$, giving
$1+3/\beta_1+5/\beta_2\le73/5<15$.
This proves the all-spin quadratic lower bound.
For $j\ge3/2$ and $p\le1$, the second inequality in
Eq.~\eqref{revexp:eq:quadratic-degrading-lower} reduces,
after multiplying positive denominators, to
$3(j^2-1)-p\ge0$.
Taking the infimum over $\mathcal D$ proves both claims.
Theorem~2 of Ref.~\cite{LoLeeHsieh2026LSV6} gives the
upper bound $(2+8/\kappa)p^2$ in the full diamond norm
for $p\le1/8$. Dividing by two completes
Eq.~\eqref{revexp:eq:quadratic-degrading-two-sided}.
\end{proof}

The lower bound concerns the optimum over all degrading
channels. The quadratic lower bound in
Ref.~\cite{LoLeeHsieh2026LSV6} concerns its specified
construction; its upper bound applies to the optimized error.
Lee and Hsieh subsequently determine the exact optimized
quadratic coefficient for every fixed-noise mixture
\cite[Theorem~2]{LeeHsieh2026UniversalQuadratic}. In the
half-diamond convention, their coefficient is
\[
 \left\|\sum_{a,b}[A_a,A_b]^\dagger[A_a,A_b]\right\|_\infty,
\]
where $\{A_a\}$ are Kraus operators of the fixed noise channel.
For $A_a=J_a/\sqrt\kappa$, the sum is $2\mathbb{1}/\kappa$.
Consequently their theorem already implies
\[
 \lim_{p\downarrow0}
 \frac{\delta_{\mathrm{deg}}(\mathcal N_{j,p})}{p^2}
 =\frac2\kappa
\]
for every fixed physical spin. The present finite-noise lower
bound complements that asymptotic formula with a short proof
from positivity and a three-multipole inverse estimate.
Its constants are not optimal. It leaves the sharp joint
finite-noise dependence on $p$ and $j$ open and does not
determine the quantum capacity at lower spins.

\begin{corollary}[Exact benefit of correlated error sectors]
\label{revexp:cor:sector-correlation}
In the certified correlated-spin regime,
\[
 Q(\mathcal C_{j,p}^{(r)})
 -Q(\mathcal N_{j,p}^{\otimes r})=(r-1)h_2(p).
\]
In particular, two carriers with $p=1/2$ and $j\ge367/2$
carry exactly one additional qubit per joint use compared with
independent dipole events having the same marginal probabilities.
\end{corollary}

\begin{proof}
The marginal channel at each site is $\mathcal N_{j,p}$, which
is in the certified all-noise range. Subtract its product
capacity from Corollary~\ref{revexp:thm:correlated-spins}.
The dimension and mean sector-multiplicity terms agree. The
entropy of the common Bernoulli event is $h_2(p)$, whereas the
entropy of $r$ independent events is $rh_2(p)$.
\end{proof}

More generally, whenever both a joint bounded-sector mixture and
the product of its marginals have been certified, this subtraction
gives the classical total correlation
$\sum_iH(\boldsymbol q_i)-H(\boldsymbol q)
=D(\boldsymbol q\Vert\bigotimes_i\boldsymbol q_i)$,
where $\boldsymbol q$ is the joint sector law and $\boldsymbol q_i$
are its marginal laws.
No general joint-sector threshold is required for the explicit
dipole result in Corollary~\ref{revexp:thm:correlated-spins}.
Correlation benefits and entropy-rate formulas already occur for
commuting memory noise \cite{PlenioVirmani2008Memory}. Here the
dipole errors are noncommuting and the corollary concerns finitely
many correlated carriers per memoryless use. It does not establish an entropy-rate
formula for a noncommuting channel with temporal memory.

\section{Receiver extensions and quantum error records}
\label{revexp:sec:extensions}

These closure results use data processing after a base capacity has
been certified. Quantum flags, including nonorthogonal flags, are
established constructions
\cite{FanizzaKianvashGiovannetti2020,KianvashFanizzaGiovannetti2022}.

\begin{lemma}[Stationary receiver extensions]
\label{revexp:thm:extension-closure}
Let $\tau>0$ be an input state whose tensor powers maximize coherent
information of the channel $\mathcal N:A\to B$ at every block length.
Let $F$ be an additional receiver system. If the channel
$\mathcal M:A\to BF$ satisfies $\Tr_F\circ\mathcal M=\mathcal N$ and
$\tau$ is stationary for $\Ic(\,\cdot\,,\mathcal M)$, then
\[
 Q^{(1)}(\mathcal M^{\otimes n})=n\Ic(\tau,\mathcal M),
 \qquad Q(\mathcal M)=\Ic(\tau,\mathcal M).
\]
In particular, an extension covariant under an irreducible input
representation inherits the product maximally mixed optimizer.
\end{lemma}
\begin{proof}
Let $\mathcal E$ and $\mathcal E_{\mathcal M}$ be complementary
channels of $\mathcal N$ and $\mathcal M$, respectively.
Stinespring uniqueness allows them to be chosen with
$\mathcal E_{\mathcal M}=\mathcal T\circ\mathcal E$, where
$\mathcal T$ is a channel: count $F$ as part of a dilation of
$\mathcal N$ and then trace it out. The stationary-deficit identity
for the base \cite{Das2026LocalAnalysis} and relative-entropy
data processing \cite{Watrous2018} give
\begin{align*}
 D(\mathcal M^{\otimes n}(\rho)\Vert\mathcal M(\tau)^{\otimes n})
 &\ge D(\mathcal N^{\otimes n}(\rho)\Vert\mathcal N(\tau)^{\otimes n})\\
 &\ge D(\mathcal E^{\otimes n}(\rho)\Vert\mathcal E(\tau)^{\otimes n})\\
 &\ge D(\mathcal E_{\mathcal M}^{\otimes n}(\rho)
                         \Vert\mathcal E_{\mathcal M}(\tau)^{\otimes n}).
\end{align*}
Stationarity for $\mathcal M$ now proves the result. Faithfulness
of $\tau$ puts every output inside the corresponding anchor support,
where the logarithms are taken. Under irreducible covariance, the
coherent-information derivative at the maximally mixed input is a
scalar operator, giving the required stationarity.
\end{proof}

The stationarity assumption is necessary for this conclusion.
The lemma does not assert degradability of the extension.

\subsection{Arbitrary mixed records and exact capacity}
Let $\mathcal N_a:A\to B$ be channels and let
$\boldsymbol q=(q_a)_a$ be an input-independent probability law.
Define $\mathcal N=\sum_aq_a\mathcal N_a$.
For density operators $\omega_a$ on a receiver record system $F$, set
\[
 \mathcal N_F(X)=\sum_aq_a\mathcal N_a(X)\otimes\omega_a,
 \quad\overline\omega=\sum_aq_a\omega_a,
 \quad\chi_F=S(\overline\omega)-\sum_aq_aS(\omega_a).
\]
The record is part of the channel output, not external communication.

\begin{lemma}[Information gained from a mixed record]
\label{revexp:lem:flag-gain}
For every input and block length,
\[
 0\le\Ic(\rho,\mathcal N_F^{\otimes n})
          -\Ic(\rho,\mathcal N^{\otimes n})\le n\chi_F.
\]
Consequently $Q(\mathcal N)\le Q(\mathcal N_F)\le Q(\mathcal N)+\chi_F$,
and $C(\mathcal N)\le C(\mathcal N_F)
\le\min\{\log_2\dim A,C(\mathcal N)+\chi_F\}$.
\end{lemma}
\begin{proof}
Purify the input on $R$ and adjoin the classical branch label $L$.
The resulting state has form
$\sum_aq_a|a\rangle\langle a|_L\otimes\theta^a_{RB}\otimes\omega_a$.
The conditional mutual-information identity and data processing
\cite{Watrous2018,Wilde2017} give the coherent-information gain
$I(R:F\mid B)\le I(RB:F)\le I(L:F)=\chi_F$; the last step uses
the preparation channel $L\to RB$. For $n$ uses the branch ensemble
on the record is a product ensemble even if the input is entangled,
so its Holevo information is $n\chi_F$. Optimize and regularize.
Replacing $R$ by a classical message proves the classical bound;
input dimension gives its remaining upper bound.
\end{proof}

\begin{proposition}[Exact capacity for every mixed record ensemble]
\label{revexp:thm:flags}
Suppose $\tau^{\otimes n}$ maximizes the base coherent information
for every $n$, all $\mathcal N_a(\tau)$ are identical, and the branch
reference--output states at a purification of $\tau$ have mutually
orthogonal supports. Then
\[
 Q^{(1)}(\mathcal N_F^{\otimes n})
 =n[\Ic(\tau,\mathcal N)+\chi_F],
 \qquad Q(\mathcal N_F)=\Ic(\tau,\mathcal N)+\chi_F,
\]
with optimizer $\tau^{\otimes n}$.
\end{proposition}
\begin{proof}
At the anchor $I(B:F)=0$, while orthogonal branch supports give
$I(RB:F)=I(L:F)=\chi_F$. The preceding upper bound is therefore
attained, and these properties persist at every product anchor.
\end{proof}

For distinct Weyl errors, the branches fix $\pi_d$ and have orthogonal
Choi vectors. Every certified base law thus gives
\begin{equation}
 Q(\mathcal N_F)=\log_2d-H(\boldsymbol q)+\chi_F=\log_2d-H(L\mid F),
 \label{revexp:eq:flagged-weyl-Q}
\end{equation}
where the conditional entropy is evaluated on
$\sum_aq_a|a\rangle\langle a|\otimes\omega_a$.
For completeness, define the canonical spin-sector channels used here.
On the spin-$j$ space, let $d=2j+1$ and choose Hilbert--Schmidt
orthonormal irreducible tensor operators $F_{\ell m}$, where
$0\le\ell\le2j$ and $-\ell\le m\le\ell$. Set
\[
 \mathcal T_{j,\ell}(X)=\frac{d}{2\ell+1}
        \sum_{m=-\ell}^{\ell}F_{\ell m}XF_{\ell m}^\dagger.
\]
Schur's lemma and the trace normalization show that this map is
trace preserving and unital. Its normalized Choi state is
$\Pi_\ell/(2\ell+1)$, where $\Pi_\ell$ projects onto the span of
the vectorized operators $F_{\ell m}$. These are the established
irreducibly $SU(2)$-covariant sector channels
\cite{CompAlNuwairan2014}; in particular,
$\mathcal T_{j,0}=\id$ and $\mathcal T_{j,1}=\Phi_j$.
Their Choi supports are mutually orthogonal. Hence every certified
sector mixture with record output satisfies
\[
 Q\!\left(\sum_{\ell=0}^{2j}q_\ell
                    \mathcal T_{j,\ell}\otimes\omega_\ell\right)
 =\log_2(2j+1)-H(L\mid F)
                     -\sum_{\ell=0}^{2j}q_\ell\log_2(2\ell+1),
\]
where the channel in the left-hand side maps $X$ to
$\sum_\ell q_\ell\mathcal T_{j,\ell}(X)\otimes\omega_\ell$, and
$L$ is the classical sector label.
The same saturation applies to correlated product sectors.
The flag construction and pure-flag entropy formula have prior art
\cite[Eq.~(43)]{KianvashFanizzaGiovannetti2022}; here the base
converse permits arbitrary mixed records without a degradability
assumption for the extension.

\subsection{Complementary postprocessing and capacity budgets}
Let $\mathcal E_0$ and $\mathcal E_F$ be complementary channels
of $\mathcal N$ and $\mathcal N_F$, respectively.
Choose Stinespring isometries $V_a:A\to BE$ for the branches,
using a common environment $E$, and purifications
$|\varphi_a\rangle_{FG}$ of $\omega_a$.
Here $G$ is an additional purifying system. A base dilation is
$\sum_a\sqrt{q_a}V_a\otimes|a\rangle_L$. The controlled isometry
$W:|\xi\rangle_E|a\rangle_L\mapsto
|\xi\rangle_E|a\rangle_L|\varphi_a\rangle_{FG}$ gives
\begin{equation}
 \mathcal E_F=\mathcal T_F\circ\mathcal E_0,
 \qquad\mathcal T_F(X)=\Tr_F[WXW^\dagger].
 \label{revexp:eq:flag-complement-processing}
\end{equation}
The map $\mathcal T_F$ is a channel from $EL$ to $ELG$.
Thus all unassisted capacities of the complement decrease under this
postprocessing.

\begin{corollary}[Capacity budgets for error records]
\label{revexp:cor:flag-budgets}
For the certified covariant Weyl and spin-sector families,
\begin{align}
 P(\mathcal N_F)-P(\mathcal N)
       +Q(\mathcal E_0)-Q(\mathcal E_F)&=\chi_F,
       \label{revexp:eq:private-flag-budget}\\
 C(\mathcal N_F)-C(\mathcal N)
       +C(\mathcal E_0)-C(\mathcal E_F)&=\chi_F.
       \label{revexp:eq:classical-flag-budget}
\end{align}
Every displayed capacity difference is nonnegative. In particular,
$P(\mathcal N_F)-Q(\mathcal N_F)\le P(\mathcal N)-Q(\mathcal N)$.
\end{corollary}
\begin{proof}
Apply the common covariant-pair identities from
Sec.~\ref{sec:ac-unassisted-relations} to the base and extension:
$P(\mathcal N)=Q(\mathcal N)+Q(\mathcal E_0)$ and
$C(\mathcal N)-C(\mathcal E_0)=Q(\mathcal N)$, and likewise for
$\mathcal N_F$. Subtract and use the exact gain $\chi_F$.
Discarding the record and Eq.~\eqref{revexp:eq:flag-complement-processing}
prove nonnegativity. The identities' established ingredients are
attributed in Lemma~\ref{prop:focused-covariant-capacities}
\cite{BhaleraoEtAl2026LowNoise,HircheLeditzky2023Complementarity,
MatsumotoShimonoWinter2004MSW,Holevo2007Complementary}.
\end{proof}
These budgets do not individually evaluate $C$ or $P$. If one record
ensemble is a common postprocessing of another, the same argument
uses the difference of their Holevo informations.

\subsection{Exact recovery as record discrimination}
The recovery optimization below reduces to minimum-error state
discrimination. We use its standard primal and dual semidefinite
programs \cite{Watrous2018}.
\begin{lemma}[Recovery of the complete flagged Weyl input]
\label{revexp:prop:flag-recovery}
For distinct Weyl errors and arbitrary mixed records, independently of
any capacity certificate,
\[
 r_{\mathrm{rec}}(\mathcal N_F)=1-P_{\mathrm{guess}},
 \qquad P_{\mathrm{guess}}=\max_{\{M_a\}}\sum_aq_a\Tr(M_a\omega_a).
\]
The maximum is over positive operators $M_a$ on $F$ satisfying
$\sum_a M_a=\mathbb{1}_F$. For independent uses,
$r_{\mathrm{rec}}(\mathcal N_F^{\otimes n})=1-P_{\mathrm{guess}}^n$,
including arbitrary joint recovery channels.
\end{lemma}
\begin{proof}
Let $\mathcal R:BF\to A$ be a recovery channel.
Weyl averaging cannot increase its recovery error. The averaged channel's
unnormalized Choi operator has Bell-sector decomposition
\[
 J_{\mathcal R}=d\sum_t|\Phi_t\rangle\langle\Phi_t|\otimes M_t^{\mathsf T},
 \quad M_t\ge0,\quad\sum_tM_t=\mathbb{1}_F,
 \quad|\Phi_t\rangle=(W_t^\dagger\otimes\mathbb{1})|\Omega_d\rangle.
\]
It therefore measures the record and applies the Weyl correction.
The corrected identity weight is $\sum_aq_a\Tr(M_a\omega_a)$.
Bell orthogonality and the triangle inequality make one minus this
weight the exact half-diamond error. For product ensembles, product
POVMs give one multiplicativity inequality. Tensoring dual feasible
operators $Y\ge q_a\omega_a$ gives the reverse inequality, since
tensor products preserve positive order and multiply $\Tr[Y]$.
\end{proof}

For the canonical spin-sector channels just defined, the corresponding
formula is
\[
 r_{\mathrm{rec}}\!\left(\sum_{\ell=0}^{2j}q_\ell
                    \mathcal T_{j,\ell}\otimes\omega_\ell\right)
 =1-\max_{\{M_\ell\}}\sum_{\ell=0}^{2j}
               \frac{q_\ell}{2\ell+1}\Tr(M_\ell\omega_\ell).
\]
The maximum is over POVMs on the record register $F$.
Indeed the recovery blocks are $\sum_\ell\Pi_\ell\otimes K_\ell$, with
$M_\ell=(2\ell+1)K_\ell^{\mathsf T}/d$ a POVM. Hilbert--Schmidt
orthogonality gives
$F_{\rm e}(\pi_d,\mathcal T_{j,t}\circ\mathcal T_{j,\ell})
=\delta_{t\ell}/(2\ell+1)$. Covariant Choi norm reduction and the same
positive dual prove the distance and tensor-power statements. The
arbitrary-product-sector version is detailed below.

\subsection{Optimal records of a prescribed dimension}
\begin{corollary}[Capacity optimization over a finite record]
\label{revexp:thm:optimal-flags}
For a certified Weyl base with $r_{\rm err}$ equally likely distinct
errors and a record dimension $1\le d_F\le r_{\rm err}$,
\begin{align}
 \max_{\{\omega_a\}}Q(\mathcal N_F)
 &=\log_2d-\log_2r_{\rm err}+\log_2d_F,
 \label{revexp:eq:optimal-quantum-flags}\\
 \max_{[\omega_a,\omega_b]=0}Q(\mathcal N_F)
 &=\log_2d-\log_2r_{\rm err}
        +H(n_1/r_{\rm err},\ldots,n_{d_F}/r_{\rm err}),
 \label{revexp:eq:optimal-classical-flags}
\end{align}
where $\sum_i n_i=r_{\rm err}$ and the integer group sizes differ
by at most one. Both optima attain the minimum recovery error
$1-d_F/r_{\rm err}$. The quantum optimum is strictly larger exactly
when $d_F$ does not divide $r_{\rm err}$.
\end{corollary}
\begin{proof}
The capacity objective obeys the standard Holevo dimension bound
$\chi_F\le\log_2d_F$ \cite{Watrous2018,Wilde2017}. The pure Fourier
frame
\[
 |\phi_a\rangle=d_F^{-1/2}\sum_{b=0}^{d_F-1}
 e^{2\pi iab/r_{\rm err}}|b\rangle\quad(0\le a<r_{\rm err})
\]
has average $\mathbb{1}/d_F$ and attains the bound. For commuting
records, $\chi_F$ is classical mutual information. Its convexity
in the stochastic encoding of a fixed input law
\cite{Watrous2018,Wilde2017} implies that its maximum occurs
at a deterministic assignment to $d_F$ symbols. Entropy is maximized
by balanced group sizes: moving a label from a group at least two
larger to the smaller one increases entropy.

For every record $P_{\rm guess}\le d_F/r_{\rm err}$, since
$\omega_a\le\mathbb{1}$ and $\sum_a\Tr[M_a]=d_F$. The Fourier
POVM $M_a=(d_F/r_{\rm err})|\phi_a\rangle\langle\phi_a|$ attains
it. A balanced classical assignment attains it by guessing one
error in each occupied bin. Finally, the balanced probabilities are
uniform precisely when $d_F$ divides $r_{\rm err}$.
\end{proof}

For the uniform three-error support $\{\mathbb{1},U,Z\}$, certified
for $d\ge128$, a qubit record gives
$Q_{\rm quantum}=\log_2d-\log_2 3+1$ and
$Q_{\rm classical}=\log_2d-2/3$. Pure trine records and a balanced
classical bit attain these values, with the same recovery error
$1/3$ and capacity difference $5/3-\log_2 3$.
Both attaining channels are degradable. For the quantum record,
put $\zeta=e^{2\pi i/d}$ and use the columns of
\[
 B=\frac1{\sqrt2}\begin{pmatrix}-1&0&1\\0&\zeta&-\zeta\\1&-1&0\end{pmatrix}.
\]
Their Gram matrix is that of a rank-two trine. They obey
$B_{ab}W_aW_b=B_{ba}W_bW_a$ for $W_0=\mathbb{1},W_1=U,W_2=Z$;
the only nontrivial check is $B_{12}=\zeta B_{21}$ when
$UZ=\zeta^{-1}ZU$. This is the prior flag criterion
\cite[Proposition~3.1, Eq.~(10)]{KianvashFanizzaGiovannetti2022}.
The classical flag separates a unitary branch and a two-unitary
dephasing branch. Thus the example illustrates record optimization,
not a new nondegradable attaining mechanism.

\subsection{Growing supports with fixed-dimensional records}
For the uniform $k\times k$ box under $d^2\ge2^{28}k^9$, arbitrary
records of fixed dimension $d_F$ satisfy
\[
 Q(\mathcal N_F)=\log_2d-2\log_2k+\chi_F,
 \qquad r_{\rm rec}(\mathcal N_F)\ge1-d_F/k^2.
\]
Use the retained complementary approximation with half-diamond error
$\delta_E=\sqrt{106}\,k/\sqrt d$ and output dimension $d_E=k^2$.
It gives $Q(\mathcal E_0)\le4\delta_E\log_2d_E+2g(\delta_E)$,
where $g(x)=(1+x)h_2(x/(1+x))$. A separate private-capacity bound is
\begin{equation}
 P(\mathcal E_0)\le8\delta_E\log_2d_E+4g(\delta_E).
 \label{eq:new-record-private-continuity}
\end{equation}
To justify the latter constant, telescope one channel use at a time.
Two applications of conditional-entropy continuity bound a coherent
information change per use by $4\delta_E\log_2d_E+2g(\delta_E)$.
Private information is coherent information of the average input
minus its ensemble average, giving twice that bound. Optimize and
regularize; the EB comparison has zero private capacity
\cite{LeungSmith2009,Winter2016}. This does not infer private-capacity
smallness from a quantum-capacity estimate.

For $k=s^2$, $d=2^{14}s^9+1$, the stronger error estimate is
$O(s^{-5/2})$, while the retained classical deficit is $o(1)$.
Thus, uniformly over records of fixed dimension,
\begin{align*}
 Q(\mathcal N_F)&=\log_2d-4\log_2s+\chi_F,&
 P(\mathcal N_F)&=Q(\mathcal N_F)+o(1),\\
 C(\mathcal N_F)&=\log_2d-o(1),&
 C(\mathcal N_F)-P(\mathcal N_F)&=4\log_2s-\chi_F+o(1).
\end{align*}
Quantum and private relative rates tend to $5/9$, the classical
relative rate and recovery error tend to one. No universal strict
private excess is asserted for arbitrary records: perfectly
informative records can remove complementary quantum capacity.

\subsection{Full-rank mixed records and nondegradable open families}
\begin{corollary}[Full-rank quantum records]
\label{revexp:cor:fullrank-flags}
Let $\boldsymbol q^\epsilon=(q_a^\epsilon)_a$ be the full-support
error law of a uniform-box Weyl center from
Proposition~\ref{thm:article-growing-fullrank}, and attach an arbitrary
positive-definite state $\omega_a$ of fixed dimension $d_F$ to each
error. Then
\[
 Q(\mathcal N_F)=\log_2d-H(\boldsymbol q^\epsilon)+\chi_F<P(\mathcal N_F),
\]
the channel is neither degradable nor conjugate degradable, and
\[
 0<Q^{(1)}(\mathcal E_F)\le Q(\mathcal E_F)\le Q(\mathcal E_0),
 \quad P(\mathcal E_F)\le P(\mathcal E_0),
 \quad r_{\rm rec}(\mathcal N_F)\ge1-d_F\max_aq_a^\epsilon\ge1-d_F/k^2.
\]
Each center has a relative-open neighborhood in the full
fixed-dimensional CPTP affine space with exact single-letter capacity
and a faithful analytic optimizer.
\end{corollary}
\begin{proof}
Its Choi operator
$J_{\mathcal N_F}=d\sum_aq_a^\epsilon|\Phi_a\rangle\langle\Phi_a|
\otimes\omega_a$ is positive definite, of rank $d^2d_F$.
Every pure input has a positive-definite receiver output of rank
$dd_F$ and complementary output of the same rank; the complementary
anchor has rank $d^2d_F$. Mixing that input with $\pi_d$ therefore
creates a positive $t\log_2(1/t)$ complementary entropy term while
receiver entropy is differentiable. Hence $Q^{(1)}(\mathcal E_F)>0$,
and the covariant-pair identity gives $P>Q$.

A degrading map applied to a positive-definite pure-input receiver
output would have image support of dimension $dd_F$. The image of
every other positive input is contained in that support, because
the support of a positive map on a faithful state equals its support
on the identity. This contradicts the larger complementary anchor
rank. Transposition preserves rank, excluding conjugate degradation
as well. Postprocessing proves the complementary capacity bounds.
The recovery estimate follows from $\omega_a\le\mathbb{1}_F$ and
$\sum_a\Tr[M_a]=d_F$.

For openness, lift the strict base POVM to $E_z\otimes\mathbb{1}_F$.
Put $\mathcal L_F(Y)=\Tr_F[Y]$ and
$\mathcal J_F(X)=X\otimes\mathbb{1}_F/\sqrt{d_F}$. The first is a
channel; the second is a Hilbert--Schmidt isometry, not generally a
channel. Let $\mathcal A_B$ and $\mathcal A_F$ denote the base and
lifted receiver-frame maps, respectively. They obey
\[
 \mathcal A_F=\mathcal L_F^\dagger\circ\mathcal A_B\circ\mathcal L_F
 =d_F(\mathcal J_F\circ\mathcal A_B\circ\mathcal J_F^\dagger),
 \qquad
 (\mathcal A_F^{1/2}\circ\mathcal J_F)(X)
 =\mathcal A_B^{1/2}(X)\otimes\mathbb{1}_F.
\]
An orthonormal basis of this image, completed in the fixed kernel
$\ker\mathcal L_F$, gives exactly the base Gram variance, since
$\Gamma_{\mathcal N_F}(Y\otimes\mathbb{1}_F)=\Gamma_{\mathcal N}(Y)$.
Complementary postprocessing decreases the environmental geometric
form by sandwiched order-two data processing and expansion at its
faithful anchor. Thus the strict input-direction gap survives.
The nonzero frame part varies analytically, full Choi rank supplies
analytic Kraus operators, and the receiver marginal is injective.
The same strict comparison makes the coherent-information Hessian
negative definite. The implicit-function argument of
Lemma~\ref{thm:revcore-open} gives the moving faithful optimizer
and open neighborhood in output dimension $dd_F$. Its radius may
depend on the center and all record states.
\end{proof}

For full-support growing centers the output dimension of the base
complement is $d_E=d^2$, and the retained approximation has error
$\delta_E=\sqrt{106}\,k/\sqrt d+\sqrt\epsilon$. Whenever
$\delta_E\log_2 d\to0$, Eq.~\eqref{eq:new-record-private-continuity}
and its quantum counterpart separately give
$P(\mathcal E_0),Q(\mathcal E_0)\to0$. They therefore also vanish
for $\mathcal E_F$. If $C(\mathcal N)=\log_2d-o(1)$, the budgets imply
\[
 P(\mathcal N_F)-P(\mathcal N)=\chi_F+o(1),\quad
 C(\mathcal N_F)-C(\mathcal N)=o(1),\quad
 C(\mathcal E_0)-C(\mathcal E_F)=\chi_F+o(1).
\]
These statements are uniform over fixed-dimensional records when the
base bounds are uniform.

For an explicit faithful noncommuting qubit record, assume $3\mid k$
and partition the box into three equal classes. To class $i$ attach
$\omega_i=(\mathbb{1}+v\boldsymbol n_i\cdot\boldsymbol\sigma)/2$,
where the scalar $v\in(0,1)$ is the Bloch-vector length,
$\boldsymbol n_i=(\cos(2\pi i/3),\sin(2\pi i/3),0)$, and
$\boldsymbol\sigma$ is the Pauli vector. Attach $\mathbb{1}/2$ off
the box. The average is $\mathbb{1}/2$ and
\[
 \chi_F=\left(1-\epsilon+\frac{\epsilon k^2}{d^2}\right)
            \left[1-h_2\!\left(\frac{1+v}{2}\right)\right].
\]
With $q_{\rm in}=(1-\epsilon)/k^2+\epsilon/d^2$, the recovery is exactly
\begin{equation}
 r_{\rm rec}(\mathcal N_F)=1-(1+v)q_{\rm in},\qquad
 r_{\rm rec}(\mathcal N_F^{\otimes n})=1-[(1+v)q_{\rm in}]^n.
 \label{revexp:eq:mixed-trine-recovery}
\end{equation}
Indeed $Y=(1+v)q_{\rm in}\mathbb{1}/2$ dominates every
$q_a^\epsilon\omega_a$. A matching POVM chooses one error $a_i$ per class
and sets $M_{a_i}=(2/3)\Pi_i$, where
$\Pi_i=(\mathbb{1}+\boldsymbol n_i\cdot\boldsymbol\sigma)/2$;
all other effects vanish. These three effects sum to the identity.
The product primal and dual prove the block formula. Along a growing
sequence with $3\mid k$, this actual qubit record has nonvanishing
Holevo information, full Choi rank, and recovery error tending to one.

\begin{corollary}[Quantum records of arbitrary correlated spin patterns]
\label{cor:new-flagged-arbitrary-patterns}
Let $r\ge1$ be the number of carriers, let
$\boldsymbol j=(j_1,\ldots,j_r)$ consist of physical spins $j_i\ge1/2$,
and let $\boldsymbol q=(q_{\boldsymbol s})_{\boldsymbol s\in\{0,1\}^r}$
be a probability law. The unflagged channel is
$\mathcal N_{\boldsymbol j,\boldsymbol q}
=\sum_{\boldsymbol s} q_{\boldsymbol s}\bigotimes_{i=1}^r\Phi_{j_i}^{[s_i]}$,
with $d_i=2j_i+1$ and $D=\prod_i d_i$. Suppose the product maximally mixed input is
optimal for $\mathcal N_{\boldsymbol j,\boldsymbol q}$ at every block length, as in the
arbitrary-pattern capacity theorem. For any finite-dimensional
mixed states $\omega_{\boldsymbol s}$ on a receiver record $F$, define
\[
 \mathcal N_{\boldsymbol j,\boldsymbol q,F}(X)=
 \sum_{\boldsymbol s} q_{\boldsymbol s}\left(\bigotimes_i\Phi_{j_i}^{[s_i]}\right)(X)
                    \otimes\omega_{\boldsymbol s},
 \qquad
 \Omega_{SF}=\sum_{\boldsymbol s} q_{\boldsymbol s}|\boldsymbol s\rangle\langle\boldsymbol s|\otimes\omega_{\boldsymbol s}.
\]
Here $S$ is the classical pattern register with basis
$\{|\boldsymbol s\rangle\}_{\boldsymbol s\in\{0,1\}^r}$,
and $|\boldsymbol s|=\sum_i s_i$ is the number of active carriers.
Then
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q,F})
 =\log_2D-H(S\mid F)_\Omega
                -\sum_{\boldsymbol s} q_{\boldsymbol s}|\boldsymbol s|\log_2 3,
 \label{eq:new-flagged-pattern-capacity}
\end{equation}
and the maximally mixed input remains optimal at every block length.
No orthogonality, purity, commutativity, or degradability condition
is imposed on the record states.

Independently of the capacity hypothesis, the whole-input recovery
error is
\begin{equation}
 r_{\rm rec}(\mathcal N_{\boldsymbol j,\boldsymbol q,F})
 =1-\max_{\{M_{\boldsymbol s}\}}\sum_{\boldsymbol s}\frac{q_{\boldsymbol s}}{3^{|\boldsymbol s|}}
                                      \Tr(M_{\boldsymbol s}\omega_{\boldsymbol s}),
 \label{eq:new-flagged-pattern-recovery}
\end{equation}
where the maximum is over POVMs on $F$. The maximum success term
is multiplicative for independent uses, including arbitrary joint
recovery channels.
\end{corollary}
\begin{proof}
Every pattern branch maps $\mathbb{1}_D/D$ to itself. Its normalized
Choi state is a tensor product of the orthogonal scalar and vector
projectors, with rank $3^{|\boldsymbol s|}$. Distinct patterns therefore have
orthogonal reference--receiver supports. Proposition~\ref{revexp:thm:flags}
gives a capacity gain
$S(\sum_{\boldsymbol s} q_{\boldsymbol s}\omega_{\boldsymbol s})-\sum_{\boldsymbol s} q_{\boldsymbol s}S(\omega_{\boldsymbol s})$, which changes
$H(S)$ to $H(S\mid F)$ in the exact unflagged formula.

For recovery, average over independent rotations of the $r$ carriers.
This does not increase the diamond error. To track the normalization,
let $t_i\in\{0,1,\ldots,2j_i\}$ index a local operator multipole,
write $\boldsymbol t=(t_1,\ldots,t_r)$ and
$h_{\boldsymbol t}=\prod_i(2t_i+1)$, and let $\Pi_{\boldsymbol t}$ be its product Choi
projector. The representation is multiplicity free before adjoining
the record, and $\Tr_A[\Pi_{\boldsymbol t}]=(h_{\boldsymbol t}/D)\mathbb{1}_B$.
For a recovery channel $\mathcal R:BF\to A$, let $B'$ and $F'$
be the Choi copies of its input systems $B$ and $F$.
After reordering the record factor, every covariant recovery has
unnormalized Choi operator
\[
 J_{\mathcal R}=\sum_{\boldsymbol t}\Pi_{\boldsymbol t}^{B'A}\otimes K_{\boldsymbol t}^{F'},
 \qquad K_{\boldsymbol t}\ge0,\qquad
 \sum_{\boldsymbol t}\frac{h_{\boldsymbol t}}{D}K_{\boldsymbol t}=\mathbb{1}_{F'}.
\]
Thus $M_{\boldsymbol t}=(h_{\boldsymbol t}/D)K_{\boldsymbol t}^{\mathsf T}$ form a POVM. Equivalently,
the recovery measures this POVM and, conditional on $\boldsymbol t$, applies
the channel $\mathcal T_{\boldsymbol t}$ with normalized Choi state $\Pi_{\boldsymbol t}/h_{\boldsymbol t}$.
The transpose is in the flag basis used to define the Choi operator.

For completeness, choose a Hilbert--Schmidt orthonormal tensor-operator
basis $T_{\boldsymbol t,\mu}$ of each multipole space. Its adjoints span the same
space. The Kraus operators of $\mathcal T_{\boldsymbol t}$ can be taken as
$\sqrt{D/h_{\boldsymbol t}}\,T_{\boldsymbol t,\mu}$, so orthogonality gives
\[
 F_{\rm e}(\mathbb{1}_D/D,\mathcal T_{\boldsymbol t}\circ\mathcal T_{\boldsymbol s})
 =\frac1{h_{\boldsymbol t}h_{\boldsymbol s}}\sum_{\mu,\nu}
             |\Tr(T_{\boldsymbol t,\mu}T_{\boldsymbol s,\nu})|^2
 =\frac{\delta_{\boldsymbol t\boldsymbol s}}{h_{\boldsymbol s}}.
\]
For a binary error pattern $\boldsymbol s$, $h_{\boldsymbol s}=3^{|\boldsymbol s|}$.
The corrected entanglement fidelity is
\[
 F_{\rm e}(\mathbb{1}_D/D,\mathcal R\circ\mathcal N_{\boldsymbol j,\boldsymbol q,F})
 =\sum_{\boldsymbol s}\frac{q_{\boldsymbol s}}{3^{|\boldsymbol s|}}\Tr(M_{\boldsymbol s}\omega_{\boldsymbol s}).
\]
Recovery outcomes outside
the active binary patterns contribute zero and can be absorbed into
an active outcome without decreasing this value. Conversely, every
POVM on the active patterns defines the described CPTP recovery.
The corrected channel is covariant. Its normalized Choi state has
the maximally entangled identity sector as a one-dimensional block
of weight $F_{\rm e}$. Its half trace distance from the identity
Choi state is therefore $1-F_{\rm e}$, and the covariant
diamond-norm identity gives the same channel distance. This proves
Eq.~\eqref{eq:new-flagged-pattern-recovery}.

For independent uses, product POVMs give one multiplicativity
inequality. The dual problem minimizes $\Tr[Y]$ subject to
$Y\ge q_{\boldsymbol s}\omega_{\boldsymbol s}/3^{|\boldsymbol s|}$ for every $\boldsymbol s$. Tensor products of
positive feasible dual operators are feasible for the product
problem, giving the reverse inequality.
\end{proof}

An independent dual certificate also bounds arbitrary recoveries
before averaging. With the input-first Choi convention, the
entanglement-fidelity objective operator for recovery is
\[
 C_{\mathcal N}=D^{-2}\sum_\alpha
             |K_\alpha^\dagger\rangle\!\rangle
             \langle\!\langle K_\alpha^\dagger|,
\]
where $K_\alpha$ are Kraus operators of $\mathcal N_{\boldsymbol j,\boldsymbol q,F}$.
Here $|X\rangle\!\rangle=\sum_i|i\rangle\otimes X|i\rangle$.
Its blocks are $D^{-1}\Pi_{\boldsymbol s}\otimes(q_{\boldsymbol s}\omega_{\boldsymbol s}^{\mathsf T}/h_{\boldsymbol s})$.
Any feasible guessing dual $Y$ therefore gives the recovery dual
operator $\mathbb{1}_B\otimes Y^{\mathsf T}/D$, with the same
objective $\Tr[Y]$: after the fixed tensor reordering,
$[(\mathbb{1}_B\otimes Y^{\mathsf T})/D]\otimes\mathbb{1}_A
\ge C_{\mathcal N}$. This confirms that joint processing of the carrier
and record cannot improve the recovery value.

With compatible dilations, the new complement is a postprocessing
of the unflagged complement. The exact classical and private
capacity budgets in Corollary~\ref{revexp:cor:flag-budgets} therefore
apply with the pattern record's Holevo information. The exact
distance and max-relative formulas for the unflagged complement
are not asserted for this postprocessed complementary channel.

\section{Exact geometry of spin environments}
\label{sec:supp-environment}

One support functional supplies the distance, max-relative, and
fixed-probe results below. We first establish the covariance reduction
and pure-spin support certificate, then evaluate the functional for
arbitrary scalar--vector pattern laws. The one-use formulas, product
formulas, and block-length estimates follow as consequences. One-use
PPT and EB statements include $j=1$; tensor and Rains statements require
every spin to be at least $3/2$.

\subsection{Choi multiplicities and covariance}
\label{sec:ac-complement-geometry}

This section uses normalized Choi states. For a channel
\(\mathcal T:\mathcal L(\mathbb C^d)\to\mathcal L(\mathcal H)\), write
\[
 \omega_{\mathcal T}
 =(\id_R\otimes\mathcal T)
   (|\Omega_d\rangle\langle\Omega_d|),\qquad
 |\Omega_d\rangle=d^{-1/2}\sum_{a=1}^d|a\rangle_R|a\rangle_A.
\]
The spin matrices are denoted by \(J_x,J_y,J_z\); the symbol
\(\omega_{\mathcal T}\), rather than \(J\), is used for Choi states.
Let \(j\ge1\) be an integer or half-integer, \(d=2j+1\), and
\[
 \Phi_j(X)=\frac1{j(j+1)}\sum_{a=x,y,z}J_aXJ_a,\qquad
 \mathcal N_{j,p}=(1-p)\id+p\Phi_j,\qquad
 \mathcal E_{j,p}=\mathcal N_{j,p}^{c}.
\]
The environment is embedded in
\(\mathcal H_E=\mathbb C|0\rangle\oplus\mathbb C^3\), including
the endpoints where one summand is inactive. Its representation
is spin zero plus spin one.

\subsubsection{The two-dimensional multiplicity space}

After a fixed local change of reference basis, the Choi state is
\[
 \omega_{\mathcal E_{j,p}}=\frac{\Pi(p)}{d}.
\]
Indeed, if $K_a$ are the canonical Kraus operators of
$\mathcal N_{j,p}$, then
$\widetilde V=\sum_a K_a^{\mathsf T}\otimes|a\rangle$ is an isometry
by unitality, and $\omega_{\mathcal E_{j,p}}=
\widetilde V\widetilde V^\dagger/d$ before that basis change.
Here \(\Pi(p)\) has rank \(d\) and occupies one linear combination
of the two spin-\(j\) subrepresentations in
\(\mathcal H_j\otimes(\mathcal H_0\oplus\mathcal H_1)\).
Let \(T_j:\mathcal H_j\otimes\mathbb C^2\to
\mathcal H_j\otimes(\mathcal H_0\oplus\mathcal H_1)\)
be an isometry onto the two spin-\(j\) copies, and define
\[
 a(p)=\begin{pmatrix}\sqrt{1-p}\\ \sqrt p\end{pmatrix},
 \qquad
 \vartheta_j=\frac{j}{j+1},\qquad
 D_j=\begin{pmatrix}1&0\\0&\vartheta_j\end{pmatrix}.
\]
The phase of the second multiplicity vector is chosen so that
\begin{equation}
 \Pi(p)=T_j\bigl(\mathbb{1}_d\otimes a(p)a(p)^\dagger\bigr)T_j^\dagger.
 \label{eq:ac-support-multiplicity}
\end{equation}
For a projector \(\Pi\) on a bipartite space, define
\[
 g(\Pi)=\max_{\|u\|=\|v\|=1}\langle u,v|\Pi|u,v\rangle.
\]
Write $\nu_\infty(\mathcal T)=\max_\rho\|\mathcal T(\rho)\|_\infty$.
The established one-use maximum output norm of the LS channel
\cite{FilippovKuzhamuratova2019LS} implies
\begin{equation}
 g(\Pi(p))=1-\frac{p}{j+1}
        =a(p)^\dagger D_j a(p),\qquad 0\le p\le1.
 \label{eq:ac-product-overlap}
\end{equation}
For completeness, the Stinespring-support identity
\(g(VV^\dagger)=\max_\rho\|\Tr_E(V\rho V^\dagger)\|_\infty\)
follows by maximizing
\(|\langle u,v|V\psi\rangle|^2\) in the two possible orders.
The transpose-Kraus channel of \(\mathcal N_{j,p}\) is the same
channel: \(J_x^{\mathsf T}=J_x\), \(J_y^{\mathsf T}=-J_y\), and
\(J_z^{\mathsf T}=J_z\). Thus the support of its complementary
Choi state is the required Stinespring support.
Finally, convexity of the operator norm gives
\[
 \nu_\infty(\mathcal N_{j,p})
 \le(1-p)+p\,\nu_\infty(\Phi_j)
 =1-\frac p{j+1}.
\]
A highest-weight input attains equality, since its output has
eigenvalues \(1-p/(j+1)\) and \(p/(j+1)\).

\begin{lemma}[A separable orbit in the multiplicity space]
\label{lem:ac-separable-orbit}
Let \(\Pi_+\) denote the total-spin-\(j+1\) projector, of rank \(d+2\).
For \(0\le r\le1\), define
\[
 b(r)=\begin{pmatrix}\sqrt{1-r}\\\sqrt{\vartheta_j r}\end{pmatrix}
\]
and
\begin{equation}
 \sigma(r)=
 T_j\left(\frac{\mathbb{1}_d}{d}\otimes b(r)b(r)^\dagger\right)T_j^\dagger
 +\frac{r}{j+1}\frac{\Pi_+}{d+2}.
 \label{eq:ac-separable-orbit}
\end{equation}
Then \(\sigma(r)\) is the normalized Choi state of an
entanglement-breaking, covariant channel.
\end{lemma}

\begin{proof}
Apply the standard group-twirling construction
\cite{VollbrechtWerner2001Symmetry} to the product vector
\[
 |j,-j\rangle\otimes
 \bigl(\sqrt{1-r}|0\rangle+\sqrt r\,|1,0\rangle\bigr)
\]
under the joint rotation representation. The vector
\(|j,-j\rangle|1,0\rangle\) has squared Clebsch--Gordan
coefficients \(j/(j+1)\) and \(1/(j+1)\) in total spins
\(j\) and \(j+1\), respectively. There is no total-spin-\(j-1\)
component because the magnetic quantum number is \(-j\).
Schur orthogonality therefore gives
\eqref{eq:ac-separable-orbit}, with the same fixed multiplicity
phase as in \eqref{eq:ac-support-multiplicity}.
The twirled state is separable. Its reference marginal is \(\mathbb{1}_d/d\),
because the reference representation is irreducible.
It is consequently the Choi state of a trace-preserving
entanglement-breaking channel.
\end{proof}

The representation-theoretic description of these channels is established
\cite{CompAlNuwairan2014}; the calculations below evaluate the
resource optimizations for the scalar--vector multiplicity coherence.

\subsubsection{A covariance lemma for the diamond norm}

The following standard reduction applies the diamond-norm semidefinite
program to an irreducible covariance representation
\cite{Watrous2009CompletelyBounded}.

\begin{lemma}[Choi evaluation of a covariant Hermiticity-preserving map]
\label{lem:ac-covariant-diamond}
Let \(\Delta\) be Hermiticity-preserving and covariant under an
irreducible input representation. Its normalized Choi operator
is denoted by \(\omega_\Delta\), without an assumption of positivity.
Then
\[
 \|\Delta\|_\diamond=\|\omega_\Delta\|_1.
\]
\end{lemma}

\begin{proof}
The maximally entangled input gives the lower bound.
Let \(J_\Delta=d\omega_\Delta\) be the unnormalized Choi operator.
The Hermiticity-preserving diamond-norm semidefinite program gives
\[
 \|\Delta\|_\diamond
 \le\|\Tr_{\rm out}[|J_\Delta|]\|_\infty;
\]
indeed \(|J_\Delta|\ge\pm J_\Delta\) is dual feasible
\cite{Watrous2009CompletelyBounded}.
Covariance implies that \(|J_\Delta|\) is invariant under the
Choi representation. Its partial trace therefore commutes with
the irreducible conjugate input representation and is scalar.
Its value is
\[
 \Tr_{\rm out}[|J_\Delta|]
 =\frac{\Tr[|J_\Delta|]}{d}\mathbb{1}_d.
\]
The upper bound is consequently \(\|\omega_\Delta\|_1\).
\end{proof}

\subsection{Spin support certificates}

Throughout this section, $\Gamma$ is partial transpose on the reference.
The support optimization of Wang--Duan \cite{NewWangDuan2017Rains} is
\[
 \beta(\Pi)=\max_{\substack{Y\ge0\\\|Y^\Gamma\|_1\le1}}
                    \Tr(\Pi Y)
          =\min_{Z^\Gamma\ge \Pi}\|Z\|_\infty.
\]
It obeys \(\beta(\Pi\otimes \Xi)=\beta(\Pi)\beta(\Xi)\).
The displayed primal and dual have strictly feasible points,
so finite-dimensional semidefinite strong duality applies.
The lower bound follows by tensoring primal feasible points;
the upper bound follows by tensoring dual feasible points,
since \(Z^\Gamma\ge \Pi\ge0\) and \(W^\Gamma\ge \Xi\ge0\)
imply \(Z^\Gamma\otimes W^\Gamma\ge \Pi\otimes \Xi\).
Since \(g(\Pi)\le\beta(\Pi)\), equality \(g(\Pi)=\beta(\Pi)\)
for each factor implies multiplicativity of \(g\).

The LS calculation can be proved without a Wigner-\(6j\) table.
On \(\mathcal H_j\otimes\mathcal H_1\), let
\[
 X_{\rm spin}=\sum_{a=x,y,z}J_a\otimes S_a,
\]
where \(S_a\) are the spin-one generators. Its eigenvalues in
total spins \(j-1,j,j+1\) are \(-(j+1),-1,j\).
The relevant projectors are
\[
 \Pi_-=\frac{(X_{\rm spin}+\mathbb{1})(X_{\rm spin}-j\mathbb{1})}{j(2j+1)},
 \qquad
 \Pi_j=\frac{j(j+1)\mathbb{1}-X_{\rm spin}-X_{\rm spin}^2}{j(j+1)}.
\]
Partial transpose on the reference followed by the spin
time-reversal unitary is denoted by \(\Theta\)
\cite{Breuer2005Rotational}. The angular
momentum commutators give
\[
 \Theta(X_{\rm spin})=-X_{\rm spin},\qquad
 \Theta(X_{\rm spin}^2)=X_{\rm spin}^2+X_{\rm spin}.
\]
Replacing partial transpose by partial time reversal in the
dual is equivalent to a local-unitary change of its dual
variable and preserves the operator norm.
For \(j\ge1\), take
\[
 Z=\frac{j}{j+1}
       \left[\mathbb{1}-\frac{2j+1}{2j-1}\Pi_-\right].
\]
Its eigenvalues are
\(-2j/[(j+1)(2j-1)]\), \(j/(j+1)\), and \(j/(j+1)\);
its norm is \(j/(j+1)\) when \(j\ge3/2\).
The eigenvalues of \(\Theta(Z)\) are
\[
 \frac{j}{j+1}\left(1-\frac1{j(2j-1)}\right),
 \quad 1,\quad 0.
\]
They prove \(\Theta(Z)\ge \Pi_j\). A coherent product vector
attains overlap \(j/(j+1)\), giving, for \(j\ge3/2\),
\[
 g(\Pi_j)=\beta(\Pi_j)=\frac{j}{j+1}.
\]
This is the explicit family-level certificate; the SDP and its
tensorization are prior tools.

For a support projector $P$, let $g_{\rm PPT}(P)$ be its largest
expectation over normalized PPT states. Recall that $g(P)$ is the
corresponding separable optimum, while $\beta(P)$ optimizes over the
Rains set $\{Y\ge0:\|Y^\Gamma\|_1\le1\}$.

\begin{lemma}[The same support bound for PPT alternatives]
\label{lem:verified-ppt-support}
For every physical $j\ge1$ and $0\le p\le1$,
\[
 g_{\rm PPT}(\Pi(p))=g(\Pi(p))=1-\frac{p}{j+1}.
\]
If $j\ge3/2$, then also
\[
 \beta(\Pi(p))=1-\frac{p}{j+1}.
\]
Consequently, for heterogeneous factors $j_k\ge3/2$,
\[
 \beta\!\left(\bigotimes_k\Pi_{j_k}(p_k)\right)
 =g_{\rm PPT}\!\left(\bigotimes_k\Pi_{j_k}(p_k)\right)
 =g\!\left(\bigotimes_k\Pi_{j_k}(p_k)\right)
 =\prod_k\left(1-\frac{p_k}{j_k+1}\right).
\]
\end{lemma}

\begin{proof}
Put $\vartheta=j/(j+1)$. The angular-momentum calculation above
also gives $Z\le\vartheta\mathbb{1}$ for every $j\ge1$. Hence a
PPT operator $Y$ in the vector sector obeys
$\Tr[\Pi_jY]\le\Tr[Z\Theta(Y)]\le\vartheta\Tr[Y]$.
For $j\ge3/2$, the stronger bound $\|Z\|_\infty=\vartheta$ gives
$\Tr(\Pi_jY)\le\vartheta\|Y^\Gamma\|_1$ for every positive $Y$.
This distinguishes the one-use PPT extension at $j=1$ from the
Rains certificate needed for tensor products.

Now retain the scalar environmental sector. For a positive operator
$Y$, let $Y_{00}$ and $Y_{11}$ be its scalar and vector diagonal
blocks, put $t=\Tr[Y_{00}]$, and put
$z=\Tr(\Pi_jY_{11})$. The off-diagonal term in
$\Tr(\Pi(p)Y)$ has absolute value at most
$\sqrt{tz}$, by the Cauchy--Schwarz inequality for a positive
two-by-two block operator. Therefore
\[
 \Tr(\Pi(p)Y)
 \le\left(\sqrt{(1-p)t}+\sqrt{pz}\right)^2.
\]
For a normalized PPT operator, the vector-sector bound gives
$z\le\vartheta(1-t)$, so the right side is at most
$1-p+p\vartheta=: \alpha$. The separable orbit with
$r=\vartheta p/\alpha$ has multiplicity vector $D_ja(p)/\sqrt\alpha$
and attains this value.

For a Rains-feasible operator, instead set
$u=\|Y_{11}^\Gamma\|_1$. Local pinching of $Y^\Gamma$ onto the
scalar and vector sectors is trace-norm contractive, so $t+u\le1$.
The pure-sector Rains bound gives $z\le\vartheta u$ and hence
\[
 \left(\sqrt{(1-p)t}+\sqrt{p\vartheta u}\right)^2
 \le(1-p+p\vartheta)(t+u)
 \le1-p+p\vartheta.
\]
The same separable orbit attains equality. Finally, $\beta$ is
multiplicative: tensor products preserve primal feasibility and
the dual feasibility $Z^\Gamma\ge P\ge0$. Matching product
separable states give the remaining equalities.
\end{proof}

\subsection{Resource definitions}
\label{sec:supp-environment-resources}

For a bipartite state \(\rho_{XY}\), separability and partial transpose
refer to the cut \(X:Y\). Write
\(D_{\max}(\rho\Vert Y)=\log_2\inf\{c>0:\rho\le cY\}\)
for a positive comparison operator \(Y\). We use
\begin{align*}
 E_{\max}(\rho)&=\log_2\inf\{c>0:\rho\le c\sigma,
                  \ \sigma\text{ separable},\ \Tr[\sigma]=1\},\\
 R_{\max}(\rho)&=\log_2\inf\{c>0:\rho\le cY,
                  \ Y\ge0,\ \|Y^\Gamma\|_1\le1\}.
\end{align*}
Replacing separable states by normalized PPT states defines
\(E_{\max}^{\rm PPT}\). For a channel \(\mathcal T:A\to B\),
the channel quantities optimize output entanglement across \(R:B\):
\begin{align*}
 E_{\max}(\mathcal T)
 &=\sup_{\rho_{RA}}E_{\max}((\id_R\otimes\mathcal T)(\rho_{RA})),\\
 E_{\max}^{\rm PPT}(\mathcal T)
 &=\sup_{\rho_{RA}}E_{\max}^{\rm PPT}((\id_R\otimes\mathcal T)(\rho_{RA})),\\
 R_{\max}^{\rm out}(\mathcal T)
 &=\sup_{\rho_{RA}}R_{\max}((\id_R\otimes\mathcal T)(\rho_{RA})).
\end{align*}
The reference can be chosen isomorphic to the input. These are
standard unsmoothed resource quantities
\cite{Datta2008MaxRelative,ChristandlMullerHermes2017RelativeEntropy}.
Their state and channel arguments specify different optimizations;
the bipartite-state formation and cost measures remain those of
Sec.~\ref{sec:supp-state-entanglement}.
For \(\mathsf C=\mathrm{EB}\) or \(\mathrm{PPT}\), put
\[
 \Delta_{\mathsf C}(\mathcal T)=
 \inf_{\mathcal M\in\mathsf C}\frac12\|\mathcal T-\mathcal M\|_\diamond.
\]
Comparison channels have the same complete input and output spaces
as \(\mathcal T\), and a PPT channel has a PPT Choi state.

\subsection{A quadratic support theorem for environmental resources}
\label{sec:new-quadratic-resource-engine}

The same multiplicity-space calculation controls distance, max-relative
resources, and zero-false-rejection testing. The following statement isolates
the assumptions responsible for that unification. Covariant norm reduction
and support optimization are established tools
\cite{VollbrechtWerner2001Symmetry,NewWangDuan2017Rains}; the hypotheses
below must be verified for the particular channel family.

\begin{theorem}[Quadratic support envelope]
\label{thm:new-quadratic-resource-engine}
Let $\mathcal E_a$ be a covariant channel with irreducible input
representation of dimension $d$ and normalized Choi state
\[
 \omega_a=P(a)/d,\qquad
 P(x)=T(\mathbb{1}_d\otimes |x\rangle\langle x|)T^\dagger,
 \qquad \|a\|=1,
\]
where $T$ is an isometry identifying an isotypic subspace and its
multiplicity space $\mathbb C^m$. Suppose $0<W\le\mathbb{1}_m$ and:
\begin{enumerate}
\item Every normalized PPT state $\sigma$ satisfies
      $\Tr[P(x)\sigma]\le x^\dagger Wx$ for every unit $x$.
\item For every unit $x$, there is a covariant entanglement-breaking
      channel with Choi state
\[
 \sigma_x=T\left(\frac{\mathbb{1}_d}{d}\otimes
             |b_x\rangle\langle b_x|\right)T^\dagger+\sigma_x^\perp,
 \qquad b_x=\frac{Wx}{\sqrt{x^\dagger Wx}},
\]
where $\sigma_x^\perp\ge0$ is supported orthogonally to the isotypic
subspace. Its input and output spaces agree with those of $\mathcal E_a$.
\end{enumerate}
Then
\begin{align}
 \Delta_{\rm EB}(\mathcal E_a)
 &=\Delta_{\rm PPT}(\mathcal E_a)
   =\lambda_{\max}(aa^\dagger-W),
 \label{eq:new-quadratic-distance}\\
 E_{\max}(\mathcal E_a)
 &=E_{\max}^{\rm PPT}(\mathcal E_a)
   =\log_2(a^\dagger W^{-1}a),
 \label{eq:new-quadratic-emax}\\
 \beta_{\rm EB}^{(0)}(\mathcal E_a)
 &=\beta_{\rm PPT}^{(0)}(\mathcal E_a)=a^\dagger Wa.
 \label{eq:new-quadratic-testing}
\end{align}
The max-relative channel quantities are output optimized and equal their
Choi-state counterparts. The testing quantities use the fixed maximally
entangled probe and arbitrary joint comparison channels, as in
Eq.~\eqref{eq:rs-one-sided-error}.
If the support bound in the first hypothesis holds for every
$Y\ge0$ with $\|Y^\Gamma\|_1\le1$, then the Choi and output-optimized
max-Rains quantities also equal Eq.~\eqref{eq:new-quadratic-emax}.
\end{theorem}

\begin{proof}
The Choi input followed by the two-outcome measurement
$\{P(x),\mathbb{1}-P(x)\}$
gives the distance lower bound
$|x^\dagger a|^2-x^\dagger Wx$. Its maximum is
$\delta=\lambda_{\max}(aa^\dagger-W)\ge0$.
For a unit top eigenvector $x$, put $\beta=x^\dagger Wx$.
The common block of $\omega_a-\sigma_x$ is $\mathbb{1}_d/d$ tensored with
\[
 A=aa^\dagger-\frac{Wxx^\dagger W}{\beta}.
\]
It obeys $Ax=\delta x$ and has at most one positive eigenvalue.
All other blocks of the Choi difference are negative. Equal traces
therefore imply $\tfrac12\|\omega_a-\sigma_x\|_1=\delta$.
Covariant diamond-norm reduction proves attainability by an EB channel.
If $\delta=0$, then $a^\dagger Wa=1$ and $Wa=a$; the orbit at $a$
equals the target, so the same conclusion holds.

The normalized support witness $P(x)/(x^\dagger Wx)$ is feasible
against normalized PPT states, and against the Rains set under the
stronger hypothesis. The largest target expectation is
\[
 \max_{x\ne0}\frac{|x^\dagger a|^2}{x^\dagger Wx}
 =a^\dagger W^{-1}a=:c.
\]
Choose $x=W^{-1}a/\|W^{-1}a\|$. Then $b_x=a/\sqrt c$, so
$\omega_a\le c\sigma_x$. This is a completely positive domination
by an EB channel, and hence gives a separable upper bound for every
reference-assisted output. It matches the Choi lower bound.

Finally, zero false rejection forces an acceptance effect
$0\le M\le\mathbb{1}$ to satisfy $M\ge P(a)$.
Indeed $(\mathbb{1}-M)P(a)=0$ follows from positivity and
$\Tr[(\mathbb{1}-M)P(a)]=0$. The support test is therefore optimal. The first
hypothesis bounds its false acceptance by $a^\dagger Wa$, and
$\sigma_a$ attains that value.
\end{proof}

For the correlated spin patterns, Lemma~\ref{lem:verified-general-support}
and its explicit orbit verify both hypotheses with
$a_s=\sqrt{q_s}$ and $W_{ss}=w_s$.
Let $S$ have pattern law $\boldsymbol q$, and put
$\delta=\Delta_{\rm EB}(\mathcal E_{\boldsymbol j,\boldsymbol q})=\Delta_{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q})$.
The distance, max-relative, and fixed-probe formulas are consequently
three functions of the same finite distribution:
\begin{align*}
 \mathbb E_{S\sim\boldsymbol q}\frac1{\delta+w_S}&=1,\\
 2^{E_{\max}(\mathcal E_{\boldsymbol j,\boldsymbol q})}&=\mathbb E_{S\sim\boldsymbol q}\frac1{w_S},\\
 \beta_{\rm EB}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q})
 =\beta_{\rm PPT}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q})&=\mathbb E_{S\sim\boldsymbol q}w_S.
\end{align*}
The equation for $\delta$ applies when the distance is positive;
the all-scalar case has distance zero. This abstraction does not identify
the ambient PPT and separable state sets and does not determine an
unassisted communication capacity.

\subsection{Arbitrary correlated patterns and exact finite-block distance}
\label{sec:verified-exact-tensor}
The paired witness and attaining-state method below uses symmetry
and convex approximation, established tools for entanglement
optimization \cite{VollbrechtWerner2001Symmetry,AkibueKatoTani2024Convex}.
The family-specific step is the quadratic support envelope for
coherent equivalent spin representations.

Fix physical spins $j_1,\ldots,j_n\ge3/2$ and put
$\boldsymbol j=(j_1,\ldots,j_n)$. Write
$d_i=2j_i+1$, $d_{\rm tot}=\prod_i d_i$, and
$\vartheta_i=j_i/(j_i+1)$. For a binary pattern
$s=(s_1,\ldots,s_n)\in\{0,1\}^n$, define
\[
 \mathcal L_s=\bigotimes_{i=1}^n\mathcal L_{i,s_i},
 \qquad \mathcal L_{i,0}=\id_{d_i},\quad
 \mathcal L_{i,1}=\Phi_{j_i}.
\]
Let $\boldsymbol q=(q_s)_{s\in\{0,1\}^n}$ be any probability law and define
\begin{equation}
 \mathcal N_{\boldsymbol j,\boldsymbol q}=\sum_s q_s\mathcal L_s.
 \label{eq:verified-correlated-pattern-channel}
\end{equation}
The errors can be correlated across the spins. Independent noisy LS
channels are obtained when $q_s=\prod_i(1-p_i)^{1-s_i}p_i^{s_i}$.
The common-switch channel
$(1-p)\id^{\otimes n}+p\bigotimes_i\Phi_{j_i}$
has only $q_{0\cdots0}=1-p$ and $q_{1\cdots1}=p$ nonzero.

Use the canonical Kraus dilation with environment
$\bigotimes_i(\mathcal H_0\oplus\mathcal H_1)$: the scalar
Kraus operator is $\mathbb{1}$, each vector operator is
$J_{i,a}/\sqrt{j_i(j_i+1)}$, and the Kraus operators in pattern
$s$ are multiplied by $\sqrt{q_s}$. Denote its complement by
$\mathcal E_{\boldsymbol j,\boldsymbol q}$. Put
\begin{equation}
 a_s=\sqrt{q_s},\qquad
 w_s=\prod_i\vartheta_i^{s_i},\qquad
 W=\operatorname{diag}(w_s).
 \label{eq:verified-pattern-weight}
\end{equation}
The vector $a=(a_s)_s$ belongs to the $2^n$-dimensional
multiplicity space, and $W$ is a positive diagonal operator on that space.

Each $\mathcal L_s$ is unital. Consequently the normalized
complementary Choi state is flat on a $d_{\rm tot}$-dimensional
support. After the fixed reference time-reversal change of basis,
there are mutually orthogonal intertwining isometries $T_s$ such that
\[
 V_x=\sum_s x_sT_s,\qquad
 P(x)=V_xV_x^\dagger\quad(\|x\|=1),\qquad
 \omega_{\mathcal E_{\boldsymbol j,\boldsymbol q}}=\frac{P(a)}{d_{\rm tot}}.
\]
Define the fixed isometry $T$ by
$T(|\psi\rangle\otimes|s\rangle)=T_s|\psi\rangle$.
It identifies the common $(j_1,\ldots,j_n)$ representation
and its $2^n$-dimensional multiplicity space with this isotypic component.
Consequently,
$P(x)=T(\mathbb{1}_{d_{\rm tot}}\otimes|x\rangle\langle x|)T^\dagger$.

\begin{lemma}[Exact support functional on the multiplicity space]
\label{lem:verified-general-support}
For every unit vector $x\in\mathbb C^{2^n}$,
\begin{equation}
 \sup_{\substack{Y\ge0\\\|Y^\Gamma\|_1\le1}}
       \Tr(P(x)Y)
 =\sup_{\sigma\ {\rm PPT}}\Tr(P(x)\sigma)
 =\sup_{\sigma\ {\rm separable}}\Tr(P(x)\sigma)
 =x^\dagger Wx.
 \label{eq:verified-general-support}
\end{equation}
The second and third suprema are over normalized states. The
separable optimum has uniform reference marginal and is therefore
the Choi state of an entanglement-breaking channel.
\end{lemma}

\begin{proof}
Write a positive operator $Y$ in blocks $Y_{st}$ with respect to
the orthogonal environmental pattern sectors. Set
\[
 u_s=\|Y_{ss}^\Gamma\|_1,\qquad
 z_s=\Tr(T_sT_s^\dagger Y_{ss}).
\]
Local pinching commutes with reference transposition and contracts
the trace norm, so $\sum_su_s\le\|Y^\Gamma\|_1$.
The pure-support Wang--Duan certificate for each vector factor,
together with tensorization and the trivial scalar factor, gives
$z_s\le w_su_s$. This is where $j_i\ge3/2$ is used.

The matrix with entries
$Z_{st}=\Tr(T_s^\dagger Y_{st}T_t)$ is positive
semidefinite: it is the partial trace over the representation
space of a compression of $Y$. Hence
$|Z_{st}|\le\sqrt{z_sz_t}$. Therefore
\begin{align*}
 \Tr(P(x)Y)
 &\le\left(\sum_s|x_s|\sqrt{z_s}\right)^2\\
 &\le\left(\sum_s|x_s|\sqrt{w_su_s}\right)^2
 \le(x^\dagger Wx)\sum_su_s.
\end{align*}
This proves the upper bound over the Rains set and hence over
normalized PPT and separable states.

For attainability let
$|r\rangle=\bigotimes_i|j_i,-j_i\rangle$ and let
$|e_s\rangle$ use the scalar vector $|0\rangle$ when $s_i=0$
and the spin-one magnetic vector $|1,0\rangle$ when $s_i=1$.
Fix their harmless phases so that
$T_s^\dagger(|r\rangle\otimes|e_s\rangle)=\sqrt{w_s}|r\rangle$.
With $\beta=x^\dagger Wx$, prepare
\[
 |\eta_x\rangle
 =\sum_s\frac{\sqrt{w_s}x_s}{\sqrt\beta}|e_s\rangle.
\]
This vector is normalized. Twirl the product
$|r\rangle\langle r|\otimes|\eta_x\rangle\langle\eta_x|$
under independent rotations of all factors. The twirl is
separable across the complete reference--environment cut.
Irreducibility gives its reference marginal
$\mathbb{1}_{d_{\rm tot}}/d_{\rm tot}$.

The relevant Clebsch--Gordan coefficient in vector factor $i$
is $\sqrt{\vartheta_i}$. The common representation block of
the twirled state is consequently
\begin{equation}
 \sigma_x=
 T\left(\frac{\mathbb{1}_{d_{\rm tot}}}{d_{\rm tot}}
       \otimes|b_x\rangle\langle b_x|\right)T^\dagger
       +\sigma_x^\perp,
 \qquad b_x=\frac{Wx}{\sqrt\beta},
 \label{eq:verified-orbit-block}
\end{equation}
where $\sigma_x^\perp\ge0$ is supported on inequivalent
representation sectors. Thus
$\Tr(P(x)\sigma_x)=|x^\dagger b_x|^2=\beta$.
\end{proof}

\begin{theorem}[Exact resources for arbitrary spin-pattern laws]
\label{thm:verified-exact-block-distance}
\label{thm:verified-pattern-emax}
\label{cor:verified-rains-exact}
For the complement of Eq.~\eqref{eq:verified-correlated-pattern-channel},
with $a_s=\sqrt{q_s}$ and $W_{ss}=w_s$ as above,
\begin{equation}
 \Delta_{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q})=\Delta_{\rm EB}(\mathcal E_{\boldsymbol j,\boldsymbol q})
 =\lambda_{\max}(aa^\dagger-W).
 \label{eq:verified-exact-block-distance}
\end{equation}
This is zero for the all-scalar law. Otherwise it is the unique
positive solution $\delta$ of
\begin{equation}
 \sum_s\frac{q_s}{\delta+w_s}=1.
 \label{eq:verified-distance-secular}
\end{equation}
The Choi and output-optimized max-relative quantities satisfy
\[
 R_{\max}(\omega_{\mathcal E_{\boldsymbol j,\boldsymbol q}})
 =R_{\max}^{\rm out}(\mathcal E_{\boldsymbol j,\boldsymbol q})
 =E_{\max}^{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q})=E_{\max}(\mathcal E_{\boldsymbol j,\boldsymbol q})
 =\log_2\sum_s\frac{q_s}{w_s}.
\]
The corresponding Choi-state PPT and separable quantities have the
same value. The fixed-probe, zero-false-rejection error is
$\beta_{\rm EB}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q})
=\beta_{\rm PPT}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q})=\sum_s q_sw_s$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:verified-general-support} and
Eq.~\eqref{eq:verified-orbit-block} verify the hypotheses of
Theorem~\ref{thm:new-quadratic-resource-engine}, including its
Rains extension. The secular equation is the rank-one eigenvalue
equation for $aa^\dagger-W$. Its left side at zero exceeds one
exactly when a nonzero pattern has positive probability.
\end{proof}

For $n$ identical independent factors, the secular equation has
only $n+1$ terms:
\begin{equation}
 \sum_{m=0}^n\frac{\binom nm(1-p)^{n-m}p^m}
                         {\delta+[j/(j+1)]^m}=1.
 \label{eq:verified-binomial-distance}
\end{equation}
At $p=1$ this gives $\delta=1-[j/(j+1)]^n$. For the common switch
with $q_{0^n}=1-p$, $q_{1^n}=p$, and $\vartheta=j/(j+1)$,
\begin{equation}
 \Delta_{\rm EB}(\mathcal E_{\boldsymbol j,\boldsymbol q})=\Delta_{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q})
 =\frac{\sqrt{\vartheta^{2n}+4p(1-\vartheta^n)}-\vartheta^n}{2}.
 \label{eq:verified-common-switch-distance}
\end{equation}
All distances allow arbitrary joint comparison channels.
For a bipartite state $\rho$, generalized robustness is the least
$t\ge0$ for which $(\rho+t\tau)/(1+t)$ is separable for some state
$\tau$; standard robustness additionally requires $\tau$ to be
separable. Writing $c=1+t$ in the domination definition shows that
generalized robustness equals $2^{E_{\max}(\rho)}-1$.
Thus the max-relative result evaluates the generalized robustness
of the Choi state. It does not assert standard-robustness additivity,
since the remainder in the orbit construction need not be separable
for correlated patterns.

\subsection{One-use and independent-product formulas}
\begin{corollary}[One-use formulas, including spin one]
\label{thm:ac-exact-emax}
\label{thm:ac-exact-eb-distance}
\label{cor:verified-ppt-exact}
For every physical $j\ge1$ and $0\le p\le1$,
\begin{align}
 E_{\max}^{\rm PPT}(\omega_{\mathcal E_{j,p}})
 &=E_{\max}(\omega_{\mathcal E_{j,p}})
 =E_{\max}^{\rm PPT}(\mathcal E_{j,p})
 =E_{\max}(\mathcal E_{j,p})=\log_2(1+p/j),
 \label{eq:ac-exact-emax}\\
 \Delta_{\rm PPT}(\mathcal E_{j,p})
 &=\Delta_{\rm EB}(\mathcal E_{j,p})
 =\frac{\sqrt{j^2+4p(j+1)}-j}{2(j+1)}.
 \label{eq:ac-exact-eb-distance}
\end{align}
Put $c=1+p/j$ and $r_0=p(j+1)/(j+p)$. An explicit EB domination is
\begin{equation}
 \sigma(r_0)=c^{-1}\omega_{\mathcal E_{j,p}}
              +(1-c^{-1})\frac{\Pi_+}{d+2}.
 \label{eq:ac-exact-eb-domination}
\end{equation}
The generalized and standard robustness both equal $p/j$ for this
one-use Choi state and are attained by trace-preserving comparisons.
\end{corollary}
\begin{proof}
Take $W=D_j$ in Theorem~\ref{thm:new-quadratic-resource-engine}.
To verify both hypotheses for arbitrary complex multiplicity vectors,
let $x=(x_0,x_1)^{\mathsf T}$ be a unit vector, put $p_x=|x_1|^2$,
and write
\[
 x=D_\phi a(p_x),\qquad
 D_\phi=\operatorname{diag}(e^{i\phi_0},e^{i\phi_1}).
\]
Phases at zero components may be chosen arbitrarily. Define the
environmental unitary
\[
 U_E=e^{i\phi_0}|0\rangle\langle0|
       \oplus e^{i\phi_1}\mathbb{1}_{\mathcal H_1}.
\]
Then $(\mathbb{1}_d\otimes U_E)T_j
=T_j(\mathbb{1}_d\otimes D_\phi)$, so
\[
 T_j(\mathbb{1}_d\otimes xx^\dagger)T_j^\dagger
 =(\mathbb{1}_d\otimes U_E)\Pi(p_x)
   (\mathbb{1}_d\otimes U_E^\dagger).
\]
Local unitary conjugation preserves the PPT and separable sets,
so Lemma~\ref{lem:verified-ppt-support} gives the first hypothesis,
including $j=1$. For the second, set
$r_x=\vartheta_j p_x/(x^\dagger D_jx)\in[0,1]$.
The rotated separable orbit is
\[
\begin{split}
 (\mathbb{1}_d\otimes U_E)\sigma(r_x)
 (\mathbb{1}_d\otimes U_E^\dagger)
 ={}&T_j\left(\frac{\mathbb{1}_d}{d}\otimes
       \frac{D_jxx^\dagger D_j}{x^\dagger D_jx}\right)T_j^\dagger\\
 &+\frac{r_x}{j+1}\frac{\Pi_+}{d+2}.
\end{split}
\]
Its reference marginal is still $\mathbb{1}_d/d$. Since $U_E$
commutes with the environmental rotation representation, this
is the Choi state of a covariant entanglement-breaking channel.
Its common multiplicity vector is $D_jx/\sqrt{x^\dagger D_jx}$,
as required by the second hypothesis. The largest eigenvalue of $aa^\dagger-D_j$ follows
from its trace $-j/(j+1)$ and determinant $-p/(j+1)$.
Substitution of $r_0$ in the orbit gives the displayed domination.
The remainder $\Pi_+/(d+2)$ is an EB Choi state, obtained by twirling
a highest-weight product vector, proving standard robustness as well.
No Rains equality at $j=1$ is invoked.
\end{proof}

The LS one-use output norm and pure rotationally invariant endpoint
are established \cite{FilippovKuzhamuratova2019LS,WangWang2008Rotational};
the interior formulas evaluate scalar--vector coherence.

\begin{corollary}[Independent products]
\label{thm:ac-tensor-emax}
For $j_k\ge3/2$ and $0\le p_k\le1$,
\begin{equation}
 \nu_\infty\!\left(\bigotimes_k\mathcal N_{j_k,p_k}\right)
 =\nu_\infty\!\left(\bigotimes_k\mathcal E_{j_k,p_k}\right)
 =\prod_k\left(1-\frac{p_k}{j_k+1}\right),
 \label{eq:ac-heterogeneous-infinity}
\end{equation}
and the Choi-state measures $E_{\max}$, $E_{\max}^{\rm PPT}$,
and $R_{\max}$, together with the channel measures $E_{\max}$,
$E_{\max}^{\rm PPT}$, and $R_{\max}^{\rm out}$, all equal
\begin{equation}
 \sum_k\log_2(1+p_k/j_k).
 \label{eq:ac-tensor-emax}
\end{equation}
The identical-factor distance is Eq.~\eqref{eq:verified-binomial-distance}.
\end{corollary}
\begin{proof}
Independence factors the moments $a^\dagger Wa$ and
$a^\dagger W^{-1}a$. The Stinespring-support identity converts
the first moment into the maximal output norm, since the
transpose-Kraus spin channel is unchanged. A channel and its
complement have the same maximum output norm: pure inputs suffice
by convexity and give the same nonzero output spectra.
\end{proof}
\subsection{Optimal environmental simulation requires multipartite preparations}
\label{sec:new-multipartite-preparations}

A state on $E_1\cdots E_n$ is biseparable if it is a convex combination
of states separable across nontrivial bipartitions, allowing different
bipartitions in different terms. A state outside this convex set is
genuinely multipartite entangled. This definition concerns the prepared
output systems, not the input-reference versus total-output cut.

\begin{theorem}[A strict gap for biseparable preparations]
\label{thm:new-gme-preparation-gap}
\label{thm:verified-product-comparison-gap}
\label{cor:verified-entangled-preparations}
Let $n\ge2$, $j_i\ge3/2$, and $0<p_i<1$. Set
\[
 \mathcal T=\bigotimes_{i=1}^n\mathcal E_{j_i,p_i},\qquad
 a_s=\prod_i(1-p_i)^{(1-s_i)/2}p_i^{s_i/2},\qquad
 w_s=\prod_i\left(\frac{j_i}{j_i+1}\right)^{s_i}.
\]
Write $W=\diag(w_s)$, let $x$ be the positive unit top eigenvector
of $aa^\dagger-W$, and put
\[
 \delta=\lambda_{\max}(aa^\dagger-W),\qquad \beta=x^\dagger Wx.
\]
For every nontrivial bipartition $A:B$ of the output indices, define
the rectangular matrix
\[
 (B_{A:B})_{u,v}=\sqrt{w_{uv}}\,x_{uv},
 \qquad u\in\{0,1\}^{A},\quad v\in\{0,1\}^{B},
\]
and the positive number
\[
 \varepsilon=\min_{A:B}
       \left[\beta-\|B_{A:B}\|_\infty^2\right]>0.
\]
Every EB channel $\mathcal M$ admitting a measure-and-prepare
representation with only biseparable prepared outputs obeys
\begin{equation}
 \frac12\|\mathcal T-\mathcal M\|_\diamond
 \ge\delta+\varepsilon>\delta
 =\Delta_{\rm EB}(\mathcal T)=\Delta_{\rm PPT}(\mathcal T).
 \label{eq:new-gme-preparation-gap}
\end{equation}
Thus every optimal EB comparison requires a genuinely multipartite
entangled preparation in every measure-and-prepare representation.
The same quantitative bound holds for convex mixtures of product
PPT channels across nontrivial bipartitions, allowing the partition
and both PPT factors to vary between terms.
\end{theorem}

\begin{proof}
Fix a cut $A:B$ and a normalized operator $Y$ that is PPT across
$R:E_1\cdots E_n$ and has environmental pattern probabilities
$t_{uv}=r_us_v$, with probability vectors $r,s$. This includes a
product of two PPT Choi states across the cut. It also includes a
normalized EB Choi summand
$Y=\rho_R\otimes\zeta_{E_A}\otimes\xi_{E_B}$, with no product
restriction inside any of these three factors.
The pure-sector support bounds and positive-block Cauchy--Schwarz
used in Lemma~\ref{lem:verified-general-support} give
\[
 \Tr[P(x)Y]
 \le\left(\sum_{u,v}(B_{A:B})_{u,v}\sqrt{r_us_v}\right)^2
 \le\|B_{A:B}\|_\infty^2.
\]
All entries of $B_{A:B}$ are positive. The same inequality survives
convex decomposition of an output state separable across this cut.
Allowing different cuts and then convex mixing gives
acceptance at most $\max_{A:B}\|B_{A:B}\|_\infty^2$.
The target acceptance is $\Tr[P(x)\omega_{\mathcal T}]=\delta+\beta$.
Subtracting proves the quantitative bound once strictness is shown.

The eigenvalue equation gives
$x_s=c\,a_s/(\delta+w_s)$ for a positive normalization constant $c$;
all entries are strictly positive and $\delta>0$. For a given cut,
select one index $i\in A$ and one index $k\in B$, and hold every
other pattern bit at zero. Put $\vartheta_i=j_i/(j_i+1)$ and
$\vartheta_k=j_k/(j_k+1)$. Positive row and column factors do not affect the
rank of the resulting two-by-two minor. Its determinant is nonzero
because
\[
 \frac1{(\delta+1)(\delta+\vartheta_i\vartheta_k)}
 -\frac1{(\delta+\vartheta_i)(\delta+\vartheta_k)}
 =\frac{-\delta(1-\vartheta_i)(1-\vartheta_k)}
 {(\delta+1)(\delta+\vartheta_i\vartheta_k)
   (\delta+\vartheta_i)(\delta+\vartheta_k)}<0.
\]
Hence $B_{A:B}$ has rank at least two. Its Hilbert--Schmidt norm
squared is $\beta$, so $\|B_{A:B}\|_\infty^2<\beta$.
There are finitely many cuts; their minimum gap is strictly positive.
\end{proof}

The theorem permits arbitrary joint input measurements and arbitrary
classical randomness. It does not claim that an unconditioned output
of every optimal comparison channel is entangled. For $n=2$, it
recovers the previous strict gap $s_{\min}(B)^2$. The general existence
of an entangled-preparation advantage has the older Werner-state
antecedent discussed in Sec.~\ref{sec:prior-collective-approximation};
the present statement supplies an arbitrary-block, noise-dependent
multipartite obstruction for this spin family.

\begin{corollary}[Schmidt rank of the attaining preparation]
\label{cor:new-cauchy-preparation-rank}
For identical $j_i=j$ and $p_i=p$ with $0<p<1$, an attaining
orbit EB channel prepares the pure state
\[
 |\eta_n\rangle\ \propto\!
 \sum_{s\in\{0,1\}^n}
 \frac{(1-p)^{(n-|s|)/2}(p\vartheta)^{|s|/2}}
      {\delta+\vartheta^{|s|}}|e_s\rangle,
 \qquad\vartheta=\frac j{j+1},
\]
and its local rotation orbit. Across every cut with $a$ outputs on
one side and $b=n-a$ on the other, this state has Schmidt rank
$\min(a+1,b+1)$.
\end{corollary}
\begin{proof}
The formula is the attaining preparation
$\sum_s\sqrt{w_s}x_s|e_s\rangle/\sqrt\beta$ from the orbit construction.
In the normalized Dicke bases on the two groups, its coefficient matrix
has entries proportional to
\[
 \frac{\sqrt{\binom ai\binom b\ell}
       (1-p)^{(n-i-\ell)/2}(p\vartheta)^{(i+\ell)/2}}
      {\delta+\vartheta^{i+\ell}},\qquad 0\le i\le a,\quad0\le \ell\le b.
\]
Removing positive row and column factors leaves
$1/(\delta+\vartheta^i\vartheta^\ell)$.
Multiplication of column $\ell$ by $\vartheta^\ell$ converts this to the
Cauchy matrix $1/(\vartheta^i+\delta\vartheta^{-\ell})$.
The row and column parameters are distinct and all denominators are
positive. The Cauchy determinant formula makes every square minor
of maximal possible size nonzero. The rank is therefore
$\min(a+1,b+1)$.
\end{proof}

The Schmidt-rank statement describes this explicit optimal construction.
The universal necessity statement is Eq.~\eqref{eq:new-gme-preparation-gap};
no matching Schmidt-rank lower bound for every optimal construction is
claimed.
\subsection{NPT witnesses and angular-momentum cutoffs}

\begin{lemma}[All nonconstant spin complements are NPT]
\label{prop:verified-npt}
For every physical $j\ge1/2$, $\mathcal E_{j,p}$ is NPT exactly
when $p>0$. Every $\mathcal N_{j,p}$ with $j\ge1$ is NPT for all
$p\in[0,1]$. At $j=1/2$ the receiver is PPT, equivalently EB,
exactly for $p\ge1/2$.
\end{lemma}

\begin{proof}
Write $d=2j+1$ and $\kappa=j(j+1)$. In environment-first order,
the complementary Choi partial transpose has blocks
$K_bK_a/d$. On the vector environmental sector,
$[J_bJ_a]_{a,b}=A^\dagger A+\sum_c S_c\otimes J_c$, where
$A=(J_x,J_y,J_z)$ and $AA^\dagger=\kappa \mathbb{1}$.
Here $(S_c)_{ab}=-i\epsilon_{cab}$ in the Cartesian environmental
basis $|x\rangle,|y\rangle,|z\rangle$; this tensor order agrees
with the environment-first block matrix.
Angular-momentum addition gives eigenvalues
\[
 -\frac{p}{jd}\quad(2j-1\text{ copies}),\qquad
 \frac{p}{(j+1)d}\quad(2j+3\text{ copies}),
\]
and each eigenvalue of
\[
 \frac1d\begin{pmatrix}
 1-p&\sqrt{p(1-p)}\\
 \sqrt{p(1-p)}&p(\kappa-1)/\kappa
 \end{pmatrix}
\]
repeated $d$ times. The first sector is absent at $j=1/2$.
The two-by-two determinant is $-p(1-p)/(\kappa d^2)$.
At $p=1$, the first eigenvalue proves NPT for $j\ge1$; for
$j=1/2$, the two-by-two block has eigenvalue $-1/6$.
At $p=0$ the complement is a replacement channel.

The receiver partial transpose equals
$[(1-p)\mathbb{1}+(p/\kappa)\sum_aJ_a\otimes J_a]F/d$.
Its total-spin-$L$ eigenvalue is
\[
 \frac{(-1)^{2j-L}}d
 \left(1-2p+\frac{pL(L+1)}{2\kappa}\right).
\]
For $j\ge1$, positivity of sectors $L=2j-1$ and $L=2j-2$
would require $p\ge(j+1)/3$ and
$p\le j(j+1)/(5j-1)$, which are incompatible. The two-qubit
case follows from eigenvalues $p-1/2$ and $1/2-p/3$ and
the two-qubit PPT separability criterion \cite{Watrous2018}.
\end{proof}

\begin{corollary}[Obstruction to serial PPT factorization]
\label{cor:verified-no-ppt-factor}
No nonconstant $\mathcal E_{j,p}$ can be expressed as a serial
composition containing a PPT channel and arbitrary CPTP channels
before or after that factor.
\end{corollary}

\begin{proof}
Let \(\mathcal F:\mathcal L(A)\to\mathcal L(B)\) be PPT,
and write \(\mathsf T_X\) for matrix transposition on system \(X\)
in the fixed basis. By definition, \(\mathsf T_B\circ\mathcal F\)
is completely positive. For every channel
\(\mathcal G:\mathcal L(C)\to\mathcal L(A)\),
\[
 \mathsf T_B\circ(\mathcal F\circ\mathcal G)
 =(\mathsf T_B\circ\mathcal F)\circ\mathcal G
\]
is completely positive. For every channel
\(\mathcal H:\mathcal L(B)\to\mathcal L(D)\),
\[
 \mathsf T_D\circ(\mathcal H\circ\mathcal F)
 =(\mathsf T_D\circ\mathcal H\circ\mathsf T_B)
       \circ(\mathsf T_B\circ\mathcal F)
\]
is also completely positive: the first factor has the
entrywise-conjugated Kraus operators of \(\mathcal H\).
Thus arbitrary channel pre- and postprocessing preserve PPT.
The claimed factorization would therefore be PPT, contradicting
Lemma~\ref{prop:verified-npt}.
\end{proof}

The next bound uses the rotational decomposition and
partial-time-reversal calculus
\cite{Breuer2005Rotational,CompAlNuwairan2014}.

\begin{lemma}[Angular-momentum support obstructs PPT]
\label{prop:verified-cutoff}
Let a rotationally invariant equal-spin Choi state be
$\omega=\sum_{s=0}^{2j}q_s\Pi_s/(2s+1)$, where $\Pi_s$ is the
total-spin-$s$ projector and $q_s=\Tr[\omega\Pi_s]$ is its sector
probability, with $\sum_{s=0}^{2j}q_s=1$. If $\omega$ is PPT, then
\[
 q_{2j}\ge\binom{4j}{2j}^{-1}.
\]
Consequently, every proper-cutoff channel, with $q_s=0$ for
$s>L<2j$, is NPT. Every serial composition
$\mathcal N_{j,p_n}\circ\cdots\circ\mathcal N_{j,p_1}$ of length
$n<2j$ is NPT, for arbitrary $p_1,\ldots,p_n\in[0,1]$.
\end{lemma}

\begin{proof}
The state $\Pi_{2j}/(4j+1)$ is the rotation twirl of the
highest-weight product state. Its partial time reversal is the
twirl of $|j,j\rangle|j,-j\rangle$. The squared
Clebsch--Gordan coefficient in sector $L$ is
\[
 \frac{(2L+1)[(2j)!]^2}{(2j-L)!(2j+L+1)!}.
\]
Thus $\Theta(\Pi_{2j})$ is strictly positive and its smallest
eigenvalue, in sector $L=2j$, is $\binom{4j}{2j}^{-1}$.
For a PPT state,
$q_{2j}=\Tr[\Theta(\omega)\Theta(\Pi_{2j})]$
is at least that eigenvalue. A product of $n$ scalar-or-vector
Kraus operators has multipole rank at most $n$, which proves
the serial conclusion. This selection rule constrains
entanglement breaking, not quantum capacity.
\end{proof}

\subsection{PPT complements and the entanglement-breaking boundary}
\label{sec:verified-ppt-complements}

The square input--output dimensions impose a useful restriction that
does not require covariance. It follows directly from the established
low-rank PPT-separability theorem of Horodecki, Lewenstein, Vidal,
and Cirac \cite{HLVC2000LowRank}.

\begin{lemma}[A low-rank restriction on complementary channels]
\label{prop:verified-square-complement}
Let $\mathcal N:A\to B$ be a channel with complement $\mathcal E$.
If $\operatorname{rank}\mathcal N(\mathbb{1}_A)\le\dim A$, then
$\mathcal E$ is PPT if and only if it is entanglement breaking.
In particular, this equivalence holds whenever $\dim B\le\dim A$.
\end{lemma}

\begin{proof}
Apply a Stinespring isometry of $\mathcal N$ to one half of a
maximally entangled state. The resulting state on $RBE$ is pure.
Therefore the normalized complementary Choi state $\omega_{RE}$
has rank $\operatorname{rank}\mathcal N(\mathbb{1}_A)$, while its $R$
marginal has rank $d_A=\dim A$. If $\omega_{RE}$ is PPT, its
global rank is at least either marginal rank. Hence the assumed
upper bound forces $\operatorname{rank}\omega_{RE}=d_A$ and
$r_E:=\operatorname{rank}\omega_E\le d_A$.
After restricting $E$ to its marginal support, the state is a
rank-$d_A$ PPT state on an $r_E\times d_A$ space. Theorem~1
of Ref.~\cite{HLVC2000LowRank} makes it separable. The converse
follows from positivity of the partial transpose of separable states.
\end{proof}

For random-unitary channels, the same conclusion has an elementary
algebraic form. Its proof uses the standard Schur-complement test
\cite{Watrous2018} and the entanglement-breaking measure-and-prepare
representation \cite{Holevo2007Complementary}.
It also gives a direct test at boundary probability distributions,
where inactive Kraus operators must first be discarded.

\begin{lemma}[Relative unitaries]
\label{prop:verified-relative-unitaries}
Let
$\mathcal N(X)=\sum_{a=0}^{r-1}q_aU_aXU_a^\dagger$, where
$\boldsymbol q=(q_0,\ldots,q_{r-1})$ is a strictly positive
probability vector and the $U_a$ are unitaries on the same
$d$-dimensional space. Set $V_a=U_0^\dagger U_a$. The following conditions are equivalent:
$\mathcal N^c$ is PPT; $\mathcal N^c$ is entanglement breaking;
and $[V_a,V_b]=0$ for every $a,b$.
\end{lemma}

\begin{proof}
The normalized complementary Choi state, after partial transpose
on the reference and reordering its tensor factors, has blocks
$d^{-1}\sqrt{q_aq_b}\,V_b^\dagger V_a$. An invertible positive
congruence removes the probabilities and the common scalar.
The resulting block matrix has $00$ block $\mathbb{1}$. Its Schur complement
has blocks
\[
 V_b^\dagger V_a-V_aV_b^\dagger,\qquad a,b\ne0.
\]
Every diagonal block is zero. A positive block matrix with zero
diagonal blocks is zero: each two-by-two principal block must be
positive, which forces its off-diagonal block to vanish. Therefore
PPT implies $[V_a,V_b^\dagger]=0$. Since the $V_b$ are unitary,
this is equivalent to $[V_a,V_b]=0$.

Conversely, simultaneously diagonalize the relative unitaries,
writing $V_a|\ell\rangle=v_{a,\ell}|\ell\rangle$. Then
\[
 \mathcal N^c(X)=\sum_\ell\langle\ell|X|\ell\rangle
      |\eta_\ell\rangle\langle\eta_\ell|,
 \qquad
 |\eta_\ell\rangle=\sum_a\sqrt{q_a}v_{a,\ell}|a\rangle.
\]
The vectors $|\eta_\ell\rangle$ are normalized. This is an
entanglement-breaking measure-and-prepare representation.
\end{proof}

For Weyl errors, subtract the label of any active error from all
active labels. The criterion says that the symplectic product of
each pair of resulting difference labels vanishes modulo the dimension.
A random-unitary channel with at most two active unitaries therefore
has an entanglement-breaking complement. In particular, for
the three-error support $\{\mathbb{1},U,Z\}$ with a nontrivial Weyl phase,
the complementary channel is NPT whenever all three weights are
positive, and becomes entanglement breaking when only two remain.
This endpoint change does not imply a discontinuity of capacity.

These lemmas also delimit the use of serial PPT-composition
results. The PPT cone is closed under pre- and postcomposition by
completely positive maps. An NPT complementary channel therefore
cannot factor through even one PPT map. A theorem about composing
two PPT maps cannot establish that such a complement is
entanglement breaking. Conversely, for the square families here,
PPT of the complement would already imply entanglement breaking
by Lemma~\ref{prop:verified-square-complement}.

The rank hypothesis in Lemma~\ref{prop:verified-square-complement}
applies to the target complementary channel. It does not restrict
the rank of an arbitrary PPT comparison
channel in the diamond-distance optimization. Equality of the
PPT and EB distances therefore still requires the witnesses
and attaining constructions proved above.

\subsection{Collective approximation of Werner--Holevo channels}
\label{sec:prior-collective-approximation}

Collective closest separable states already occur in Vollbrecht and
Werner's two-copy antisymmetric example
\cite[Sec.~V.2, Eqs.~(69)--(71)]{VollbrechtWerner2001Symmetry}.
The following short deduction gives the corresponding channel and
prepared-output statement; it is not a claim that the diamond-norm
formulation appears in that reference.
For $d\ge3$, set
\[
 \mathcal W_d(X)=\frac{\Tr(X)\mathbb{1}_d-X^{\mathsf T}}{d-1},
 \quad P_-=(\mathbb{1}-F)/2,\quad
 \rho_-=P_-/\Tr[P_-],\quad P=P_-^{R_1E_1}\otimes P_-^{R_2E_2}.
\]
The normalized Choi state is $\rho_-^{\otimes2}$. For product
vectors across $R_1R_2:E_1E_2$, let their coefficient matrices be
$U,V$, each of Hilbert--Schmidt norm one. Expanding the swaps gives
\[
 \langle u,v|P|u,v\rangle
 =\frac14\left(1-\|U^\dagger V\|_2^2-\|UV^\dagger\|_2^2
                         +|\Tr[U^\dagger V]|^2\right)
 \le\frac{d-1}{2d}=:\alpha_d.
\]
Indeed, if $t=|\Tr[U^\dagger V]|^2\le1$, each squared norm is at
least $t/d$. Equality holds at $U=V=\mathbb{1}/\sqrt d$.
The twirl under independent $U_i\otimes U_i$ of this attaining product state is
separable across $R:E$, has uniform reference marginal, and has
$P$-block $\alpha_d\rho_-^{\otimes2}$. The support test and
Lemma~\ref{lem:ac-covariant-diamond} therefore give
\begin{equation}
 \Delta_{\rm EB}(\mathcal W_d^{\otimes2})=(d+1)/(2d).
 \label{eq:prior-wh-eb-distance}
\end{equation}

If every prepared output is separable across $E_1:E_2$, each Choi
summand has form $\rho_R\otimes\zeta_{E_1}\otimes\xi_{E_2}$.
Let $\mathsf{EB}_{\rm sep}$ denote the EB channels admitting such a
measure-and-prepare representation, with arbitrary joint input measurements.
Contracting $P$ with the output factors gives, up to transpose,
$(\mathbb{1}-\zeta)\otimes(\mathbb{1}-\xi)/4$, whose norm is at
most $1/4$. Hence the distance in this restricted class is at least
$3/4$. Twirling an orthogonal reference--output product vector in
each use gives product EB comparisons with $P$-block
$\rho_-^{\otimes2}/4$, so covariance also proves attainability:
\begin{equation}
 \inf_{\mathcal M\in\mathsf{EB}_{\rm sep}}
 \tfrac12\|\mathcal W_d^{\otimes2}-\mathcal M\|_\diamond=3/4.
 \label{eq:prior-wh-sep-preparation}
\end{equation}
Thus this earlier geometry already implies necessity of entangled
preparations in optimal EB approximation. The noisy-spin contribution
is the noise-dependent arbitrary-pattern formula and its quantitative
gap, not the existence of the phenomenon alone. The Werner--Holevo
channel agrees with the canonical spin LS channel only at $d=3$,
up to unitary equivalence.

\subsection{Capacity gains and environmental entanglement}
\label{sec:verified-correlated-consequences}

The exact environmental formulas permit comparison of two noise models
with identical one-carrier marginal channels. For $r\ge2$ define
\[
 \mathcal C_{j,p}^{(r)}=(1-p)\id^{\otimes r}
                         +p\Phi_j^{\otimes r},
 \qquad
 \mathcal I_{j,p}^{(r)}=\mathcal N_{j,p}^{\otimes r}.
\]
The first uses one common classical switch for all carriers, while the
second switches each carrier independently. Both have marginal
$\mathcal N_{j,p}$. All capacities below are per use of the joint
$r$-carrier channel, rather than per individual carrier.

\begin{corollary}[Correlations increase capacity and environmental entanglement]
\label{cor:verified-correlated-two-resources}
Suppose $j(j+1)\ge1536r11^{r-1}$. Then
\begin{equation}
 Q(\mathcal C_{j,p}^{(r)})-Q(\mathcal I_{j,p}^{(r)})
 =(r-1)h_2(p).
 \label{eq:verified-correlated-Q-gain}
\end{equation}
For every $j\ge3/2$, without this capacity hypothesis,
\begin{align}
 E_{\max}((\mathcal C_{j,p}^{(r)})^c)
 &=\log_2[1-p+p(1+1/j)^r],\\
 E_{\max}((\mathcal I_{j,p}^{(r)})^c)
 &=r\log_2(1+p/j).
 \label{eq:verified-correlated-resource-gain}
\end{align}
The first resource is strictly larger when $0<p<1$.
The same statements hold for the output-optimized max-Rains quantities.
Moreover, whenever $[j/(j+1)]^r\ge1/2$, one has, for $0<p<1$,
\begin{equation}
 \Delta_{\rm EB}((\mathcal C_{j,p}^{(r)})^c)
 =\Delta_{\rm PPT}((\mathcal C_{j,p}^{(r)})^c)
 >\Delta_{\rm EB}((\mathcal I_{j,p}^{(r)})^c)
 =\Delta_{\rm PPT}((\mathcal I_{j,p}^{(r)})^c).
 \label{eq:verified-correlated-distance-gain}
\end{equation}
The capacity hypothesis implies this additional condition.
\end{corollary}

\begin{proof}
Corollary~\ref{revexp:thm:correlated-spins} gives
$Q(\mathcal C_{j,p}^{(r)})=r\log_2(2j+1)-h_2(p)-rp\log_2 3$.
Its dimension assumption implies $j\ge18$, so the independent
channel has capacity
$r[\log_2(2j+1)-h_2(p)-p\log_2 3]$.
Subtracting proves \eqref{eq:verified-correlated-Q-gain}.
The two exact resource formulas follow from
Theorem~\ref{thm:verified-pattern-emax}. With $c=1+1/j>1$,
strict convexity of $x\mapsto x^r$ gives
$(1-p)+pc^r>[(1-p)+pc]^r$ for $r>1$ and $0<p<1$.
Taking logarithms proves the resource comparison.

To prove the distance ordering, put $\vartheta=j/(j+1)$ and let
$\delta_{\rm c}$ be the common-switch distance. Its secular equation is
\[
 \frac{1-p}{\delta_{\rm c}+1}
 +\frac{p}{\delta_{\rm c}+\vartheta^r}=1.
\]
For $0<p<1$, its unique positive root satisfies
$0<\delta_{\rm c}<1-\vartheta^r$. If $\vartheta^r\ge1/2$,
then $\delta_{\rm c}<\vartheta^r$. The function
$f(x)=1/(\delta_{\rm c}+\vartheta^x)$ obeys
\[
 f''(x)=
 \frac{(\ln\vartheta)^2\vartheta^x
                (\vartheta^x-\delta_{\rm c})}
      {(\delta_{\rm c}+\vartheta^x)^3}>0
 \qquad(0\le x\le r).
\]
Thus strict convexity holds also when $\vartheta^r=1/2$.
If $K$ has the binomial distribution with parameters $r,p$,
its mean is $rp$ and it assigns positive probability to an interior
integer. The strict chord inequality gives
\[
 \mathbb E f(K)<(1-p)f(0)+pf(r)=1.
\]
The independent-environment secular function is strictly decreasing
in its distance argument. Its positive root is consequently smaller
than $\delta_{\rm c}$, proving
\eqref{eq:verified-correlated-distance-gain}.

Finally, $11^{r-1}\ge r$ for integers $r\ge2$, so
$1536r11^{r-1}>(2r-1)(2r)$. The capacity hypothesis therefore
implies $j>2r-1$. Bernoulli's inequality gives
$\vartheta^r\ge1-r/(j+1)>1/2$, as required.
\end{proof}

The entropy of the common switch is counted once in the exact
quantum rate, whereas independent switches contribute $r$ binary
entropies. This explains the capacity benefit. The environmental
max-relative quantity and its distance to both PPT and
entanglement-breaking channels increase at the same time in the
certified capacity regime. Thus a decrease of either environmental
resource is not the explanation for the rate increase. The conclusion
uses the exact converse for the stated
correlated family; entropy of the classical error record alone
would only provide a coherent-information lower bound.

There is a separate, exact contrast in approximation at fixed $j$.
For $0<p<1$ and $\vartheta=j/(j+1)$,
\begin{equation}
 \Delta_{\rm EB}((\mathcal C_{j,p}^{(r)})^c)
 =\Delta_{\rm PPT}((\mathcal C_{j,p}^{(r)})^c)
 =\frac{\sqrt{\vartheta^{2r}+4p(1-\vartheta^r)}
              -\vartheta^r}{2}\longrightarrow\sqrt p.
 \label{eq:verified-common-switch-limit}
\end{equation}
Its max-relative resource grows as
$r\log_2(1+1/j)+\log_2p+o(1)$, whereas the independent environment's
distance tends to one. This fixed-spin, growing-carrier limit is a
resource statement. The correlated capacity certificate requires a
spin growing with $r$ and cannot be invoked in this different limit.

\subsection{Correlations, capacity, and environmental resources}
\label{sec:new-pattern-correlation-consequences}

Write $S=(S_1,\ldots,S_r)$ for a binary random pattern with law
$\boldsymbol q=(q_s)_{s\in\{0,1\}^r}$, let
$\boldsymbol j=(j_1,\ldots,j_r)$, and put $p_i=\Pr\{S_i=1\}$.
The corresponding channel is
$\mathcal N_{\boldsymbol j,\boldsymbol q}=\sum_s q_s\bigotimes_{i=1}^r\mathcal L_{i,s_i}$,
where $\mathcal L_{i,0}=\id_{d_i}$ and
$\mathcal L_{i,1}=\Phi_{j_i}$, as defined in
Eq.~\eqref{eq:verified-correlated-pattern-channel}.
In this subsection, capacity comparisons are made in the regime
where the arbitrary-pattern capacity theorem proves
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q})=\sum_i\log_2(2j_i+1)-H(S)
                  -\sum_i p_i\log_2 3
 \quad\hbox{for every }\boldsymbol q.
 \label{eq:new-all-pattern-capacity-premise}
\end{equation}
One sufficient condition is
$\sum_i[j_i(j_i+1)]^{-1}\le(1536\,11^{r-1})^{-1}$.
The environmental resource statements below hold separately whenever
the spins satisfy $j_i\ge3/2$.

The total-correlation identity proved with the capacity theorem makes
the receiver gain depend on the full pattern entropy. The environmental
resources depend instead on weighted moments of the active sectors.
The next results compare these two dependencies.

\begin{corollary}[A common switch maximizes both quantities at fixed marginals]
\label{cor:new-common-switch-extremal}
Suppose the spins are identical, put $\vartheta=j/(j+1)$, and fix
$r\ge2$ and $0<p<1$. Among all pattern laws with
$\Pr\{S_i=1\}=p$ for every $i$, the common-switch law
$q_{0^r}=1-p$, $q_{1^r}=p$ maximizes the capacity in
Eq.~\eqref{eq:new-all-pattern-capacity-premise}. It is the unique
maximizer of each of the exact environmental max-relative quantities,
whose common maximum is
\begin{equation}
 \log_2(1-p+p\vartheta^{-r}).
 \label{eq:new-common-switch-max-emax}
\end{equation}
If $\vartheta^r\ge1/2$, the same law uniquely maximizes the distance
of the complement from both EB and PPT channels. The common maximum is
\begin{equation}
 \delta_{\rm com}=
 \frac{\sqrt{\vartheta^{2r}+4p(1-\vartheta^r)}-\vartheta^r}{2}.
 \label{eq:new-common-switch-max-distance}
\end{equation}
The sufficient capacity condition stated above implies
$\vartheta^r>1/2$ for identical spins.
\end{corollary}
\begin{proof}
The entropy inequality $H(S)\ge H(S_i)=h_2(p)$ proves the capacity
claim, because the mean weight $\mathbb E|S|=rp$ is fixed. For the
resources, set $M=|S|$. The exact max-relative formula is
$\log_2\mathbb E[\vartheta^{-M}]$. Strict convexity gives the chord bound
\[
 \vartheta^{-m}\le1+\frac mr(\vartheta^{-r}-1),\qquad0\le m\le r,
\]
with strict inequality for $0<m<r$. Averaging proves the asserted
maximum and its uniqueness.

For distance, the common-switch root satisfies
$0<\delta_{\rm com}<1-\vartheta^r\le\vartheta^r$.
The strict upper bound follows either from its secular equation or
from the maximal eigenvalue of $aa^\dagger-W$, since both common-switch
weights are positive. At this root, the function
$f(m)=1/(\delta_{\rm com}+\vartheta^m)$ obeys
\[
 f''(m)=
 \frac{(\ln\vartheta)^2\vartheta^m
              (\vartheta^m-\delta_{\rm com})}
      {(\delta_{\rm com}+\vartheta^m)^3}>0
 \qquad (0\le m\le r).
\]
Its chord bound yields
\[
 \mathbb E f(M)\le(1-p)f(0)+pf(r)=1,
\]
strictly unless $M\in\{0,r\}$ with probability one. The secular
function is strictly decreasing in its distance argument, so every
other law has a strictly smaller root. Finally, the capacity condition
implies $j(j+1)\ge1536r11^{r-1}\ge1536r^2$, hence
$j+1>2r$. Bernoulli's inequality gives
$\vartheta^r\ge1-r/(j+1)>1/2$.
\end{proof}

The capacity maximizer need not be unique. At $p=1/2$, an equal mixture
of any two complementary binary strings has entropy one. Thus the
uniqueness assertions concern the environmental resources and the
simultaneous maximization, rather than capacity alone.

\paragraph{The same capacity gain can accompany opposite resource changes.}
For two identical carriers, compare independent fair switches with the
common law $q_{00}=q_{11}=1/2$ and the anticorrelated law
$q_{01}=q_{10}=1/2$. Each correlated law gains exactly one qubit per
use over the independent law in the certified regime. Nevertheless,
the three environmental max-relative quantities have the strict order
\begin{equation}
 \log_2(\vartheta^{-1})
 <2\log_2\frac{1+\vartheta^{-1}}2
 <\log_2\frac{1+\vartheta^{-2}}2,
 \label{eq:new-anti-independent-common-emax}
\end{equation}
corresponding to anticorrelated, independent, and common switches.
For $j\ge3/2$, the EB and PPT distances have the same strict order.
Indeed, the anticorrelated distance is $\delta_{\rm anti}=1-\vartheta$.
The independent secular function at this point exceeds one by
\[
 \frac{(1-\vartheta)^2(2\vartheta-1)}
 {4(2-\vartheta)(1-\vartheta+\vartheta^2)}>0.
\]
For the common-switch root $\delta_{\rm com}$ at $r=2,p=1/2$,
the common secular function at $\vartheta$ equals $1/(2\vartheta)<1$,
so $\delta_{\rm com}<\vartheta$. At that root,
\[
 \frac1{\delta_{\rm com}+1}
 +\frac1{\delta_{\rm com}+\vartheta^2}
 -\frac2{\delta_{\rm com}+\vartheta}
 =\frac{(1-\vartheta)^2(\vartheta-\delta_{\rm com})}
 {(\delta_{\rm com}+1)(\delta_{\rm com}+\vartheta)
                         (\delta_{\rm com}+\vartheta^2)}>0.
\]
The independent secular function there is consequently less than one.
Monotonicity proves
$\delta_{\rm anti}<\delta_{\rm ind}<\delta_{\rm com}$.

\begin{corollary}[Identical resource profiles and different exact capacities]
\label{cor:new-fixed-weight-resource-separation}
Let $r$ identical spins satisfy $j\ge3/2$, put
$\vartheta=j/(j+1)$, and suppose a pattern law is supported on strings
of a fixed Hamming weight $m$. For every
number $b\ge1$ of independent uses of this complete channel,
\begin{align}
 \Delta_{\rm EB}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
 &=\Delta_{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
   =1-\vartheta^{mb},\\
 E_{\max}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
 &=E_{\max}^{\rm PPT}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
   =R_{\max}^{\rm out}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
   =mb\log_2(\vartheta^{-1}),\\
 \beta_{\rm EB}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
 &=\beta_{\rm PPT}^{(0)}(\mathcal E_{\boldsymbol j,\boldsymbol q}^{\otimes b})
   =\vartheta^{mb}.
 \label{eq:new-fixed-weight-resource-profile}
\end{align}
The testing quantity uses the fixed maximally entangled probe.
All these formulas are independent of how $\boldsymbol q$ distributes probability
among the weight-$m$ strings.

For a concrete capacity separation, take four identical spins in the
arbitrary-pattern certified regime. Let $\boldsymbol q_A$ be uniform on
the six strings of weight two, and let $\boldsymbol q_B$ give probability
$1/2$ to each of $0011$ and $1100$. Every one-carrier marginal is
$1/2$ for both laws. Their resource profiles in
Eq.~\eqref{eq:new-fixed-weight-resource-profile} coincide, whereas
\begin{equation}
 Q(\mathcal N_{\boldsymbol j,\boldsymbol q_B})-Q(\mathcal N_{\boldsymbol j,\boldsymbol q_A})
 =\log_2 3.
 \label{eq:new-fixed-weight-capacity-separation}
\end{equation}
\end{corollary}
\begin{proof}
For $b$ uses, every active combined pattern has weight $mb$.
Thus $W$ is the scalar $\vartheta^{mb}$ on the support of the
target multiplicity vector. The distance secular equation reduces
to $(\delta+\vartheta^{mb})^{-1}=1$. The max-relative and testing
formulas are the corresponding inverse and direct moments of $W$.
For the four-carrier pair, the entropies are respectively
$\log_2 6$ and one. Equation~\eqref{eq:new-all-pattern-capacity-premise}
therefore gives the claimed difference.
\end{proof}

The separation concerns the explicitly computed distance, max-relative,
and fixed-probe testing quantities, including their values at every
block length. It does not assert equality of all possible properties
of the two complementary channels. It shows that even this collection
of exact environmental resource profiles, together with the local
noise marginals, does not determine the receiver's unassisted capacity.

\section{Environmental tests and block-length scales}
\label{sec:supp-environment-tests}

\subsection{Exact fixed-probe certification}
\label{sec:rs-environment-certification}
Fix a maximally entangled reference--input pair for each factor, and
write $\mathcal T_n=\bigotimes_{k=1}^n\mathcal E_{j_k,p_k}$ and
$\Pi_n=\bigotimes_{k=1}^n\Pi_{j_k}(p_k)$, with $j_k\ge3/2$.
Here $\Pi_{j_k}(p_k)$ is the support projector for factor $k$.
For $\mathsf C=\mathrm{EB}$ or $\mathrm{PPT}$ define
\begin{equation}
 \beta_{\mathsf C}^{(0)}(\mathcal T_n)=
 \inf_{\substack{0\le T\le\mathbb{1}\\\Tr(T\omega_{\mathcal T_n})=1}}
 \sup_{\mathcal F\in\mathsf C}\Tr(T\omega_{\mathcal F}).
 \label{eq:rs-one-sided-error}
\end{equation}
The effect $T$ accepts the target, and
$\Tr(T\omega_{\mathcal T_n})=1$ imposes zero false rejection.
The supremum is the worst-case false-acceptance probability over
arbitrary joint comparison channels with the same complete input
and output spaces. The probe is fixed; neither other probes nor
adaptive discrimination strategies are optimized.

\begin{corollary}[Exact fixed-probe certification error]
\label{thm:rs-one-sided-environment}
For $0\le p_k\le1$,
\begin{equation}
 \beta_{\rm PPT}^{(0)}(\mathcal T_n)
 =\beta_{\rm EB}^{(0)}(\mathcal T_n)
 =\prod_k\left(1-\frac{p_k}{j_k+1}\right).
 \label{eq:rs-exact-certification}
\end{equation}
The product support test $T=\Pi_n$ is optimal, and a product EB
channel attains its worst-case acceptance.
\end{corollary}

\begin{proof}
Zero false rejection implies $T\ge\Pi_n$: positivity and
$\Tr[(\mathbb{1}-T)\Pi_n]=0$ force $(\mathbb{1}-T)\Pi_n=0$,
which eliminates the off-diagonal blocks of $T$.
Lemma~\ref{lem:verified-general-support}, with $x=a$, bounds the
acceptance of every normalized PPT alternative by
$\prod_k\alpha_k$, where $\alpha_k=1-p_k/(j_k+1)$.
For each factor put $\vartheta_k=j_k/(j_k+1)$ and choose the orbit in
Lemma~\ref{lem:ac-separable-orbit} with
$r_k=\vartheta_kp_k/\alpha_k$.
Its multiplicity vector is $D_{j_k}a(p_k)/\sqrt{\alpha_k}$ and
its support acceptance is $\alpha_k$.
Their product has the correct Choi marginal and attains the bound.
Since every admissible test dominates $\Pi_n$, the same alternative
also proves optimality among all admissible tests.
\end{proof}

The test can be implemented separately on each reference--output pair,
accepting precisely when every local test accepts. For identical
factors with $p>0$, the smallest block length for false acceptance at
most $\varepsilon\in(0,1)$ is
\begin{equation}
 n_{\min}(j,p,\varepsilon)=
 \left\lceil\frac{\ln\varepsilon}{\ln(1-p/(j+1))}\right\rceil.
 \label{eq:rs-exact-certification-blocklength}
\end{equation}
At fixed $\varepsilon$, it equals
$[(j+1)/p]\ln(1/\varepsilon)+O(1)$ uniformly for $0<p\le1$ as
$j\to\infty$. At $j=25/2,p=3/4$, acceptance is $(17/18)^n$;
exactly $81$ uses make it at most $1/100$, since
$100\,17^{81}<18^{81}$ and $100\,17^{80}>18^{80}$.
This testing statement follows from the support calculation; it is
distinct from the distance optimization, whose optimal EB comparison
requires joint preparations in the noisy interior.

\subsection{Uniform block scale and relative-entropy bounds}
The exact distance theorem identifies the PPT and EB distances, so
all bounds below apply to both.

\begin{corollary}[Finite-block EB distance and a sharp limiting scale]
\label{thm:ac-block-distance}
For \(j\ge3/2\), \(0\le p\le1\), and \(n\ge1\),
\begin{equation}
 1-\left(1-\frac{p}{j+1}\right)^n
 \le
 \Delta_{\rm EB}(\mathcal E_{j,p}^{\otimes n})
 \le
 1-\left(1+\frac pj\right)^{-n}.
 \label{eq:ac-block-distance}
\end{equation}
At the pure endpoint these bounds coincide:
\begin{equation}
 \Delta_{\rm EB}((\Phi_j^c)^{\otimes n})
 =1-\left(\frac{j}{j+1}\right)^n.
 \label{eq:ac-pure-block-distance}
\end{equation}
There is also a finite, uniform estimate:
\begin{equation}
 0\le
 1-e^{-np/j}-\Delta_{\rm EB}(\mathcal E_{j,p}^{\otimes n})
 \le\frac1{j+1}\left(\frac{j}{j+1}\right)^j
 <\frac1{e j}.
 \label{eq:ac-uniform-profile}
\end{equation}
Estimate~\eqref{eq:ac-uniform-profile} holds simultaneously for
all block lengths and all noise probabilities, including both endpoints.
If physical spins \(j\) tend to infinity,
\(0<p_j\le1\), and positive integers \(n_j\) obey
\(n_jp_j/j\to u\in[0,\infty)\), then
\begin{equation}
 \lim_{j\to\infty}
 \Delta_{\rm EB}(\mathcal E_{j,p_j}^{\otimes n_j})
 =1-e^{-u}.
 \label{eq:ac-distance-crossover}
\end{equation}
If \(n_jp_j/j\to\infty\), the distance tends to one.
\end{corollary}

\begin{proof}
The tensor support \(\Pi(p)^{\otimes n}\) has expectation one
on the product Choi state, whereas every separable state has
expectation at most \((1-p/(j+1))^n\), by
\eqref{eq:ac-heterogeneous-infinity}. Its two-outcome
measurement proves the lower bound.

Put \(c=1+p/j\) and let \(\mathcal M\) be the EB comparison
in \eqref{eq:ac-exact-eb-domination}. For \(c>1\),
\[
 \mathcal G=
 \frac{c^n\mathcal M^{\otimes n}
             -\mathcal E_{j,p}^{\otimes n}}{c^n-1}
\]
is a channel: complete positivity follows from tensoring
the order, and its trace is preserved by the normalization.
Consequently
\[
 \mathcal M^{\otimes n}
 =c^{-n}\mathcal E_{j,p}^{\otimes n}
       +(1-c^{-n})\mathcal G.
\]
The diamond norm of the difference of two channels is at most two,
which proves the upper bound. The case \(c=1\) is immediate.
At \(p=1\) the two expressions agree.

For the uniform estimate, write \(z=np/j\).
The upper bound in \eqref{eq:ac-block-distance} is at most
\(1-e^{-z}\), since \(\ln(1+p/j)\le p/j\).
The lower bound is at least \(1-e^{-jz/(j+1)}\), since
\(1-y\le e^{-y}\).
The maximum over \(z\ge0\) of
\(e^{-jz/(j+1)}-e^{-z}\) is
\[
 \frac1{j+1}\left(\frac{j}{j+1}\right)^j.
\]
Multiplying this expression by \(j\) gives
\([j/(j+1)]^{j+1}<e^{-1}\), which proves
\eqref{eq:ac-uniform-profile}.

For the finite limiting parameter, set \(x_j=p_j/j\).
Then \(x_j\to0\), \(n_jx_j\to u\), and
\[
 n_j\ln(1+x_j)\to u,\qquad
 n_j\ln\left(1-\frac{p_j}{j+1}\right)\to-u.
\]
For example, the quadratic errors are bounded by constants
times \(n_jx_j^2=(n_jx_j)x_j\to0\), uniformly even if
\(p_j\to0\). The squeeze theorem gives
\eqref{eq:ac-distance-crossover}. The lower bound alone
settles the divergent case.
\end{proof}

For heterogeneous products the same proof gives lower bound
$1-\prod_k[1-p_k/(j_k+1)]$ and upper bound
$1-\prod_k(1+p_k/j_k)^{-1}$. Hence one-use EB closeness is not
uniform over blocks: the scale is $n\asymp j/p$.

For completeness, the ordinary Rains bound and the relative entropy
of entanglement of a bipartite state are
\[
 R(\rho)=\inf_{\substack{Y\ge0\\\|Y^\Gamma\|_1\le1}}
 D(\rho\Vert Y),\qquad
 E_R(\rho)=\inf_{\substack{\sigma\ {\rm separable}\\\Tr[\sigma]=1}}
 D(\rho\Vert\sigma).
\]
Their bipartition is the displayed reference--output cut. We also use
\[
 E_R^{\rm out}(\mathcal T)=\sup_{\rho_{RA}}
 E_R((\id_R\otimes\mathcal T)(\rho_{RA})),\qquad
 R^\infty(\rho)=\lim_{n\to\infty}\frac1nR(\rho^{\otimes n})
               =\inf_{n\ge1}\frac1nR(\rho^{\otimes n}).
\]
The limit exists by subadditivity of $R$.
For $\omega_n=\omega_{\mathcal E_{j,p}}^{\otimes n}$,
$\alpha=1-p/(j+1)$, and $c=1+p/j$, the same certificates give
\begin{align}
 -n\log_2\alpha
 &\le R(\omega_n)\le E_R(\omega_n)
 \le E_R^{\rm out}(\mathcal E_{j,p}^{\otimes n})
 \le n\log_2c,
 \label{eq:rs-relative-entanglement-bracket}\\
 n\log_2(c\alpha)
 &=n\log_2\left(1+\frac{p(1-p)}{j(j+1)}\right).
 \label{eq:rs-relative-entanglement-width}
\end{align}
Measuring the target support proves the lower bound by data
processing; the tensor CP domination and $D\le D_{\max}$ prove
the upper bound for every reference-assisted output.
For a state $\rho$ with support projector $P_\rho$, its
min-relative entanglement is
$E_{\min}(\rho)=-\log_2\sup_{\sigma\ {\rm separable}}
\Tr(P_\rho\sigma)$, with normalized comparison states
\cite{Datta2008MaxRelative}. The support of $\omega_n$ has maximum
separable overlap $\alpha^n$, so
$E_{\min}(\omega_n)=-n\log_2\alpha$ as well.
At $p=1$ the bracket collapses and the ordinary Rains bound and
relative entropy of entanglement equal $n\log_2(1+1/j)$.
If $j\to\infty$ and $n_jp_j/j\to u<\infty$, the width is at most
$[n_jp_j/j][(1-p_j)/(j+1)]\log_2e\to0$ and all displayed
relative-entropy quantities converge to $u\log_2e$.
For any displayed relative-entropy quantity $E_n$ inside this bracket,
the same lower and upper bounds also give the direct resource--distance relation
\begin{equation}
 \left|\Delta_{\rm EB}(\mathcal E_{j,p}^{\otimes n})
       -(1-2^{-E_n})\right|<\frac1{\mathrm e j}.
 \label{eq:rs-distance-relative-entanglement}
\end{equation}
Indeed both terms lie between $1-\alpha^n$ and $1-c^{-n}$,
whose difference is bounded by the uniform estimate above.
These consequences do not identify entanglement cost or unassisted
capacity.

\section{Unassisted capacities of a channel and its complement}
\label{sec:ac-unassisted-relations}

\subsection{A common framework for complementary capacities}
\label{sec:focused-covariant-pairs}

The following collection records established covariance,
private-information, and entanglement-assisted arguments in a common
notation. The classical formulas use the covariant orbit construction
and equality of the pure-output spectra of complementary channels
\cite{MatsumotoShimonoWinter2004MSW,Holevo2007Complementary}.
The private-information inequality is
Ref.~\cite[Corollary~2.4]{HircheLeditzky2023Complementarity}; its
covariance saturation is proved for Pauli channels in
Ref.~\cite[Sec.~VII]{BhaleraoEtAl2026LowNoise} and extends by the
same orbit argument below. The assisted bound uses the
Bennett--Shor--Smolin--Thapliyal capacity formula
\cite{BennettEtAl2002EA}.
For the present families, the additional work is to certify the
all-block coherent-information optimizer, construct complementary
positivity witnesses, and evaluate useful pure-input entropies.

\begin{lemma}[Covariant complementary pairs]
\label{prop:focused-covariant-capacities}
Let \(V:A\to B\otimes E\) be an isometry covariant under a compact group whose input
representation is irreducible, and let \(\mathcal N,\mathcal E\) be
its complementary channels. Let \(d_A=\dim A\), and define
\[
 \pi_A=\mathbb{1}_A/d_A,\qquad
 s_B=S(\mathcal N(\pi_A)),\qquad s_E=S(\mathcal E(\pi_A)).
\]
Here \(s_B\) and \(s_E\) are scalar output entropies, with
\(s_B-s_E=\Ic(\pi_A,\mathcal N)\). For each positive integer \(n\), define
\[
 m_n=\min_{\substack{|\psi\rangle\in A^{\otimes n}\\\langle\psi|\psi\rangle=1}}
 S\bigl(\mathcal N^{\otimes n}(|\psi\rangle\langle\psi|)\bigr),
 \qquad m_\infty=\inf_{n\ge1}m_n/n.
\]
Then
\begin{equation}
 \begin{aligned}
 \chi(\mathcal N^{\otimes n})&=ns_B-m_n,\\
 \chi(\mathcal E^{\otimes n})&=ns_E-m_n,\\
 C(\mathcal N)-C(\mathcal E)&=\Ic(\pi_A,\mathcal N),\\
 C(\mathcal N)-\chi(\mathcal N)
 &=C(\mathcal E)-\chi(\mathcal E)=m_1-m_\infty.
 \end{aligned}
 \label{eq:ac-classical-pair}
\end{equation}
If \(\pi_A^{\otimes n}\) maximizes receiver coherent information for
every \(n\), then \(Q(\mathcal N)=\Ic(\pi_A,\mathcal N)\) and
\begin{equation}
 \begin{aligned}
 P^{(1)}(\mathcal N^{\otimes n})
   &=n\Ic(\pi_A,\mathcal N)+Q^{(1)}(\mathcal E^{\otimes n}),\\
 P(\mathcal N)&=Q(\mathcal N)+Q(\mathcal E).
 \end{aligned}
 \label{eq:ac-private-duality}
\end{equation}
In particular, the two receiver capacity gaps are determined by
the complementary capacities:
\begin{equation}
 P(\mathcal N)-Q(\mathcal N)=Q(\mathcal E),\qquad
 C(\mathcal N)-P(\mathcal N)=C(\mathcal E)-Q(\mathcal E).
 \label{eq:focused-capacity-gap-transfer}
\end{equation}

Suppose additionally that \(d_A=d_B=d\) and \(\mathcal N\) is
unital. Then
\begin{equation}
 C_{\mathrm{EA}}(\mathcal E)=s_E,\qquad
 Q(\mathcal E)\le s_E/2.
 \label{eq:focused-complement-assisted-bound}
\end{equation}
Here \(C_{\mathrm{EA}}\) denotes entanglement-assisted classical
capacity, used only as an upper bound on unassisted quantum capacity.
If a pure input has receiver output entropy \(t\), then
\begin{equation}
 C(\mathcal N)\ge\log_2d-t,\qquad C(\mathcal E)\ge s_E-t.
 \label{eq:focused-covariant-classical-bounds}
\end{equation}
Under the all-block optimizer hypothesis as well,
\begin{equation}
 P(\mathcal N)\le\log_2d-s_E/2,\qquad
 C(\mathcal N)-P(\mathcal N)\ge s_E/2-t.
 \label{eq:focused-capacity-hierarchy}
\end{equation}
Under these additional hypotheses, \(Q(\mathcal E)>0\) and \(t<s_E/2\) imply
\(Q(\mathcal N)<P(\mathcal N)<C(\mathcal N)\) and
\(0<Q(\mathcal E)<C(\mathcal E)\).
\end{lemma}

\begin{proof}
Independent input twirling sends every \(n\)-use state to
\(\pi_A^{\otimes n}\). Covariance and entropy concavity therefore
bound the two maximum output entropies by \(ns_B\) and \(ns_E\).
Pure complementary outputs have the same nonzero spectrum. The orbit
of a pure minimizer of \(m_n\) attains both Holevo bounds, proving
the first two identities in \eqref{eq:ac-classical-pair} by the standard covariance
argument \cite{MatsumotoShimonoWinter2004MSW}.
The classical coding theorem and regularization give the remaining identities
\cite{Holevo1998ClassicalCapacity,SchumacherWestmoreland1997ClassicalCapacity}. Compact group orbits may be replaced by finite
ensembles preserving their average and entropy, by finite-dimensional
convexity.

For an ensemble \(\{p_x,\rho_x\}\) on \(A^{\otimes n}\), with
average \(\bar\rho=\sum_xp_x\rho_x\), private information equals
\[
 \Ic(\bar\rho,\mathcal N^{\otimes n})
 -\sum_xp_x\Ic(\rho_x,\mathcal N^{\otimes n}).
\]
Under the all-block optimizer hypothesis, this is at most
\[
 \begin{aligned}
 &\max_{\rho}\Ic(\rho,\mathcal N^{\otimes n})
  -\min_{\rho}\Ic(\rho,\mathcal N^{\otimes n})\\
 &\qquad=n\Ic(\pi_A,\mathcal N)
            +Q^{(1)}(\mathcal E^{\otimes n}),
 \end{aligned}
\]
where both extrema range over density operators on \(A^{\otimes n}\).
The orbit of a state minimizing \(\Ic(\rho,\mathcal N^{\otimes n})\)
has average \(\pi_A^{\otimes n}\) and attains this upper bound, as in the
Pauli-channel argument of Ref.~\cite[Sec.~VII]{BhaleraoEtAl2026LowNoise}.
Taking the regularized private-capacity limit \cite{Devetak2005}
proves \eqref{eq:ac-private-duality}.
This identity does not assert private-capacity additivity.
Subtracting it from \eqref{eq:ac-classical-pair} proves
\eqref{eq:focused-capacity-gap-transfer}.

In the equal-dimensional unital case, relative-entropy data processing
with the maximally mixed reference gives
\(S(\mathcal N(\rho))\ge S(\rho)\), while covariance gives
\(S(\mathcal E(\rho))\le s_E\). Thus the channel mutual information
satisfies
\[
 I(\rho,\mathcal E)
 =S(\rho)+S(\mathcal E(\rho))-S(\mathcal N(\rho))\le s_E,
\]
with equality at \(\pi_A\). The
Bennett--Shor--Smolin--Thapliyal formula
\cite{BennettEtAl2002EA} proves \(C_{\mathrm{EA}}(\mathcal E)=s_E\).
Superdense coding through an unassisted quantum code implies
\(2Q(\mathcal E)\le C_{\mathrm{EA}}(\mathcal E)\).
The pure input gives \(m_1\le t\), proving
\eqref{eq:focused-covariant-classical-bounds}.
Finally combine \eqref{eq:ac-private-duality} with
\(Q(\mathcal N)=\log_2d-s_E\) to obtain
\eqref{eq:focused-capacity-hierarchy} and the strict inequalities.
\end{proof}

The same orbit argument gives the standard state-entanglement
identities
\[
 E_F\bigl((V\pi_AV^\dagger)^{\otimes n}\bigr)=m_n,
 \qquad E_C(V\pi_AV^\dagger)=m_\infty,
\]
with the bipartition \(B^n:E^n\) in the first expression and
\(B:E\) in the second. Here \(E_F\) and \(E_C\) are the bipartite
state measures defined in Section~\ref{sec:supp-state-entanglement}.
Every pure vector in the range of \(V^{\otimes n}\) has output
entropy at least \(m_n\), and the minimizing orbit decomposes
the reference state. This is the covariant form of the
Matsumoto--Shimono--Winter correspondence
\cite{MatsumotoShimonoWinter2004MSW}. The regularization identity
\eqref{eq:supp-entanglement-cost} gives the second equality
\cite{HaydenHorodeckiTerhal2001}.

\subsection{A short proof of positive complementary quantum capacity in the interior}

For \(j\ge1\) and \(0<p<1\), write \(\kappa=j(j+1)\). For
the mixing probability \(0<t<1\), consider
\[
 \rho_t=(1-t)|j,j-1\rangle\langle j,j-1|
            +t|j,j\rangle\langle j,j|.
\]
Set
\[
 r_+=\frac{p}{j+1},\quad
 r_0=1-p+\frac{p(j-1)^2}{\kappa},\quad
 r_-=\frac{p(2j-1)}{\kappa},\quad
 g_{j,p}=\frac{p(1-p)}{\kappa}.
\]
The three positive probabilities obey \(r_++r_0+r_-=1\).
The receiver output probabilities are
\[
 r_++t(1-2r_+),\qquad r_0+t(r_+-r_0),\qquad (1-t)r_-.
\]
The environment has two scalar blocks and a \(2\times2\)
scalar--vector block. Its eigenvalues are
\[
 (1-t)r_+,\quad(1-t)r_-+tr_+,\quad\lambda_+(t),\quad\lambda_-(t),
\]
where
\[
 \lambda_\pm(t)=
 \frac{r_0+r_-t\pm\sqrt{(r_0+r_-t)^2-4g_{j,p}t(1-t)}}2.
\]
At \(t=0\), both outputs have the same three positive
eigenvalues \(r_+,r_0,r_-\). The receiver support does not grow,
whereas
\[
 \lambda_-(t)=\frac{g_{j,p}}{r_0}t+O(t^2).
\]
Consequently,
\begin{equation}
 \Ic(\rho_t,\mathcal E_{j,p})
 =\frac{g_{j,p}}{r_0}\,t\log_2(1/t)+O(t)>0
 \label{eq:ac-interior-positive}
\end{equation}
for sufficiently small positive \(t\).
This is a family-specific calculation using the established
entropy-support-growth method
\cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}.

It follows that \(Q(\mathcal E_{j,p})>0\).
Receiver coherent information is nonconcave, because it is
negative at \(\rho_t\) and zero on every pure input.
Where the all-block receiver formula has been certified,
\eqref{eq:ac-private-duality} also gives \(P(\mathcal N)>Q(\mathcal N)\).
These properties already coexist with single-letter capacity
for low-noise Pauli channels \cite{BhaleraoEtAl2026LowNoise};
their coexistence alone is not a new phenomenon.
The high-noise LS examples add large optimal recovery error
and the complementary resource geometry proved above.

At \(p=1\), \(g_{j,p}=0\), and the expansion is not valid
when an additional baseline eigenvalue vanishes. This proof gives no positivity
claim. Explicit rational witnesses give positive complementary
coherent information at \(j=3/2,2\). The complete spectra are
\[
 \begin{array}{c|c|c}
 j&\operatorname{spec}\Phi_j(\rho)&
          \operatorname{spec}\Phi_j^c(\rho)\\ \hline
 3/2&(33,10,32,0)/75&(13,24,38)/75\\
 2&(8,4,9,0,0)/21&(5,6,10)/21
 \end{array}
\]
Here \(\Phi_j^c\) uses its minimal three-dimensional environment.
In the four-dimensional scalar--vector realization of
\(\mathcal E_{j,1}\), each complementary spectrum has one additional
zero eigenvalue because the identity Kraus label is inactive.
The corresponding inputs put weights \(1/5,4/5\) and
\(1/7,6/7\), respectively, on \(|j,j\rangle,|j,j-1\rangle\).
The second strict entropy comparison reduces to
\(2^{16}3^{12}>5^{15}\); the first is the explicit integer
comparison
\[
 33^{33}10^{10}32^{32}>13^{13}24^{24}38^{38}.
\]
No conclusion about \(Q(\Phi_j^c)\) for \(j\ge5/2\) follows.

\subsection{Classical bounds from the pure-channel support estimate}

For \(j\ge3/2\), put \(\ell_j=\log_2(1+1/j)\).
Expanding a noisy tensor product over subsets of pure LS uses,
entropy concavity and \eqref{eq:ac-heterogeneous-infinity}
give
\[
 m_n\ge np\ell_j.
\]
Identity ancillas do not lower minimum output entropy: for
a pure joint input, the complementary output is evaluated
on a reduced state, and entropy concavity reduces the minimum
to a pure reduced input.
The one-use output bound for the pure LS channel is established
\cite{FilippovKuzhamuratova2019LS}. For the noisy mixture it gives
majorization by \((1-p/(j+1),p/(j+1),0,\ldots)\), attained by
a coherent input. Thus \(m_1=h_2(p/(j+1))\). Equation
\eqref{eq:ac-classical-pair} yields
\[
 \log_2 d-h_2\left(\frac{p}{j+1}\right)
 \le C(\mathcal N_{j,p})
 \le\log_2 d-p\ell_j
\]
and
\[
 s(p)-h_2\left(\frac{p}{j+1}\right)
 \le C(\mathcal E_{j,p})
 \le s(p)-p\ell_j,\qquad
 s(p)=h_2(p)+p\log_2 3.
\]
These are capacity bounds, not an assertion of output
von Neumann entropy additivity.

These classical bounds also explain the relation to the exact
complementary resource formulas. The support estimates control maximum
output infinity norms and unsmoothed max-relative resources. Determining
minimum output von Neumann entropy or the state entanglement cost
requires the separate regularized optimizations described above
\cite{MatsumotoShimonoWinter2004MSW,HaydenHorodeckiTerhal2001}.
Receiver quantum-capacity additivity follows from the anchored entropy
comparison. Positivity of the complementary unassisted capacity follows
from its explicit coherent-information witnesses; a two-way assisted
resource statement alone does not supply such a witness.

\section{Activation with a prescribed qubit channel}
\label{sec:activation-strengthening}

Bhalerao et al.\ use a small sign record and an emerging entropy
eigenvalue to prove strict superadditivity for a qubit Pauli channel
$\mathcal N_{\boldsymbol q}^{\rm Pauli}$ with four positive Pauli
probabilities, under the hypothesis
\[
 Q(\mathcal N_{\boldsymbol q}^{\rm Pauli})
 =\Ic(\mathbb{1}_2/2,\mathcal N_{\boldsymbol q}^{\rm Pauli})
 =1-H(\boldsymbol q).
\]
Here $\boldsymbol q$ is the Pauli probability distribution.
Every amplitude-damping helper in the range considered below then
gives a strict gain
\cite[Proposition~5 and Sec.~VIII]{BhaleraoEtAl2026LowNoise}.
Full support alone does not give this capacity comparison.
Here the construction is extended to arbitrary principal dimensions
through an output-support criterion, and an explicit finite gain is
derived. The asymptotic-capacity consequence retains the finite-block
attainment hypothesis stated below.

The amplitude-damping channel $\mathcal A_\lambda$ has the Stinespring isometry
$|0\rangle\mapsto|00\rangle$ and
$|1\rangle\mapsto\sqrt{1-\lambda}|10\rangle+\sqrt\lambda|01\rangle$.
Its complement is $\mathcal A_{1-\lambda}$. It is antidegradable and
has zero quantum capacity for $1/2\le\lambda\le1$; at $\lambda=1/2$
it is self-complementary \cite{CubittRuskaiSmith2008}. Throughout the activation statements,
$1/2\le\lambda<1$: the endpoint $\lambda=1$ is a pure-state replacer.
The prescribed helper has qubit input and output, independently of
the principal channel's dimensions.

For positive semidefinite operators $A$ and $B$ on the same
Hilbert space, their parallel sum is
$A:B=A(A+B)^+B=A-A(A+B)^+A\ge0$
\cite{AndersonDuffin1969}. The superscript $+$ denotes the inverse
on the support, extended by zero. Setting
$Z=(A+B)^{-1/2}A(A+B)^{-1/2}$ on that support gives
$A:B=(A+B)^{1/2}Z(\mathbb{1}-Z)(A+B)^{1/2}$.
The number of eigenvalues of $Z$ strictly between zero and one is
$\operatorname{rank}A+\operatorname{rank}B-\operatorname{rank}(A+B)$.
Thus $\Tr(A:B)>0$ exactly when the supports intersect nontrivially.
Disjoint supports need not be orthogonal.

The next expansion is a matrix form of the entropy-singularity
mechanism \cite{Siddhu2021Singularities,SinghDatta2022PositiveCapacity}.
Its sign-record specialization is used in
Ref.~\cite[Sec.~VIII]{BhaleraoEtAl2026LowNoise}; the calculation below
keeps the coefficient for general output operators.

\begin{lemma}[Entropy created by a small quantum record]
\label{lem:record-entropy}
Let $\sigma$ be a density operator and $X=X^\dagger$ satisfy
$\sigma\pm X\ge0$. The density operator
\[
 M_a(t;\sigma,X)=
 \begin{pmatrix}(1-at)\sigma&\sqrt{at(1-t)}X\\
 \sqrt{at(1-t)}X&at\sigma\end{pmatrix},\qquad 0\le a,t\le1,
\]
satisfies, as $t\downarrow0$,
\begin{equation}
 S(M_a(t;\sigma,X))=S(\sigma)
 +a[1-\Tr(X\sigma^+X)]t\log_2(1/t)+O(t).
 \label{eq:record-entropy}
\end{equation}
\end{lemma}
\begin{proof}
Put $|u_\pm(t)\rangle=\sqrt{1-t}|0\rangle\pm\sqrt t|1\rangle$.
Applying $\mathcal A_{1-a}$ to the qubit of
$\tfrac12\sum_{\pm}(\sigma\pm X)\otimes
|u_\pm(t)\rangle\langle u_\pm(t)|$ gives $M_a$ and proves positivity.
Restrict to $\operatorname{supp}\sigma$, which contains
$\operatorname{supp}X$. For $z=\sqrt t$, define the anti-Hermitian matrix
\[
 K=\begin{pmatrix}0&-\sqrt a\sigma^{-1}X\\
 \sqrt a X\sigma^{-1}&0\end{pmatrix}
\]
The rotated matrix $e^{-zK}M_a(z^2;\sigma,X)e^{zK}$ has no
order-$z$ off-diagonal term. Its effective lower block is
$at(\sigma-X\sigma^{-1}X)+O(t^{3/2})$; its leading coefficient is
positive because $\sigma^{-1/2}X\sigma^{-1/2}$ is a contraction.
The old positive eigenvalues change by $O(t)$. Each new eigenvalue
$ct+O(t^{3/2})$ with $c>0$ contributes
$ct\log_2(1/t)+O(t)$, whereas a zero coefficient contributes $o(t)$.
Summing proves the formula.
\end{proof}

\begin{lemma}[Local activation from output support overlap]
\label{prop:local-overlap-activation}
Let $\tau=T_++T_-$ be a density operator with nonzero $T_\pm\ge0$,
and let $\mathcal E$ be a complementary channel of $\mathcal N$.
For $0<t<1$, define
$|u_\pm(t)\rangle=\sqrt{1-t}|0\rangle\pm\sqrt t|1\rangle$.
For $\mathcal F\in\{\mathcal N,\mathcal E\}$, set
\[
 v_{\mathcal F}=4\Tr[\mathcal F(T_+):\mathcal F(T_-)],\qquad
 \omega_t=\sum_{\pm}T_\pm\otimes|u_\pm(t)\rangle\langle u_\pm(t)|.
\]
This separable input has first marginal $\tau$ and satisfies
\begin{equation}
 \Ic(\omega_t,\mathcal N\otimes\mathcal A_\lambda)-\Ic(\tau,\mathcal N)
 =[(1-\lambda)v_{\mathcal N}-\lambda v_{\mathcal E}]
 t\log_2(1/t)+O(t).
 \label{eq:general-overlap-expansion}
\end{equation}
In particular, every $1/2\le\lambda<1$ gives a strict gain for small
positive $t$ if
\begin{equation}
 \operatorname{supp}\mathcal N(T_+)\cap\operatorname{supp}\mathcal N(T_-)
 \ne\{0\},\qquad
 \operatorname{supp}\mathcal E(T_+)\cap\operatorname{supp}\mathcal E(T_-)
 =\{0\}.
 \label{eq:support-overlap-condition}
\end{equation}
If $v_{\mathcal E}>0$, the sufficient range is
$\lambda<v_{\mathcal N}/(v_{\mathcal N}+v_{\mathcal E})$.
\end{lemma}
\begin{proof}
For $\sigma=\mathcal F(\tau)$ and $X=\mathcal F(T_+-T_-)$,
expansion gives $1-\Tr(X\sigma^+X)=v_{\mathcal F}$.
The receiver and environmental outputs are respectively
$M_{1-\lambda}$ and $M_\lambda$. Subtract
\eqref{eq:record-entropy} and use the parallel-sum support criterion.
Convexity of trace distance gives
$\tfrac12\|\omega_t-\tau\otimes|0\rangle\langle0|\|_1\le\sqrt t$.
Condition~\eqref{eq:support-overlap-condition} does not imply
perfectly distinguishable environmental states.
\end{proof}

\begin{proposition}[Fixed qubit activation in arbitrary dimensions]
\label{thm:universal-qubit-activation}
If $\mathcal N:A\to B$ has positive definite Choi matrix, then every
mixed input $\tau$ and every $1/2\le\lambda<1$ admit a separable
input $\omega$ arbitrarily close to
$\tau\otimes|0\rangle\langle0|$ such that
$\Ic(\omega,\mathcal N\otimes\mathcal A_\lambda)>
\Ic(\tau,\mathcal N)$ and
$\operatorname{rank}\omega=\operatorname{rank}\tau$.
Consequently a mixed one-use maximizer gives
$Q^{(1)}(\mathcal N\otimes\mathcal A_\lambda)>Q^{(1)}(\mathcal N)$.
\end{proposition}
\begin{proof}
Choose a nontrivial spectral split $\tau=T_++T_-$ and write
$w_\pm=\Tr[T_\pm]$. If the unnormalized Choi matrix obeys
$J_{\mathcal N}\ge c\mathbb{1}$ with $c>0$, then
$\mathcal N(T_\pm)\ge cw_\pm\mathbb{1}_B>0$.
For minimal Kraus operators $K_\alpha$, use the full-rank complementary
congruence of Ref.~\cite[Eq.~(62)]{IyerEtAl2026Symmetric}:
the matrix $L_{\alpha,(i,b)}=(K_\alpha)_{bi}$ is square and invertible,
with
\begin{equation}
 \mathcal E(Z)=L(Z\otimes\mathbb{1}_B)L^\dagger.
 \label{eq:complement-congruence-activation}
\end{equation}
The two environmental supports are injective images of subspaces
with zero intersection. Lemma~\ref{prop:local-overlap-activation}
applies. Orthogonality of the first-register spectral vectors gives
both $\operatorname{rank}\omega_t=\operatorname{rank}\tau$ and
$\tfrac12\|\omega_t-\tau\otimes|0\rangle\langle0|\|_1=\sqrt t$.
Inverse order in $A:B=(A^{-1}+B^{-1})^{-1}$ further gives
\begin{equation}
 v_{\mathcal N}\ge4cd_Bw_+w_-,\qquad
 (1-\lambda)v_{\mathcal N}\ge4(1-\lambda)cd_Bw_+w_->0.
 \label{eq:activation-coefficient-lower}
\end{equation}
\end{proof}

The full-Choi assumption is only needed on the restriction to
$\operatorname{supp}\tau$ and its common output support.
The local criterion also applies to some singular-Choi channels:
adjoining an orthogonal input and output branch to a full-rank
channel preserves the criterion on its original input subspace.
No optimality of $\tau$ is needed for the local statement.

\subsection{A finite gain and its capacity consequences}

The next estimate quantifies the same sign-record construction.
It uses standard concavity, mixture-entropy, and relative-entropy
bounds \cite{Watrous2018,Wilde2017}; its additional content is the
explicit positive scale in Eq.~\eqref{eq:revision-explicit-activation-scale}.

\begin{lemma}[Finite activation bound]
\label{thm:revision-finite-activation}
Let $\mathcal N:A\to B$ have full Choi rank, let $\mathcal E$ be
a complementary channel, and let $\tau=T_++T_-$ be a nontrivial
spectral split of a mixed input: $T_\pm\ge0$ are nonzero and have
orthogonal supports. For $1/2\le\lambda<1$, use the input $\omega_t$
of Lemma~\ref{prop:local-overlap-activation} and define
\[
 \sigma_B=\mathcal N(\tau),\quad X_B=\mathcal N(T_+-T_-),\quad
 \sigma_E=\mathcal E(\tau),\quad
 \vartheta_B=1-\|\sigma_B^{-1/2}X_B\sigma_B^{-1/2}\|_\infty>0,
 \quad g_E=\lambda_{\min}^+(\sigma_E)>0.
\]
Here $\sigma_B,\sigma_E$ are density operators, $X_B$ is Hermitian,
and $\vartheta_B,g_E$ are positive scalars. The symbol
$\lambda_{\min}^+$ denotes the least positive eigenvalue. For
$0<t<1$, put $f_\lambda(t)=\lambda t(1-t)/(1-\lambda t)$ and
$e_\lambda(t)=\lambda(1-\lambda)t^2/(1-\lambda t)$. Then
\begin{align}
 \Ic(\omega_t,\mathcal N\otimes\mathcal A_\lambda)-\Ic(\tau,\mathcal N)
 &\ge\vartheta_Bh_2((1-\lambda)t)
 -f_\lambda(t)\log_2(1/g_E)-h_2(e_\lambda(t)).
 \label{eq:revision-finite-gain}
\end{align}
The gain is at least $t_*>0$ for
\begin{equation}
 t_*=2^{-[\lambda\log_2(1/g_E)+3]/[\vartheta_B(1-\lambda)]}.
 \label{eq:revision-explicit-activation-scale}
\end{equation}
\end{lemma}
\begin{proof}
Write $c_B=1-\vartheta_B<1$ and $a=1-\lambda$. If $c_B>0$,
$M_a(t;\sigma_B,X_B)$ is the convex combination with weights
$1-c_B,c_B$ of $M_a(t;\sigma_B,0)$ and
$M_a(t;\sigma_B,X_B/c_B)$. The latter is separable with first
marginal $\sigma_B$, so its conditional entropy is nonnegative.
Concavity of entropy therefore gives
\begin{equation}
 S(M_a(t;\sigma_B,X_B))\ge
 S(\sigma_B)+\vartheta_Bh_2(at).
 \label{eq:revision-receiver-finite-bound}
\end{equation}
This is immediate if $c_B=0$.

For the environment, abbreviate $\sigma=\sigma_E$,
$X=\mathcal E(T_+-T_-)$, $f=f_\lambda(t)$ and $e=e_\lambda(t)$.
The positive operator $\sigma-X\sigma^+X$ has trace
$v_{\mathcal E}=0$, hence vanishes. This is also the spectral-split
case of the inverse-state quadratic identity in
Ref.~\cite[Lemma~5.7]{IyerEtAl2026Symmetric}. On $\operatorname{supp}\sigma$,
\[
 M_\lambda=RR^\dagger+e|1\rangle\langle1|\otimes\sigma,\quad
 R=\begin{pmatrix}\sqrt{1-\lambda t}\,\sigma^{1/2}\\
 \sqrt f\,X\sigma^{-1/2}\end{pmatrix},\quad
 \mathsf G_E=R^\dagger R=(1-\lambda t)\sigma+f\sigma',
 \quad\sigma'=\sigma^{-1/2}X^2\sigma^{-1/2}.
\]
Here $R$ is a block-column operator and $\mathsf G_E=R^\dagger R$
is its positive Gram operator. Also, $\Tr[\sigma']=1$ and
$\Tr[\mathsf G_E]=1-e$. The mixture entropy bound,
the common nonzero spectrum of $RR^\dagger$ and $\mathsf G_E$, and
nonnegativity of relative entropy give
\begin{align*}
 S(M_\lambda)&\le h_2(e)+(1-e)S(\mathsf G_E/(1-e))+eS(\sigma),\\
 S(\mathsf G_E/(1-e))-S(\sigma)
 &\le\frac f{1-e}[-\Tr(\sigma'\log_2\sigma)-S(\sigma)]
 \le\frac f{1-e}\log_2(1/g_E).
\end{align*}
Subtracting proves~\eqref{eq:revision-finite-gain}.
For $0<t\le1/2$, one has $f\le\lambda t$, $e\le t^2/2$,
$h_2(e)\le2t$, and
$h_2((1-\lambda)t)\ge(1-\lambda)t\log_2(1/t)$.
For the third bound, use monotonicity of $h_2$ up to $1/2$ and
$h_2(x)\le x\log_2(\mathrm e/x)$; the resulting
$(t/2)\log_2(2\mathrm e/t^2)$ is increasing and less than $2$
on this interval. The gain is thus at least
$t[\vartheta_B(1-\lambda)\log_2(1/t)-\lambda\log_2(1/g_E)-2]$.
Since $t_*\le2^{-6}$, substituting~\eqref{eq:revision-explicit-activation-scale}
proves the claim.
\end{proof}

With the unnormalized Choi matrix
$J_{\mathcal N}=d_A\omega_{\mathcal N}$, put
$s_\tau=\lambda_{\min}^+(\tau)$ and
$\mu_{\mathcal N}=\lambda_{\min}(J_{\mathcal N})>0$. Then
\begin{equation}
 \vartheta_B\ge
 \frac{2\mu_{\mathcal N}\min\{w_+,w_-\}}{\|\sigma_B\|_\infty}
 \ge2\mu_{\mathcal N}s_\tau,\qquad
 g_E\ge\mu_{\mathcal N}s_\tau.
 \label{eq:revision-conditioning-bounds}
\end{equation}
Indeed, conjugate $\sigma_B\pm X_B\ge
2\mu_{\mathcal N}w_\pm\mathbb{1}_B$ by $\sigma_B^{-1/2}$.
Each nonempty spectral branch has trace at least $s_\tau$.
For $g_E$, restrict $L$ to $S\otimes B$, where
$S=\operatorname{supp}\tau$. Its least singular value is at least
$\sqrt{\mu_{\mathcal N}}$; the nonzero spectrum in
\eqref{eq:complement-congruence-activation} equals that of
$(\tau|_S^{1/2}\otimes\mathbb{1}_B)L_S^\dagger L_S
(\tau|_S^{1/2}\otimes\mathbb{1}_B)$.
Consequently the gain is also at least $\widehat t$ at
\begin{equation}
 \widehat t=2^{-[\lambda\log_2(1/(\mu_{\mathcal N}s_\tau))+3]/
 [2\mu_{\mathcal N}s_\tau(1-\lambda)]}.
 \label{eq:revision-choi-only-gain}
\end{equation}
The finite gain need not be practical or uniform: these bounds
degenerate as $\mu_{\mathcal N}$, $s_\tau$, or $1-\lambda$ tends to zero.

\begin{corollary}[Finite-block attainment implies activation]
\label{cor:finite-attainment-activation}
If $\mathcal N$ has full Choi rank and
$Q(\mathcal N)=Q^{(1)}(\mathcal N^{\otimes m})/m>0$ for some
finite $m$, then every $1/2\le\lambda<1$ satisfies
\[
 Q(\mathcal N\otimes\mathcal A_\lambda)>Q(\mathcal N)+Q(\mathcal A_\lambda)
 =Q(\mathcal N).
\]
For a full-Choi-rank channel with $Q(\mathcal N)>0$, equality
for one such helper would therefore require
$Q^{(1)}(\mathcal N^{\otimes m})/m<Q(\mathcal N)$ at every finite $m$.
\end{corollary}
\begin{proof}
The tensor power has full Choi rank and a mixed maximizer, since a
pure input has zero coherent information. Activate it with one helper
and supply vacuum to $m-1$ further helpers. This is an input to
$(\mathcal N\otimes\mathcal A_\lambda)^{\otimes m}$ with a gain at
least $t_{*,m}$, where $t_{*,m}$ is the value in
Eq.~\eqref{eq:revision-explicit-activation-scale} for
$\mathcal N^{\otimes m}$ and its attaining input.
Divide by $m$ and apply the quantum coding theorem
\cite{Lloyd1997,Shor2002,Devetak2005}.
\end{proof}

Without finite attainment, a full-Choi-rank channel with positive
capacity gives, for each block with $Q^{(1)}(\mathcal N^{\otimes m})>0$,
the bound $Q(\mathcal N\otimes\mathcal A_\lambda)\ge a_m+\delta_m/m$,
where $a_m=Q^{(1)}(\mathcal N^{\otimes m})/m$ and $\delta_m>0$ is
the coherent-information gain from the sign-record construction.
It does not prove $\delta_m>m[Q(\mathcal N)-a_m]$ for any $m$.
The corollary is therefore a conditional dichotomy, not an existence
theorem for capacities unattained at every finite block.
Separability of the two input registers does not exclude entanglement
with the reference used in quantum coding.

Strict private excess follows by combining the support-growth
criterion \cite{SinghDatta2022PositiveCapacity} with Watanabe's
ensemble argument \cite[Proposition~2]{Watanabe2012Orders}, applied
on the support of a maximizing input. The following proof records
that application; it is not a separate new private-capacity principle.

\begin{lemma}[A direct proof of strict private excess]
\label{prop:full-choi-private-direct}
Full Choi rank and $Q^{(1)}(\mathcal N)>0$ imply
$P^{(1)}(\mathcal N)>Q^{(1)}(\mathcal N)$.
\end{lemma}
\begin{proof}
A maximizer $\tau$ has support $S$ of dimension $r\ge2$.
For a unit vector $|\psi\rangle\in S$, the pure input
$|\psi\rangle\langle\psi|$ has receiver and environmental outputs
of rank $d_B$, whereas $\mathcal E(\tau)$ has rank $rd_B$
by~\eqref{eq:complement-congruence-activation}.
In $\rho_t=(1-t)|\psi\rangle\langle\psi|+t\tau$, with $0<t<1$,
new environmental eigenvalues produce
a positive $t\log_2(1/t)$ entropy term; receiver entropy is differentiable
because its output is positive definite. Hence
$\Ic(\rho_t,\mathcal N)<0$ for small positive $t$.
On $S$, the maximizer $\tau$ is faithful. Watanabe's construction
\cite[Proposition~2]{Watanabe2012Orders} therefore chooses such a
$\rho$ and $w>0$ with $\tau-w\rho\ge0$.
Decomposing this remainder into pure states yields an ensemble
with average $\tau$ and private information
$\Ic(\tau,\mathcal N)-w\Ic(\rho,\mathcal N)>Q^{(1)}(\mathcal N)$.
\end{proof}

\begin{corollary}[Finite attainment also implies private advantage]
\label{cor:finite-attainment-private-advantage}
Positive quantum capacity attained at a finite block implies
$P(\mathcal N)>Q(\mathcal N)$ for a full-Choi-rank channel.
Thus $P(\mathcal N)=Q(\mathcal N)>0$ would require nonattainment
at every finite block.
\end{corollary}
\begin{proof}
At an attaining block,
$P(\mathcal N)\ge P^{(1)}(\mathcal N^{\otimes m})/m>
Q^{(1)}(\mathcal N^{\otimes m})/m=Q(\mathcal N)$.
No converse is asserted.
\end{proof}

\paragraph{Zero-error communication.}
Every tensor power of a full-Choi-rank channel maps nonzero positive
inputs to positive definite outputs. Two messages therefore cannot
have orthogonal output supports. The unassisted zero-error classical
and quantum capacities vanish, and no finite block has a nontrivial
perfectly correctable code. This standard output-support consequence
\cite{Watrous2018} distinguishes an exact asymptotic capacity formula
from perfect finite-block recovery.

There is also a fixed-helper antecedent in
Ref.~\cite[Theorem~6.7]{IyerEtAl2026Symmetric}. Setting its side-channel
parameter to one gives a symmetric helper with input dimension six
and output dimension three for a mixed one-use optimizer of a
full-Choi-rank principal channel. In that construction, the state
occupies a two-dimensional input subspace. The symmetrization in
Lemma~6.2 and Appendix~B of that reference restricts the helper to
the $50\%$ erasure channel with input dimension two and output
dimension three. Choosing a diagonal Schmidt block in that construction
gives a separable principal/helper input. Its local calculation also
applies to every mixed input; optimality is needed only for the
comparison with optimized one-use coherent information. These are
consequences of the construction, whereas Theorem~6.7 is stated for
an optimizer. Applying the result to an attaining tensor block gives
a corresponding finite-attainment consequence. The refinement proved
here prescribes a qubit-input, qubit-output amplitude-damping helper
for every fixed $1/2\le\lambda<1$, gives the local support-overlap
condition, and quantifies a finite gain. Neither construction settles whether positive
quantum capacity is attained at some finite block for every such channel.

\section{Exact certificate programs and reproducibility}
\label{sec:supp-programs}

The complete Python source code for all seven exact certificates is
included in this article's TeX source. Compiling the article does not
execute these programs or require separate Python or numerical-data
files. The default PDF presents their hypotheses and exact verification
outcomes. Replacing \verb|\printcertificatecodefalse| by
\verb|\printcertificatecodetrue| also displays the source listings.
The infinite-spin and correlated-spin checks use SymPy; the remaining
programs use Python standard-library rational arithmetic. Finite
arithmetic verifies the explicit inequalities specified in the proofs,
and does not replace the structural analytic arguments.

\subsection{Finite-spin all-noise certificate}
\label{program:finite-spin}

The integer seed table and rational interval endpoints cover all $42$ physical spins $18\le j\le77/2$ in $32$ noise intervals: $1344$ comparisons. The program also checks the $j=27/2$ balanced interval and the $j=35/2$ endpoint interval. The uniform dipole and quadrupole margins exceed $12047/62500000$ and $15647/125000000$.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
"""Standalone rational all-p LS certificate for 18 <= j <= 77/2.
No external input is needed. DATA stores each right endpoint in units
10^-6, alpha in units10^-7, and the nonzero lower/upper tails of a
37-entry integer seed. The middle entries are zero.
"""
from fractions import Fraction as F
from math import isqrt

DATA = [
    (200000, 7867355, (),
     (44127698, 146695504, 301948541, 507228257)),
    (400000, 7240311, (),
     (20692706, 58240355, 112161172, 181396780, 265085657, 362423330)),
    (600000, 6935344, (),
     (1767872, 17916796, 43822885, 79800347, 125042653, 179039677, 241285939, 311323832)),
    (762217, 6738034, (285005014, 227157351, 174928874, 128650219, 88680887, 55422947, 29265534, 10889174),
     ()),
    (867261, 5461611, (403920770, 277731957, 174347200, 94122955, 37599869, 4273635),
     (8003613,)),
    (908298, 5452308, (43545355, 10184440),
     (3292428, 34914757, 88995183, 166075063, 265638770, 387354004)),
    (931461, 5444738, (70047575, 24303110),
     (2236604, 32318469, 84276791, 158691417, 255060127, 373065907)),
    (945471, 5462337, (84193406, 34337772, 5491068),
     (1657307, 30654058, 81021770, 153354218, 247159600, 362130800)),
    (954651, 5470962, (94409457, 41534143, 9458446),
     (1039652, 29216927, 78484078, 149456753, 241647014, 354753530)),
    (960563, 5474425, (101295620, 46339668, 12083383),
     (535042, 28146453, 76697319, 146823324, 238037467, 350041725)),
    (964905, 5475806, (106859053, 50197469, 14177252),
     (79379, 27226290, 75212350, 144692313, 235179053, 346376841)),
    (968233, 5480288, (111352740, 53325098, 15881140),
     (26622030, 74068583, 142920931, 232704712, 343124767)),
    (970877, 5484493, (115082811, 55918369, 17292339),
     (26144307, 73124029, 141436244, 230620419, 340381483)),
    (973043, 5487763, (118257596, 58119673, 18487031),
     (25729403, 72311812, 140169580, 228854247, 338070659)),
    (974866, 5490372, (121021465, 60031935, 19522562),
     (25362157, 71598663, 139064595, 227322269, 336076355)),
    (976438, 5492497, (123478597, 61728668, 20439587),
     (25031065, 70960075, 138080587, 225964670, 334316751)),
    (977825, 5494263, (125706355, 63264444, 21268205),
     (24727206, 70377430, 137187102, 224737236, 332732022)),
    (979074, 5495756, (127766015, 64682189, 22031966),
     (24443241, 69835727, 136359912, 223605278, 331275672)),
    (980221, 5497036, (129704891, 66014932, 22748892),
     (24173297, 69323144, 135580286, 222542188, 329912370)),
    (981295, 5498148, (131563328, 67290718, 23434259),
     (23912208, 68829499, 134832151, 221525407, 328612428)),
    (982319, 5499123, (133378200, 68535103, 24101960),
     (23655050, 68345223, 134100708, 220534454, 327349302)),
    (983316, 5503177, (134827240, 69676738, 24901406, 423191),
     (23428160, 67889015, 133374083, 219502648, 325977518)),
    (984311, 5507520, (136267368, 70826609, 25724171, 890536),
     (23198723, 67426358, 132635573, 218452042, 324578620)),
    (985329, 5511971, (137771131, 72025136, 26580341, 1376077),
     (22957441, 66941832, 131864581, 217358124, 323125337)),
    (986400, 5516654, (139386426, 73310166, 27496713, 1894881),
     (22696348, 66419762, 131036575, 216186570, 321572558)),
    (987561, 5521735, (141180370, 74734435, 28510490, 2467791),
     (22404092, 65838057, 130117217, 214889590, 319857957)),
    (988865, 5527436, (143250560, 76374371, 29675350, 3124766),
     (22063938, 65164352, 129056548, 213398190, 317891924)),
    (990394, 5534103, (315527607, 211598690, 127771855, 64344692, 21647735),
     (3914843, 31079652, 78356164, 145758762)),
    (992291, 5542324, (149001941, 80910649, 32884418, 4927295),
     (21103198, 63279522, 126111285, 209283507, 312498186)),
    (994840, 5553228, (153624528, 84536559, 35436099, 6353146),
     (20315044, 61751269, 123745534, 206005506, 308232314)),
    (998760, 5569415, (161456954, 90642149, 39707333, 8725612),
     (18949370, 59136558, 119739859, 200506518, 301135648)),
    (1000000, 5598469, (281627162, 185102827, 108288520, 51494588, 14852810),
     (15250096, 51613945, 107888271, 183881781)),
]

def seed_data(twice_j,weights):
    j=F(twice_j,2);d=twice_j+1;kap=j*(j+1)
    assert len(weights)==d and all(w>=0 for w in weights) and sum(weights)>0
    total=sum(weights);w=[F(x,total) for x in weights]
    ms=[F(i)-j for i in range(d)]
    Lw=[]
    for i,m in enumerate(ms):
        prev=w[i-1] if i else F(0)
        nex=w[i+1] if i+1<d else F(0)
        Lw.append((kap-m*(m-1))*(w[i]-prev)
                  +(kap-m*(m+1))*(w[i]-nex))
    assert sum(Lw)==0
    A=F(d)/kap*sum(x*y for x,y in zip(w,Lw))
    B=F(d)/(4*kap*kap)*sum(x*x for x in Lw)
    mu1=sum(m*x for m,x in zip(ms,w))
    mu2=sum(m*m*x for m,x in zip(ms,w))
    R1=mu1*mu1/kap
    R2=(3*mu2-kap)**2/(kap*(4*kap-3))
    assert A>=0 and B>=0 and R1>=0 and R2>=0
    return {'j':j,'d':d,'kappa':kap,'A':A,'B':B,'R1':R1,'R2':R2}

def sqrt_upper(x,precision=10**12):
    assert x>=0
    r=isqrt(x.numerator*precision*precision//x.denominator)+1
    y=F(r,precision)
    assert y*y>x
    return y

def compare_row(seed,lo,hi,alpha):
    assert 0<=lo<=hi<=1 and 0<alpha<1
    j=seed['j'];k=seed['kappa']
    C=k*seed['A'];C2=4*k*k*seed['B']
    xp=C/(2*(j+1)**2)-(C2-2*C)/(4*j*(j+1)**2*(2*j+3))
    xm=C/(2*j*j)-(C2-2*C)/(4*j*j*(j+1)*(2*j-1))
    z=C2/(4*k*k)
    assert xp>=0 and xm>=0 and z>=0
    pc=min(max(F(1,2),lo),hi)
    row_bounds=[hi*xp,hi*xm,pc*(1-pc)*z]
    v=max(row_bounds)
    eta=2*alpha-alpha*alpha-2*alpha*alpha*v/(1-alpha)
    base=sqrt_upper(F(4,3)*pc*(1-pc))
    c1=base+hi/(2*k);c2=hi*(4*k-3)/(10*k)
    b1=1-hi/k;b2=1-3*hi/k
    assert b1>0 and b2>0
    m1=eta*b1*b1*seed['R1']-c1
    m2=eta*b2*b2*seed['R2']-c2
    return {'C':C,'C2':C2,'row_x_plus':xp,'row_x_minus':xm,
            'row_zero_coefficient':z,'row_eigenvalue_bounds':row_bounds,
            'variance_upper':v,'eta_lower':eta,'c1_upper':c1,'c2_upper':c2,
            'dipole_margin':m1,'quadrupole_margin':m2,
            'passed':eta>0 and m1>0 and m2>0}

def rescale(weights,twice_j):
    answer=[]
    for i in range(twice_j+1):
        q,r=divmod(36*i,twice_j)
        answer.append(twice_j*weights[q] if r==0 else
                      (twice_j-r)*weights[q]+r*weights[q+1])
    return answer

def verify():
    assert len(DATA)==32
    count=0;minimum=[F(1),F(1)]
    for tj in range(36,78):
        left=F(0)
        for end,alpha_integer,prefix,suffix in DATA:
            weights=list(prefix)+[0]*(37-len(prefix)-len(suffix))+list(suffix)
            assert len(weights)==37 and all(x>=0 for x in weights)
            right=F(end,10**6);alpha=F(alpha_integer,10**7)
            assert 0<=left<right<=1
            cert=compare_row(seed_data(tj,rescale(weights,tj)),left,right,alpha)
            assert cert['passed'] and cert['eta_lower']>0
            assert cert['dipole_margin']>F(1,6000)
            assert cert['quadrupole_margin']>F(1,9000)
            minimum[0]=min(minimum[0],cert['dipole_margin'])
            minimum[1]=min(minimum[1],cert['quadrupole_margin'])
            left=right;count+=1
        assert left==1
    assert count==1344
    print('PASS:',count,'exact interval comparisons; every j=18,...,77/2')
    for margin in minimum:
        scaled=margin*10**9
        print('Margin >',F(scaled.numerator//scaled.denominator,10**9))
    special=[
        (27,F(149,200),F(151,200),F(5585509,10**7),
         [0]*22+[452547,3992817,9716920,17728141,27910451,40199124]),
        (35,F(9999,10000),F(1),F(2783401,5000000),
         [21022837,12645517,6326964,2096907]+[0]*27+
         [862498,4136692,9496342,16950096,26462146])]
    for tj,lo,hi,alpha,weights in special:
        assert len(weights)==tj+1 and all(x>=0 for x in weights)
        cert=compare_row(seed_data(tj,weights),lo,hi,alpha)
        assert cert['passed']
        margins=[cert['dipole_margin'],cert['quadrupole_margin']]
        assert margins[0]>F(1,12500) and margins[1]>F(1,1000)
        lower=[]
        for margin in margins:
            scaled=margin*10**9
            lower.append(F(scaled.numerator//scaled.denominator,10**9))
        print('Special interval PASS: twice j=',tj,'p=',lo,hi,
              'margins >',*lower)

if __name__=='__main__':
    verify()

\end{lstlisting}
\fi

\subsection{Infinite-spin polynomial certificate}
\label{program:infinite-spin}

Symbolic Bernoulli sums and the shift $d=79+u$ prove all required polynomial coefficient signs for $j\ge39$. The compression factor is at least $5435/7488$; the terminal margins are $15808047/4499456000$ and $11578553/8998912000$. This ray joins the finite cover without a missing half-integer spin.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
"""Exact symbolic certificate for all physical j >= 39.
The complete polynomial seed and formulas are given here. Requires SymPy,
but no data file, numerical optimization, or floating-point calculation.
"""
import sympy as s

d,m,u=s.symbols('d m u')
j=(d-1)/2;kappa=(d*d-1)/4
moment={r:s.expand((s.bernoulli(r+1,(d+1)/2)
                    -s.bernoulli(r+1,(1-d)/2))/(r+1))
        for r in range(21)}
def trace(poly):
    return s.factor(sum(c*moment[p[0]]
                        for p,c in s.Poly(s.expand(poly),m).terms()))
f=m**8*(j+m)**2;Z=trace(f)
Lf=s.expand((kappa-m*(m-1))*(f-f.subs(m,m-1))
            +(kappa-m*(m+1))*(f-f.subs(m,m+1)))
R1=s.factor(trace(f*m)**2/(Z**2*kappa))
R2=s.factor(trace(f*(3*m*m-kappa))**2/(Z**2*kappa*(4*kappa-3)))
mu1=s.factor(d*trace(f*Lf)/Z**2)
for label,difference in [('R1',R1-s.Rational(81,100)),
                         ('R2',R2-s.Rational(111,200)),
                         ('mu1',100-mu1)]:
    numerator,denominator=s.fraction(s.cancel(difference))
    num=s.Poly(numerator,d);den=s.Poly(denominator,d)
    if den.LC()<0:num=-num;den=-den
    cn=s.Poly(num.as_expr().subs(d,u+79),u).all_coeffs()
    cd=s.Poly(den.as_expr().subs(d,u+79),u).all_coeffs()
    assert all(x>0 for x in cn) and all(x>0 for x in cd)
    print(label,'degrees',num.degree(),den.degree(),
          'minimum shifted coefficients',min(cn),min(cd))
k0=s.Integer(1560);eta=s.Rational(55,64)-s.Rational(25,12)*100/k0
margin1=s.factor(eta*s.Rational(81,100)*(1-1/k0)**2
                 -s.Rational(7,12)-1/(2*k0))
margin2=s.factor(eta*s.Rational(111,200)*(1-3/k0)**2-s.Rational(2,5))
assert margin1==s.Rational(15808047,4499456000)>0
assert margin2==s.Rational(11578553,8998912000)>0
assert 3*s.Rational(7,12)**2>1
print('PASS: all j >= 39, all p in [0,1]; eta >=',eta)
print('Terminal margins',margin1,margin2)

\end{lstlisting}
\fi

\subsection{Dimension-26 interval certificate}
\label{program:dimension26}

The rational highest-weight recurrence, metric factors, and Bernstein coefficient matrices are constructed directly from the spin operators. All $38$ multiplicity blocks pass exact LDL elimination, with $1518$ positive pivots and represented dimension $17550$. Together with the exact scalar response margins this certifies $v\le103/1000$ throughout $749/1000\le p\le751/1000$.

\ifprintcertificatecode
\begin{lstlisting}[language=Python,caption={Standalone exact verifier for the dimension-26 interval.}]
"""Standalone exact LS j=25/2 certificate on p in [749/1000,751/1000].
Uses only Python's standard library. No external data or floating-point
arithmetic is used. Expected final output: PASS, 1518 positive pivots.
"""
from fractions import Fraction as F
from math import comb, factorial, isqrt

def rational_spin_data(tj, weights):
    d=tj+1; spin=F(tj,2); kap=spin*(spin+1)
    magnetic=[F(a)-spin for a in range(d)]
    metric=[F(comb(tj,a)) for a in range(d)]
    w=[F(x,sum(weights)) for x in weights]
    polynomials=[[F(1)]*d,magnetic]
    for ell in range(1,tj):
        beta=F(ell*ell*(d*d-ell*ell),4*(4*ell*ell-1))
        polynomials.append([magnetic[a]*polynomials[ell][a]
                            -beta*polynomials[ell-1][a] for a in range(d)])
    for ell in range(d):
        P=polynomials[ell]
        for a,m in enumerate(magnetic):
            value=F(0)
            if a:value+=(kap-m*(m-1))*(P[a]-P[a-1])
            if a+1<d:value+=(kap-m*(m+1))*(P[a]-P[a+1])
            assert value==ell*(ell+1)*P[a]
        for other in range(ell):
            assert sum(x*y for x,y in zip(P,polynomials[other]))==0
    bands={}; norms={}; frame={}
    for ell in range(1,d):
        diag=polynomials[ell]
        h=sum(x*x for x in diag)
        moment=sum(x*y for x,y in zip(w,diag))
        D=F(d*d,2*ell+1)*moment*moment/h
        if D==0:
            continue
        frame[ell]=D
        bands[ell,0]=diag
        norms[ell,0]=h
        for mm in range(1,ell+1):
            last=bands[ell,mm-1]
            band=[F(0)]*d
            for a in range(d-mm):
                band[a]=(a+mm)*last[a]-(a+1)*last[a+1]
            bands[ell,mm]=band
            norms[ell,mm]=h*F(factorial(ell+mm),factorial(ell-mm))
            neg=[F(0)]*d
            for a in range(mm,d):
                neg[a]=(-1)**mm*metric[a]/metric[a-mm]*band[a-mm]
            bands[ell,-mm]=neg
            norms[ell,-mm]=norms[ell,mm]
        for mm in range(-ell,ell+1):
            actual=sum(metric[a+mm]/metric[a]*bands[ell,mm][a]**2
                       for a in range(d) if 0<=a+mm<d)
            assert actual==norms[ell,mm]
    return d,spin,kap,magnetic,metric,bands,norms,frame

def highest_weight(spin, total, ell):
    # Original operator-index magnetic weight mm; input weight total+mm.
    maximum=int(spin-total)
    assert maximum<=ell
    coefficients={-ell:F(1)}
    for mm in range(-ell,maximum):
        input_index=int(spin+total+mm)
        ratio=F(input_index+1)
        if mm>=0:
            ratio/=F((ell-mm)*(ell+mm+1))
        coefficients[mm+1]=coefficients[mm]*ratio
    return coefficients

def exact_blocks(tj,p,weights):
    d,spin,kap,mag,metric,bands,norms,frame=rational_spin_data(tj,weights)
    multiplier={ell:1-p*ell*(ell+1)/(2*kap) for ell in frame}
    def product_entry(ell,mm,other,nn,a,b):
        # Y=B_(other,nn)^dagger B_(ell,mm), at output a,input b.
        k=b+mm
        if not(0<=a<d and 0<=b<d and 0<=k<d) or k!=a+nn:
            return F(0)
        return metric[k]/metric[a]*bands[other,nn][a]*bands[ell,mm][b]
    for tJ in range(tj%2,3*tj+1,2):
        total=F(tJ,2)
        ranks=[ell for ell in frame if abs(spin-ell)<=total<=spin+ell]
        if not ranks:
            continue
        hs={ell:highest_weight(spin,total,ell) for ell in ranks}
        metric_diag=[]
        for ell in ranks:
            s=F(0)
            for mm,c in hs[ell].items():
                a=int(spin+total+mm)
                s+=c*c*metric[a]*norms[ell,mm]/frame[ell]
            assert s>0
            metric_diag.append(s)
        M=[[F(0) for _ in ranks] for _ in ranks]
        for i,ell in enumerate(ranks):
            for k,other in enumerate(ranks[:i+1]):
                entry=F(0)
                for mm,c in hs[ell].items():
                    a=int(spin+total+mm)
                    for nn,cc in hs[other].items():
                        b=int(spin+total+nn)
                        here=product_entry(ell,mm,other,nn,a,b)
                        val=(1-p+p*mag[a]*mag[b]/kap
                             -multiplier[ell]*multiplier[other])*here
                        if a and b:
                            val+=p*F(a*(d-b),2)/kap*product_entry(
                                ell,mm,other,nn,a-1,b-1)
                        if a+1<d and b+1<d:
                            val+=p*F((d-1-a)*(b+1),2)/kap*product_entry(
                                ell,mm,other,nn,a+1,b+1)
                        entry+=c*cc*metric[a]*val
                M[i][k]=M[k][i]=entry
        yield {'twice_total_spin':tJ,'ranks':ranks,'metric_diag':metric_diag,'matrix':M}

def positive_definite_ldl(matrix):
    M=[row[:] for row in matrix]; pivots=[]
    for k in range(len(M)):
        pivot=M[k][k]
        assert pivot>0,(k,pivot)
        pivots.append(pivot)
        for a in range(k+1,len(M)):
            for b in range(a,len(M)):
                value=M[a][b]-M[a][k]*M[k][b]/pivot
                M[a][b]=M[b][a]=value
    return pivots

def verify():
    tj=25; d=26; kap=F(675,4)
    weights=[0]*20+[6788205,71498265,208578382,
                    411158641,677396655,1004978100]
    assert len(weights)==d and all(x>=0 for x in weights)
    w=[F(x,sum(weights)) for x in weights]
    magnetic=[F(a)-F(tj,2) for a in range(d)]
    R1=sum(m*x for m,x in zip(magnetic,w))**2/kap
    R2=(sum((3*m*m-kap)*x for m,x in zip(magnetic,w)))**2/(kap*(4*kap-3))
    lo=F(749,1000);hi=F(751,1000);mid=(lo+hi)/2
    upper=F(103,1000);alpha=F(9,16)
    eta=2*alpha-alpha**2-2*alpha**2*upper/(1-alpha)
    assert eta==F(147753,224000)
    radicand=F(4,3)*lo*(1-lo);precision=10**12
    rt=isqrt(radicand.numerator*precision**2//radicand.denominator)+1
    root_upper=F(rt,precision)
    assert root_upper**2>radicand
    margin1=eta*R1*(1-hi/kap)**2-root_upper-hi/(2*kap)
    margin2=eta*R2*(1-3*hi/kap)**2-hi*(4*kap-3)/(10*kap)
    assert margin1==F(1190954478901902176500645827208927,
                     169424458387340266868625000000000000)
    assert margin2==F(575608976455761605724585146833,
                     2657080352780523684000000000000000)
    assert margin1>0 and margin2>0
    count=0;physical_dimension=0
    for left,center,right in zip(exact_blocks(tj,lo,weights),
                                 exact_blocks(tj,mid,weights),
                                 exact_blocks(tj,hi,weights)):
        tJ=center['twice_total_spin'];diag=center['metric_diag']
        assert left['twice_total_spin']==tJ==right['twice_total_spin']
        assert left['metric_diag']==diag==right['metric_diag']
        size=len(diag);physical_dimension+=(tJ+1)*size
        lows=[]
        for which in range(3):
            if which==0:matrix=left['matrix']
            elif which==2:matrix=right['matrix']
            else:
                matrix=[[2*center['matrix'][a][b]
                         -(left['matrix'][a][b]+right['matrix'][a][b])/2
                         for b in range(size)] for a in range(size)]
            slack=[[(upper*diag[a] if a==b else F(0))-matrix[a][b]
                    for b in range(size)] for a in range(size)]
            pivots=positive_definite_ldl(slack)
            normalized=min(x/y for x,y in zip(pivots,diag))
            scaled=normalized*10**9
            lower=scaled.numerator//scaled.denominator
            assert lower>0
            count+=len(pivots);lows.append(lower)
        print(tJ,size,*lows,flush=True)
    assert count==1518 and physical_dimension==d*(d*d-1)==17550
    print('PASS:',count,'positive exact rational LDL pivots')
    print('Response margins:',margin1,margin2)

if __name__=='__main__':
    verify()

\end{lstlisting}
\fi

\subsection{Four lower-spin endpoint certificates}
\label{program:pure-endpoint}

For $j=31/2,16,33/2,17$, the code constructs $198$ highest-weight blocks with $3367$ positive rational pivots. Their represented dimensions are $32736$, $35904$, $39270$, and $42840$. The bound $1399/10000$ and the dimension-explicit derivative estimate in the proof give the common interval $1-10^{-12}\le p\le1$.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
"""Exact rational lower-spin pure-endpoint LS certificate.
Every physical spin j>=31/2 has the stated capacity on
p in [1-10^-12,1], combining these four finite certificates
with the already verified j>=35/2 endpoint and j>=18 all-p results.
This standalone file verifies the new j=31/2,16,33/2,17 cases.
Only Python's standard library is required.
"""
from fractions import Fraction as F
from math import comb, factorial, isqrt

def rational_spin_data(tj, weights):
    d=tj+1; spin=F(tj,2); kap=spin*(spin+1)
    magnetic=[F(a)-spin for a in range(d)]
    metric=[F(comb(tj,a)) for a in range(d)]
    w=[F(x,sum(weights)) for x in weights]
    polynomials=[[F(1)]*d,magnetic]
    for ell in range(1,tj):
        beta=F(ell*ell*(d*d-ell*ell),4*(4*ell*ell-1))
        polynomials.append([magnetic[a]*polynomials[ell][a]
                            -beta*polynomials[ell-1][a] for a in range(d)])
    for ell in range(d):
        P=polynomials[ell]
        for a,m in enumerate(magnetic):
            value=F(0)
            if a:value+=(kap-m*(m-1))*(P[a]-P[a-1])
            if a+1<d:value+=(kap-m*(m+1))*(P[a]-P[a+1])
            assert value==ell*(ell+1)*P[a]
        for other in range(ell):
            assert sum(x*y for x,y in zip(P,polynomials[other]))==0
    bands={}; norms={}; frame={}
    for ell in range(1,d):
        diag=polynomials[ell]
        h=sum(x*x for x in diag)
        moment=sum(x*y for x,y in zip(w,diag))
        D=F(d*d,2*ell+1)*moment*moment/h
        if D==0:
            continue
        frame[ell]=D
        bands[ell,0]=diag
        norms[ell,0]=h
        for mm in range(1,ell+1):
            last=bands[ell,mm-1]
            band=[F(0)]*d
            for a in range(d-mm):
                band[a]=(a+mm)*last[a]-(a+1)*last[a+1]
            bands[ell,mm]=band
            norms[ell,mm]=h*F(factorial(ell+mm),factorial(ell-mm))
            neg=[F(0)]*d
            for a in range(mm,d):
                neg[a]=(-1)**mm*metric[a]/metric[a-mm]*band[a-mm]
            bands[ell,-mm]=neg
            norms[ell,-mm]=norms[ell,mm]
        for mm in range(-ell,ell+1):
            actual=sum(metric[a+mm]/metric[a]*bands[ell,mm][a]**2
                       for a in range(d) if 0<=a+mm<d)
            assert actual==norms[ell,mm]
    return d,spin,kap,magnetic,metric,bands,norms,frame

def highest_weight(spin, total, ell):
    # Original operator-index magnetic weight mm; input weight total+mm.
    maximum=int(spin-total)
    assert maximum<=ell
    coefficients={-ell:F(1)}
    for mm in range(-ell,maximum):
        input_index=int(spin+total+mm)
        ratio=F(input_index+1)
        if mm>=0:
            ratio/=F((ell-mm)*(ell+mm+1))
        coefficients[mm+1]=coefficients[mm]*ratio
    return coefficients

def exact_blocks(tj,p,weights):
    d,spin,kap,mag,metric,bands,norms,frame=rational_spin_data(tj,weights)
    multiplier={ell:1-p*ell*(ell+1)/(2*kap) for ell in frame}
    def product_entry(ell,mm,other,nn,a,b):
        # Y=B_(other,nn)^dagger B_(ell,mm), at output a,input b.
        k=b+mm
        if not(0<=a<d and 0<=b<d and 0<=k<d) or k!=a+nn:
            return F(0)
        return metric[k]/metric[a]*bands[other,nn][a]*bands[ell,mm][b]
    for tJ in range(tj%2,3*tj+1,2):
        total=F(tJ,2)
        ranks=[ell for ell in frame if abs(spin-ell)<=total<=spin+ell]
        if not ranks:
            continue
        hs={ell:highest_weight(spin,total,ell) for ell in ranks}
        metric_diag=[]
        for ell in ranks:
            s=F(0)
            for mm,c in hs[ell].items():
                a=int(spin+total+mm)
                s+=c*c*metric[a]*norms[ell,mm]/frame[ell]
            assert s>0
            metric_diag.append(s)
        M=[[F(0) for _ in ranks] for _ in ranks]
        for i,ell in enumerate(ranks):
            for k,other in enumerate(ranks[:i+1]):
                entry=F(0)
                for mm,c in hs[ell].items():
                    a=int(spin+total+mm)
                    for nn,cc in hs[other].items():
                        b=int(spin+total+nn)
                        here=product_entry(ell,mm,other,nn,a,b)
                        val=(1-p+p*mag[a]*mag[b]/kap
                             -multiplier[ell]*multiplier[other])*here
                        if a and b:
                            val+=p*F(a*(d-b),2)/kap*product_entry(
                                ell,mm,other,nn,a-1,b-1)
                        if a+1<d and b+1<d:
                            val+=p*F((d-1-a)*(b+1),2)/kap*product_entry(
                                ell,mm,other,nn,a+1,b+1)
                        entry+=c*cc*metric[a]*val
                M[i][k]=M[k][i]=entry
        yield {'twice_total_spin':tJ,'ranks':ranks,'metric_diag':metric_diag,'matrix':M}

def positive_definite_ldl(matrix):
    M=[row[:] for row in matrix]; pivots=[]
    for k in range(len(M)):
        pivot=M[k][k]
        assert pivot>0,(k,pivot)
        pivots.append(pivot)
        for a in range(k+1,len(M)):
            for b in range(a,len(M)):
                value=M[a][b]-M[a][k]*M[k][b]/pivot
                M[a][b]=M[b][a]=value
    return pivots


def verify_new(tj):
    assert tj in [31,32,33,34]
    d=tj+1; j=F(tj,2); kap=j*(j+1)
    weights=[262640185,177259353,28674695,295659]+[0]*(d-9)+[177,676667,46234251,196742164,287476850]
    w=[F(x,sum(weights)) for x in weights]
    magnetic=[F(a)-j for a in range(d)]
    R1=sum(m*x for m,x in zip(magnetic,w))**2/kap
    R2=sum((3*m*m-kap)*x for m,x in zip(magnetic,w))**2/(kap*(4*kap-3))
    endpoint_upper=F(1399,10000); interval_upper=F(7,50)
    alpha=F(21,40); delta=F(1,10**12)
    assert endpoint_upper+6*d*d*delta<interval_upper
    eta=2*alpha-alpha*alpha-2*alpha*alpha*interval_upper/(1-alpha)
    margin1=eta*R1*(1-1/kap)**2-2*F(1,10**6)-1/(2*kap)
    margin2=eta*R2*(1-3/kap)**2-(4*kap-3)/(10*kap)
    assert margin1>0 and margin2>0
    count=0;dimension=0;blocks=0;minimum=None
    for item in exact_blocks(tj,F(1),weights):
        diag=item['metric_diag'];matrix=item['matrix'];n=len(diag)
        slack=[[(endpoint_upper*diag[a] if a==b else F(0))-matrix[a][b] for b in range(n)] for a in range(n)]
        pivots=positive_definite_ldl(slack)
        ratio=min(x/y for x,y in zip(pivots,diag))
        if minimum is None or ratio<minimum:minimum=ratio
        count+=n;dimension+=(item['twice_total_spin']+1)*n;blocks+=1
        print('block',tj,item['twice_total_spin'],n,'PASS',flush=True)
    assert dimension==d*(d*d-1)
    print('PASS spin',tj,'/2:',blocks,'blocks,',count,'positive pivots; dimension',dimension,flush=True)
    print('eta',eta,'margin1',margin1,'margin2',margin2,flush=True)
    print('normalized pivot lower',minimum,flush=True)
    return dict(twice_j=tj,blocks=blocks,pivots=count,dimension=dimension,endpoint_variance_upper=str(endpoint_upper),interval_variance_upper=str(interval_upper),alpha=str(alpha),eta=str(eta),interval=['999999999999/1000000000000','1'],response_margins=[str(margin1),str(margin2)],minimum_normalized_pivot=str(minimum),status='PASS')

if __name__=='__main__':
    import sys,json
    from pathlib import Path
    cases=[int(x) for x in sys.argv[1:]] or [31,32,33,34]
    results=[verify_new(tj) for tj in cases]
    destination=Path(__file__).with_name('pure_endpoint_exact_'+ '_'.join(map(str,cases))+'.json')
    destination.write_text(json.dumps(results,indent=2)+'\n')

\end{lstlisting}
\fi

\subsection{Four- and five-error Weyl certificates}
\label{program:finite-cloud}

Exact rational moments of the positive seed prove the endpoint certificates at $d=128$ and $d=448$. The code checks all eight plaquette and twelve cross difference directions, using rational bounds on the path-overlap radicals. Monotonicity in $d$ extends the endpoint margins to the full stated dimension ranges.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
#!/usr/bin/env python3
"""Exact rational certificates for four- and five-error Weyl families.

The analytic proof establishes uniformity in d and all probabilities.
This checker verifies the finite moment identities, graph path lengths,
and the rational endpoint comparisons. The only transcendental bound
used in the endpoint proof is pi^2 < 10.
"""
from fractions import Fraction as F
from pathlib import Path
import json
import os

def window_data(v):
    k=len(v)
    S=sum(x*x for x in v)
    a={u:F(sum(v[i]*v[i-u] for i in range(max(0,u),min(k,k+u))),S)
       for u in range(1-k,k)}
    return S,a,sum(x*x for x in a.values()),sum(u*u*x*x for u,x in a.items())

def lower_frame(v,u,z,d):
    S,a,_,_=window_data(v)
    k=len(v)
    inds=[b for b in range(k) if 0<=b-z<k]
    center=F(min(inds)+max(inds),2)
    M0=sum(v[b]*v[b-z] for b in inds)
    M2=sum(v[b]*v[b-z]*(F(b)-center)**2 for b in inds)
    lower=a[u]/S*(M0-F(u*u,2)*F(40,d*d)*M2)
    assert lower>0
    return lower*lower,{"M0":str(M0),"M2":str(M2),"character_lower":str(lower)}

def directions_and_paths(points):
    pts=set(points)
    diffs={tuple(b[i]-a[i] for i in range(2)) for a in pts for b in pts if a!=b}
    paths={}
    for t in diffs:
        seen=set()
        lengths=[]
        for a in pts:
            prev=(a[0]-t[0],a[1]-t[1])
            if prev not in pts:
                b=a;count=0
                while b in pts:
                    assert b not in seen
                    seen.add(b);count+=1
                    b=(b[0]+t[0],b[1]+t[1])
                lengths.append(count)
        assert seen==pts
        paths[t]=max(lengths)
    return paths

square={(0,0),(1,0),(0,1),(1,1)}
square_paths=directions_and_paths(square)
assert len(square_paths)==8 and set(square_paths.values())=={2}
v=(1,2,3,3,2,1);d=128;alpha=F(2,3)
S,a,S0,S2=window_data(v)
assert (S,S0,S2)==(28,F(729,196),F(1551,196))
variance=F(20,d*d)*S0*S2
assert variance==F(5653395,157351936)
eta=2*alpha-alpha*alpha-2*alpha*alpha*variance/(1-alpha)
assert eta==F(140391751,177020928)>F(19,24)
square_frames={t:lower_frame(v,*t,d) for t in square_paths}
min_frame=min(pair[0] for pair in square_frames.values())
assert min_frame==F(408480765625,644513529856)>F(19,30)
multiplier=1-F(40,d*d)
assert multiplier==F(2043,2048)>F(399,400)
simple_margin=F(19,24)*F(19,30)*F(399,400)-F(1,2)
assert simple_margin==F(13,96000)>0
square_result={
    "dimension_domain":"every integer d>=128",
    "probability_domain":"the full four-error simplex",
    "error_indices":sorted(square),
    "seed":v,"seed_squared_norm":S,
    "S0":str(S0),"S2":str(S2),
    "variance_upper":str(variance),"alpha":str(alpha),
    "eta_lower":str(eta),"minimum_visible_frame_lower":str(min_frame),
    "visible_multiplier_square_lower":str(multiplier),
    "simple_comparison_margin":str(simple_margin),
    "translation_path_vertex_counts":{str(t):n for t,n in sorted(square_paths.items())},
    "overlap_moments":{str(t):row[1] for t,row in sorted(square_frames.items())},
}

cross={(0,0),(1,0),(-1,0),(0,1),(0,-1)}
cross_paths=directions_and_paths(cross)
assert len(cross_paths)==12
for t,n in cross_paths.items():
    assert n==(3 if abs(t[0])+abs(t[1])==1 else 2)
v=(1,2,3,4,4,3,2,1);d=448;alpha=F(3,4)
S,a,S0,S2=window_data(v)
assert (S,S0,S2)==(60,F(481,100),F(15463,900))
variance=F(40,d*d)*S0*S2
assert variance==F(1062529,64512000)
eta=2*alpha-alpha*alpha-2*alpha*alpha*variance/(1-alpha)
assert eta==F(12377471,14336000)
assert F(442,625)**2>F(1,2)
cross_frames={t:lower_frame(v,*t,d) for t in cross_paths}
group_specs=[
    ("unit_axis",lambda t:abs(t[0])+abs(t[1])==1,F(40,d*d),F(442,625)),
    ("doubled_axis",lambda t:max(abs(t[0]),abs(t[1]))==2,F(160,d*d),F(1,2)),
    ("diagonal",lambda t:abs(t[0])==abs(t[1])==1,F(40,d*d),F(1,2)),
]
rows={}
for name,select,loss,environment in group_specs:
    fs=[pair[0] for t,pair in cross_frames.items() if select(t)]
    assert len(fs)==4
    frame=min(fs);receiver=1-loss
    margin=eta*frame*receiver-environment
    assert margin>0
    rows[name]={
        "frame_lower":str(frame),"multiplier_square_lower":str(receiver),
        "environment_upper":str(environment),"comparison_margin":str(margin),
    }
assert rows["unit_axis"]["frame_lower"]==str(F(40265639569,46242201600))
assert rows["doubled_axis"]["frame_lower"]==str(F(53186045641,90634715136))
assert rows["diagonal"]["frame_lower"]==str(F(493266024241,650280960000))
assert min(F(row["comparison_margin"]) for row in rows.values())==F(
    16964295981839968079,2716485313420591104000)
cross_result={
    "dimension_domain":"every integer d>=448",
    "probability_domain":"the full five-error simplex",
    "error_indices":sorted(cross),
    "seed":v,"seed_squared_norm":S,
    "S0":str(S0),"S2":str(S2),
    "variance_upper":str(variance),"alpha":str(alpha),"eta_lower":str(eta),
    "comparison_rows":rows,
    "translation_path_vertex_counts":{str(t):n for t,n in sorted(cross_paths.items())},
    "overlap_moments":{str(t):row[1] for t,row in sorted(cross_frames.items())},
}
artifact={"status":"PASS","arithmetic":"exact integer and rational arithmetic",
          "plaquette":square_result,"cross":cross_result}
out = Path(__file__).with_suffix(".json")
if out.exists() and "user.library-file-id" in os.listxattr(out):
    raise RuntimeError("Refusing to overwrite a saved artifact; run in a fresh directory.")
out.write_text(json.dumps(artifact,indent=2)+"\n")
print(json.dumps({
    "status":artifact["status"],
    "plaquette_dimension_domain":square_result["dimension_domain"],
    "plaquette_comparison_margin":square_result["simple_comparison_margin"],
    "cross_dimension_domain":cross_result["dimension_domain"],
    "cross_comparison_rows":rows,
},indent=2))
\end{lstlisting}
\fi

\subsection{Correlated-spin frame certificate}
\label{program:correlated-spin}

For $f_j(m)=m^8(j+m)^2$, exact polynomial coefficients after $d=79+u$ prove $R_1\ge81/100$, $R_2\ge111/200$, $T\le11$, and $C\le100$ for every $j\ge39$. The complete frame through degree ten is included. The arbitrary-pattern proof then uses the separately displayed exact margin $8771075/44694503424>0$.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
"""Exact frame certificate for the correlated-spin theorem.

All inputs are contained here. Requires SymPy. No sampling is used.
The proof of the representation-theoretic formulas is in the article.
"""
from pathlib import Path
import json
import sympy as s

d, m, u = s.symbols('d m u')
j = (d-1)/2
kappa = (d*d-1)/4
moments = {r: s.expand((s.bernoulli(r+1,(d+1)/2)
                      -s.bernoulli(r+1,(1-d)/2))/(r+1))
           for r in range(21)}
def trace(polynomial):
    return s.factor(sum(c*moments[a[0]]
                        for a,c in s.Poly(s.expand(polynomial),m).terms()))
def casimir(polynomial):
    return s.expand((kappa-m*(m-1))*(polynomial-polynomial.subs(m,m-1))
                   +(kappa-m*(m+1))*(polynomial-polynomial.subs(m,m+1)))
f = m**8*(j+m)**2
normalizer = trace(f)
P = [s.Integer(1),m,m*m-kappa/3]
for ell in range(3):
    assert s.expand(casimir(P[ell])-ell*(ell+1)*P[ell]) == 0
    for smaller in range(ell):
        assert s.cancel(trace(P[ell]*P[smaller])) == 0
R = {ell: s.factor(d*trace(f*P[ell])**2/
                  (normalizer**2*(2*ell+1)*trace(P[ell]**2)))
     for ell in [1,2]}
C = s.factor(d*trace(f*casimir(f))/normalizer**2)
T = s.factor(d*trace(f*f)/normalizer**2)
proofs = {}
for name,difference in [('rank_one',R[1]-s.Rational(81,100)),
                        ('rank_two',R[2]-s.Rational(111,200)),
                        ('Casimir_sum',100-C),('frame_sum',11-T)]:
    num,den = s.fraction(s.cancel(difference))
    if s.Poly(den,d).LC() < 0:
        num,den = -num,-den
    nc = s.Poly(num.subs(d,79+u),u).all_coeffs()
    dc = s.Poly(den.subs(d,79+u),u).all_coeffs()
    assert all(c>0 for c in nc),name
    assert all(c>0 for c in dc),name
    proofs[name] = {'difference':str(difference),
                   'shifted_numerator_coefficients':list(map(str,nc)),
                   'shifted_denominator_coefficients':list(map(str,dc))}
    print(name, 'PASS: positive shifted coefficients',len(nc),len(dc))
eta = s.Rational(55,64)-s.Rational(25,12)*s.Rational(25,384)
assert eta == s.Rational(3335,4608)
margin = eta*s.Rational(511,512)**2-s.Rational(80,111)
assert margin == s.Rational(8771075,44694503424) > 0
assert s.Rational(175,243) < s.Rational(3,4)
assert s.Rational(50,81*1560) < s.Rational(1,1000)
assert s.Rational(3,4)**2+s.Rational(1,1000)**2 < s.Rational(80,111)
assert s.Rational(367*369,4) >= 1536*2*11
assert 183*184 < 1536*2*11
result = {'status':'PASS','frame_domain':'all physical j>=39',
          'correlated_domain':
              'r>=1; every j_i>=39; sum_i p_i/[j_i(j_i+1)] '
              '<=1/[1536*11**(r-1)]',
          'exact_margin':str(margin),'proofs':proofs}
Path(__file__).with_suffix('.json').write_text(json.dumps(result,indent=2)+'\n')
print('PASS: correlated-spin comparison margin',margin)
\end{lstlisting}
\fi

\subsection{Symmetric-generator exact certificates}
\label{sec:su-certificate-program}

Rational comparisons verify the mixed degree-12/13 kernel at $s=99$ for all probabilities, the degree-17 kernel at $86\le s\le98$ for $p\ge93/100$, the monotone extensions, and all constants in Proposition~\ref{thm:su-general-exact}. The closed energy formula is also checked against its exact finite sum in $330$ instances; its general validity is established analytically above.

The following standalone Python program uses only integer and rational
arithmetic. It verifies the finite \(SU(3)\) inequalities, the general
\(SU(k)\) comparison constants, and diagnostic instances of the closed
Dirichlet-energy identity. The proofs above supply the monotonicity and
all-dimension arguments; the finite checks do not replace them.

\ifprintcertificatecode
\begin{lstlisting}[language=Python]
#!/usr/bin/env python3
"""Exact scalar certificates for symmetric SU(k) generator channels.
Standard library only. These finite comparisons accompany analytic
representation and monotonicity proofs; numerical capacity optimization is
not used. The degree is s, the group parameter k, and the cutoff L.
"""
from fractions import Fraction as F
from math import comb
import json


def berezin(s,k,ell):
    if ell>s:return F(0)
    value=F(1)
    for t in range(ell):value*=F(s-t,s+k+t)
    return value


def harmonic_dimension(k,ell):
    if ell==0:return 1
    return comb(k+ell-1,ell)**2-comb(k+ell-2,ell-1)**2


def casimir(s,k):return F(s*(k-1)*(s+k),2*k)


def spectral_energy(k,L):
    return sum(harmonic_dimension(k,l)*l*(l+k-1)*berezin(L,k,l)**2 for l in range(1,L+1))


def closed_energy(k,L):
    return F((k-1)*L,2)*F(comb(L+k-1,k-1)**2,comb(2*L+k-1,k-1))


def all_noise_99():
    s=99;k=3;C=casimir(s,k)
    weights=[F(1,3)*berezin(12,k,l)+F(2,3)*berezin(13,k,l) for l in range(14)]
    M=sum((l+1)**3*l*(l+2)*berezin(s,k,l)*weights[l]**2/C for l in range(1,14))
    variance_slack=F(217,2500)-M
    assert variance_slack>F(3,100000)
    R=s*(s+3)
    monotone=(2*s+3)*F(R-180,R)-195
    assert monotone==F(452,187)>0
    F1=berezin(s,k,1)*weights[1]**2*(1-F(3,2)/C)**2
    F2=berezin(s,k,2)*weights[2]**2*(1-F(4)/C)**2
    assert weights[1]==F(97,120) and weights[2]==F(577,1020)
    A1=F(1,5)+F(27,10*s*(s+3));assert A1==F(749,3740)
    a=F(55,64)*F1;b=F(217,1200)*F1+A1
    adjoint_margin=8*a*(a-b)-1
    second_margin=F(3257,4800)*F2-F(1,5)
    assert a>b>0
    assert adjoint_margin>F(4,10000)
    assert second_margin>F(4,100000)
    return {'status':'PASS','degree':s,'dimension':5050,
            'variance_slack':str(variance_slack),'monotonicity_margin':str(monotone),
            'a':str(a),'b':str(b),'F1':str(F1),'F2':str(F2),
            'adjoint_margin':str(adjoint_margin),'adjoint_margin_float':float(adjoint_margin),
            'second_margin':str(second_margin),'second_margin_float':float(second_margin)}


def high_noise_86():
    k=3;L=17;alpha=F(5,11);variance_bound=F(29,125)
    eta=2*alpha-alpha**2-2*alpha**2*variance_bound/(1-alpha)
    assert eta==F(956,1815)
    cases=[]
    for s in range(86,99):
        C=casimir(s,k)
        v=sum((l+1)**3*berezin(s,k,l)*berezin(L,k,l)**2*
              (1-(1-F(l*(l+2),2)/C)**2) for l in range(1,L+1))
        assert F(L*(L+2),2)/C<1
        assert variance_bound-v>F(1,4000)
        cases.append({'s':s,'variance':str(v),'slack':str(variance_bound-v)})
    s=86;C=casimir(s,k);p0=F(93,100)
    F1=berezin(s,k,1)*berezin(L,k,1)**2*(1-F(3,2)/C)**2
    F2=berezin(s,k,2)*berezin(L,k,2)**2*(1-F(4)/C)**2
    A1=F(1,5)+F(27,10*s*(s+3));assert A1<F(1,4)
    h=eta*F1-p0*A1
    adjoint_margin=h*h-p0*(1-p0)/2
    second_margin=eta*F2-F(1,5)
    assert h>0 and adjoint_margin>F(19,100000)
    assert second_margin>F(9,10000)
    return {'status':'PASS','degrees':list(range(86,99)),'dimension_at_86':3828,
            'p_interval':['93/100','1'],'eta':str(eta),'cases':cases,
            'adjoint_squared_margin':str(adjoint_margin),
            'adjoint_squared_margin_float':float(adjoint_margin),
            'second_margin':str(second_margin),'second_margin_float':float(second_margin)}


def general_constants():
    first=F(4,5)*F(20,21)*F(4,5)**2*F(99,100)**2-F(47,100)
    second=F(4,5)*F(295,336)*F(11,20)**2*F(99,100)**2-F(1,5)
    assert first==F(3463,437500)>0
    assert second==F(923113,112000000)>0
    a=F(1,5)+F(1,1400);q=F(47,100)
    assert (2*q-a)**2-a*a-F(1,2)==F(219,35000)>0
    a=F(1,4)
    assert (2*q-a)**2-a*a-F(4,15)==F(551,3750)>0
    assert 60*F(25,9)**2-210==F(6830,27)>0
    return {'status':'PASS','sector1_margin':str(first),'sector2_margin':str(second)}


def run():
    count=0
    for k in range(3,14):
        for L in range(1,31):
            assert spectral_energy(k,L)==closed_energy(k,L)
            count+=1
    return {'status':'PASS','all_noise_99':all_noise_99(),
            'high_noise_86':high_noise_86(),'general_k':general_constants(),
            'closed_energy_exact_diagnostic_cases':count}


if __name__=='__main__':print(json.dumps(run(),indent=2))
\end{lstlisting}
\fi

\section{Methods that do not settle the remaining capacity questions}
\label{sec:article-unsuccessful}

This section records structural obstructions and unsuccessful
sufficient tests. It distinguishes failure of a proposed optimizer
from failure of a certificate, and both from a proof of
nonadditivity. The obstructions concern the displayed generators, capacity
converses, and unresolved endpoints; established facts retain their
prior attributions.

\subsection{A known obstruction to commuting-generator approximations}
\label{sec:article-topological}

Small variance does not mean that the displayed spin generators are
close to a commuting triple. The standard fuzzy-sphere obstruction
\cite{HastingsLoring2010AlmostCommuting} gives, for
\(H_a=J_a/\sqrt{j(j+1)}\),
\[
 \|[H_a,H_b]\|_\infty=\frac1{j+1}\quad(a\ne b),\qquad
 \max_a\|H_a-Y_a\|_\infty\ge\frac13\sqrt{\frac j{j+1}}
\]
for every commuting Hermitian triple \((Y_x,Y_y,Y_z)\) of the same
matrix size. A short proof uses the Pauli matrices
\(\varsigma_x,\varsigma_y,\varsigma_z\) and defines
\(B_H=\sum_a\varsigma_a\otimes H_a\) and
\(B_Y=\sum_a\varsigma_a\otimes Y_a\). The operator \(B_H\) has eigenvalues
\(\sqrt{j/(j+1)}\) and \(-\sqrt{(j+1)/j}\), with multiplicities
\(2j+2\) and \(2j\). Its signature is two. A commuting triple gives
a direct sum of traceless two-by-two matrices, whose signature is zero
when invertible. The bound
\(\|B_H-B_Y\|_\infty\le3\max_a\|H_a-Y_a\|_\infty\) and stability
of the signature within the spectral gap prove the assertion.

This is a known generator-level obstruction, not a separation from
every Hadamard dilation. Small EB distance of the complement allows
an approximate Hadamard extension by Stinespring continuity
\cite{KretschmannSchlingemannWerner2008}; that extension can change the
output space and Kraus representation. Such approximations give
capacity bounds. The exact capacity here uses the all-block comparison.

\subsection{Local curvature cannot replace the global comparison}

At the uniform input, the quadrupole part of the LS environmental
response commutes with its reference state. Its geometric and
Bogoliubov--Kubo--Mori forms therefore agree. With
\(\kappa=j(j+1)\), a positive coherent-information Hessian direction
occurs if
\[
 e_2>b_2^2,\qquad
 e_2=\frac{p(4\kappa-3)}{10\kappa},\qquad
 b_2=1-\frac{3p}{\kappa}.
\]
Solving this elementary quadratic gives
\[
 \begin{array}{c|c}
 j&\text{a range where the uniform input is not a one-use maximum}\\ \hline
 3/2&p>(6-\sqrt{11})/4\\
 2&p>(27-\sqrt{329})/10 .
 \end{array}
\]
A single-letter proof in these ranges would need a different
optimizer or a different formula.

At \(j=3/2\) and \(p=3/4\), this failure has a simple explicit
witness. In magnetic order \(3/2,1/2,-1/2,-3/2\), take
\[
 \rho_* = \operatorname{diag}(3/8,1/8,1/8,3/8).
\]
Its spin moments are
\(\Tr(\rho_*J_z^2)=7/4\) and
\(\Tr(\rho_*J_x^2)
 =\Tr(\rho_*J_y^2)=1\).
The first moments and off-diagonal second moments vanish.
Direct application of the Kraus operators gives
\[
 \operatorname{spec}\mathcal N_{3/2,3/4}(\rho_*)
 =(3/10,1/5,1/5,3/10),\qquad
 \operatorname{spec}\mathcal E_{3/2,3/4}(\rho_*)
 =(1/4,1/5,1/5,7/20).
\]
Consequently
\begin{equation}
 \Ic(\rho_*,\mathcal N_{3/2,3/4})
 =\frac{7\log_2 7+5\log_2 5-12\log_2 6}{20}
 =0.0120787460093\ldots>0.
 \label{eq:article-spin32-witness}
\end{equation}
The strict inequality follows from strict convexity of
\(x\log_2 x\) at \(5,6,7\).
The uniform input instead has coherent information zero.
This is a positive lower bound on quantum capacity and an
explicit obstruction to the uniform-optimizer formula at this
point; it does not establish a single-letter capacity formula.

Conversely, nonpositive local curvature is not a proof of global
optimality. Ref.~\cite{Das2026LocalAnalysis} gives a finite-distance coding
advantage before local instability. In our small-spin searches,
failure of an explicit positive-frame test is also insufficient
to prove nonadditivity. The test is a sufficient condition.

\subsection{Why the row and column variance bounds lose information}

A valid variance constant is the maximum over product vectors of
the auxiliary Gram operator. It allows arbitrary complex
coefficients, whereas the criterion only needs Hermitian
perturbations. The row and column norms bound it
after dropping part of that product constraint. A failed row
bound therefore does not exclude a smaller product expectation.
The partial-transpose refinement in
Lemma~\ref{prop:article-product-variance} keeps more of this
geometry and certifies dimension \(26\).
There is no claim that this relaxation is optimal.
Numerical searches at still smaller spins are not used as
impossibility results or as proofs of a capacity formula.

The partial transpose in this method acts on an auxiliary
coefficient register. It is unrelated to assuming that
\(\omega_\N\) or \(\omega_\E\) is PPT. In particular, its success
is compatible with positive complementary quantum capacity.

\subsection{A limitation of the scalar column-variance certificate}
\label{sec:rev-column-barrier}

\begin{proposition}[Optimal dimension exponent within one certificate]
\label{prop:rev-column-exponent}
Consider the uniform square-box channel with $k\ge8$ and $d\ge k^2$.
Suppose a Weyl-covariant positive measurement, with normalized frame
multipliers $0\le f_t\le1$, certifies the channel through
\[
 \eta |\lambda_t|^2 f_t\ge e_t\quad(t\ne0),\qquad
 \eta=2\alpha-\alpha^2-
 \frac{2\alpha^2}{1-\alpha}v_{\rm col},\qquad
 v_{\rm col}=\sum_{t\ne0}f_t(1-|\lambda_t|^2)
\]
for some $0<\alpha<1$.  Then necessarily
\[
 d^2\ge\frac{k^{15/2}}{2048}.
\]
This limitation concerns the specified scalar column-variance
certificate.  It does not apply to all positive-frame methods, the
product-vector or PPT refinements, or the physical capacity itself.
\end{proposition}

\begin{proof}
At $t=(1,0)$ the environmental response is $1-1/k$.
Since $|\lambda_t|^2f_t\le1$, one has $1-\eta\le1/k$.
Writing $b=1-\alpha$ gives
\[
 b^2+\frac{2(1-b)^2v_{\rm col}}b\le\frac1k.
\]
Thus $b\le1/\sqrt k\le1/2$ and
$v_{\rm col}\le2k^{-3/2}$.

Choose integer displacements
$\lceil k/4\rceil\le u\le\lfloor k/2\rfloor$ and
$0\le v\le\lfloor k/2\rfloor$.  There are at least $k^2/16$
such modes, and $e_{(u,v)}\ge1/4$.  Hence the assumed comparison
forces $f_{(u,v)}\ge1/4$.
For independent uniform $A,A'\in\{0,\ldots,k-1\}$, the condition
$d\ge k^2$ makes $|2\pi u(A-A')/d|\le\pi$.  Therefore
\[
 1-\left|\frac1k\sum_{a=0}^{k-1}e^{2\pi iau/d}\right|^2
 \ge\frac{2}{\pi^2}\frac{4\pi^2u^2}{d^2}
                   \mathbb E(A-A')^2
 =\frac{4(k^2-1)u^2}{3d^2}
 \ge\frac{k^4}{16d^2}.
\]
The two-coordinate multiplier is a product, so the same lower bound
holds for $1-|\lambda_{(u,v)}|^2$.  Summing over these modes yields
$v_{\rm col}\ge k^6/(1024d^2)$.  Combining the upper and lower
variance bounds proves the result.
\end{proof}

\subsection{Separation from a published reduced recovery certificate}
\label{sec:rev-recovery-certificate-separation}

Das's reduced recovery inequality
\cite[Eq.~(S109) and Lemma~S5]{Das2026LocalAnalysis} implies the
necessary comparison below. Let \(\mathsf H_0\) be the real Hilbert
space of traceless Hermitian input operators, with the unscaled
Hilbert--Schmidt inner product. Let
\(\mathcal R:\mathcal L(B)\to\mathcal L(A)\) be a CPTP recovery
channel satisfying
\((\mathcal R\circ\mathcal N)(\mathbb{1}_d/d)=\mathbb{1}_d/d\).
Let \(\gamma=\mathcal E(\mathbb{1}_d/d)\) be the environmental
reference state, with inverse powers restricted to its support.
Define the linear maps
\[
 P_0(X)=X-\Tr[X]\mathbb{1}_d/d,\qquad
 \mathcal S_\gamma(Y)=\gamma^{-1/2}Y\gamma^{-1/2},\qquad
 T=(\mathcal R\circ\mathcal N)|_{\mathsf H_0}.
\]
Here \(P_0\) is the orthogonal projection onto \(\mathsf H_0\);
\(\mathcal S_\gamma\) is completely positive but generally not
trace preserving. The environmental response operator is
\[
 C_{\mathcal E}
 =\left.
 P_0\circ\mathcal E^\dagger\circ\mathcal S_\gamma
       \circ\mathcal E\circ P_0
 \right|_{\mathsf H_0}.
\]
If \(D\succeq0\) is the measurement operator on
\(\mathsf H_0\) in that certificate, its necessary inequality is
\[
 C_{\mathcal E}\preceq
 T^\dagger\circ D\circ
       (\operatorname{id}_{\mathsf H_0}+D)^{-1}\circ T.
\]
The maps \(D,T,C_{\mathcal E}\) act on operator Hilbert space;
they are not asserted to be quantum channels. The order here is
the ordinary L\"owner order on that Hilbert space, not CP order.
Dropping the source inequality's scalar prefactor \(\eta^2\le1\)
only weakens its requirement, which suffices for the obstruction.

For an equal-dimensional unital center,
\(\mathcal R\circ\mathcal N\) is unital and trace preserving.
Kadison's inequality therefore gives
\(T^\dagger\circ T\preceq\operatorname{id}_{\mathsf H_0}\).
Since
\(D\circ(\operatorname{id}_{\mathsf H_0}+D)^{-1}
\preceq\operatorname{id}_{\mathsf H_0}\), the right side of the
necessary inequality is at most
\(\operatorname{id}_{\mathsf H_0}\), for every such measurement
operator and every admissible recovery channel.
For a box probability law $\boldsymbol q=(q_z)_{z\in\mathbb Z_d^2}$
satisfying $q_z\ge1/(2k^2)$ on its active $k\times k$ support, however,
\[
 e_{(1,0)}\ge\frac{k-1}{2k}\ge\frac14,
\]
and $C_{\mathcal E}$ has eigenvalue $d e_{(1,0)}>1$ in the present
dimension range.  With replacement noise this eigenvalue is at least
$(1-\epsilon)d e_{(1,0)}>1$ as well.  Thus that specific reduced
recovery inequality cannot certify these maximally mixed centers,
regardless of recovery or measurement choice. At the strict full-Choi-rank
centers, the optimizer is uniquely $\mathbb{1}_d/d$, so a stationary-anchor
capacity certificate would have to use that anchor.  This does not exclude
the general entropy-transfer framework of the same paper, which is
an essential input to the present argument, or other operator-space
converses.

The same obstruction applies at the balanced spin center. For $p=3/4$,
the dipole eigenvalue of $C_{\mathcal E}$ is
\[
 d e_1=d\left(\frac12+\frac{3}{8j(j+1)}\right)>1
 \qquad(j\ge1).
\]
The receiver is bistochastic, so the reduced right-hand side remains
bounded by \(\id_{\mathsf H_0}\). In particular, no recovery or measurement in that
specific certificate certifies the dimension-$26$ balanced center
at its maximally mixed anchor.

\subsection{Known operator-space constructions and a shared-bound obstruction}

The distinction between a known construction and a known exact
capacity formula is essential here. Gao, Junge, and LaRacuente
develop operator-space estimates and comparisons with channels
whose Stinespring spaces are ternary rings of operators (TROs)
\cite{GaoJungeLaRacuente2018OperatorSpaces,GaoJungeLaRacuente2018TRO}.
The Weyl channel belongs to their modified-TRO group construction:
use the projective representation of \(\mathbb Z_d^2\) and the
uniform group comparator. Let \(\boldsymbol q=(q_z)_{z\in\mathbb Z_d^2}\)
be the Weyl probability law, extended by zero outside its active support.
The symbol in the commutative comparison algebra is the function
\(f(z)=d^2q_z\).
The comparator is completely depolarizing. The common quantum
and private upper bound in that representation is
\[
 u_{\mathrm{TRO}}=2\log_2d-H(\boldsymbol q),
\]
which does not match the exact value \(\log_2d-H(\boldsymbol q)\) here.
The generalized-Pauli discussion in the operator-space paper
also supplies the entanglement-assisted upper bound
\(\log_2d-H(\boldsymbol q)/2\) on this Weyl channel's unassisted
quantum capacity. This bound does not match the exact formula proved here.

More generally, Proposition~3.4 and Corollary~3.5 of
Ref.~\cite{GaoJungeLaRacuente2018TRO} give \(Q(\mathcal T)=P(\mathcal T)\) for a literal
TRO channel \(\mathcal T\), and an upper bound valid for both capacities,
\[
 Q(\mathcal N),P(\mathcal N)
 \le u_{\mathcal T,f}
 =Q(\mathcal T)+\mathrm{tr}_{\rm alg}(f\log_2 f)
 =P(\mathcal T)+\mathrm{tr}_{\rm alg}(f\log_2 f)
\]
for each admissible modified-TRO comparison. Here \(f\) is the
positive symbol in the comparison algebra, \(u_{\mathcal T,f}\) is a
scalar capacity upper bound, and \(\mathrm{tr}_{\rm alg}\) is the
normalized trace functional of that construction.
For our strict-private-gap members,
\(u_{\mathcal T,f}\ge P(\mathcal N)>Q(\mathcal N)\).
Thus no choice of admissible comparison can make this particular
shared bound equal the quantum capacity. This excludes the
matching-bound proof, not membership in the modified-TRO family
or all uses of operator-space analysis.

The same logic excludes a capacity-preserving simulation by a
degradable comparator: if
\(\mathcal N=\mathcal D\circ\mathcal M\circ\mathcal E_0\) with degradable
\(\mathcal M\), CPTP pre- and postprocessing maps
\(\mathcal E_0,\mathcal D\), and \(Q(\mathcal M)=Q(\mathcal N)\),
data processing would imply
\(P(\mathcal N)\le P(\mathcal M)=Q(\mathcal M)=Q(\mathcal N)\).
Smith--Wu's more general comparison results allow additive
comparators beyond degradable channels and are not excluded by
this argument \cite{SmithWu2025Nondegradable}.

The canonical LS example also differs from a random-unitary
group channel. For \(j\ge1\), a unitary in
\(\operatorname{span}\{\mathbb{1},J_x,J_y,J_z\}\) must be scalar.
Indeed, write it as \(a\mathbb{1}+(\boldsymbol u+i\boldsymbol v)\cdot
\boldsymbol J\), with real \(\boldsymbol u,\boldsymbol v\).
The rank-two part of \(U^\dagger U=\mathbb{1}\) forces
\(\boldsymbol u\boldsymbol u^{\mathsf T}
+\boldsymbol v\boldsymbol v^{\mathsf T}\) to be proportional
to \(\mathbb{1}_3\). Its rank is at most two, so both vectors vanish.
The spin-two tensors are independent for \(j\ge1\).
Every Kraus representation lies in the Choi-support Kraus span;
therefore \(\mathcal N_{j,p}\), \(p>0\), is not random unitary.
This elementary support observation is consistent with the
established LS literature
\cite{LandauStreater1993Original,FilippovKuzhamuratova2019LS}.

\subsection{A Rains-converse obstruction at balanced noise}

The receiver's Choi support provides a different obstacle.
Write \(d=2j+1\) and \(\kappa=j(j+1)\). At \(p=3/4\),
a local change of basis identifies
\[
 \omega_{\N_{j,3/4}}=\frac{\Pi_0+\Pi_1}{4},
\]
where \(\Pi_L\) projects onto total spin \(L\) in
\(j\otimes j\). Let \(\Pi=\Pi_0+\Pi_1\),
\(F\) be the swap, and \(X=\sum_aJ_a\otimes J_a\).
Partial time reversal \(\Theta\), which is partial transpose
conjugated by a local unitary, obeys
\[
 \Theta(\Pi)=\frac Fd\left(\mathbb{1}+\frac{3X}{\kappa}\right).
\]
The identity follows from
\(\Theta(\Pi_0)=F/d\) and
\(\Pi_1=(3/\kappa)\sum_a(J_a\otimes \mathbb{1})\Pi_0(J_a\otimes \mathbb{1})\).
On total spin \(L\), its eigenvalue is
\[
 \frac{(-1)^{2j-L}}d
 \left[1+\frac3\kappa
 \left(\frac{L(L+1)}2-\kappa\right)\right].
\]
The bracket increases from \(-2\) to
\((4j+1)/(j+1)\). Hence
\[
 \|\Theta(\Pi)\|_\infty=\frac{4j+1}{d(j+1)}.
\]
The product vector \(|j,j\rangle|j,-j\rangle\) has weights
\(1/d\) and \(3j/[d(j+1)]\) in the two support sectors.
It attains the same value, so the support SDP and product
overlap agree. Wang--Duan's additive support measure is a
lower bound on regularized Rains entanglement
\cite{NewWangDuan2017Rains}. Therefore
\[
 R^\infty(\omega_{\N_{j,3/4}})
 \ge\log_2\frac{d(j+1)}{4j+1}
 =\log_2d-2+\log_2\frac{4(j+1)}{4j+1}.
\]
The last term is strictly positive for every finite spin.
Where the uniform-input quantum formula is proved, this
prevents the standard Rains-information converse from matching
the capacity. At unresolved smaller spins it only prevents
matching that particular rate; the optimized rate might be
larger. The comparison is with unclipped coherent information:
for \(j<3/2\) it is negative, and at \(j=1/2\) there is no
strict gap above its clipping at zero.

\subsection{Endpoint and lower-spin limitations}

For \(j>1\), the coefficient of \(t\log_2(1/t)\) in
\eqref{eq:ac-interior-positive} tends to zero as \(p\to1\).
The interior witness therefore gives no positive endpoint rate;
continuity also does not make this inference valid. The explicit
endpoint witnesses above cover \(j=3/2,2\), while
\(Q(\Phi_j^c)\) remains undetermined here for \(j\ge5/2\).
At spin one the pure channel is self-complementary up to an output
unitary, so \(Q(\Phi_1^c)=0\)
\cite{FilippovKuzhamuratova2019LS}, despite positive complementary
entanglement measures. Positive PPT distance excludes a PPT
factorization in the spin regimes considered here, since the PPT
property is preserved under CPTP pre- and postcomposition.

There is an actual obstruction to extending the higher-spin Rains
identities to \(j=1\). For the normalized qutrit antisymmetric state
\(\rho_-=\Pi_-/3\), Werner twirling reduces a positive comparison to
\(Y=a\Pi_-/3+b\Pi_+/6\), with \(a,b\ge0\), and
\[
 \|Y^\Gamma\|_1=\frac{|b-a|+4a+2b}{3}.
\]
Its largest feasible \(a\) under \(\|Y^\Gamma\|_1\le1\) is \(3/5\),
attained at \(b=0\). Hence
\(R_{\max}(\rho_-)=\log_2(5/3)\), whereas
\(E_{\max}^{\rm PPT}(\rho_-)=E_{\max}(\rho_-)=1\).
The same spin also violates the higher-spin output-norm product formula:
a maximally entangled two-use input has an output eigenvalue satisfying
\[
 1-2p+4p^2/3>(1-p/2)^2\qquad(p>12/13),
\]
where \(1-p/2\) is the one-use maximum output norm.
These are support and output-norm obstructions; neither proves
coherent-information superadditivity
\cite{VollbrechtWerner2001Symmetry,NewWangDuan2017Rains,
FilippovKuzhamuratova2019LS,UpdateMichalakis2007}.

The known spin-one formulas and the basis-correct competing input are
given in the next subsection.
The correlated-spin capacity result likewise retains its condition
\(j(j+1)\ge1536r11^{r-1}\); the fixed-spin, growing-carrier
environmental limits do not satisfy that capacity hypothesis.

\subsection{Known low-spin single-letter formulas and their residual gap}

For $j=1$, Hirche's zero-private-capacity and complementary-capacity
results \cite[Theorem~5.1 and Corollary~5.2]{Hirche2026Estimation},
building on Zhu and Wang's observable-shadowing construction
\cite{EndpointZhuWang2026}, give
\[
 P(\mathcal N_{1,p})=0,\qquad
 Q(\mathcal E_{1,p})=P(\mathcal E_{1,p})
 =h_2(p)+p\log_2 3-\log_2 3\qquad(1/2\le p\le1).
\]
These follow from the less-noisy argument and covariance, rather
than the variance certificate developed here. The complement is
nondegradable for $1/2\le p<4/7$ but remains less noisy.
A broader orthogonally covariant extension is studied in
Ref.~\cite{EndpointBhaleraoBhatiaLeditzky2026}.

A competing input excludes an extension of the uniform-input
formula below a definite threshold. In the magnetic basis
$(|1,1\rangle,|1,0\rangle,|1,-1\rangle)$, use
\[
 \rho_* =\tfrac12\bigl(|1,1\rangle\langle1,1|
                +|1,-1\rangle\langle1,-1|\bigr)
         =\operatorname{diag}(1/2,0,1/2).
\]
The spin matrices give
\[
 \mathcal N_{1,p}(\rho_*)
 =\operatorname{diag}(1/2-p/4,p/2,1/2-p/4),\qquad
 \mathcal E_{1,p}(\rho_*)
 =\operatorname{diag}(1-p,p/4,p/4,p/2),
\]
where the environmental order is the identity, $J_x$, $J_y$, and
$J_z$ Kraus labels. Hence
\begin{align*}
 \Ic(\rho_*,\mathcal E_{1,p})
 &=h_2(p)+2p-h_2(p/2)-1,\\
 \Ic(\mathbb{1}/3,\mathcal E_{1,p})
       -\Ic(\rho_*,\mathcal E_{1,p})
 &=h_2(p/2)+1-\log_2 3+p(\log_2 3-2).
\end{align*}
The last expression is strictly increasing on $[0,1/2]$, is
negative at zero, and is positive at $1/2$. Its unique root there is
$p_*=0.455379159303925\ldots$.
Thus $\rho_*$ improves on the uniform input for $p<p_*$.
These arguments leave $[p_*,1/2)$ unresolved; they do not establish
a new exact-capacity region or an all-block converse.
The equivalent diagonal input in the Cartesian Werner--Holevo
basis is $\operatorname{diag}(1/2,1/2,0)$.

\subsection{Limits of the symmetric-generator certificates}
\label{sec:su-method-limits}

The thresholds in Proposition~\ref{thm:main-su-capacity} are sufficient.
They arise from positive smoothing kernels and a column-variance bound,
not from a known transition in coherent-information additivity.
The environmental response has only two nonconstant harmonic sectors,
but all harmonics present in the measurement contribute to its variance.
Dropping those additional contributions would not verify
Theorem~\ref{thm:main-criterion}. A failed scalar comparison at a lower
degree therefore does not prove superadditivity, and the kernels used
here need not be optimal. Mixtures of positive kernels already improve
the all-probability certificate, indicating a concrete direction for
further optimization.

The smoothing frame has zero eigenvalues above its cutoff. Strict
comparison in the two environmental sectors consequently does not,
by itself, establish uniqueness of the optimizer or stability under
arbitrary channel perturbations. The separate full-frame hypotheses
in Section~\ref{sec:supp-open} must be checked before invoking those
conclusions. The present argument proves additivity for products of
separately certified factors, not for an arbitrary auxiliary channel.

The support-growth witness in
Proposition~\ref{prop:su-complement-positive} survives at \(p=1\)
because the Cartan sector has at least two dimensions. Its coefficient
vanishes in the corresponding \(SU(2)\) endpoint calculation; this is
an obstruction to that witness, not to all possible complementary
codes. Conversely, positive complementary capacity at degree two
does not certify the receiver capacity there. Finally, the defining
representation \(s=1\) gives a depolarizing channel. The large-
representation thresholds do not yield a new all-noise depolarizing
capacity formula, and positivity of its complement is already known
\cite{LeungWatrous2017,SinghDatta2022PositiveCapacity}.

\end{document}